\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Tannakian spectra and valued extensions}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}
\newcommand{\V}{\mathsf{Vect}_K^{\mathrm{fd}}}

\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}
\newcommand{\pow}[2]{#1^{\boxtimes #2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Hh}{\mathcal H}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Tannakian spectra and valued extensions]{Tannakian spectra and valued extensions}

\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}


\begin{document}
\begin{abstract}
We describe tensor characters from valued frames and integral extension data. For a special linear group we construct finite-dimensional cubes in a fiber of all proper restrictions, with a continuous retraction given by determinants. For ordinary characters in characteristic zero we obtain a size dichotomy on each component and a recurrence criterion for uniqueness. For finite group schemes we separate the ordinary and stable spectra. In characteristic two, iterated homology detects flags with the same terminal space. Over any field the ordinary spectrum is uniform Eberlein. Over algebraically closed fields each character has a least algebraically closed field of definition. For three sites and the special linear group of degree three we give finite tests for the scalar data and a Taylor criterion for every character over those data. For special linear groups in every rank we give explicit translation radii and a uniqueness criterion for generic frames with a distinguished line.
At unit Gauss radius we reduce uniqueness over a fixed base character to local injectivity for a quadratic cover. For a fixed three-site incidence pattern we describe the scalar image and a contraction of its fiber. Higher homology pages separate infinitely many characters with identical subgroup marks in characteristic two.
Over any residue field a rational function whose reduction has separable degree at least two tests uniqueness locally at the greatest Gauss extension. A single sequence of lifts detects failure for every such function, with a threshold depending on the function.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}

An invariant tensor can be evaluated in many coordinate frames. Which information comes from their relative positions and which requires a choice of scalar extension? The determinant calculation in Section~\ref{new:tan} exhibits parameters that no proper collection of sites can recover. Section~\ref{new:uni} treats the different question of ordinary uniqueness. For nonsemisimple representations even a wire can vanish. Section~\ref{new:tanmod} explains the consequences of that vanishing.

\subsection{Conventions and main results}

Let $K$ be a field, $k\ge2$, and $\cC$ an essentially small additive
$K$-linear symmetric monoidal category with biadditive $K$-bilinear tensor
product and nonzero unit $\one$. A state has the form
$T:\one\to X_1\otimes\cdots\otimes X_k$. We write $T\ord U$ if one
morphism at each site takes $U$ to $T$. The semiring $\Sp_k(\cC)$
uses mutual restriction, direct sum in disjoint blocks at all sites and
sitewise product $\bp$. Write $\Delta_k(\cC)$ for the zero- and
unit-preserving monotone homomorphisms to $\R_{\ge0}$, with pointwise topology.
We call such a homomorphism a character. The ordinary characters
over a field $E$ are those for finite-dimensional $E$-vector
spaces with all linear maps and the usual flip. We write
$\cD_k(E)=\Delta_k(\mathsf{Vect}_E^{\mathrm{fd}})$ and
$\V=\mathsf{Vect}_K^{\mathrm{fd}}$. This notation with a calligraphic
$\cD$ and field argument is distinct from $D_k(G)$ for a group,
introduced below.

The question of passing from a grading to a nonabelian action
already has a substantive answer for three sites. Let $K$ be algebraically
closed of characteristic zero and let $\mathcal R$ be the category of
finite-dimensional rational representations of $\mathrm{SL}_2$ over $K$.
For a character $F$ let $f$ be its restriction to trivial
representations. Give the standard representation at site $i$
a basis $X_i,Y_i$. For distinct sites $i,j$ use the invariant
bracket $[ij]=X_iY_j-Y_iX_j$, with trivial undisplayed legs.
Here $[ij]^n$ is the polynomial power in the two symmetric
algebras, of degree $n$ at each endpoint. Thus the natural maps
from tensor powers to symmetric powers have already been applied. Set $d_{ii}=0$ and
$d_{ij}=\lim_{n\to\infty}n^{-1}\log F([ij]^n)$ for $i\ne j$,
with existence proved in Lemma~\ref{l:slrate}. A tree pseudometric
is obtained by placing the sites at points of a finite tree with
nonnegative edge lengths and using path distance. Two sites may
occupy the same point.

\begin{introtheorem}[Trivalent invariant tensors]\label{H}
Restriction to trivial representations and the rates $d_{ij}$ induce
a homeomorphism
\[
 \Delta_3(\mathcal R)\ \simeq\ \Delta_3(\V)\times\R_{\ge0}^3,\qquad
 F\longmapsto (f,x_1,x_2,x_3),\quad d_{ij}=x_i+x_j\quad(i\ne j).
\]
The characters obtained from one common maximal torus followed by
Theorem~\mbox{A~\cite{companion1}} are precisely those with $\min_i x_i=0$.
In every arity the rates form a tree pseudometric. For $k\ge3$ the
common-torus construction is not dense.
\prooflink{s:sl}
\end{introtheorem}

\subsection{What replaces a degree in a Tannakian category?}
The three arms in Theorem~\ref{H} have a feature worth isolating.
One can move the frame at each site independently, even though the
tensor is invariant under the simultaneous action. With this freedom,
a previously constant entry becomes a function on a product of
groups. The question is whether a single way of valuing those
functions can account for every tensor at once.

Let $\mathcal T$ be an essentially small neutral Tannakian category
over a field $K$, with fiber functor $\omega$, affine group scheme
$G=\operatorname{Aut}^{\otimes}\omega$ and actions $\rho_X$ on
$\omega X$. We use $D_k(G)=\Delta_k(\mathsf{Rep}_K G)$.
An inclusion at a site is a monomorphism into a possibly larger
object. Say that a character is invariant under inclusions if applying
such maps leaves its value unchanged. A valued extension below means
an extension $E/K$ with a real nonarchimedean absolute value trivial
on $K^\times$, allowing the trivial absolute value. An integral
character $Q$ on based $E$-arrays is additive on external sums,
multiplicative on grouped products, monotone for local matrices over
the valuation ring and equal to $|\cdot|$ on scalars.

\begin{introtheorem}[Valued frames]\label{I}
For $k\ge2$ a character $F\in\Delta_k(\mathcal T)$ is invariant under
inclusions if and only if there exist a valued extension $E/K$,
an integral character $Q$ and $g_i\in G(E)$ with $g_k=1$ such that
for all states $T$ on all lists $(X_i)$,
\[
 F(T)=Q\big((\otimes_i\rho_{X_i}(g_i))\omega(T)_E\big).
\]
For each such field and every $f\in\Delta_k(\V)$ there exists $Q$
extending $f$. Every tuple of frames then gives a character over $f$.
If $\mathcal T$ is semisimple the representation holds for the full
spectrum.
\prooflink{s:tann}
\end{introtheorem}

The quantifiers are important here. The same field and frames work
for every object, without a finite generation assumption on the
category. The extension assertion includes finite base fields.
Its proof interpolates over auxiliary fields and descends the local
maps with subexponential loss. On the other hand, the restriction to
inclusion-invariant characters has real content. Although every
injection splits as a map of fiber spaces, its retraction may fail to
respect the group. We can detect this failure even in a category with
no finite tensor generator.

\begin{introtheorem}[The obstruction from the unipotent radical]\label{J}
Let $\mathcal T$ be neutral Tannakian over a field of characteristic
zero. For each fixed $k\ge2$, all characters admit the representation
of Theorem~\ref{I} if and only if $\mathcal T$ is semisimple.
In the nonsemisimple case one inclusion of a line into an exterior
power detects failure in every arity. For an affine algebraic group
over an algebraically closed field this criterion is reductivity of
$G^\circ$.
\prooflink{s:radical}
\end{introtheorem}

For the remaining classifications in this introduction assume $K$
algebraically closed of characteristic zero and algebraic groups
affine of finite type. There is a concrete measure of what the
obstruction leaves out.
For a connected reductive group the two-site spectrum is the real
dual of the character lattice of a maximal torus modulo its Weyl
group, by Proposition~\ref{p:twoG}. For the additive group,
Theorem~\ref{t:twoGa} gives instead
\[
 D_2(\mathbb G_a)\simeq
 \{(d,\alpha,\beta)\in[0,\infty)\times[0,1]^2:
                  e^{-d}\alpha\le\beta\le e^d\alpha\}.
\]
Here $d$ measures the growth of the identity wires of the Jordan
blocks. The other coordinates measure the inclusions of the invariant
line in a block of length two, at the two possible sites. In particular
the same wire growth is compatible with vanishing on those lines.

The freedom to choose $E$ in Theorem~\ref{I} raises a uniqueness
question. For connected $G$, Theorem~\ref{th:canonical} identifies the
inclusion-invariant subspace homeomorphically with translation-invariant
integral characters on the single field $K(G^k/\operatorname{diag}G)$.
The inverse is a uniform limit in logarithmic coordinates for each
nonzero regular array. Passing to scalar values gives a closed
surjection onto the ordinary spectrum times the space of invariant
valuations, with compact inverse images of compact sets
(Proposition~\ref{p:invval}). We next ask how much of this structure
can be read from two-site experiments.

\begin{introtheorem}[Tree data and their fibers]\label{K}
For $G=\mathrm{SL}_2$ and any $k\ge2$ the continuous map
\[
 D_k(G)\longrightarrow \Delta_k(\V)\times
 \{\text{tree pseudometrics on the $k$ sites}\},\qquad
 F\longmapsto (f,(d_{ij}))
\]
is surjective. For each fixed $f$ and $k\ge4$ the fiber with all
off-diagonal distances equal to two contains an injectively
parametrized family indexed by $(0,2)^{k-3}$.
\prooflink{s:alltree}
\end{introtheorem}

At three sites the invariant lines of Theorem~\ref{H} determine the
answer. At four sites two different pairings already have the same
multidegree. In a linear combination their largest coefficients can
cancel to a prescribed order, which a pairwise measurement cannot
see. The proof exhibits a family of tests that reads these orders
separately. The distinction concerns the pair data. The richer
invariant valuation in Proposition~\ref{p:invval} can see such
cancellations.

The three-site calculation can nevertheless be used for all groups
whose identity component is reductive with all simple factors of
type $A_1$.
One must distinguish a central kernel from a group of components.
A central kernel grades the local objects, while components can
identify different choices of lengths. Write
$L_k(M)=\ker(M^k\xrightarrow{\sum}M)$ and let $X^*(H)$ denote the
group of algebraic characters of $H$.

\begin{introtheorem}[Descent and rank-one factors]\label{L}
For $k\ge2$ a finite central isogeny $\widetilde G\to G$ induces
$D_k(\widetilde G)\simeq D_k(G)$ by inflation of states. For a closed
normal subgroup $H$ with finite quotient $Q=G/H$, restriction of
representations induces $D_k(H)/Q\simeq D_k(G)$. Both maps are
homeomorphisms. If
$H=G^\circ=(\mathrm{SL}_2^r\times\mathbb G_m^s)/Z$ with $Z$ finite
central, then
\[
 D_3(G)\simeq\bigl(\Delta_3(\V)\times\R_{\ge0}^{3r}\times
             \ch_{\Z}(L_3(X^*(H)),\R)\bigr)/Q .
\]
The action fixes the first factor, permutes the $r$ triples of arms
and acts on the last factor by duality from the lattice action.
\prooflink{s:rankone}
\end{introtheorem}

The length and lattice parameters in Theorem~\ref{L} can be
contracted simultaneously, compatibly with passing to full tensor
subcategories closed under subquotients. Corollary~\ref{c:retract}
uses this compatibility to obtain a strong deformation retraction
for categories with arbitrarily many generators of the indicated
type.

For $\mathrm{GL}_m$ and $\mathrm{SL}_m$ a relative position has
several coordinates. Proposition~\ref{p:hc} recovers all of them from
identity wires. Proposition~\ref{p:htrop} determines their simultaneous
image in arbitrary arity by tropicalization, and
Corollary~\ref{c:hhorn} characterizes the three-site image by Horn
inequalities. We distinguish throughout between an image theorem
for these observations and a classification of all characters.

\subsection{Which information is left after fixing the valuation?}
An ordinary character $f$ assigns a value to every constant array.
The scalar valuation specifies the size of every rational function
of a generic frame. A matrix of rational functions involves both
kinds of data. For a matrix one can use the minors to separate the
two contributions. With three or more sites, ordinary elimination
of rows can mix sites and cease to be an allowed operation. This is
the reason for studying the projection
\[
 \pi:F\longmapsto(f,v_F)
\]
of Proposition~\ref{p:invval}. For the function field described
below, $v_F$ is minus the logarithm of the value on nonzero scalars
of the invariant integral character corresponding to $F$.
We give an exact description of its
fibers and criteria for them to consist of one point.

Here $K$ is algebraically closed of characteristic zero, $k\ge2$,
$G$ is a connected affine algebraic group, $P=G^k$,
$X=P/\operatorname{diag}G$ and $L=K(X)$. For reductive $G$, choose
a Borel subgroup $B$ of $P$ and multiplicative representatives
$e_\lambda$ for the weights $\Lambda_X$ of rational eigenfunctions.
A useful field is $E=L^B$. It keeps the ratios between two coefficients
that transform by the same weight.

\begin{introtheorem}[Classification over the invariant field]\label{M}
For connected reductive $G$, $D_k(G)$ is homeomorphic to the pairs
\[
 (\ell,q)\in\ch_{\Z}(\Lambda_X,\R)\times
 \{\text{integral characters on arrays over } E
             \text{ trivial on }K^\times\}
\]
satisfying the product inequalities \eqref{eq:admissible}.
Over $(f,v)$ one prescribes $\ell(\lambda)=-v(e_\lambda)$,
$q|_K=f$ on constant arrays and $q(a)=e^{-v(a)}$ on $E^\times$.
These tests require no choice of a character over $L$. For a
coefficient space of dimension $b$, the logarithmic error in the
$n$th approximation of a nonzero value is at most
$12b\log(2(n+1))/n$. If $B$ has a dense orbit, $\pi$ is a
homeomorphism.
\prooflink{s:boreltest}
\end{introtheorem}

Three criteria approach uniqueness from different directions.
Theorem~\ref{t:cutrigidity} uses the ordinary character alone. For a
cut rank, every valued extension is the sum of the absolute values
of the invariant factors of the corresponding matrix.
Theorem~\ref{th:gradedrigid} uses only the valuation and its associated
graded ring. Corollary~\ref{c:dualframe} treats all pairs together by
asking for order comparisons between framed powers and sums of scalar
multiples of constant arrays. These tests also apply on the
inclusion-invariant part for nonreductive $G$.

The first positive-dimensional field for $\mathrm{SL}_2$ occurs with
four sites. Its coordinate is the cross-ratio $z$. The two radii
in the following statement have different origins. The central edge
of the tree has length $h$ and the shortest pendant edge has length
$\delta$, giving $R=e^{-2h-2\delta}$. The scalar valuation gives
$\rho=\min_{c\in K}|z-c|$ after ordering the labels as in
\eqref{eq:fourpq}.

\begin{introtheorem}[Four sites]\label{N}
For $G=\mathrm{SL}_2$ and $k=4$ the fiber over $(f,v)$ is
homeomorphic to the integral extensions $Q$ of $f$ on $K(z)$ with
the prescribed absolute value satisfying
\[
 R^j Q((D_jA)(z))\le(r+1)Q(A(z))
 \quad(0\le j\le r,\ \deg A\le r).
\]
Here $D_j$ extracts the coefficient of $Y^j$ in $A(t+Y)$ and $A$
ranges over polynomial arrays over $K$. The fiber has a strong
deformation retraction onto its pointwise greatest character.
Each state takes a compact interval of values. If $R=\rho$, the
fiber is a singleton.
\prooflink{s:slfour}
\end{introtheorem}

A scalar valuation can already distinguish configurations with the
same wire lengths. Theorem~\ref{N} fixes the entire valuation. To
decide whether all fibers are singletons one may instead vary the
valuation while keeping the ordinary character fixed. This change
in quantifiers permits an encoding by flags.

\begin{introtheorem}[A universal test in type A]\label{O}
Fix $k\ge3$ and $f$. For $G=\prod_\nu\mathrm{SL}_{m_\nu}$, $m_\nu\ge2$,
put
\[
 D=\sum_\nu\left((k-2)\binom{m_\nu-1}{2}+(k-3)(m_\nu-1)\right).
\]
All fibers over $(f,v)$ for this $G$ are singletons if and only if
$f$ has a unique integral extension to $K(t_1,\ldots,t_D)$ for
each real nonarchimedean absolute value trivial on $K^\times$.
To test uniqueness for all connected affine groups on the
inclusion-invariant spectrum it suffices to test the groups
$\mathrm{SL}_m$ for all $m\ge2$.
\prooflink{s:liftreduction}
\end{introtheorem}

For example $D(3,3)=D(2,4)=1$. Triples of $\mathrm{SL}_3$ and
quadruples of $\mathrm{SL}_2$ each test the one-variable extension problem for ordinary characters
of the respective arity. We give explicit encodings in both cases. The
equivalence does not settle the one-variable problem.

\subsection{Realizations and variation within a fiber}
The extension problem has a separate existence component. A realization
may already carry an integral character over a valued field, and a
comparison may enlarge that field. Preserving all the earlier values
is what allows us to lift a character to a larger category.

\begin{introtheorem}[Extension and elliptic motives]\label{P}
An integral character extends along every isometric field extension.
In a neutral Tannakian category the inclusion-invariant spectrum
surjects onto that of any full tensor subcategory closed under
subquotients. Let $\mathcal M_E$ be generated by $h^1(E)$ for a
complex elliptic curve in the category of pure Andr\'e motives with
rational coefficients and modified symmetry. Every character extends
to the ambient category. In the non-CM case
\[
 \Delta_3(\mathcal M_E)\simeq
 \Delta_3(\mathsf{Vect}^{\mathrm{fd}}_\Q)\times
 \R_{\ge0}^{3}\times\R^2.
\]
A character comes from the Hodge bigrading exactly when the smallest
of the three arm lengths is zero. For a CM curve all characters
come from the bigrading in every arity.
\prooflink{s:mot}
\end{introtheorem}

For a finite family of pairwise nonisogenous elliptic curves,
Theorem~\ref{t:ellfamily} computes the rational spectrum at three
sites, including the Galois action on the CM factors. In every arity
a common Hodge bigrading requires a single potential for all the
curves. Two restrictions can each satisfy the one-curve test and
fail this simultaneous condition.

The preceding existence statement also helps compare two extensions
over a single field. If we embed the field isometrically in a larger
one, we can extend both characters and search for a common upper
bound there. A convenient larger field has a Gauss absolute value,
which takes the maximum of the weighted monomials in each polynomial.

\begin{introtheorem}[Greatest characters]\label{Q}
In the setting of Theorem~\ref{M}, suppose the valued field $L^B$
embeds over $K$ isometrically in the completion of a rational
function field with a Gauss absolute value. Then the fiber over
$(f,v)$ has a pointwise greatest character. This holds in particular
in complexity at most one and whenever $v$ is trivial on $L^B$.
If $L$ itself admits rational Gauss coordinates, the fiber has a
strong deformation retraction onto its greatest character, also
for connected nonreductive $G$ on the inclusion-invariant spectrum.
\prooflink{s:gauss}
\end{introtheorem}

The statement about a greatest character has a simultaneous meaning.
One and the same character attains the maximum for every state.
The order comparisons in Section~\ref{s:dualext} compute
both extremes for each state separately. Equality of the two
extremes for all states is precisely the missing uniqueness assertion.

\subsection{From extension of characters to realization functors}
We now give two tests for uniqueness. The first concerns ordinary
arrays with trivial absolute value. The second concerns a field of
variable coefficients equipped with a fixed norm. Neither test assumes
that uniqueness is known for tensors of arbitrary order.

\begin{introtheorem}[Ordinary fields]\label{R}
For an extension $E/K$ in characteristic zero, the components of a
fiber of ordinary restriction are contractible and indexed by extensions
of the character to the relative algebraic closure of $K$ in $E$.
For fixed $k\ge2$, uniqueness for all such extensions with $K$
algebraically closed is equivalent to metrizability of $\cD_k(\C)$,
and also to separability. If uniqueness fails, continuum many disjoint
nonempty open sets meet a single fiber over $\overline\Q$.
\prooflink{s:fieldfive}
\end{introtheorem}

The distinction between a contraction and a unique extension becomes
especially visible for four sites. In the notation of Theorem~\ref{N},
$R$ measures the radius at which information is discarded, while
$\rho$ is the ambient radius of the cross-ratio parameter.

\begin{introtheorem}[A fixed valuation and a dichotomy]\label{S}
In the type A setting of Theorem~\ref{O} with $D>0$, for any fixed
norm on the rational field of $D$ parameters with bounded coordinate
derivations, one invariant valuation independent of $f$ tests
uniqueness of extensions of each $f$ at that norm. For four sites
and $\mathrm{SL}_2$ at fixed $f,\rho$, either every fiber with
$R<\rho$ is a singleton or each contains $|K|$ arcs meeting only
at a common endpoint. The alternative is unchanged on replacing
$\rho$ by a positive rational power.
\prooflink{s:extorbit}
\end{introtheorem}

For valued extensions one can always choose a greatest extension
under the hypotheses below. To detect whether another choice
exists it suffices to study one automorphism, at the cost of
varying the valued base.

\begin{introtheorem}[A test for universal uniqueness]\label{AH}
Fix $k\ge2$, a trivially valued algebraically closed field $K$
of characteristic zero and $f\in\cD_k(K)$. Every prescribed
valued extension admits a greatest lift of $f$. Uniqueness for
all extensions is equivalent to invariance under $z\mapsto 2z$
of every lift to a unit Gauss variable over the greatest lift on
each nontrivially valued algebraically closed $F/K$ of finite
transcendence degree. The two-variable fixed locus in
Theorem~\ref{t:slopes7} gives a corresponding test for curves.
\prooflink{s:slopes7}
\end{introtheorem}

The distinction between scalar information and its extension is
also needed when a representation contains a nonsplit subobject.
We keep the original morphisms while changing the group that supplies
the matrix coefficients. Write $G\to R$ for the pro-reductive
envelope, whose simple representations restrict bijectively, up to
isomorphism, to the indecomposable $G$-modules. Put
$A=K[R^k]^G$, using simultaneous right translation by $G$.
Here an admissible seminorm $\nu$ on $A$ is multiplicative,
nonarchimedean, trivial on $K^\times$, invariant under left
translations at each finite stage, zero at zero and at most one on
each single-site invariant subalgebra. Its residue fraction field
is $\operatorname{Frac}(A/\ker\nu)$ with the induced norm. The
precise translation action and the topology on the pairs are given
in Section~\ref{s:radical7}.

\begin{introtheorem}[The full spectrum in characteristic zero]\label{AI}
Let $G$ be connected affine algebraic over an algebraically closed
field $K$ of characteristic zero. For $k\ge2$, the full spectrum
$D_k(G)$ is homeomorphic to the space of pairs consisting of an
admissible seminorm on $K[R^k]^G$ and a translation-invariant
integral character over its residue fraction field, where $R$ is
the pro-reductive envelope. At two sites the seminorm alone
suffices. The general neutral case follows by descent, finite orbits
and inverse limits.
\prooflink{s:radical7}
\end{introtheorem}

In positive characteristic a different argument uses the values
on permutation modules. For a finite group with cyclic Sylow
$p$-subgroup of order $p^a$, Theorem~\ref{t:radcyclic7} gives
exactly $a+1$ points at two sites over any field of characteristic
$p$.

\subsection{Varying the norm and fixing the pair values}
The existence of a greatest lift gives a function of the norm.
A second lift with a different value consumes part of the change
of slope of this function. Varying the radii together allows one
to isolate the field of fewer variables on which the loss first
occurs.

A logarithmic radius is the logarithm of the norm of a Gauss
variable. The extra condition in the second assertion below asks
for constancy of the character on the nonzero simultaneous
invariants of each tuple of absolutely irreducible rational
representations of a finite group. The constant may depend on
the tuple.

\begin{introtheorem}[Exceptional radii]\label{AK}
Fix an ordinary character over a trivially valued algebraically
closed field of characteristic zero. In any positive finite
number of Gauss variables the set of logarithmic
radii with more than one integral lift is a countable union of
proper affine subspaces with rational direction spaces. Under
\eqref{eq:constant8} uniqueness over a valued extension is
equivalent to ordinary uniqueness over its residue extension.
In this case the exponents on all partial diagonals with at least
two sites are sums of the corresponding entries of a single
probability vector.
\prooflink{s:residue8}
\end{introtheorem}

One can also prescribe a collection of radii and vary the
character. Here the interpolation has to respect integral maps
on each representation block. Interpolating the values on
arbitrary tensors directly would lose the direct sum identity.

For this test, universal uniqueness means uniqueness of a lift
of every ordinary character over every trivially valued
algebraically closed field of characteristic zero to every
prescribed valued extension. The Hahn field $\C((u^\R))$
consists of series with well-ordered real support. The norm of a
nonzero series is $e^{-a}$ for its least exponent $a$. The
singleton cut rank at site $i$ is the integral character given by
the sum of the absolute values of the nonzero elementary divisors
of the matrix obtained by flattening that site against all others.

\begin{introtheorem}[Testing a neighborhood of a rank]\label{AL}
In fixed arity $k\ge2$, universal uniqueness as in
Theorem~\ref{t:hahnfield8} is equivalent to metrizability of the
space of integral characters with the given scalar norm on
$\C((u^\R))$. It suffices that some neighborhood of one singleton
rank have no uncountable disjoint collection of nonempty open
subsets. Over each constant field as in Theorem~\ref{AK}, for
any countable list of finite logarithmic radius vectors, each with
$\Q$-linearly independent coordinates, a dense set of ordinary
characters has unique lifts simultaneously at the listed vectors.
\prooflink{s:pathfield8}
\end{introtheorem}

A separate use of positivity is to choose values on the two-site
states before evaluating more general tensors. This permits a
classification in terms of linear inequalities even when a
group has wild representation type.

\begin{introtheorem}[Pair values and extreme points]\label{AM}
In an essentially small additive rigid symmetric tensor category
with bilinear tensor product, the characters with prescribed
two-site evaluations are exactly the extreme points of the inverse
limit of the bounded polytopes of Section~\ref{s:poly8}. The limit
is a Bauer simplex when nonempty. For a finite group with Klein
four Sylow subgroup over a perfect field of characteristic two,
Theorem~\ref{t:klein8} gives all two-site evaluations explicitly,
including their topology.
\prooflink{s:klein8}
\end{introtheorem}

For the Tannakian statements the point of departure is reconstruction
\cite{DM}. The minimality argument for multiplicativity adapts a
seminorm argument from nonarchimedean analysis \cite{Berk,Jiang}.
The scalar part of the generic orbit construction belongs to the
theory of invariant valuations \cite{VLV,VTV,VCol,VCU}. We track
external sums and integral restriction on arrays in addition to the
scalar absolute value. The proofs below separate these steps and
state the relevant classical inputs locally. The classifications
are relative to the ordinary tensor spectrum whenever that spectrum
appears as a factor. We have not established priority over every
formulation in the literature.

The last three tests apply to shifts indexed by a bi-ordered group, determinant states of a represented matroid and order spaces inside a modular fiber. Their hypotheses and proofs are given in Section~\ref{r18:det}.

Section~\ref{r19:field} controls the number of independent coefficients needed at each precision. Its measure criterion for uniqueness requires full support, an additional requirement even when an invariant probability is unique.

A triple of full flags in dimension three has a rational parameter.
The next criterion determines how the motion of that parameter
under the group constrains the entire array character.
It also treats any connected reductive group in complexity one.

\begin{introtheorem}[Translation radius in complexity one]\label{r20:CS}
Over an algebraically closed field $K$ of characteristic zero let
$G$ be connected reductive, $P=G^k$, $k\ge2$, $B$ a Borel subgroup
of $P$ and $L=K(P/\operatorname{diag}G)$. Suppose $L^B=K(z)$ for a
transcendental $z$. For an invariant valuation $v$ on $L$ trivial
on $K^\times$ write $|\cdot|=e^{-v}$ on $L^\times$ and set
\[
 R=\max_{p\in P(K)}|p z-z|,\qquad
 \rho=\min_{c\in K}|z-c|.
\]
For each $f\in\Delta_k(\V)$ the fiber over $(f,v)$ is homeomorphic
to the integral extensions $q$ of $f$ to $K(z)$ at this absolute
value satisfying
\[
 R^j q((D_j A)(z))\le (r+1)q(A(z))
 \qquad(0\le j\le r,\ \deg A\le r).
\]
Here $D_j A$ is the coefficient of $Y^j$ in the polynomial array
$A(Z+Y)$ over $K$. The fiber strongly deformation retracts onto
its greatest element and is a singleton when $R=\rho$.
For $G=\mathrm{SL}_3$ and $k=3$, the scalar parameters are determined
by the norms of six incidences and one determinant together with the
absolute value on the triple ratio field. Their realizability is
equivalent to the finite tests \eqref{r20:fincheck}.
\prooflink{r20:sec}
\end{introtheorem}

Theorem~\ref{r20:jets} extends the inequalities to independently
movable coordinates, including any number of factors of type $A_2$
at three sites. Example~\ref{r20:example} gives a family with all
pairwise tests fixed and an exact threshold for the scalar data.

In the next family all coordinates move together. The quotient of a
configuration of flags by projective transformations gives explicit
radii even when the gaps at the different sites are unequal.

\begin{introtheorem}[A distinguished line at each site]\label{fl21:main}
Let $G=\mathrm{SL}_m$ over an algebraically closed field $K$ of
characteristic zero, $m\ge2$, $k\ge3$. In the frames
$g_i\operatorname{diag}(1,t^{a_i},\ldots,t^{a_i})h_i$ take
independent generic invertible matrices $g_i,h_i$ and integers
$a_1\ge\cdots\ge a_k\ge0$. Use the induced $t$-adic valuation
on the quotient by the simultaneous right action, normalizing
frame determinants to one. Write $0<|t|<1$.
The fiber at these scalar data and each fixed ordinary character
admits a strong deformation retraction to its greatest element.
In rational coordinates on the field of Borel invariants the
Taylor test of Theorem~\ref{r20:jets} holds with radii
\[
 |t|^{a_i}\quad(m+2\le i\le k,\ m-1\text{ coordinates per }i),
 \qquad 1\quad\text{on all remaining coordinates}.
\]
In particular the fiber is a singleton if at most $m+1$ of the
$a_i$ are positive.
\prooflink{fl21:sec}
\end{introtheorem}

A single quadratic restriction suffices to test uniqueness. The
two fields can be fixed in advance, even when the original
extension has many independent parameters. The same argument
determines the largest possible size of a fiber on a class of
finite covers.

\begin{introtheorem}[A quadratic test and maximal fibers]\label{univ26:main}
Fix $k\ge2$. Give $H=\C((u^\R))$ its Hahn norm as in
Section~\ref{s:hahnfield8}, and let $Z$ have Gauss radius one.
Universal uniqueness in Theorem~\ref{t:hahnfield8} is equivalent to
injectivity of restriction of integral characters at the given norm
from $H(Z)$ to $H(Z^2)$. It suffices to have injectivity on some
neighborhood of one singleton cut rank. If uniqueness fails, every
such neighborhood contains a character whose fiber over $H(Z^m)$
has exactly $m$ points simultaneously for every $m\ge2$.
For ordinary uniqueness in Theorem~\ref{t:fieldccc} the same
assertions hold with $H$ replaced by
$K_*=\overline{\Q(t_1,t_2,\ldots)}$ and trivial norms.
\prooflink{univ26:sec}
\end{introtheorem}

We return to the extension problem with the
character on the base field held fixed.
\begin{introtheorem}[Local quadratic detection]\label{introX30}
Suppose a nonarchimedean field $B$ contains a trivially valued
algebraically closed subfield of characteristic zero. Fix an
integral character $P$ of $B$ and the unit Gauss norm on $B(z)$.
For the fiber $\mathcal X(P)$ of extensions, with greatest
element $G$, one has
\[
 \mathcal X(P)=\{G\}
 \quad\Longleftrightarrow\quad
 Q\longmapsto Q|_{B(z^2)}
 \text{ is injective near }G\text{ in }\mathcal X(P).
\]
The statement also holds after rescaling by the value group.
\prooflink{r30fx:sec}
\end{introtheorem}
We also describe a three-flag scalar fiber and produce
infinitely many characters with identical subgroup marks
in characteristic two. These results address different
notions of uniqueness.

The quadratic map can itself be replaced. This permits
positive residue characteristic and maps without deck symmetries.
\begin{introtheorem}[Rational detection]\label{introR31}
Let $B$ be any nonarchimedean field and let
$P$ be an integral character over $B$. Use unit Gauss norm on
$B(z)$. For every $f\in B(T)$ represented by integral polynomials
with nonzero reduced denominator and nonconstant reduced quotient
of separable degree at least two, uniqueness of extension is equivalent to
local injectivity at the greatest extension of
\[
                    Q\longmapsto Q|_{B(f(z))}
\]
within the fiber over $P$.
Here separable degree counts the distinct geometric points of a
generic fiber of the reduced map. The residue field may be finite.
\prooflink{escape32sec}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Arrows trace the inputs to each conclusion. Dashed frames identify external inputs and dotted frames signal hypotheses.

\tikzset{boxstep/.style={draw,rounded corners=1.8pt,thin,align=center,font=\small,
text width=3.85cm,minimum height=10mm,inner sep=3pt},
main/.style={boxstep,very thick,fill=black!6},ext/.style={boxstep,dashed,draw=citeblue},
cond/.style={boxstep,draw=linkred,densely dotted,thick,fill=linkred!3},
dep/.style={-{Stealth[length=1.9mm]},line width=.55pt}}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.9cm,y=1.65cm]
\node[boxstep] (f) at (0,0) {Filtrations\\Proposition~\mbox{3.1~\cite{companion3}}};
\node[ext] (c) at (1,0) {Semisimplicity\\Clebsch--Gordan};
\node[boxstep] (m) at (2,0) {Transvections\\Lemma~\ref{l:slmove}};
\node[boxstep] (r) at (1,-1) {Wire rates\\Lemma~\ref{l:slrate}};
\node[boxstep] (o) at (2,-1.5) {Invariant lines\\Lemma~\ref{l:slcost}};
\node[boxstep] (a) at (0,-1.5) {Independent flags\\Proposition~\ref{p:slflags}};
\node[boxstep] (t) at (1,-2.2) {Tree condition\\Proposition~\ref{p:sltree}};
\node[boxstep] (k) at (2,-2.8) {Multiplicities\\Proposition~\ref{p:slrecover}};
\node[main] (h) at (1,-3.5) {Three sites\\Theorem~\ref{H}};
\foreach \a/\b in {f/a,c/r,r/a,r/t,r/o,m/o,o/k,k/h,t/h,a/h}\draw[dep] (\a)--(\b);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.54cm]
\node[ext] (t) at (0,0) {Reconstruction\\Deligne--Milne \cite{DM}};
\node[boxstep] (a) at (0,-1) {Regular action\\Lemma~\ref{l:framenorm}};
\node[boxstep] (m) at (0,-2) {Refinement\\Lemma~\ref{l:minimal}};
\node[boxstep] (l) at (0,-3) {Localization\\Lemma~\ref{l:localize}};
\node[boxstep] (b) at (2,0) {Reduction\\Lemma~\ref{l:treeinitial}};
\node[boxstep] (c) at (2,-1) {Thresholds\\Lemma~\ref{l:treethreshold}};
\node[ext] (e) at (1,-2) {Extension theorem\\Fritz \cite{Fritz}};
\node[boxstep] (d) at (2,-2) {Integral extension\\Prop.~\ref{p:treeextension}};
\node[main] (i) at (1,-3) {Valued frames\\Theorem~\ref{I}};
\node[boxstep] (j) at (0,-4) {Filtration\\Lemma~\ref{l:mono}};
\node[main] (rr) at (1,-4) {Radical criterion\\Theorem~\ref{J}};
\node[boxstep] (f) at (2,-4) {Filtered states\\Prop.~\mbox{3.1~\cite{companion3}}};
\foreach \a/\b in {t/a,a/m,m/l,l/i,b/c,c/d,e/d,d/i,i/rr,j/rr,f/rr}\draw[dep] (\a)--(\b);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.63cm]
\node[main] (i) at (1,0) {Valued frames\\Theorem~\ref{I}};
\node[boxstep] (a) at (1,-1) {Interpolation\\Lemma~\ref{l:orbitavg}};
\node[main] (b) at (1,-2) {Generic orbit\\Theorem~\ref{th:canonical}};
\node[boxstep] (c) at (1,-3) {Scalar valuation\\Prop.~\ref{p:invval}};
\node[boxstep] (d) at (1,-4) {Finite tests\\Corollary~\ref{c:invpoly}};
\node[boxstep] (t) at (0,-1) {Lifting trees\\Lemma~\ref{l:treematrices}};
\node[boxstep] (u) at (0,-2) {Four-site tests\\Prop.~\ref{p:cross}};
\node[main] (k) at (0,-3) {Tree fibers\\Theorem~\ref{K}};
\node[boxstep] (w) at (2,-1) {Wire values\\Lemma~\ref{l:hwire}};
\node[boxstep] (h) at (2,-2) {Pair coordinates\\Prop.~\ref{p:hc}};
\node[boxstep] (r) at (2,-3) {Joint positions\\Prop.~\ref{p:htrop}};
\node[boxstep] (v) at (2,-4) {Three sites\\Corollary~\ref{c:hhorn}};
\foreach \a/\b in {i/a,a/b,b/c,c/d,u/k,i/w,w/h,h/r,r/v}\draw[dep] (\a)--(\b);
\draw[dep] (i.south west) -- ++(-.068,-.20) |- (u.east);
\draw[dep] (t.west) -- ++(-.11,0) |- (k.west);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.56cm]
\node[boxstep] (a) at (0,0) {Central kernel\\Prop.~\ref{p:centiso}};
\node[boxstep] (b) at (1,0) {Products\\Prop.~\ref{p:producttrip}};
\node[boxstep] (c) at (2,0) {Orbit extension\\Lemma~\ref{l:orbitext}};
\node[boxstep] (d) at (1,-1) {Component action\\Prop.~\ref{p:charact}};
\node[boxstep] (e) at (2,-1) {Finite quotient\\Prop.~\ref{p:compdesc}};
\node[main] (f) at (1,-2) {Descent\\Theorem~\ref{L}};
\foreach \a/\b in {a/d,b/d,c/e,d/f,e/f}\draw[dep] (\a)--(\b);
\draw[dep] (a) |- (f);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.59cm]
\node[boxstep] (a) at (1,0) {Valuation map\\Prop.~\ref{p:invval}};
\node[boxstep] (b) at (0,-1) {Cut rigidity\\Theorem~\ref{t:cutrigidity}};
\node[boxstep] (c) at (1,-1) {Highest weights\\Lemma~\ref{l:highest}};
\node[boxstep] (d) at (2,-1) {Initial forms\\Theorem~\ref{th:gradedrigid}};
\node[main] (e) at (1,-2) {Classification\\Theorem~\ref{M}};
\node[boxstep] (h) at (2,-2) {Flag encoding\\Lemma~\ref{l:flagencode}};
\node[boxstep] (f) at (0,-2) {Taylor bounds\\Lemmas~\ref{l:fourjets}, \ref{l:fourlift}};
\node[main] (g) at (0,-3) {Four sites\\Theorem~\ref{N}};
\node[main] (j) at (2,-3) {Type A tests\\Theorem~\ref{O}};
\foreach \x/\y in {a/b,a/c,a/d,c/e,h/j,e/j,f/g}\draw[dep] (\x)--(\y);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.6cm]
\node[boxstep] (a) at (1,0) {Valued extension\\Theorem~\ref{t:motextension}};
\node[boxstep] (b) at (0,-1) {Subcategories\\Prop.~\ref{p:motlift}};
\node[boxstep] (c) at (1,-1) {Galois descent\\Theorem~\ref{t:motgalois}};
\node[boxstep] (d) at (2,-1) {Gauss paths\\Theorem~\ref{t:gausspath}};
\node[ext] (f) at (0,-2) {Andr\'e and Moonen\\Elliptic input};
\node[main] (g) at (1,-2) {Elliptic motives\\Theorem~\ref{P}};
\node[boxstep] (e) at (2,-2) {Translation\\Prop.~\ref{p:gaussframe}};
\node[boxstep] (h) at (1,-3) {Reconstruction\\Theorem~\ref{M}};
\node[main] (j) at (2,-3) {Greatest element\\Theorem~\ref{Q}};
\foreach \x/\y in {a/b,a/d,b/g,c/g,f/g,d/e,h/e,e/j}\draw[dep] (\x)--(\y);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.57cm]
\node[boxstep] (a) at (0,0) {Relative Taylor map\\Theorem~\ref{t:fieldhomotopy}};
\node[boxstep] (b) at (1,0) {Taylor bounds\\Prop.~\ref{p:extconvex}};
\node[boxstep] (c) at (2,0) {Flag coordinates\\Theorem~\ref{O}};
\node[main] (d) at (0,-1) {Ordinary fibers\\Theorem~\ref{R}};
\node[boxstep] (e) at (1,-1) {Dilation orbits\\Theorem~\ref{t:extarcs}};
\node[boxstep] (f) at (2,-1) {One valuation\\Theorem~\ref{t:extsingle}};
\node[boxstep] (g) at (0,-2) {Variable radii\\Theorem~\ref{t:extall}};
\node[main] (h) at (1,-2) {Fixed norm\\Theorem~\ref{S}};
\node[boxstep] (i) at (2,-2) {Four sites\\Theorem~\ref{N}};
\foreach \x/\y in {a/d,b/e,b/f,c/f,d/g,e/h,f/h,i/h}\draw[dep] (\x)--(\y);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.53cm]
\node[boxstep] (a) at (0,0) {Greatest lift\\Cor.~\ref{c:generalmax7}};
\node[boxstep] (b) at (1,0) {Envelope\\Section~\ref{s:radical7}};
\node[boxstep] (c) at (2,0) {Tilted price\\Theorem~\mbox{11.1~\cite{companion3}}};
\node[boxstep] (d) at (0,-1) {Unit dilation\\Theorem~\ref{t:unit7}};
\node[boxstep] (e) at (1,-1) {Evaluation\\Lemma~\ref{l:radeval7}};
\node[boxstep] (f) at (2,-1) {Feasible minors\\Theorem~\mbox{11.3~\cite{companion3}}};
\node[boxstep] (g) at (0,-2) {Curve lifts\\Theorem~\ref{t:slopes7}};
\node[boxstep] (h) at (1,-2) {Interpolation\\Lemma~\ref{l:radinterp7}};
\node[boxstep] (i) at (2,-2) {Exact threshold\\Theorem~\mbox{11.5~\cite{companion3}}};
\node[main] (j) at (0,-3) {Fixed loci\\Theorem~\ref{AH}};
\node[main] (k) at (1,-3) {All characters\\Theorem~\ref{AI}};
\node[main] (l) at (2,-3) {Witt length\\Theorem~\mbox{E~\cite{companion3}}};
\foreach \x/\y in {a/d,d/g,g/j,b/e,e/h,h/k,c/f,f/i,i/l}\draw[dep] (\x)--(\y);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.53cm]
\node[boxstep] (a) at (0,0) {Loss in a branch\\Lemma~\ref{l:branch8}};
\node[boxstep] (b) at (1,0) {Block bounds\\Lemma~\ref{l:coverfield8}};
\node[boxstep] (c) at (2,0) {Pair evaluation\\Lemma~\ref{l:marginal8}};
\node[boxstep] (d) at (0,-1) {Exceptional radii\\Theorem~\ref{t:locus8}};
\node[boxstep] (e) at (1,-1) {Interpolation\\Theorem~\ref{t:powerfield8}};
\node[boxstep] (f) at (2,-1) {Extreme points\\Theorem~\ref{t:linear8}};
\node[boxstep] (g) at (0,-2) {Residue field\\Theorem~\ref{t:residue8}};
\node[boxstep] (h) at (1,-2) {Generic lifts\\Theorem~\ref{t:pathfield8}};
\node[boxstep] (i) at (2,-2) {Klein group\\Theorem~\ref{t:klein8}};
\node[main] (j) at (0,-3) {Radii and prices\\Theorem~\ref{AK}};
\node[main] (k) at (1,-3) {Local tests\\Theorem~\ref{AL}};
\node[main] (l) at (2,-3) {Modular spectrum\\Theorem~\ref{AM}};
\foreach \x/\y in {a/d,b/e,c/f,d/h,e/h,g/j,h/k,i/l}\draw[dep] (\x)--(\y);
\draw[dep] (d.west)--++(-.06,0)|-(j.west);
\draw[dep] (f.east)--++(.06,0)|-(l.east);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\begin{tikzpicture}[x=4.58cm,y=1.65cm]
\node[boxstep] (orbit) at (0,0) {Generic orbit\\\eqref{eq:gaussretract}};
\node[boxstep] (sep) at (1,0) {Interpolation\\Lemma~\ref{r20:sep}};
\node[boxstep] (flag) at (2,0) {Flag coordinates\\Prop.~\ref{p:flagfield}};
\node[boxstep] (gauss) at (0,-1) {Gauss deformation\\Theorem~\ref{t:gausspath}};
\node[boxstep] (jets) at (1,-1) {Taylor tests\\Theorem~\ref{r20:jets}};
\node[boxstep] (radius) at (2,-1) {Simple moves\\Prop.~\ref{r20:radius}};
\node[boxstep] (fiber) at (0,-2) {Contraction\\Cor.~\ref{r20:contract}};
\node[boxstep] (scalar) at (2,-2) {Scalar test\\Theorem~\ref{r20:finite}};
\node[main] (finish) at (1,-3) {Three flags\\Theorem~\ref{r20:CS}};
\draw[dep] (orbit)--(jets);
\draw[dep] (sep)--(jets);
\draw[dep] (flag)--(radius);
\draw[dep] (flag.east) -- ++(.12,0) |- (scalar.east);
\draw[dep] (jets)--(fiber);
\draw[dep] (gauss)--(fiber);
\draw[dep] (jets)--(finish);
\draw[dep] (fiber)--(finish);
\draw[dep] (scalar)--(finish);
\draw[dep] (radius.south west) -- ([xshift=.9cm]finish.north);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}[a/.style={draw,rounded corners,align=center,inner sep=4pt,text width=38mm,font=\small,minimum height=9mm}]
\node[a] (x0) at (0,-0.0) {Taylor bounds \ref{r20:jets}};
\node[a] (y0) at (5,-0.0) {Motion \ref{fl21:dense}, \ref{fl21:motion}};
\node[a,thick,fill=black!4] (z0) at (10,-0.0) {Flags \ref{fl21:main}};
\draw[-{Stealth}] (x0)--(y0);\draw[-{Stealth}] (y0)--(z0);
\end{tikzpicture}
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Gauss estimate\\\ref{eq:gausserror}};
\node[stepbox] (N01) at (5,-0.0){Fixed base\\\ref{r30fx:fixed}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Quadratic test\\\ref{introX30}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{The spectrum and its extension problem}}
{\centering\small\scshape The spectrum and its extension problem\par}\nopagebreak
\section{Wire lengths and trivalent states for \texorpdfstring{$\mathrm{SL}_2$}{SL(2)}}\label{s:sl}
The arithmetic estimates take distances between sites as given. We now reverse the question and extract distances from a
character. The analogue of a wire is a coevaluation in a simple
representation. Its logarithmic value, measured per unit of highest
weight, will supply the length. This also brings us back to the
question of realization from Section~\mbox{7~\cite{companion1}}, now for a
connected group.

Let $K$ be algebraically closed of characteristic zero and put
$G=\mathrm{SL}_2(K)$. Throughout this section $\mathcal R=\mathsf{Rep}_K(G)$
consists of finite-dimensional rational representations with the ordinary
symmetry. A state is a vector fixed by the diagonal action of $G$.
For $F\in\Delta_k(\mathcal R)$ let $f\in\Delta_k(\V)$ be its restriction
to trivial representations. This is a character by Proposition~\mbox{3.1~\cite{companion1}}.
The proof of Theorem~\ref{H} will use the special form of a
three-site invariant to recover $F$ on all states from its wire lengths
and $f$.

\subsection{Simple representations and wire estimates}
The basic operation is to multiply two homogeneous polynomials at
an endpoint of a wire. This adds their degrees. We will also need
the other simple constituents of their tensor product, since a
character can detect those constituents after projecting at each
site.

Write $V_n=\operatorname{Sym}^n K^2$, with $V_0=K$, and use $X,Y$ as
basis vectors in the symmetric algebra. We use complete reducibility
and the classification of the irreducibles as $V_n$, $n\ge0$,
in the characteristic-zero form of \cite[Theorem~2.4]{LosevSL}.
The diagonal torus has character
$\chi_n(z)=\sum_{h=0}^n z^{n-2h}$ on $V_n$. For $u\ge v$ we have
\[
 (z-z^{-1})\chi_u(z)\chi_v(z)
 =\sum_{t=0}^v\bigl(z^{u+v-2t+1}-z^{-(u+v-2t+1)}\bigr).
\]
Indeed, multiplying $z^{u+1}-z^{-u-1}$ by $\chi_v$ and reversing the
second sum gives this identity. Cancelling $z-z^{-1}$ and comparing
largest powers successively gives the Clebsch--Gordan decomposition
\begin{equation}\label{eq:slcg}
 V_u\otimes V_v\simeq
 \bigoplus_{t=0}^{\min(u,v)}V_{u+v-2t}.
\end{equation}
Here linear independence of the characters determines multiplicities
because of complete reducibility.

Use subscripts for sites. Put $[ij]=X_iY_j-Y_iX_j$ and let $W_{ij,n}$
be the state $[ij]^n$ in $V_n$ at $i,j$ and $K$ elsewhere. The bracket
is invariant by the determinant identity. In the monomial bases,
\[
 [ij]^n=\sum_{h=0}^n(-1)^h\binom nh
 X_i^{n-h}Y_i^h X_j^hY_j^{n-h}.
\]
All coefficients are nonzero, so the induced map $V_n^\vee\to V_n$
is an equivariant isomorphism. Thus $W_{ij,n}$ is a coevaluation up to
a local isomorphism. Its inverse pairing pairs complementary monomials
nontrivially and all other pairs to zero. A nonzero scalar multiplying
any state can always be removed by an invertible scalar map at one site.

We use two operations repeatedly. If $T=\sum_h T_h$ in common ambient
representations, then $T\ord\bigoplus_h T_h$ by addition at every site.
More generally one may first map each summand into the common ambient
spaces, using the map out of a direct sum specified by these component
maps. Conversely, a component obtained by local projections is a
restriction of $T$. The first operation by itself gives only an upper
bound for $F(T)$.

To price a tensor built from several wires, we need control of
wires of finite weight. The next bound gives a uniform error at
most $\log(n+1)$ when the logarithmic value at highest weight $n$
is replaced by its linear approximation.

\begin{lem}[Uniform wire bounds]\label{l:slrate}
For every $i\ne j$ the nonnegative limit
\[
 d_{ij}=\lim_{n\to\infty}\frac{\log F(W_{ij,n})}{n}
\]
exists and varies continuously with $F$. For all $n\ge0$ one has
\begin{equation}\label{eq:slwire}
 e^{nd_{ij}}\le F(W_{ij,n})\le(n+1)e^{nd_{ij}}.
\end{equation}
\end{lem}
\begin{proof}
Identify the first wire with the coevaluation in $V_n\otimes V_n^\vee$
and a second copy with the one in $V_n^\vee\otimes V_n$. Evaluation at
each of the two sites yields the trace of the identity, $n+1\ne0$ in
$K$. Thus $1\le F(W_{ij,n})^2$. For fixed $i,j$ write
$a_n=\log F(W_{ij,n})$. Then $a_0=0$. Multiplication in the symmetric
algebra at each end maps $W_{ij,n}\bp W_{ij,m}$ to $W_{ij,n+m}$,
so $a_{n+m}\le a_n+a_m$. For any $h\ge1$ write $n=qh+r$ with $0\le r<h$.
The bound $a_n\le qa_h+\max_{0\le j'<h}a_{j'}$ gives
$\limsup_n a_n/n\le a_h/h$. Taking the infimum over $h$ proves
$d_{ij}=\inf_{h\ge1}a_h/h$ and the lower bound.

Fix $n\ge1$. For each $m\ge1$, $\pow{W_{ij,n}}m$ is the coevaluation
of $V_n^{\otimes m}$ with trivial factors at the other sites.
Decompose that representation into irreducibles and its dual by the
dual decomposition. The identity is the sum of the identities of the
summands, inserted by inclusion and projection. There are at most
$(n+1)^m$ summands counting multiplicities, since each has positive
dimension. Each is some $V_j$ with $j\le nm$ by \eqref{eq:slcg}.
Inserting the coevaluations and folding the trivial sites therefore
bounds $F(W_{ij,n})^m$ by the sum of their values. Given $\eps>0$,
convergence of $a_j/j$ supplies $C_\eps\ge0$ with
$a_j\le j(d_{ij}+\eps)+C_\eps$ for all $j$, including $0$. Hence
\[
 F(W_{ij,n})^m\le(n+1)^m
 \exp\bigl(nm(d_{ij}+\eps)+C_\eps\bigr).
\]
Take $m$th roots, let $m$ tend to infinity and then let $\eps$ decrease
to zero. For $n=0$ both bounds are equalities. For $n\ge1$ the error
in $a_n/n$ is at most $\log(n+1)/n$, uniformly in $F$. Each $a_n$ is
continuous by positivity and pointwise convergence, giving the asserted
continuity of $d_{ij}$.
\end{proof}

\subsection{The four-point condition in every arity}
Speyer and Sturmfels relate tropical Pl\"ucker relations to trees in
\cite[\S4]{SpeyerSturmfels}. Manon constructs tropical points from
weighted trees by representation theory in
\cite[Theorems~1.5 and~1.6]{ManonSL}. Here the input is a monotone
character on invariant states. The polynomial factor in
\eqref{eq:slwire} permits a direct passage from the ordinary bracket
identity to its tropical inequality.

\begin{prop}[Necessary tree condition]\label{p:sltree}
Set $d_{ii}=0$. For every $k\ge2$ the array $d$ is a tree
pseudometric. Thus the sites can be placed on a finite weighted tree,
allowing coincident positions, with pairwise path lengths $d_{ij}$.
\end{prop}
\begin{proof}
Reversing a bracket changes its sign, so $d_{ij}=d_{ji}$. For distinct
$i,j,l$, evaluate the two middle factors at $j$ in
$W_{ij,n}\bp W_{jl,n}$, identifying them with mutually dual objects.
Composition of the two identity maps gives $W_{il,n}$ up to local
isomorphisms. Taking logarithms, dividing by $n$ and passing to the
limit proves $d_{il}\le d_{ij}+d_{jl}$. Repeated indices cause no
difficulty since all lengths are nonnegative and $d_{ii}=0$.

For four distinct sites $i,j,l,m$, expansion of the determinants gives
the Pl\"ucker identity $[ij][lm]=[il][jm]-[im][jl]$. Raising it to
the $n$th power expresses $W_{ij,n}\bp W_{lm,n}$ as a sum of $n+1$
images of states
\[
 W_{il,h}\bp W_{jm,h}\bp W_{im,n-h}\bp W_{jl,n-h},
 \qquad 0\le h\le n.
\]
At each site multiply the two polynomial factors and at one site absorb
the coefficient $(-1)^{n-h}\binom nh$. Applying the fold bound and
\eqref{eq:slwire} gives, with $P=d_{il}+d_{jm}$ and $Q=d_{im}+d_{jl}$,
\[
 e^{n(d_{ij}+d_{lm})}
 \le \sum_{h=0}^n(h+1)^2(n-h+1)^2 e^{hP+(n-h)Q}
 \le (n+1)^5e^{n\max(P,Q)} .
\]
Logarithms divided by $n$ give in the limit
$d_{ij}+d_{lm}\le\max(P,Q)$. If two indices coincide within a pair
on the left this reduces to the triangle inequality. If they coincide
across the two pairs, one sum on the right equals the left side.

The classical four-point criterion goes back to work of Zaretskii
\cite{ZaretskiiSL}, Sim\~oes Pereira \cite{PereiraSL} and Buneman
\cite[Theorem~2]{BunemanSL}. To see the tree explicitly, choose a site
$o$, put $r_i=d_{io}$ and let $c_{ij}=(r_i+r_j-d_{ij})/2$.
The triangle inequalities give $0\le c_{ij}\le\min(r_i,r_j)$.
The four-point inequality applied to $i,j,l,o$ gives
$c_{ij}\ge\min(c_{il},c_{jl})$ by subtracting $r_i+r_j+r_l$ from
both sides and dividing by $-2$. Take intervals $[0,r_i]$ and identify
points at equal height $h$ exactly when $h\le c_{ij}$. This is an
equivalence relation at each height since $c_{ii}=r_i$ and the last
inequality gives transitivity. All origins coincide. Subdivide at the
finitely many distinct heights $0,c_{ij},r_i$. Each vertex above zero
has exactly one descending edge, since equivalent intervals remain
equivalent at every lower height. The graph is connected by descent,
and a cycle would have a highest vertex with two descending edges.
The paths to the endpoints $i,j$ agree up to height $c_{ij}$, giving
distance $r_i+r_j-2c_{ij}=d_{ij}$. This construction also allows the
tree consisting of one point.
\end{proof}

\subsection{Two sites and a common torus}
For two sites the problem reduces to a known character classification.
Sz\'ekelyhidi and Vajday \cite[Theorem~1]{SzV} give the recurrence and
its solution on the $\mathrm{SU}(2)$ hypergroup, with their value
$M(n)$ equal to our value on $V_n$ divided by $n+1$. Fritz
\cite[Proposition~3.2, proof of Theorem~1.1 and \S5]{FritzSU} treats
positive evaluations on representation semirings. The multiplication
rule \eqref{eq:slcg} gives the same based semiring over the present
field. We give the reduction and the rank-one computation.

\begin{prop}[Bipartite characters]\label{p:slpair}
The map $F\mapsto d_{12}$ identifies $\Delta_2(\mathcal R)$
homeomorphically with $\R_{\ge0}$. At $d=d_{12}$ one has
\[
 F(W_{12,n})=\sum_{h=0}^n e^{(n-2h)d}.
\]
Every such character comes from restriction to one maximal torus.
\end{prop}
\begin{proof}
A state in $X\otimes Y$ corresponds to a $G$-map $A:X^\vee\to Y$.
A local restriction replaces $A$ by $vAu^\vee$ for maps out of $X,Y$.
Thus its image is a subquotient of $\operatorname{im}A$, hence a
subrepresentation up to isomorphism by complete reducibility.
Conversely write $A=i p$ through $U=\operatorname{im}A$, choose
a section $s$ of $p$ and a retraction $r$ of $i$. Then $rAs=1_U$
and $A=i1_Up$. These factorizations are local restrictions in both
directions by finite-dimensional duality. A subrepresentation of $U$
is a direct summand and its identity is obtained by inclusion and
projection. Mutual containment forces isomorphism by dimension.
Images commute with direct sums and tensor products over a field.
Consequently the ordered semiring is the representation semiring
ordered by containment.

Set $z_n=F(W_{12,n})$ and $\alpha=z_1$. By Lemma~\ref{l:slrate}
and \eqref{eq:slcg}, $z_n\ge1$, $z_0=1$ and
$z_{n+1}=\alpha z_n-z_{n-1}$ for $n\ge1$. If $\alpha<2$, write
$\alpha=2\cos\theta$ with $0<\theta\le\pi/3$. The sine addition
formula and the two initial values give
$z_n=\sin((n+1)\theta)/\sin\theta$. Taking
$n+1=\lceil\pi/\theta\rceil$ contradicts positivity. Hence
$\alpha=2\cosh d$ for a unique $d\ge0$. The displayed sum in the
statement satisfies the recurrence and both initial values, including
$d=0$ where it equals $n+1$. Its largest term is $e^{nd}$, so the
limit of $n^{-1}\log z_n$ is $d$. Additivity now determines $F$.

Conversely, restrict to the diagonal torus and take Theorem~\mbox{A~\cite{companion1}}
with ordinary matrix rank and $\ell(h,-h)=dh$. Each wire splits as
an external sum of its opposite-weight lines at the two sites by the
binomial expansion. Their values give the displayed sum for every
$d\ge0$. Each representation has finitely many simple summands, so
this inverse is continuous. Lemma~\ref{l:slrate} gives continuity in
the other direction.
\end{proof}

In higher arity one must distinguish the use of a single maximal torus
for the whole state from the use of separate weight filtrations on
individual sites. We call a character a \emph{common-torus pullback}
if it is obtained by restriction to one maximal torus, followed by
Theorem~\mbox{A~\cite{companion1}} for its weight grading with the ordinary symmetry.

\begin{prop}[Two constructions of characters]\label{p:slflags}
For a common-torus pullback there exist $u_1,\ldots,u_k\in\R$ with
$d_{ij}=|u_i-u_j|$. Conversely, for any $f\in\Delta_k(\V)$ every choice
of $u_i$ gives such a pullback restricting to $f$. Independent weight
filtrations realize, for the same $f$, all arrays of the form
\[
 d_{ij}=x_i+x_j\quad(i\ne j),\qquad x_1,\ldots,x_k\ge0.
\]
For $k\ge3$ the common-torus pullbacks are not dense in the spectrum.
\end{prop}
\begin{proof}
A maximal torus acts diagonally in a suitable basis of $K^2$.
Indeed a torus splits into weight spaces on this representation, its
determinant is one, and maximality then gives the full diagonal torus
in that basis. The bracket changes by a nonzero scalar under a common
basis change. An additive $\ell$ on $L=\ker(\Z^k\to\Z)$ has the form
$\ell(h)=\sum_i u_i h_i$ since the vectors $e_i-e_k$ for $i<k$ are a
basis. Here one may set $u_k=0$ and $u_i=\ell(e_i-e_k)$.
Each opposite-weight line block has ordinary value one. Thus
Lemma~\mbox{4.1~\cite{companion1}} gives
\[
 e^{n|u_i-u_j|}\le F(W_{ij,n})\le(n+1)e^{n|u_i-u_j|}.
\]
The limit gives the claimed distances. Conversely each $u$ defines
such an $\ell$, and Theorem~\mbox{A~\cite{companion1}} allows any $f$.

Now choose at site $i$ a conjugate $\lambda_i$ of the cocharacter
$t\mapsto\operatorname{diag}(t,t^{-1})$ whose negative weight line
$L_i^-\subset K^2$ is distinct from those chosen at other sites.
There are enough lines since $K$ is infinite. Choosing a complementary
line and scaling one basis vector gives a basis of determinant one.
Filter each representation at $i$ by the sum of its $\lambda_i$-weight
spaces of weights at most $h$, for $h\in\Z$. Every equivariant map
preserves this filtration. Direct sums use direct sums of weight spaces,
and weights add on tensors, so the product uses convolution. These
assignments preserve the unit and the ordinary shuffle. The resulting
map to the semiring of Proposition~\mbox{3.1~\cite{companion3}} is therefore monotone
and respects both operations. The target there allows arbitrary vectors,
which is essential since the weights for distinct $\lambda_i$ need not
sum to zero. Pull back its character with parameters $(f,x)$.
All weights of trivial representations vanish, so this character
restricts to $f$.

Let $\alpha_i$ be the coordinate functional on $K^2$ extracting the
positive weight component at site $i$ in the chosen basis. The coefficient
of the two positive basis vectors in $[ij]$ equals
$\alpha_i(X)\alpha_j(Y)-\alpha_i(Y)\alpha_j(X)$. It is nonzero because
$\ker\alpha_i=L_i^-$ and $\ker\alpha_j=L_j^-$ are distinct. Its $n$th
power is exactly the coefficient of the weight pair $(n,n)$ in
$W_{ij,n}$. Every weight space of $V_n$ has dimension one, and there
are at most $(n+1)^2$ pairs. Using the split weight spaces, the bounds
by maximum and sum in the proof of Proposition~\mbox{3.1~\cite{companion3}} yield
\[
 e^{n(x_i+x_j)}\le F(W_{ij,n})
 \le(n+1)^2 e^{n(x_i+x_j)}.
\]
In fact each nonzero block is a line state of ordinary value one, and
$x_i,x_j\ge0$ make the pair $(n,n)$ maximizing. Taking the limit proves
the formula.

For any three real numbers one lies between the other two. Thus one
triangle inequality for their distances is an equality. For each fixed
triple of sites this disjunction defines a closed set by
Lemma~\ref{l:slrate}, being a union of three closed sets. Take, for
example, the ordinary character given by rank across the first cut
and set $x_1=x_2=x_3=1$, all other $x_i=0$. The first three sites
then have distances $2,2,2$, violating all three equalities. This also
excludes approximation by common-torus pullbacks.
\end{proof}

\subsection{The invariant on three simple factors}
Three sites give the first case where independent filtrations produce
lengths inaccessible to a common torus. They also permit a converse argument. For each admissible
triple of simple representations the invariant space is a line, so
the only ambiguity in choosing its generator is a scalar. To recover
the character we need to bound the value of this generator in terms
of the three lengths.

Fix $k=3$ for the rest of the section. Given $F$, put
\begin{equation}\label{eq:slarms}
 x_i=\tfrac12(d_{ij}+d_{il}-d_{jl}),\qquad \{i,j,l\}=\{1,2,3\}.
\end{equation}
The triangle inequalities give $x_i\ge0$, and adding the formulas for
$x_i,x_j$ gives $d_{ij}=x_i+x_j$. They are the three arm lengths of a
possibly degenerate tripod.

By duality and \eqref{eq:slcg}, the dimension of
$(V_a\otimes V_b\otimes V_c)^G$ equals the multiplicity of $V_c$ in
$V_a\otimes V_b$. Indeed the duality identifies this invariant space
with $\operatorname{Hom}_G(V_c^\vee,V_a\otimes V_b)$, and $V_c$ is
self-dual and simple with scalar endomorphisms by Schur's lemma.
The dimension is one exactly when
\begin{equation}\label{eq:sltriple}
 (a,b,c)=(p+q,p+r,q+r),\qquad p,q,r\in\Z_{\ge0},
\end{equation}
and zero otherwise. To see uniqueness take $p=(a+b-c)/2$ in
\eqref{eq:slcg}, $q=a-p$ and $r=b-p$. When the triple is admissible,
a generator is
\[
 C(p,q,r)=[12]^p[13]^q[23]^r.
\]
It is invariant, has the required degrees and is nonzero in the
polynomial ring.

Over $\C$ the monoid in \eqref{eq:sltriple} and the cone of parameters
in \eqref{eq:slarms} have a geometric precedent. For
$\mathrm{SL}_2(\C)^3/\operatorname{diag}\mathrm{SL}_2(\C)$, Stor
\cite[Proposition~4.2(1)--(2)]{StorSL} computes this weight monoid and
the invariant valuation cone generated by the three negative coordinate
vectors in the dual fundamental-weight basis. Our orthant is its
negative after taking the real span of the generating rays with
nonnegative coefficients. The character problem also requires control
of invariant states with arbitrary multiplicity spaces, direct sums
and local restrictions. We establish the required quantitative bound
on the simple generator first. The polynomial multiplication case also
appears in the discussion of irreducible actions in \cite[\S3.7, Lemma 3.16]{VZ}.

A projection onto simple factors can change the exponents of the
three brackets. We shall compare the projected invariant with the
desired one by changing one exponent at a time. Increasing an
exponent uses multiplication. The reverse operation has the same
resource cost, provided that a certain transvection is nonzero.

\begin{lem}[Changing one bracket exponent]\label{l:slmove}
If $p,q,r\ge0$ are integers, then
\[
 C(p+1,q,r)\ord C(p,q,r)\bp W_{12,1}.
\]
For $p>0$ one also has
\[
 C(p-1,q,r)\ord C(p,q,r)\bp W_{12,1}.
\]
The corresponding statements for $q,r$ use $W_{13,1},W_{23,1}$,
respectively.
\end{lem}
\begin{proof}
Multiplication at both ends gives the first restriction. For the
second use Cayley's $\Omega$ process \cite{CayleySL}, in the
transvection convention of \cite[p.~6]{HolweckSL} before identifying
the two variable sets. At a site of degree $m\ge1$ use the local map
$V_m\otimes V_1\to V_{m-1}$ given by
\[
 P\otimes X\longmapsto-\partial_Y P,\qquad
 P\otimes Y\longmapsto\partial_X P.
\]
Indeed on $P=v_1\cdots v_m$ and $w\in V_1$ this is
$\sum_h\det(v_h,w)\prod_{j\ne h}v_j$, a symmetric multilinear
expression in the $v_h$ and equivariant by invariance of the determinant.
Applying these two maps to the additional bracket at $1,2$ produces
\[
 \Omega_{12}=\partial_{X_1}\partial_{Y_2}
             -\partial_{Y_1}\partial_{X_2}
\]
acting on the original polynomial.

Put $A=[12]$, $B=[13]$, $D=[23]$. For any two factors $U,V$, the mixed
derivatives with one derivative at site 1 on $U$ and one at site 2 on
$V$ contribute $\det(\nabla_1 U,\nabla_2 V)$, where
$\nabla_i=(\partial_{X_i},\partial_{Y_i})$. We have
\[
 \nabla_1 A=(Y_2,-X_2),\quad \nabla_2 A=(-Y_1,X_1),\quad
 \nabla_1 B=\nabla_2 D=(Y_3,-X_3).
\]
Consequently $\Omega_{12}A=2$ and
$\det(\nabla_1 A,\nabla_2 A)=A$, giving
$\Omega_{12} A^p=(2p+p(p-1))A^{p-1}$ by counting derivatives on the
same or distinct factors. The determinant of $\nabla_1 B,\nabla_2 D$
vanishes. The other two determinants are
$\det(\nabla_1 A,\nabla_2 D)=D$ and
$\det(\nabla_1 B,\nabla_2 A)=B$. Thus the mixed terms with a derivative
on $A^p$ contribute $p(r+q)A^{p-1}B^qD^r$, with zero contribution
from any absent factor. Altogether
\begin{equation}\label{eq:slomega}
 \Omega_{12}C(p,q,r)=p(p+q+r+1)C(p-1,q,r).
\end{equation}
The coefficient is invertible in $K$. Relabelling the calculation by
the transposition $(2\ 3)$ carries the distinguished edge to $13$,
and by $(1\ 3)$ to $23$. Reversals of brackets affect only invertible
signs. This relabels local maps and requires no symmetry of $F$ in its
sites.
\end{proof}

The next estimate converts the preceding local operations into a
bound for the whole invariant line. When all arms have positive
length, a large drop in highest weight at any site entails a large
drop in the predicted value. This bounds the number of operations
needed to return from a maximizing projection. When an arm has
length zero, we instead contract at its vertex to recover a wire
between the other two sites.

\begin{lem}[Two-sided trivalent estimate]\label{l:slcost}
For $a,b,c$ as in \eqref{eq:sltriple} put
$N=1+a+b+c$, $s=x_1a+x_2b+x_3c$ and
$L_F=\max_{1\le i<j\le3}F(W_{ij,1})$. Then
\begin{equation}\label{eq:slcost}
 N^{-A_F}e^s\le F(C(p,q,r))\le N^3e^s,
 \qquad
 A_F=\begin{cases}
 3&\text{if }\min_i x_i=0,\\
 3+9\log L_F/\min_i x_i&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Let $Y=W_{12,p}\bp W_{13,q}\bp W_{23,r}$. Since
$pd_{12}+qd_{13}+rd_{23}=s$, \eqref{eq:slwire} gives
\[
 e^s\le F(Y)\le(p+1)(q+1)(r+1)e^s\le N^3e^s.
\]
Local multiplication sends $Y$ to $C=C(p,q,r)$, giving the upper
bound. For $N=1$ all these states are the unit.

Suppose first that one arm length vanishes. Number the sites so that
$x_1=0$, carrying along their lengths and values. Put $C_0=C(q,p,0)$.
Its degrees are $(p+q,q,p)$. In $C\bp C_0$ use the invariant pairing
at site 1 and multiply at sites 2 and 3. The result lies in
$(V_{p+q+r}\otimes V_{p+q+r})^G$, which is a line. It is nonzero.
Indeed substitute $(X_2,Y_2)=(1,0)$ and $(X_3,Y_3)=(0,1)$ after
multiplication. Since this substitution commutes with the pairing
at site 1, the value equals the pairing of $(-Y_1)^p X_1^q$ and
$(-Y_1)^q X_1^p$. Complementary monomials pair nontrivially by the
inverse bracket pairing. The substitution here only tests a polynomial
identity. The restriction itself uses equivariant maps at all sites.
We have proved $W_{23,p+q+r}\ord C\bp C_0$. As
$F(C_0)\le N^3e^{qx_2+px_3}$, it follows that
\[
 e^{(p+q+r)(x_2+x_3)}\le F(C)N^3e^{qx_2+px_3}.
\]
The difference of the two exponents is $(p+r)x_2+(q+r)x_3=s$.
This also covers two or three zero arms.

Now let $\delta=\min_i x_i>0$. At site 1 the representation of $Y$
is $V_p\otimes V_q$, at site 2 it is $V_p\otimes V_r$, and at site 3
it is $V_q\otimes V_r$. By \eqref{eq:slcg} the local decompositions
are multiplicity-free, each with at most $N$ summands. Projecting
onto one summand at each site gives a triple of degrees
\[
 (a',b',c')=(a-2t_1,b-2t_2,c-2t_3),\qquad t_i\ge0.
\]
Each projected state is zero or a nonzero scalar multiple of a
$C'=C(p',q',r')$ by \eqref{eq:sltriple}. Inserting all the projections
and summing recovers $Y$. Of at most $N^3$ terms, some nonzero one
must therefore satisfy
\[
 N^{-3}e^s\le F(C')\le N^3\exp\bigl(s-2\textstyle\sum_i x_it_i\bigr).
\]
The second inequality uses the upper bound with $1+a'+b'+c'\le N$.
It follows that $\sum_i t_i\le3\log(N)/\delta$.

Solving for the exponents in \eqref{eq:sltriple} gives
\[
 (p'-p,q'-q,r'-r)=
 (-t_1-t_2+t_3,-t_1+t_2-t_3,t_1-t_2-t_3).
\]
Their total absolute change $D$ is at most $3\sum_i t_i$. Move one
exponent at a time from $(p,q,r)$ to $(p',q',r')$ monotonically in
that coordinate. Every decrement starts at a positive integer because
the target is nonnegative. Lemma~\ref{l:slmove} at each of these $D$
steps yields $F(C')\le L_F^D F(C)$. Lemma~\ref{l:slrate} gives
$L_F\ge1$, so $L_F^D\le N^{9\log L_F/\delta}$. Combining this with
the lower bound for $F(C')$ proves \eqref{eq:slcost}.
\end{proof}

\subsection{Recovery from multiplicity tensors}
For a general invariant state the number of copies of a given simple
representation can grow exponentially in a power. We keep these
multiplicities together as the legs of an ordinary tensor. Only the
distinct triples of highest weights have to be counted separately.
Their number grows polynomially, so the estimates for individual
invariant lines suffice after taking roots.

For $0\ne T\in(X_1\otimes X_2\otimes X_3)^G$ let $b_i$ be the largest
index of a simple summand of $X_i$. For $n\ge1$ use the evaluation
isomorphisms
\[
 X_i^{\otimes n}\simeq\bigoplus_{h=0}^{nb_i}
 V_h\otimes U^{(n)}_{i,h},\qquad
 U^{(n)}_{i,h}=\operatorname{Hom}_G(V_h,X_i^{\otimes n}).
\]
The multiplicity spaces have trivial action. Evaluation is an
isomorphism on each simple summand by Schur's lemma, hence on the
direct sum, and \eqref{eq:slcg} gives the upper index by induction.
Project $\pow Tn$ onto the three summands of indices $a,b,c$. Its
component is zero for an inadmissible triple. For an admissible triple
the component is uniquely
\[
 C(p,q,r)\bp M^{(n)}_{abc},\qquad
 M^{(n)}_{abc}\in U^{(n)}_{1,a}\otimes U^{(n)}_{2,b}
                       \otimes U^{(n)}_{3,c},
\]
because taking invariants with a trivial multiplicity factor amounts
to taking invariants in each coordinate of that factor. An invertible
change of multiplicity bases preserves $f(M^{(n)}_{abc})$. Rescaling
the chosen generator of the invariant line also preserves this value.

The ordinary character $f$ now measures all the multiplicity data.
The simplest way to see how this recovers $F$ is to bound the value
of a whole power from above and below by its largest weighted
multiplicity tensor.

\begin{prop}[Recovery formula]\label{p:slrecover}
With $B_n=1+n(b_1+b_2+b_3)$ and $A_F$ as in Lemma~\ref{l:slcost}, put
\[
 P_n=\max_{M^{(n)}_{abc}\ne0}
       e^{x_1a+x_2b+x_3c} f(M^{(n)}_{abc}).
\]
Then $P_n>0$ and
\begin{equation}\label{eq:slrecover}
 B_n^{-A_F}P_n\le F(T)^n\le B_n^6 P_n,
 \qquad F(T)=\lim_{n\to\infty}P_n^{1/n}.
\end{equation}
\end{prop}
\begin{proof}
A nonzero coefficient of $T$ has nonzero $n$th power, so at least
one block survives. Every nonzero ordinary multiplicity tensor
restricts to the unit by choosing coordinate functionals extracting a
nonzero coefficient and rescaling. Thus $P_n\ge1$. On a nonzero block
the character has value $F(C(p,q,r)) f(M^{(n)}_{abc})$ by multiplicativity
and the trivial action on multiplicity spaces. Since $1+a+b+c\le B_n$,
the projection giving a maximizing block and Lemma~\ref{l:slcost}
give the lower bound. The number of possible triples is at most
$\prod_i(1+nb_i)\le B_n^3$. Folding the external sum of their inserted
blocks and using the upper bound in Lemma~\ref{l:slcost} gives
$F(T)^n\le B_n^3 B_n^3 P_n$. Finally $\log B_n/n\to0$ for fixed
$T$, and $A_F$ is independent of $n$. Taking $n$th roots proves
\eqref{eq:slrecover}.
\end{proof}

The recovery formula proves uniqueness for prescribed lengths. For
existence and continuity we return to the three filtrations. Their
definition uses the same three lines for all choices of arm lengths,
so it applies continuously as a length approaches zero.

\begin{proof}[Proof of Theorem~\ref{H}]
In arity three define $F\mapsto(f,x)$ by restriction to trivial
representations and \eqref{eq:slarms}. The map is continuous by
Lemma~\ref{l:slrate} and the pointwise topology. Proposition~\ref{p:slrecover}
shows that two characters with the same image agree on every nonzero
state, and both send zero to zero. Proposition~\ref{p:slflags} realizes
every pair $(f,x)$, since \eqref{eq:slarms} recovers $x$ from the three
sums $x_i+x_j$. Choose the three negative lines once and for all, for
instance $KX,KY,K(X+Y)$. Evaluation of the resulting character on a
fixed state is evaluation on its fixed filtered image. It is continuous
in $(f,x)$ by Proposition~\mbox{3.1~\cite{companion3}}. This proves continuity of the
inverse even on the boundary, where the exponent in the interior
estimate of Lemma~\ref{l:slcost} need not stay bounded.

For a common-torus pullback, equality in a triangle inequality forces
one $x_i$ to vanish by \eqref{eq:slarms}. Conversely, if $x_i=0$,
let $u_i=0$, $u_j=x_j$ and $u_l=-x_l$ for the two remaining indices.
Their absolute differences are the required three lengths.
Proposition~\ref{p:slflags} gives a common-torus pullback with those
lengths and the prescribed $f$. Injectivity proves that it is $F$.
Thus the common-torus image is exactly the boundary of the orthant
in the length coordinates. Proposition~\ref{p:slpair} treats arity
two, and Propositions~\ref{p:sltree} and \ref{p:slflags} give the tree
condition and the obstruction in higher arity. This proves
Theorem~\ref{H}.
\end{proof}

The argument using one invariant line ends at three sites. Already
$(V_1^{\otimes4})^G$ has dimension two. Indeed
$V_1^{\otimes2}\simeq V_2\oplus V_0$ by \eqref{eq:slcg}, and each of
the two equal-index pairings contributes one invariant while each
mixed pair contributes none. The necessary tree condition alone
does not establish a classification for $k\ge4$.

\subsection{A numerical realization of three-site widths}
We can now compare the tripod coordinates of Theorem~\ref{H} with
the additive widths in the proof of Theorem~\mbox{C~\cite{companion3}}. They solve the
same three linear equations on the pair distances. To relate the
two evaluations on an entire count block, we choose representations
whose highest weights approximate the logarithms of the edge
alphabet sizes.

\begin{cor}[Realizing the edge-count costs]\label{c:realize}
Fix three distinct planar sites and an ordinary character $f$ over
an algebraically closed field of characteristic zero. Choose the
character $F$ of Theorem~\ref{H} with $x_i=b_i$ from the proof of
Theorem~\mbox{C~\cite{companion3}}. For an edge-count list as in Lemma~\mbox{6.1~\cite{companion3}},
let $m_e=2\lfloor(\log M_e)/2\rfloor$. Form a product $Z_n$ of
invariant tensors, one for each edge, using $W_{ij,m_e}$ on a pair
and $C(m_e/2,m_e/2,m_e/2)$ on a triple. Then
\[
 \left|\log F(Z_n)-\sum_e W(e)\log M_e\right|
 \le \sum_e \bigl(2W(e)+A_F\log(1+3\log M_e)\bigr).
\]
For a fixed network and counts tending in frequency to the optimizer,
$n^{-1}\log F(Z_n)\to\Hh_T(q)$. If the triangle is noncollinear,
this $F$ does not come from a common torus.
\end{cor}
\begin{proof}
For a pair the leading exponent in Lemma~\ref{l:slrate} is
$m_e d_{ij}=m_e W(e)$. For a triple all three degrees in
\eqref{eq:sltriple} are $m_e$, so the leading exponent of
Lemma~\ref{l:slcost} is $m_e\sum_i b_i=m_eW(S)$. In both cases the
absolute logarithmic error is bounded by $A_F\log(1+3m_e)$,
including $m_e=0$. Rounding costs less than $2W(e)$.
Multiplicativity gives the displayed bound. Since $M_e\le |Z_e|^n$
the error divided by $n$ tends to zero for a fixed edge list.
Lemma~\mbox{6.1~\cite{companion3}} gives the limit, and strict triangle inequalities
give $b_i>0$ at every site. Apply Theorem~\ref{H}.
\end{proof}

This construction encodes numerical rates by chosen highest weights.
It does not give an equivalence of categories or compare the finite
place prices of $Z_n$ with those of the original tensor.

\section{A valuative representation for neutral Tannakian categories}\label{s:tann}
A grading chooses weight spaces in advance. The comparison in
Section~\mbox{7~\cite{companion1}} suggests asking how much survives when only a
fiber functor is specified. We want one extension field and one
position at each site that recover the entire character on all states
at once. The first issue is what happens when an invariant tensor is
placed in a larger representation.

\subsection{The role of inclusions}
Let $\mathcal T$ be an essentially small neutral Tannakian category
over $K$. Thus we use a rigid abelian $K$-linear symmetric tensor
category with $\operatorname{End}(\one)=K$ and an exact faithful
$K$-linear symmetric tensor functor $\omega:\mathcal T\to\V$.
By Deligne and Milne \cite[Theorem 2.11]{DM} we may work with
finite-dimensional representations of the affine group scheme
$G=\operatorname{Aut}^{\otimes}(\omega)$, with $\omega$ the forgetful
functor. Proposition~\mbox{3.1~\cite{companion1}} applies to the equivalence and its
quasi-inverse. Write $D_k(G)=\Delta_k(\mathsf{Rep}_K G)$ and $\rho_X$
for the action on $\omega X$. Group formulas are identities of
morphisms, equivalently identities on points over every commutative
$K$-algebra. This convention includes nonreduced group schemes.

Call $F$ \emph{invariant under inclusions} if $F((\otimes_j i_j)T)=F(T)$
for every state $T$ and every family of monomorphisms
$i_j:X_j\hookrightarrow Y_j$. One inequality follows from restriction.
A retraction at each site gives the other, so semisimplicity suffices.
In general these equations define a closed subspace of the spectrum
by the pointwise topology.

For a valued extension $(E,|\cdot|)$ trivial on $K^\times$, an
\emph{integral character} $Q$ means a unital, zero-preserving character
of ordinary based arrays over $E$, monotone for local matrices of
maximum norm at most one, with $Q(a)=|a|$ on scalar arrays.
Given $g_i\in G(E)$ put
\begin{equation}\label{eq:univmodel}
 F_{g,Q}(T)=Q\left((\otimes_i\rho_{X_i}(g_i))\,\omega(T)_E\right).
\end{equation}
Choose all original bases over $K$. Changing them acts on the displayed
array by local matrices invertible over the valuation ring.
Equivariance moves each local morphism past the action of $g_i$.
The remaining matrix has entries in $K$, so monotonicity follows.
Compatibility with external sums, products and the unit follows from
the representation operations and the axioms of $Q$. A $K$-linear
left inverse of an injective morphism is integral and recovers the
already transformed array even when that inverse is not equivariant.
Consequently \eqref{eq:univmodel} always gives a character invariant
under inclusions. Common right translation fixes the original state,
so we may take $g_k=1$.

\subsection{Regular functions with independent arguments}
To recover the valued field we first allow all possible positions at
once. Orbit coordinates still carry a group action. This lets the
character measure arrays of functions before we choose a valuation.

Set $B=K[G]$ with right regular action $(h\cdot b)(g)=b(gh)$ and
$A=(B^{\otimes k})^G$ for simultaneous right translation. The ring
$A$ contains the coefficients of
\[
 \widehat T(g_1,\ldots,g_k)=(\otimes_i\rho_{X_i}(g_i))\omega(T)
\]
for every invariant state $T$. A finite array $U$ over $A$ of format
$(d_i)$ is, upon regrouping its coefficient functions, a $G$-fixed
vector in $\bigotimes_i(B\otimes K^{d_i})$ with trivial coordinate
factors. We use finite subrepresentations containing the functions.

Indeed every element $v$ of a comodule lies in a finite subcomodule.
Write $\delta(v)=\sum_j v_j\otimes b_j$ with $b_j$ linearly independent.
The counit puts $v$ in the span of the $v_j$. Coassociativity gives
$\sum_j\delta(v_j)\otimes b_j=\sum_j v_j\otimes\Delta(b_j)$.
Applying a functional selecting $b_j$ in the last factor shows that
the span is stable. A finite sum of such spans treats finitely many
elements. This is the local finiteness used for the regular
representation in \cite[\S2]{DM}.

\begin{lem}[Regular functions and a change of frame]\label{l:framenorm}
Let $F\in D_k(G)$ be invariant under inclusions. Its value $p(U)$ on
the fixed vector in any such finite subrepresentations is well defined.
It is monotone for local $K$-matrices, additive on external sums and
subadditive on ordinary sums of the same format. Moreover,
\begin{equation}\label{eq:modulecost}
 p(U\bp V)\le p(U)p(V),\qquad
 p(U\bp\widehat T)=p(U)F(T),\qquad p(1)=1 .
\end{equation}
\end{lem}
\begin{proof}
Two choices of finite ambient spaces embed into their sum at each
site, where the two vectors coincide. The hypothesis on inclusions
identifies both values with the common value there. Constant matrices
act equivariantly on the trivial factors, with finite images.
On disjoint coordinate blocks the direct sum of chosen spaces is
again an allowed choice. This proves additivity. Folding by addition
at each site proves subadditivity. The product over $A$ is obtained
from the product of states by multiplying functions separately in each
copy of $B$. These multiplications are equivariant. The constant
function one spans a trivial line.

At a single site use the map $B\otimes X\to B\otimes\omega X$ sending
$b\otimes x$ to the function $g\mapsto b(g)\rho_X(g)x$, where the
target coordinate space has trivial action. This is invertible by
using $\rho_X(g^{-1})$ instead. Both matrices are regular. Right
translation yields $b(gh)\rho_X(g)\rho_X(h)x$, the result of acting
by $h$ on the source first. Restriction to a finite source and its
image therefore gives a finite equivariant isomorphism. Leaving the
other coordinate factors unchanged, the $k$ maps send the state
for $U$ multiplied by $T$ to the state for $U\bp\widehat T$.
This proves the exact identity by the same absorption mechanism
as in Proposition~\mbox{7.1~\cite{companion1}}.
\end{proof}

\subsection{Extracting a multiplicative value}
Multiplication of functions can lose information. To make the first
inequality of \eqref{eq:modulecost} exact we adapt the minimal seminorm
argument for the Berkovich spectrum \cite[Theorem 1.2.1]{Berk},
cf.\ \cite[proof of Theorem 1.2.14]{Jiang}. We must preserve the
second identity of \eqref{eq:modulecost} throughout and prove
additivity on disjoint blocks as a separate step.

\begin{lem}[Multiplicative refinement]\label{l:minimal}
There is a nonnegative function $q\le p$ on the finite arrays over $A$,
monotone for constant local maps, subadditive for ordinary addition,
multiplicative for grouped products and additive for external sums.
It has $q(1)=1$, $q(0)=0$ and $q(\widehat T)=F(T)$ for every $T$.
\end{lem}
\begin{proof}
Order pointwise all nonnegative functions $r\le p$ with $r(1)=1$,
constant-map monotonicity, ordinary subadditivity, submultiplicativity
and the identities $r(U\bp\widehat T)=r(U)F(T)$ for all $U,T$.
Each is unchanged by invertible constant local matrices, so all
canonical reorderings at a site have equal values. The class contains
$p$. The pointwise infimum on a nonempty chain is again admissible.
For finitely many arguments one chain member approximates all infima
from above simultaneously, by taking the least of finitely many
approximants. This proves the inequalities for the infimum and the
exact identities pass directly. There is a minimal $q$ by Zorn's lemma,
using the set of based arrays in all finite coordinate formats.
Domination gives $q(0)=0$.

First form $r(U)=\lim_n q(U^{\bp n})^{1/n}$. This equals the infimum
over positive $n$ by writing $n=hm+j$ with $0\le j<m$ and bounding
by $q(U^{\bp m})^h q(U^{\bp j})$. Use $U^{\bp0}=1$. If some power
has value zero all later powers do too. The limit is at most $q(U)$
and inherits monotonicity and submultiplicativity. The exact identities
follow because $\widehat T^{\bp n}$ is the framed product state,
up to constant local reordering. For any $\epsilon>0$ there is a finite
$C_U$ such that $q(U^{\bp j})\le C_U(r(U)+\epsilon)^j$ for all
$j\ge0$, by convergence and the finitely many initial terms. Expand the
power of $U+V$ into words. Permuting factors simultaneously at all
sites leaves their values unchanged, so
\[
 q((U+V)^{\bp n})\le
 C_U C_V\sum_{j=0}^n\binom nj(r(U)+\epsilon)^j
                  (r(V)+\epsilon)^{n-j}.
\]
Taking roots and then decreasing $\epsilon$ proves ordinary
subadditivity. Thus $r=q$ by minimality. Applying the limit along
multiples of $m$ gives $q(U^{\bp m})=q(U)^m$.

Fix $V$ with $q(V)>0$ and put
\[
 r_V(U)=\lim_{n\to\infty}\frac{q(U\bp V^{\bp n})}{q(V)^n}.
\]
The ratios decrease by submultiplicativity and start at $q(U)$.
Their limit has value one at the unit by power multiplicativity.
Monotonicity, subadditivity and the exact framed identities follow at
each finite stage. To bound $r_V(U\bp W)$ take the subsequence $2n$
and split the copies of $V$ equally between $U$ and $W$.
Submultiplicativity gives the upper bound $r_V(U)r_V(W)$ in the limit.
Hence $r_V=q$. The ratio at $n=1$ is squeezed between its initial
value and the same limit, proving $q(U\bp V)=q(U)q(V)$.
For $q(V)=0$ the upper bound alone suffices.

Finally, disjoint inclusions and ordinary subadditivity give
$q(U\oplus V)\le q(U)+q(V)$. The diagonal of size $m$ on all sites
is a constant framed state of value $m$. In the $n$th power of
$U\oplus V$ project onto the words containing exactly $j$ copies
of $U$. A constant local permutation identifies the result with the
product of a diagonal of size $\binom nj$ and
$U^{\bp j}\bp V^{\bp(n-j)}$. Thus
\[
 q(U\oplus V)^n\ge\max_{0\le j\le n}
 \binom nj q(U)^j q(V)^{n-j}\ge\frac{(q(U)+q(V))^n}{n+1}.
\]
Taking roots proves the reverse bound. The framed identity at the
unit gives $q(\widehat T)=F(T)$.
\end{proof}

\subsection{From the scalar kernel to a valued field}
A multiplicative function on arrays already contains a scalar
seminorm. The next step also has to enlarge the allowed local maps.
This is where the polynomial number of monomials in a fixed number
of matrix entries will replace the polynomial number of degree tuples
in the proof of Theorem~\mbox{A~\cite{companion1}}.

\begin{lem}[Localization and integral monotonicity]\label{l:localize}
With $q$ as in Lemma~\ref{l:minimal}, there are a valued field $E$
trivial on $K^\times$, a homomorphism $\eta:A\to E$ of $K$-algebras,
and an integral character $Q$ on $E$ such that $Q(\eta U)=q(U)$
for all $U$. One can take $E$ to be the fraction field of $\eta(A)$.
\end{lem}
\begin{proof}
Write $|a|=q(a)$ on scalar arrays. This is multiplicative and equals
one on $K^\times$ by constant invertible maps. For $a,b\in A$ use
the binomial expansion, noting that each binomial coefficient has
value zero or one. Ordinary subadditivity gives
$|a+b|^n\le(n+1)\max(|a|,|b|)^n$. Thus the seminorm is ultrametric.
Its zero set $\mathfrak p$ is a proper prime ideal. It induces an
absolute value on the domain $A/\mathfrak p$, since elements differing
by a null scalar have equal norm in both directions by the triangle
inequality. Extend this value by quotients to
$E=\operatorname{Frac}(A/\mathfrak p)$ and let $\eta$ be the natural
map.

For any array $U$, coordinate projection and ordinary subadditivity
after insertion of each scalar give
\[
 \max_\alpha |U_\alpha|\le q(U)\le\sum_\alpha |U_\alpha|.
\]
Arrays with equal reductions therefore have difference of value zero
and hence equal values, by applying subadditivity in both directions.
On $E$-arrays put $Q(U)=q(bU)/|b|$ using the descended $q$ and any
nonzero common denominator $b\in A/\mathfrak p$. Two choices agree
after multiplication by their product, by scalar multiplicativity.
Use a common denominator for addition and block sum, and multiply
the two denominators for products. This proves ordinary subadditivity,
external additivity and multiplicativity. Constant local maps are
still monotone by clearing the same denominator on both sides.

Suppose $V=(\otimes_i M_i)U$ with all entries of the $M_i$ integral
in $E$ and with $h$ entries altogether. The entries of
$M_i^{\otimes n}$ are monomials of degree $n$ in the original entries.
Collecting identical formal monomials expresses that matrix as a sum
of integral scalars times constant zero-one matrices marking their
positions. Across all sites the number of choices of monomials is
at most $(n+1)^h$, since each exponent is between zero and $n$.
Consequently $V^{\bp n}$ is a sum of at most that many constant
local images of $U^{\bp n}$, each scaled by an integral element.
It follows that $Q(V)^n\le(n+1)^h Q(U)^n$. Roots and limits prove
integral monotonicity, also when $Q(U)=0$.
\end{proof}

To identify the field point, the change of coordinates
\[
 (g_1,\ldots,g_k)\longmapsto
 (g_1g_k^{-1},\ldots,g_{k-1}g_k^{-1},g_k)
\]
is an isomorphism of schemes, with inverse given by right multiplication
by the last coordinate. Simultaneous translation acts only on the
last coordinate. An invariant regular function there equals its
restriction to the identity, by translating by the inverse of the last
variable. Hence $A\simeq K[G^{k-1}]$ and $\eta$ gives
$g_1,\ldots,g_{k-1}\in G(E)$. Take $g_k=1$. Evaluation of
$\widehat T$ is precisely the array in \eqref{eq:univmodel}.
This proves the necessity assertion of Theorem~\ref{I} and also
shows that the resulting $Q$ restricts to $F$ on trivial
representations. We now address the separate question of prescribing
the field and the ordinary character in advance.

\subsection{Extending an ordinary character to a valued field}\label{s:extval}
The construction in this subsection works for every field
$K$, every $k\ge2$ and every extension $E/K$ with a nonarchimedean
absolute value $|\cdot|$ trivial on $K^\times$. We allow the absolute
value on $E$ itself to be trivial. Write $\mathcal O=\{z:|z|\le1\}$,
$\mathfrak m=\{z:|z|<1\}$ and $\kappa=\mathcal O/\mathfrak m$. The
map $K\to\kappa$ is injective since $|a|=1$ for $a\in K^\times$.
We call an array over $K$ constant and use its images over $E$ and
$\kappa$ without changing its name.

Let $S$ be the semiring of $k$-site arrays over $E$ up to mutual
restriction by local matrices over $\mathcal O$. The arrays themselves
may have nonintegral entries. Write $A\ord_{\mathcal O}B$ when such
matrices send $B$ to $A$. As in Proposition~\mbox{3.1~\cite{companion1}}, use external
direct sum and grouped product. Direct sums and tensor products of
integral maps are integral, and the coordinate permutations implementing
the semiring laws have integral inverses. Composition preserves
integrality, so the operations and the preorder descend to the
quotient. Thus $S$ is a commutative preordered semiring. Its unit
is the scalar array $1$, and $1>0$ since zero maps exist and zero
cannot produce a nonzero array. Every scalar $a\in E$ defines a class
by taking dimension one at every site.

Fix $f\in\Delta_k(\V)$. An extension $Q$ with the prescribed scalar
values must assign $\sum_j|a_j|f(A_j)$ to
$\bigoplus_j a_j A_j$ for constant $A_j$. To justify this assignment
we have to compare any two such presentations under all integral
local maps. We begin with a reduction argument which permits arbitrary
poles in the local maps, provided the output is integral.

The passage from degeneration to comparison of tensor powers goes
back to Bini, Lotti and Romani \cite{BLRTree}, Sch\"onhage
\cite{Schoenhage} and Strassen \cite{Str91}. See Vrana and Christandl
\cite[Theorem~5]{VCTree}, the interpolation argument of Christandl,
Jensen and Zuiddam \cite[Theorem~8]{CJZTree} and the Laurent polynomial
form used in \cite{ATG}. Here we use the span of the polynomial coefficients and
interpolation over finite extensions. This makes the argument independent of a choice of
uniformizer or series expansion.

\begin{lem}[Reduction of a local image]\label{l:treeinitial}
Let $X,Y$ be constant arrays. Suppose there are local matrices $h_i$
over $E$ for which $Z=(\bigotimes_i h_i)Y$ has entries in $\mathcal O$
and reduces to $X$ in $\kappa$. If $M$ is the total number of entries
in the matrices $h_i$, choose $d_n=1$ if $K$ is infinite, and if
$K$ has size $b$ choose the least positive $d_n$ with $b^{d_n}>n$.
Then for every $n\ge1$
\[
 \pow Xn\ord\bigoplus_{j=1}^{(n+1)^M d_n^k}\pow Yn
 \quad\text{over }K,\qquad f(X)\le f(Y).
\]
\end{lem}
\begin{proof}
Use independent variables $u_1,\ldots,u_M$ for the entries of local
matrices $H_i(u)$ of the same sizes. Let $V$ be the space over $K$
of arrays in the format of $\pow Xn$. Form the polynomial in $V[u]$
\[
 P_n(u)=\left(\left(\bigotimes_i H_i(u)\right)Y\right)^{\boxtimes n}.
\]
Before taking the power, each entry is a sum of products of one
matrix entry per site times a constant. Thus the degree of $P_n$ in
each variable is at most $n$. Let $D_n\subset V$ be the span of its
coefficient vectors over $K$. A functional vanishing on $D_n$ kills
the polynomial identically, hence also $\pow Zn$ upon substitution
over $E$. The output and the coefficients of the functional are
integral. Reducing gives zero on $\pow Xn$ over $\kappa$, hence over
$K$ by injectivity. Duality in the finite-dimensional $V$ shows
$\pow Xn\in D_n$. No reduction of the individual $h_i$ is required.

Take an auxiliary extension $L/K$ of degree $d_n$, using the finite
field of size $b^{d_n}$ in the finite case. It need not embed into
$E$. There are $n+1$ distinct elements in $L$. Interpolate one
variable at a time on their product grid. The Vandermonde determinant
is nonzero, so the coefficients of $P_n$ and thus $\pow Xn$ are
linear combinations over $L$ of at most $(n+1)^M$ grid evaluations.
Each evaluation is a local image of $\pow Yn$ over $L$. Absorb its
coefficient at one site.

To descend the resulting sum, choose a $K$-basis of $L$ starting with
one. Write each of the $k$ local matrices in this basis and expand.
There are at most $d_n^k$ products of basis elements times images by
constant local matrices per grid point. Apply the $K$-linear
functional selecting the coefficient of one entrywise. It fixes
$\pow Xn$ and converts each product into a scalar in $K$ which can
again be absorbed at one site. Folding the external sum of these
images proves the restriction, padding by zeros when necessary.
Evaluating and taking $n$th roots proves $f(X)\le f(Y)$, since
$d_n=O(1+\log(n+1))$.

\end{proof}

The reduction lemma applies to a whole collection of output blocks
at a fixed absolute-value threshold. Keeping these blocks together
allows arbitrary mixing between input summands by the local maps.

\begin{lem}[Dominance at each threshold]\label{l:treethreshold}
Suppose $A_j,B_l$ are constant arrays and $a_j,b_l\in E$. If
\[
 A=\bigoplus_j a_j A_j\ord_{\mathcal O}
 B=\bigoplus_l b_l B_l,
\]
then, for every $\rho>0$,
\begin{equation}\label{eq:treethreshold}
 \sum_{|a_j|\ge\rho} f(A_j)\le \sum_{|b_l|\ge\rho} f(B_l).
\end{equation}
\end{lem}
\begin{proof}
If no output is retained, the left side is zero. Otherwise choose
$a_0$ to be a retained output scalar of least absolute value. Let
$X=\bigoplus_{|a_j|\ge\rho}A_j$ and
$Y=\bigoplus_{|b_l|\ge\rho}B_l$. Project the output at every site
onto the local sum of the retained summands. At the first site also
multiply each retained block $j$ by $a_0/a_j$. These postcompositions
are integral and turn $A$ into $a_0 X$. Denote the composite matrices
out of the sites of $B$ by $M_i$.

Divide the resulting equality by $a_0$. A discarded input block $l$
contributes the image of $(b_l/a_0)B_l$ under integral matrices. Its
entries lie in $\mathfrak m$ because $|b_l|<\rho\le|a_0|$ and $B_l$
is constant. The sum $R$ of all discarded contributions also has
entries in $\mathfrak m$. Restrict the domains of the $M_i$ to the
retained summands and on the first input site absorb the factors
$b_l/a_0$ by precomposition on the respective blocks. These new maps
$h_i$ have entries in $E$. We have
\[
 \left(\bigotimes_i h_i\right)Y = X-R.
\]
The right side is integral with reduction $X$. If $Y$ is empty the
equality forces $X$ to vanish after reduction and hence over $K$.
Otherwise Lemma~\ref{l:treeinitial} gives $f(X)\le f(Y)$. Additivity
proves \eqref{eq:treethreshold}. Only the finite list of retained
output scalars entered the choice of $a_0$, so the threshold need
not belong to the value group.
\end{proof}

Integrating the threshold inequalities gives the monotone map required
by Fritz's extension theorem. We record the entry bounds as well,
since they will allow us to measure the length of a transformed wire
in Section~\ref{s:alltree}. For an array $T$ put
$\|T\|_{\max}=\max_\alpha|T_\alpha|$, with value zero for an empty
array.

\begin{prop}[Extension to integral restrictions]\label{p:treeextension}
Under the hypotheses of this subsection every $f\in\Delta_k(\V)$
admits a monotone character $Q:S\to\R_{\ge0}$ satisfying
\[
 Q(B)=f(B)\quad(B\text{ constant}),\qquad
 Q(z)=|z|\quad(z\in E\text{ a scalar array}).
\]
For every such $Q$, every $z\in E$ and every array $T$ with $N$
entries we have
\begin{equation}\label{eq:treebounds}
 Q(zT)=|z|Q(T),\qquad
 \|T\|_{\max}\le Q(T)\le\sum_\alpha|T_\alpha|\le N\|T\|_{\max}.
\end{equation}
\end{prop}
\begin{proof}
Let $S_0\subset S$ consist of the classes admitting a presentation
$A=\bigoplus_j a_j A_j$ as in Lemma~\ref{l:treethreshold}. It contains
zero, the unit and every scalar class. Concatenation and distribution
of products over sums, with scalar multiplication on each pair of
blocks, show that it is a subsemiring. Prescribe
\[
 \varphi(A)=\sum_j |a_j| f(A_j).
\]
For an integral restriction between two such presentations integrate
\eqref{eq:treethreshold} in $\rho$ over $(0,\infty)$. Each sum is
finite and the interval $0<\rho\le|a_j|$ has length $|a_j|$, including
length zero when $a_j=0$. Thus $\varphi(A)\le\varphi(B)$. Applying
this in both directions proves independence of the presentation,
even for different formats representing the same class. The formula
is additive and multiplicative by the two operations just described
and the character axioms for $f$. It preserves zero and one. This
establishes monotonicity on $S_0$ for the full preorder induced from
$S$.

For a nontrivial absolute value choose $\tau\in E^\times$ with
$|\tau|>1$, using inversion if necessary. For a trivial absolute value
take $\tau=1$. In both cases put $u=1\oplus1\oplus\tau\in S_0$.
Projection gives $u\ge1$. Let $T$ be any nonzero array with $N$
entries. Choose integers $m,l\ge0$ with
$|\tau|^m\ge\|T\|_{\max}$ and $2^l\ge N$. For a trivial absolute value
$m=0$ suffices. The product $\pow u{m+l}$ contains $2^l$ external
scalar blocks $\tau^m$ by choosing the third summand in the first
$m$ copies and either unit in the last $l$. Use one such block for
each coordinate $\alpha$ of $T$, inserting it at that coordinate
with multiplier $T_\alpha/\tau^m$ at the first site. This multiplier
is integral by choice of $m$. Sending unused blocks to zero and folding
proves $T\ord_{\mathcal O}\pow u{m+l}$. Conversely project $T$ to
a nonzero entry $a$. Choose $j\ge0$ integral with $|a||\tau|^j\ge1$,
taking $j=0$ in the trivial case. Projection of $T\bp\pow uj$ yields
$a\tau^j$ and its inverse is integral. Hence
$1\ord_{\mathcal O}T\bp\pow uj$. Increasing both exponents to their
maximum is allowed since $u\ge1$.

Since $1>0$ these inequalities verify the power universality criterion
of \cite[Lemma~3.29]{Fritz}. Thus $S$ is a preordered semiring with
$1\ge0$ and a power universal element contained in the subsemiring
$S_0$ carrying the induced preorder. By \cite[Theorem~7.17]{Fritz}
the monotone homomorphism $\varphi:S_0\to\R_{\ge0}$ extends to a
monotone homomorphism $Q$ on $S$ with the same target. The one-block
presentations of constant arrays and scalar arrays give the prescribed
values.

Multiplication by a scalar array is scalar multiplication of the
entries up to the canonical integral coordinate identifications. This
gives the first identity in \eqref{eq:treebounds}. Every entry is
obtained by integral projection. Conversely, $T$ is obtained by
inserting its scalar entries from their external sum using coordinate
unit vectors at the sites. Evaluation gives all the stated inequalities,
also for a zero array.
\end{proof}

The two halves of the argument now meet. Starting from $F$ produced
a valued extension tailored to that character. Starting from an
ordinary $f$ allowed the valued extension to be chosen first. The
normalization of the last frame is common to both constructions.

\begin{proof}[Completion of the proof of Theorem~\ref{I}]
Lemmas~\ref{l:framenorm}--\ref{l:localize} applied to any character
invariant under inclusions give the representation \eqref{eq:univmodel}.
The initial argument of this section proves the converse. For fixed
$E$ and $f$, Proposition~\ref{p:treeextension} gives the prescribed
extension $Q$ independently of the tuple of group elements. On a
trivial representation the group acts by the identity, so the resulting
character restricts to $f$. These observations prove Theorem~\ref{I}.
\end{proof}

\subsection{Compatibility through finite tensor subcategories}
The representation works with an arbitrary affine group scheme.
There is also a useful way to test a proposed character on a large
category using only a finite list of generating objects at a time.
This distinction matters for a system of realizations, where one
often understands a small subcategory before understanding all
objects simultaneously.

\begin{cor}[Finite tensor generators]\label{c:pro}
Let $\mathcal T_J$ run over the full replete Tannakian subcategories
of $\mathcal T$ generated by finite lists $J$ of objects, including
duals and subquotients. Then
\[
 \Delta_k(\mathcal T)\ \simeq\
 \varprojlim_J\Delta_k(\mathcal T_J)
\]
as topological spaces, and likewise on the closed subspaces of
characters invariant under inclusions.
\end{cor}
\begin{proof}
Restriction gives the displayed map. A compatible family assigns
a value to every state by taking a list containing its legs. A union
of two lists proves independence. A restriction, a direct sum, a
product, or an inclusion and its image use finitely many objects
and maps. Fullness places all these maps in a common subcategory,
so every required identity and inequality holds. Monomorphisms
are detected in the fiber spaces by exact faithfulness. These
constructions are mutually inverse, and evaluation on any fixed state
factors through one coordinate of the limit. This gives continuity
in both directions. No assertion about extending a single prescribed
coordinate to the limit is used.
\end{proof}

\section{The unipotent radical and two-site spectra}\label{s:radical}
Theorem~\ref{I} characterizes individual characters by a condition on
inclusions. For algebraic groups in characteristic zero we can say
precisely when this condition holds for every character. The proof
uses a single inclusion of a one-dimensional representation. The
two-site calculations that follow then show how much freedom can
remain after the values on identity arrows have been fixed.

\subsection{A filtration detecting a nonsplit inclusion}
For the finite-type argument $K$ is algebraically closed of characteristic zero
and $G$ is an affine algebraic group of finite type. We first describe
the filtration used to construct the detecting character. It is the
monodromy filtration centered at zero, with $N$ lowering indices by
two, in the convention of Deligne \cite[\S1.6]{DelW}. We give the
details used here, including compatibility with tensor products.

\begin{lem}[Weights on a nilpotent chain]\label{l:mono}
For a nilpotent endomorphism $N$, choose a decomposition into chains
$v,Nv,\ldots,N^m v$ of lengths $m+1$. Assign $N^jv$ weight $m-2j$
and take the increasing filtration spanned by vectors of weight at
most each index. It is independent of the decomposition. Intertwiners
are filtered, direct sums have the direct-sum filtration, and the
operator $N\otimes 1+1\otimes N'$ gives the convolution filtration.
\end{lem}
\begin{proof}
For a map of chains of lengths $m+1$ and $n+1$, the image of $v$ is
killed by $(N')^{m+1}$. Thus it is a linear combination of $(N')^a v'$
with $a\ge\max(n-m,0)$. The weight of each nonzero image term of
$N^jv$ is $n-2a-2j\le m-2j$. Applying this to all components proves
functoriality. Applying it to the identity in both directions gives
independence of choices. Concatenation of chains proves the sum rule.

Identify a chain with $\operatorname{Sym}^m K^2$ by taking $v=Y^m$
and $N=X\partial_Y$. Its iterates give a basis in characteristic zero,
and the assigned weights are those of the torus acting on $Y,X$ by
$t,t^{-1}$. On two chains the infinitesimal operator for the common
unipotent action is the stated sum. The Clebsch--Gordan splitting
\eqref{eq:slcg} respects this operator and the torus. On each simple
summand the assigned filtration is precisely the one by these torus
weights. On the tensor product torus weights add. This proves the
convolution assertion on chains and hence on every finite direct sum.
\end{proof}

The bottom vector of a length-two chain lies one step below the
center of this filtration. To detect a failure of splitting we will
collect all such vectors in a subrepresentation and take its top
exterior power. This lets a single line record the number of chains
affected by the chosen unipotent element.

\begin{proof}[Finite-type case of Theorem~\ref{J} over an algebraically closed field]
If $G^\circ$ is reductive, complete reducibility in characteristic
zero and averaging over the finite component group make every
inclusion split \cite[Remark 12.56 and \S22]{MilneAG}. More explicitly,
average the conjugates of a $G^\circ$-equivariant retraction over
coset representatives. Independence of representatives follows
from equivariance, and every summand is still a retraction.
Apply Theorem~\ref{I}.

Conversely suppose $U=R_u(G^\circ)$ is nontrivial. It is normal in
$G$ since conjugation preserves the maximal connected normal unipotent
subgroup of $G^\circ$. Choose a faithful finite-dimensional representation
$V$ by \cite[\S2]{DM} or \cite[\S4]{MilneAG}.
Put $V_1=\sum_{u\in U(K)}(u-1)V$ and
$V_2=\sum_{u\in U(K)}(u-1)V_1$. Both are $G$-stable by normality.
These assertions on points suffice here by smoothness in characteristic
zero and algebraic closedness. We have $V_1\ne0$. Every nonzero
$U$-module has a trivial quotient by applying the fixed-vector
property to its dual \cite[\S14]{MilneAG}. Hence $V_2\ne V_1$.
Let $M=V/V_2$, $W=V_1/V_2$ and $r=\dim W$. The action of $U$
is trivial on $W$ and $M/W$, but some $u\in U(K)$ acts nontrivially
on $M$ by the definition of $V_1$.

There is a one-parameter subgroup of $U$ passing through $u$.
Indeed in a faithful matrix representation the polynomial
$\sum_{j\ge0}\binom tj(u-1)^j$ terminates by unipotence and has
determinant one by triangularization. It takes all nonnegative
integers into $U$, hence all of $K$ by polynomial identities.
The group law follows by the same argument in two variables.
Its action on $M$ is $1+tN$ with $N=u|_M-1$, since $N^2=0$
and the formula holds at the integers. On any representation its
infinitesimal operator is nilpotent by polynomiality of the group
action, as also proved below.

Restrict to this subgroup at the first site and use Lemma~\ref{l:mono}
there. Equip the other sites with the trivial filtration in weight
zero. This defines a map to the filtered state semiring of
Proposition~\mbox{3.1~\cite{companion3}} by functoriality for sums, products and
equivariant maps. Use any ordinary cut character and strictly positive
first weight parameter $s$, all others zero. Write $h=\rk N>0$.
Inside $W$ take a basis of $\operatorname{im}N$ and complete it to
a basis of $W$. The first $h$ vectors are bottoms of length-two chains,
and the remaining $r-h$ can be taken as length-one chains since
$W\subset\ker N$. Complete the Jordan basis of $M$ in this way.
The image of $\det W$ in $\bigwedge^r M$ has weight $-h$ for
the induced splitting. Indeed the exterior power is a filtered
summand of the tensor power via antisymmetrization divided by $r!$.
The projection and section are intertwiners, so the induced filtration
agrees with that of the exterior power. The wedge of the chosen
basis vectors has exactly the sum of their weights.

Take the coevaluation of $\det W$ and its dual at the first two
sites, with unit legs elsewhere. Its value is one because $W$ is
trivial on the chosen subgroup. After the injective change
$\det W\hookrightarrow\bigwedge^r M$ the vector is a single
homogeneous pure tensor in the chosen splitting. Its value is
$e^{-sh}<1$ by Proposition~\mbox{3.1~\cite{companion3}}. This violates invariance
under inclusions in each arity $k\ge2$. By Theorem~\ref{I} it cannot
arise from a tuple of valued points. This proves the finite-type case over an algebraically closed field.
\end{proof}

\subsection{Removing the finite generation and splitting-field assumptions}
It would be insufficient to find a detecting character on a single
finitely generated tensor subcategory. Corollary~\ref{c:pro} only
identifies compatible families. To prove the general form of
Theorem~\ref{J} we extend an infinitesimal action before constructing
the character. The compatibility equations for this action are
linear. Nilpotence can be imposed after solving the equations.

\begin{lem}[Lifting a nilpotent tensor derivation]\label{l:liftLie}
Let $K$ have characteristic zero and $\Omega$ be an algebraic closure.
Fix a full Tannakian subcategory $\mathcal T_0$ generated by finitely
many objects, closed under subquotients, and let $H_0$ be its group.
Every element of $\operatorname{Lie}(H_{0,\Omega})$ acting nilpotently
on every object of $\mathcal T_0$ extends to a family of nilpotent
endomorphisms $N_X$ of $\omega(X)_\Omega$ on all of $\mathcal T$,
natural for its morphisms, with
\[
 N_{\one}=0,\qquad N_{X\otimes Y}=N_X\otimes 1+1\otimes N_Y.
\]
\end{lem}
\begin{proof}
Enlarge the list of generators by any finite list $J$ and call the
new group $H_J$. By \cite[Propositions 2.20(b) and 2.21(a)]{DM}
both groups are of finite type and $H_J\to H_0$ is faithfully flat.
The latter assertion uses fullness and closure under subobjects.
Over $\Omega$ both groups and the kernel are smooth by Cartier's
theorem \cite[Theorem 3.23]{MilneAG}. The differential is surjective.
Indeed its kernel is the tangent space of the kernel group, by the
definition on dual numbers. The dimension of that group is
$\dim H_J-\dim H_0$ by the dimension formula for a surjective
homomorphism, since all geometric fibers are translates of the
kernel. Smoothness identifies the three dimensions with their
tangent dimensions at the identity. Rank-nullity gives the claim.

Choose bases on a small model of the category and take unknown
matrices $D_X$ over $\Omega$. Impose naturality for every morphism,
the unit and tensor identities of the statement, and the prescribed
values on $\mathcal T_0$. Here the tensor identities use the fixed
structural isomorphisms of $\omega$. These are linear equations,
each involving finitely many entries. Any finite subsystem involves
only objects in one of the enlarged categories. Lift the given Lie
element by the surjective differential. Applying each representation
over $\Omega[\epsilon]/(\epsilon^2)$ gives matrices $1+\epsilon D_X$.
Equivariance and multiplication modulo $\epsilon^2$ give precisely
the required equations. Thus every finite subsystem is consistent.

To pass to all equations, regard their rows as vectors of the free
$\Omega$-space with basis the scalar unknowns. Sending each row to
its right-hand side respects every linear relation among rows,
since a relation uses only finitely many of them. Extend the resulting
linear functional on the row span to a basis of the whole space.
Its values on the original basis give a simultaneous solution.
Naturality for inclusions and projections gives the direct-sum rule.

Now replace each $D_X$ by its nilpotent part $N_X$. On the generalized
$\lambda$-eigenspace this is $D_X-\lambda$. An intertwiner carries
each generalized eigenspace into the one with the same eigenvalue,
so it intertwines these parts, even for a noninvertible map. On
the tensor product of generalized eigenspaces of eigenvalues
$\lambda,\mu$ the operator $D_{X\otimes Y}$ is $(\lambda+\mu)$
times the identity plus $N_X\otimes 1+1\otimes N_Y$. The latter
sum is nilpotent by the binomial expansion. Summing these pieces,
including pieces with the same eigenvalue, proves the tensor rule.
The prescribed matrices are unchanged because they were nilpotent.
\end{proof}

We can now retain the original field for the test state while
using a larger field to measure it. We must first make sure that
the line and its ambient representation descend together.

\begin{proof}[Completion of the proof of Theorem~\ref{J}]
Let $\mathcal T$ be neutral over any field of characteristic zero.
Semisimplicity gives the assertion by Theorem~\ref{I}. Conversely
take a nonsplit inclusion and the full Tannakian subcategory generated
by its source and target. It is still nonsplit there, and also after
extension to $\Omega$ as a map of representations of $H_{0,\Omega}$.
Indeed a retraction must satisfy the matrix equation for a left
inverse and the linear equations for equivariance obtained by
comparing the finitely many coefficient functions in the coactions.
A consistent finite linear system over an extension is consistent
over $K$ by row reduction. Hence the identity component of
$H_{0,\Omega}$ is not reductive by the splitting argument above.

Choose a faithful $H_0$-representation $V$ over $K$. Form the two
successive subspaces $V_1,V_2$ of the finite-type proof over $\Omega$
using $U=R_u(H_{0,\Omega}^\circ)$. They descend to $K$. Indeed every
automorphism of $\Omega/K$ preserves $U$ by its defining maximality
and hence preserves each of the two spans. In a $K$-basis of $V$
their unique reduced row echelon matrices are fixed entrywise.
The fixed field is $K$, because characteristic zero implies
separability. The descended subspaces are subrepresentations since
the components of the coaction in the quotient vanish after extending
scalars and therefore vanish before extension. Consequently the
objects $M,W$ and the inclusion $\det W\to\bigwedge^r M$ used above
are defined in $\mathcal T_0$ over $K$.

Over $\Omega$ the one-parameter subgroup previously constructed
supplies an infinitesimal operator nilpotent on every representation
of $H_0$ and of positive rank $h$ on $M$. Use
Lemma~\ref{l:liftLie} to extend the operators to the whole category.
Apply Lemma~\ref{l:mono} over $\Omega$ at the first site and trivial
filtrations elsewhere. Naturality and the tensor formula make this
a valid passage from $K$-states to the filtered tensors of
Proposition~\mbox{3.1~\cite{companion3}} over $\Omega$. The determinant state and
its included image are defined over $K$ and the two values are again
$1$ and $e^{-sh}$ for $s>0$. This gives the desired character on
the whole category. Padding by units works for every $k\ge2$.
\end{proof}

The distinction between the two fields is useful. The test
inclusion is defined over the original field, while the filtration
used to evaluate it may require the algebraic closure. We return
to algebraically closed $K$ and algebraic groups of finite type for
the explicit classifications below.

\subsection{Two sites for a connected reductive group}\label{s:twoG}

At two sites a state in $U\otimes V$ corresponds to an arrow
$A:U^\vee\to V$. A restriction replaces $A$ by $vAu^\vee$.
Finite-dimensional duality allows arbitrary precomposition as well
as arbitrary postcomposition by equivariant arrows. We first classify
the characters when both factorizations through the image split.
Throughout the two computations below $K$ is algebraically closed of
characteristic zero and representations are finite-dimensional and
rational.

\begin{prop}[Positive evaluations]\label{p:twoG}
Let $G$ be connected reductive, $T$ a maximal torus, $\Lambda=X^*(T)$
and $W$ the Weyl group. There is a homeomorphism
\[
 \ch_{\rm Ab}(\Lambda,\R)/W\ \xrightarrow{\ \sim\ }\ D_2(G),
 \qquad [x]\longmapsto
 \left(A\longmapsto\sum_{\mu\in\Lambda}
      \dim_K((\operatorname{im}A)_\mu)\exp(x(\mu))\right).
\]
Equivalently every unital ring character of the representation ring
that is nonnegative on actual representations is evaluation at
$\exp x$ on the formal characters, uniquely up to $W$.
\end{prop}
\begin{proof}
Complete reducibility holds by \cite[Theorem~22.42]{MilneAG}. If
$A=ip$ is the factorization through $M=\operatorname{im}A$, choose
a section $s$ of $p$ and a retraction $r$ of $i$. Then $rAs=1_M$
and $A=i1_Mp$. An image under precomposition and postcomposition is
a subquotient of $M$, hence isomorphic to a summand. Conversely the
identity of any summand is a restriction by projection and inclusion.
Mutual containment forces isomorphism by dimension. Direct sums and
tensor products of arrows give the corresponding operations on their
images, since the underlying spaces are over a field. Thus we have
the semiring of representations ordered by summand inclusion, as in
Proposition~\ref{p:slpair}. A real character extends uniquely to the
group completion. Conversely nonnegativity on representations implies
monotonicity by additivity. Values on nonzero representations $V$ are
strictly positive since the unit occurs in $V\otimes V^\vee$.

By \cite[Proposition~22.37 and Theorem~22.38]{MilneAG}, formal
characters identify the representation ring with $\Z[\Lambda]^W$.
Complexifying the given real character yields a $\C$-algebra map
$\C[\Lambda]^W\to\C$, since the orbit sums give a basis of invariants
before and after base change. It lifts to an evaluation
$z:\Lambda\to\C^\times$. Indeed each Laurent monomial satisfies
the monic polynomial with its $W$-translates as roots. Adjoining
monomials for a lattice basis and their inverses thus gives a finite
integral extension. By lying over, a maximal ideal over the given
kernel exists and its residue field, finite over $\C$, is $\C$.
The values of the invertible monomials give $z$.
Two evaluations on distinct orbits can be separated by a Laurent
polynomial taking the values zero and one on the two finite sets,
by the Chinese remainder theorem. Averaging that polynomial over $W$
preserves both values, proving uniqueness modulo $W$.

To check positivity of the individual coordinates we use the Schur
polynomial argument of Fritz \cite[Proposition~3.2]{FritzSU}, based
on total positivity \cite{AESWCat} and with credit there to R.~Stanley.
For a nonzero $G$-module $V$ of dimension $m$, list its weights
$\mu_1,\ldots,\mu_m$ with multiplicity. Restriction of polynomial
$\mathrm{GL}(V)$-representations along $G\to\mathrm{GL}(V)$, followed
by our character, gives a monotone homomorphism on Schur-positive
polynomials in $m$ variables. In fact Schur functors of $V$ have the
corresponding Schur characters and direct sums and products give the
semiring operations. Every nonzero such polynomial represents a
nonzero module, so the homomorphism has trivial kernel. The cited
proposition gives positive real numbers $y_1,\ldots,y_m$ realizing
it by evaluation. On exterior powers the two evaluations show that
all the elementary symmetric functions of the $z(\mu_j)$ agree with
those of the $y_j$. Thus the monic polynomials with these two lists
of roots coincide. Every $z(\mu_j)$ is positive real.

For any $\mu\in\Lambda$ a Weyl conjugate is dominant. The simple
module of that highest weight contains $\mu$ by Weyl invariance.
Consequently $x=\log z$ is real and additive on all of $\Lambda$.
This argument complexifies only the formal character ring. It requires
no embedding of $K$ in $\C$. Conversely the stated evaluation is
nonnegative on every representation and hence gives a character.

Continuity follows from the finite weight sums. For continuity of
the inverse, choose a lattice basis and a module $V$ containing each
basis weight, using a direct sum of the modules just constructed.
A bound on the value of $V\oplus V^\vee$ bounds $\exp(\pm x(\mu))$
on the basis, hence puts $x$ in a compact box. Its image in the
quotient is compact. On this compact set our continuous bijection
onto its image is a homeomorphism because the character space is
Hausdorff. Every character has a neighborhood with the required
bound, proving inverse continuity, including for the trivial group.
\end{proof}

\subsection{Two sites for the additive group}\label{s:twoGa}

The additive group gives a test of what is lost by retaining only the
image of an arrow. Its indecomposables are the restrictions of the
simple $\mathrm{SL}_2$-modules to a unipotent subgroup. The
semisimplification and the appearance of $\mathrm{SL}_2$ are classical
\cite[Theorem~19.5.1]{AKCat}, \cite[Example~3.5]{EO}. We compute
the character on arbitrary arrows, including the information carried
by nonsplit maps.

Write $J_m$ for the restriction of $V_m$ from Section~\ref{s:sl}
to the subgroup fixing $X$ and sending $Y$ to $Y+zX$. Thus our
index $m$ is one less than the dimension. The nilpotent operator
is $N=X\partial_Y$. A rational representation $\rho$ of
$\mathbb G_a$ has polynomial entries in $z$. Differentiating
$\rho(z+w)=\rho(z)\rho(w)$ at $w=0$ gives $\rho'(z)=\rho(z)N$
with $N=\rho'(0)$. Comparing coefficients gives
$\rho(z)=\sum_{i\ge0}z^i N^i/i!$ and forces nilpotence. Commuting
with $N$ is exactly equivariance. As $Y^m$ generates a single chain
of length $m+1$ in $J_m$, Jordan form gives all modules as sums of
these $J_m$.

In two sets of variables let $A_0=[12]=X_1Y_2-Y_1X_2$. Define
\[
 U_{p,u,v}=A_0^p X_1^u X_2^v\in J_{p+u}\otimes J_{p+v},
 \qquad p,u,v\ge0.
\]
We write $I_1=U_{0,1,0}$, $I_2=U_{0,0,1}$ and
$W_p=U_{p,0,0}$. These are invariant since the subgroup fixes
$X$ and preserves the bracket.

\begin{thm}[The additive group]\label{t:twoGa}
The values on $I_1,I_2$ and the growth rate on the wires determine
a homeomorphism
\begin{align*}
 D_2(\mathbb G_a)&\longrightarrow
 \{(d,\alpha,\beta)\in[0,\infty)\times[0,1]^2:
                         e^{-d}\alpha\le\beta\le e^d\alpha\},\\
 F&\longmapsto
 \left(\lim_{p\to\infty}p^{-1}\log F(W_p),F(I_1),F(I_2)\right).
\end{align*}
The inverse admits the power formula \eqref{eq:gaformula} below.
\end{thm}

The proof has two parts. First we estimate every character on a single
map between Jordan blocks. Next we use Smith reduction and polynomial
bounds on the number of block sizes to construct the character from
those estimates.

\begin{lem}[Values on single blocks]\label{l:gacost}
Every character has parameters in the displayed set. Set
\[
 b(p,u,v)=e^{dp}\alpha^u\beta^v,\qquad L=1+2p+u+v
\]
with $0^0=1$. For some finite constant $c_F\ge0$ depending only on
$F$,
\begin{equation}\label{eq:gacost}
 L^{-c_F} b(p,u,v)\le F(U_{p,u,v})\le L b(p,u,v).
\end{equation}
\end{lem}
\begin{proof}
Restriction of representations from $\mathrm{SL}_2$ induces a
pullback of $F$ to its bipartite spectrum. By
Proposition~\ref{p:slpair} the limit $d$ exists,
$e^{dp}\le F(W_p)\le(p+1)e^{dp}$, and $d\ge0$.
Each $I_i$ is obtainable from the unit by the equivariant inclusion
of the fixed line. Its $u$th power is mutually restrictable with
$X_i^u$ in $J_u$ and a unit at the other site. Indeed multiplication
of symmetric tensors has a section obtained by averaging permutations
in $V_1^{\otimes u}$, which carries $X^u$ to $X^{\otimes u}$.
Consequently $X_1^u X_2^v$ has value $\alpha^u\beta^v$ with
$0\le\alpha,\beta\le1$. Multiplying the local factors of its product
with $W_p$ yields the upper bound.

Adjoin $X_1^p$ to $U_{p,u,v}$ and at site 1 contract its $p$ factors
against the original polynomial using the determinant. Explicitly the
map from $J_{p+u}\otimes J_p$ is the composite of symmetrization
into $J_1^{\otimes p}$ on the second input with $p$ applications of
the local derivative map in Lemma~\ref{l:slmove}. On our input it
acts by $(-\partial_{Y_1})^p$. It produces
$p! X_1^u X_2^{v+p}$. The same operation at site 2 gives the reversed
version up to sign. Thus
\[
 \alpha^p F(U_{p,u,v})\ge\alpha^u\beta^{v+p},
 \qquad
 \beta^p F(U_{p,u,v})\ge\alpha^{u+p}\beta^v.
\]
Take $u=v=0$ and $p$th roots and pass to the limit. This gives both
required parameter inequalities. If either $\alpha$ or $\beta$ is
zero, both vanish. The upper bound then handles $u+v>0$ and the
wire bounds handle $u=v=0$. When both parameters are positive and
$|\log(\beta/\alpha)|=d$, one of the last two inequalities gives
the lower bound with $c_F=0$.

It remains to consider $\delta=d-|\log(\beta/\alpha)|>0$ with positive
parameters. Put $m=p+u$, $n=p+v$. Before multiplying, the product
of $W_p$ with $X_1^uX_2^v$ has value at least $b(p,u,v)$.
At the two sites decompose $V_p\otimes V_u$ and $V_p\otimes V_v$
by \eqref{eq:slcg} and restrict the equivariant projections to the
unipotent subgroup. In the pair of summands indexed by $i,j$ the
degrees become $m-2i,n-2j$. The original vector has weight $u+v$
for the simultaneous diagonal torus, where $X$ has weight $1$.
The projections preserve this weight. In any $J_a\otimes J_b$
the fixed vectors have basis $U_{h,a-h,b-h}$,
$0\le h\le\min(a,b)$. In fact they have distinct weights
$a+b-2h$, and \eqref{eq:slcg} gives one fixed line per summand.
Hence each nonzero component is a scalar multiple of
\begin{equation}\label{eq:gashift}
 U_{p-i-j,\,u-i+j,\,v+i-j}.
\end{equation}
All three indices are then nonnegative. Its $b$-value divided by
the initial $b$-value is
$(e^{-d}\beta/\alpha)^i(e^{-d}\alpha/\beta)^j
 \le e^{-\delta(i+j)}$.
There are at most $L^2$ components. Folding their direct sum and
using the upper bound already proved shows there is one component
with value at least $L^{-2} b(p,u,v)$ and at most
$L e^{-\delta(i+j)} b(p,u,v)$. Thus $i+j\le3\log L/\delta$.

We can reach this component from $U_{p,u,v}$ at a cost bounded by
a power of $L$. Adjoining one $W_1$ and contracting at both ends
as in Lemma~\ref{l:slmove} decreases $p>0$ by one with multiplier
$p(p+u+v+1)$. This is exactly \eqref{eq:slomega} with the third
pair of variables evaluated at $(0,1)$, so that $[13]=X_1$ and
$[23]=X_2$. If we instead contract at the first end and multiply
at the second, the operator is, up to sign,
$X_2\partial_{X_1}+Y_2\partial_{Y_1}$. It kills $A_0$ and replaces
one $X_1$ by $X_2$ with multiplier $u$ when $u>0$. Reversing the
ends gives the opposite transfer. Decrease $p$ by $i+j$ and transfer
$|i-j|$ factors in the required direction. The nonnegativity in
\eqref{eq:gashift} ensures every step is defined with nonzero
multiplier. At most $2(i+j)$ copies of $W_1$ are needed. The chosen
component therefore has value at most
$F(W_1)^{2(i+j)}F(U_{p,u,v})$. This proves \eqref{eq:gacost} with
$c_F=2+6\log F(W_1)/\delta$ in the interior.
\end{proof}

\subsubsection*{Smith reduction in each pair of sizes}
Fix an allowed triple $(d,\alpha,\beta)$. In a chosen Jordan
decomposition write $T_{mn}$ for the block of a two-site state
$T$ with first leg a sum of copies of $J_m$ and second leg a sum
of copies of $J_n$. Call a state supported on just such a pair a
rectangular block. Use the bracket self-duality of $J_m$ to write
this block as a matrix of maps from copies of $J_m$ to copies of
$J_n$. Put $R=K[t]$, with $t$ acting by $N$, so $J_m$ is identified
with $R/(t^{m+1})$ via the generator $Y^m$. A matrix entry sends
the generator to a polynomial modulo $t^{n+1}$ divisible by
$t^{(n-m)_+}$, where $a_+=\max(a,0)$. This is precisely the
condition for the image to be killed by $t^{m+1}$.

In this description $U_{p,m-p,n-p}$ corresponds to the monomial
$t^{n-p}$ up to a nonzero scalar. Indeed the duality by the bracket
pairs $Y^m$ with $X^m$. Its coefficient on the first side of the
state leaves $X_2^{n-p}Y_2^p$, proportional to $N^{n-p}Y_2^n$.
The elementary divisor procedure of Smith \cite{SmithCat} gives a
diagonal form here as follows. Choose an entry of least $t$-order,
move it to the first position, use a unit to make it a power of $t$,
and subtract multiples of its row and column to clear the remaining
entries in its column and row. The least order guarantees divisibility
modulo $t^{n+1}$. Elementary column additions use polynomial lifts of
the multipliers on the source, where they are invertible as elementary
operations. The row operations are invertible on the target. Repeating
on the smaller rectangle gives powers $t^{n-p_j}$ with
$0\le p_j\le\min(m,n)$, omitting zero entries. These changes are local
isomorphisms. The diagonal form is thus the external direct sum of
the associated $U_{p_j,m-p_j,n-p_j}$ up to zero spaces.

For a rectangular block $B$ of sizes $m,n$ define
\[
 S(B)=\sum_j b(p_j,m-p_j,n-p_j),\qquad
 r_h(B)=\#\{j:p_j\ge h\}\quad(h\ge0).
\]
For $h\le n$, reduce the target modulo $t^{n-h+1}$. The image in
that quotient is the direct sum of $r_h(B)$ nonzero cyclic modules
by the diagonal form. Their number equals the dimension of the kernel
of $t$ on the image, and also the dimension of its quotient by $t$.
Both equalities follow on each Jordan chain. Thus $r_h$ is intrinsic,
and so is $S$. Set $r_h=0$ when $h>n$.

\begin{lem}[Comparison of rectangles]\label{l:garect}
For rectangular blocks in the same spaces $S(B+C)\le S(B)+S(C)$.
If a rectangular block $B'$ of sizes $m',n'$ is a restriction of
$B$ of sizes $m,n$, then $S(B')\le S(B)$.
\end{lem}
\begin{proof}
The number of nonzero Jordan chains cannot increase on passing to a
submodule, by the kernel description, or on passing to a quotient,
by the quotient-by-$t$ description. After the target reduction above,
the image of a sum is a submodule of the sum of the images, itself
a quotient of their direct sum. Thus $r_h(B+C)\le r_h(B)+r_h(C)$.
For positive $\alpha,\beta$ the weight at index $p$ for fixed sizes
is $\alpha^m\beta^n(e^d/(\alpha\beta))^p$, nondecreasing in $p$.
Writing this weight as its value at zero plus successive differences
expresses $S$ as a nonnegative linear combination of the $r_h$.
This proves the first assertion.

For the second put $a=(m-m')_+$, $c=(n-n')_+$. In the diagonal
description of $B$, every input from a copy of $J_{m'}$ is divisible
by $t^a$ in each $J_m$. Postcomposition from a copy of $J_n$ to
the copies of $J_{n'}$ maps its generator to a vector divisible by
$t^{(n'-n)_+}$. Thus the $j$th diagonal summand contributes
multiples of a single vector divisible by
\[
 t^{a+n-p_j+(n'-n)_+}=t^{n'-(p_j-a-c)}.
\]
After reduction modulo $t^{n'-h+1}$ only $p_j\ge h+a+c$ can
contribute. The resulting image lies in the sum of at most that
many cyclic submodules. The preceding chain count gives
$r_h(B')\le r_{h+a+c}(B)$ for every $h$.
Order both lists by decreasing $p$. For every output index $j$
the input list then has an entry with $p_j\ge p'_j+a+c$.
Writing $u=m-p_j$, $u'=m'-p'_j$ gives
$u'-u=m'-m+p_j-p'_j\ge0$, and likewise $v'\ge v$ at the second leg.
The output weight is therefore at most the corresponding input
weight. Summation proves the claim. At $\alpha=\beta=0$ both
assertions follow by taking $\alpha=\beta\downarrow0$ with $d$
fixed in the finite sums.
\end{proof}

\subsubsection*{Regularization and reconstruction}
For a state $T$ in chosen decompositions put
\[
 Z_{\rm a}(T)=\sum_{m,n} S(T_{mn}),\qquad
 M_{\rm a}(T)=\sup\{S(B):B\ord T,\ B\text{ a rectangular block}\}.
\]
The supremum includes the zero block. It removes dependence on a
choice of Jordan splitting, which need not be preserved by local maps.
If $T$ has at most $D$ pairs of sizes, counting all pairs of occurring
leg sizes, then
\begin{equation}\label{eq:gasandwich}
 M_{\rm a}(T)\le Z_{\rm a}(T)\le D M_{\rm a}(T).
\end{equation}
Indeed a rectangular restriction is a sum of the restrictions of the
individual blocks to that rectangle. Apply Lemma~\ref{l:garect}
and then use that each $T_{mn}$ is a projection of $T$.
For direct sums with the induced decompositions $Z_{\rm a}$ adds
because the two diagonal lists in each rectangle concatenate.

\begin{lem}[Product estimates]\label{l:gaprod}
For two states $T,U$ suppose the indices of all Jordan summands
in their two legs are at most $A$ and $B$, respectively. For any
chosen decompositions of the factors,
\begin{align*}
 M_{\rm a}(T)M_{\rm a}(U)
 &\le M_{\rm a}(T\bp U)\\
 &\le (1+A+B)^2 Z_{\rm a}(T)Z_{\rm a}(U).
\end{align*}
\end{lem}
\begin{proof}
Take two rectangular restrictions and put both in diagonal form.
On the product, at each site multiply the two polynomial factors,
retaining the ordered pairs of multiplicity labels. The result is
a single rectangle whose diagonal entries are products of the two
individual polynomials. Since
$U_{p,u,v}U_{p',u',v'}=U_{p+p',u+u',v+v'}$,
its $S$ is exactly the product of the two rectangular values.
Taking suprema proves the lower bound.

For the upper bound fix a rectangular restriction of $T\bp U$.
Expand the product as a sum over pairs of input rectangles, using
local inclusions, and diagonalize each input rectangle separately.
The diagonalizations may depend on the term, since we are bounding
a sum of images. It suffices by Lemma~\ref{l:garect} to bound the
contribution from each pair of diagonal entries. For such a pair
take the two Clebsch--Gordan decompositions before applying the given
restriction. The total degrees at the sites are
$m=p+p'+u+u'$ and $n=p+p'+v+v'$. Each component is zero or a scalar
multiple of \eqref{eq:gashift} with parameters
$(p+p',u+u',v+v')$, by the same fixed-line and torus-weight argument.
For positive $\alpha,\beta$ the ratios
$e^{-d}\beta/\alpha$ and $e^{-d}\alpha/\beta$ are at most one,
so every component has weight at most the product of the two input
weights. The same inequality at $\alpha=\beta=0$ follows by continuity.
There are at most $(1+A+B)^2$ components. Each maps into the fixed
output rectangle, so comparison and subadditivity there bound the
total contribution by the stated factor times the product of the two
weights. Summing and taking the supremum proves the upper bound.
\end{proof}

The product bound loses a factor depending on the largest Jordan
index. That index grows at most linearly in a power. Pairing powers
of equal length makes the resulting errors summable after division
by the total length. This is what yields convergence even for
parameters on the boundary.

\begin{proof}[Proof of Theorem~\ref{t:twoGa}]
For fixed $T$ choose $A\ge0$ bounding the Jordan indices at its two
sites and put $B_n=1+nA$. By \eqref{eq:slcg}, indices in the $n$th
power are at most $nA$, so one may use $D=B_n^2$ in
\eqref{eq:gasandwich}. Put $M_n=M_{\rm a}(\pow Tn)$ and $M_0=1$.
We claim that
\begin{equation}\label{eq:gaformula}
 \Psi(T)=\lim_{n\to\infty}M_n^{1/n}
        =\lim_{n\to\infty}Z_{\rm a}(\pow Tn)^{1/n},\qquad
 M_n\le\Psi(T)^n\le 2^{12} B_n^6 M_n\quad(n\ge1).
\end{equation}
Here each $Z_{\rm a}$ may use any one Jordan decomposition of each leg.
The lower product bound gives supermultiplicativity. The upper one
and \eqref{eq:gasandwich} give
$M_{n+m}\le B_{n+m}^6 M_nM_m$ for $n,m\ge1$.
If $M_1=0$ all positive terms vanish. Otherwise all are positive.
They are exponentially bounded since each weight in the $n$th power
is at most $e^{dnA}$ and the total number of diagonal entries is at
most $(\dim U\,\dim V)^n$ for original legs $U,V$, by counting
matrix positions in all rectangles. The proof by division with
remainder in Lemma~\mbox{4.2~\cite{companion1}} gives convergence of $M_n^{1/n}$
to its supremum. Iterating the upper bound at equal lengths yields
\[
 \log\Psi(T)\le \frac{\log M_n}{n}+
 \frac6n\sum_{j\ge1}2^{-j}\log B_{2^j n}
 \le\frac{\log M_n+6\log B_n+12\log 2}{n},
\]
since $B_{2^j n}\le2^j B_n$ and $\sum_{j\ge1}j2^{-j}=2$.
This and \eqref{eq:gasandwich} prove \eqref{eq:gaformula}.

Monotonicity follows from the definition by restrictions.
Lemma~\ref{l:gaprod} applied to the two $n$th powers, with indices
growing at most linearly, gives multiplicativity after taking roots
and using \eqref{eq:gaformula}. The unit and zero have values one
and zero by their single rectangles. For additivity, expand
$(T\oplus U)^{\bp n}$ into the direct sum of $\binom nj$ copies
of $\pow Tj\bp\pow U{n-j}$ for $0\le j\le n$. Use Jordan decompositions
adapted to this direct sum, with a common bound $A$ for the starting
indices. Each product has at most $B_n^2$ pairs of sizes. By
\eqref{eq:gasandwich} and \eqref{eq:gaformula} at level one for
that product, its $Z_{\rm a}$ is between
\[
 (2^{12}B_n^6)^{-1}\Psi(T)^j\Psi(U)^{n-j}
 \quad\text{and}\quad
 B_n^2\Psi(T)^j\Psi(U)^{n-j}.
\]
Add the bounds with the indicated multiplicities. Their $n$th roots
both converge to $\Psi(T)+\Psi(U)$ by the binomial theorem. This proves
additivity.

The powers of $I_1$ are equivalent to $X_1^n$, and on a single
rectangle $M_{\rm a}=S$ by \eqref{eq:gasandwich}. Thus $\Psi(I_1)=\alpha$
and likewise $\Psi(I_2)=\beta$. For $W_p$ the lower product bound gives
$\Psi(W_p)\ge e^{dp}$. In the $n$th power of this wire take a
Clebsch--Gordan decomposition of $V_p^{\otimes n}$ and the dual one
at the other end. Its identity splits into at most $(p+1)^n$
diagonal wires of indices at most $np$, so
$Z_{\rm a}(\pow{W_p}n)\le(p+1)^n e^{dnp}$.
These bounds recover $d$ on taking logarithms and dividing by $p$
as $p$ grows.

Finally let $F$ be any character with those parameters. On each
rectangle of $\pow Tn$ its value is the sum of its values on the
diagonal entries. Each entry has $L\le1+2nA$. Projection to a largest
rectangle by $S$ and folding all rectangles back into the common
spaces give, by Lemma~\ref{l:gacost},
\[
 \frac{Z_{\rm a}(\pow Tn)}{B_n^2(1+2nA)^{c_F}}
 \le F(T)^n\le (1+2nA)Z_{\rm a}(\pow Tn).
\]
Taking roots proves $F=\Psi$. The parameter map is continuous by
Proposition~\ref{p:slpair} and coordinate evaluation. For the inverse
fix the Jordan decompositions for each power independently of the
parameters. Then $Z_{\rm a}(\pow Tn)$ is a finite sum of continuous
weights. Equations \eqref{eq:gasandwich} and \eqref{eq:gaformula}
bound $\Psi(T)$ below and above by the continuous functions
\[
 \left(Z_{\rm a}(\pow Tn)/B_n^2\right)^{1/n},
 \qquad
 \left(2^{12} B_n^6 Z_{\rm a}(\pow Tn)\right)^{1/n},
\]
both converging to it, including where the value is zero. This gives
both semicontinuities and finishes the proof.
\end{proof}

In particular the values on all identity arrows determine only $d$,
since an identity is a sum of wires in a pair of dual Jordan
decompositions. The fixed-line inclusion $K\to J_1$ and $1_K$ have
isomorphic images but values $\beta$ and $1$. Even with positive
$\alpha,\beta$, fixing $d$ leaves a choice of such values.

For comparison, the parameters $(d,1,1)$ give a character depending
only on the image. If the image is a sum of the $J_{p_j}$, its value is
\[
 \sum_j\sum_{i=0}^{p_j}e^{(p_j-2i)d}.
\]
Indeed Jordan lists concatenate under direct sums, and
\eqref{eq:slcg} with Proposition~\ref{p:slpair} gives multiplicativity
under tensor products. This gives the semiring laws for images.
For a subquotient of a module $M$, the number of blocks of index
at least $h$ cannot increase. This number is the number of chains
of $N$ on $N^h M$. Taking $N^h$ sends a submodule to a submodule
of $N^h M$ and a quotient to a quotient of it. The argument of
Lemma~\ref{l:garect} applies. Since the inner sum increases with
$p_j$ by the hyperbolic sine formula (or equals $p_j+1$ at $d=0$),
the displayed value is monotone under restriction. Both $I_i$ have
one-dimensional image, proving the parameter assertion by uniqueness.
At $d=0$ this is ordinary rank. For $d>0$ it assigns $2\cosh d>2$
to $1_{J_1}$, although $J_1$ is an extension of two trivial modules.
Thus even an image-dependent character need not be additive on short
exact sequences of images.

\section{A canonical function field and invariant valuations}\label{s:invval}

The valued realization in Section~\ref{s:tann} permits the scalar
seminorm to have a kernel before localization. For a connected
algebraic group one can instead work over a single function field
for all characters. The construction uses the freedom to translate
each leg independently. The resulting scalar valuation has a classical
geometric origin. Keeping the values on arrays as well as on scalars
gives a reversible construction.

Throughout this section $K$ is algebraically closed of characteristic
zero and $G$ is a connected affine algebraic group of finite type.
Write $P=G^k$, $H=\operatorname{diag}G$, $X=P/H$,
$A=K[X]$ and $L=K(X)$. The coordinates of Section~\ref{s:tann} identify
$X$ with $G^{k-1}$ and give a section of $P\to X$ by setting the
last component to $1$. In particular $X$ is affine and irreducible.
Use $D_k^{\rm inc}(G)$ for the subspace of $D_k(G)$ invariant under
inclusions. It is the full space when $G$ is reductive. We give all
spaces of functions the topology of pointwise convergence.

For clarity about the geometric precedents, the valuation associated
to a general translate of a field point is the construction of Luna
and Vust \cite[\S4]{VLV}. See also Tevelev and Vogiannou
\cite[\S3]{VTV} for spherical tropicalization, Coles
\cite[\S3.2]{VCol} for valued extensions and analytification,
and Coles and Ulirsch \cite{VCU} for reductive groups and buildings.
We will use a finite-dimensional interpolation argument for tensor
arrays. It works on this affine homogeneous space without a spherical
hypothesis.

\subsection{Interpolation on the product group}
For a finite array $U$ over $A$, let $p_F(U)$ denote its value as a
state of regular functions in Lemma~\ref{l:framenorm}. Choose
finite-dimensional right-translation-stable spaces $B_i\subset K[G]$
so that the entries of $U$ belong to $\bigotimes_i B_i$. We may
include $1$ in each space. Write $b_i=\dim B_i$ and $b=\sum_i b_i$.
The interpolation by powers is related to the degeneration arguments
of \cite{BLRTree,Schoenhage,Str91,CJZTree} used in
Section~\ref{s:extval}. Here the spaces needed to represent the
coefficients of a power grow only
polynomially, even though the number of entries of the power may grow
exponentially.

\begin{lem}[The value at a general translate]\label{l:orbitavg}
For $F\in D_k^{\rm inc}(G)$ choose any realization $F=F_{g,Q}$ as
in \eqref{eq:univmodel}. For each $U$ put
\[
 R_F(U)=\sup_{h\in P(K)} Q(U(hg)).
\]
This is finite, and for every $n\ge1$ it satisfies
\begin{equation}\label{eq:interp}
 R_F(U)^n\le p_F(U^{\bp n})\le(n+1)^b R_F(U)^n.
\end{equation}
In particular $R_F$ is independent of the realization. For each
$\epsilon>0$, a nonempty Zariski open subset of $P(K)$ satisfies
$Q(U(hg))>R_F(U)-\epsilon$. The same assertion holds simultaneously
for finitely many arrays.
\end{lem}

\begin{proof}
Put $B_{i,n}$ equal to the span in $K[G]$ of the products of $n$
elements of $B_i$. It is stable under right translations since these
act by algebra automorphisms. Products of basis elements span it and
depend only on their counts, so
$D_n=\prod_i\dim B_{i,n}\le(n+1)^b$.
The state representing $U^{\bp n}$ uses the $B_{i,n}$ and the ordinary
coordinate factors of the array. Acting on the function factors by
$g_i$ gives the coefficient tensor of the function of $h$
\[
                 h\longmapsto U(hg)^{\bp n}.
\]
Indeed the right regular action substitutes $h_i g_i$ in the
$i$th variable. Denote this coefficient tensor by $Z_n$, using
$K$-bases of the function spaces. The realization of $F$ gives
$Q(Z_n)=p_F(U^{\bp n})$. Evaluation at a constant $h$ consists of one
constant map at each site. These maps are integral, so
$Q(U(hg))^n\le Q(Z_n)$. This proves finiteness and the lower bound.

Now let $S\subseteq P(K)$ be any Zariski dense subset. Evaluation on
$S$ spans the dual of $\bigotimes_i B_{i,n}$, since a coefficient
function vanishing there is zero. Choose $D_n$ evaluation points
$h^{(j)}\in S$ forming a basis of this dual and let $c_j$ be the
corresponding interpolation basis of functions. Thus, after regrouping,
\[
 Z_n=\sum_{j=1}^{D_n}c_j\bp U(h^{(j)}g)^{\bp n}.
\]
The $c_j$ may themselves be nontrivial tensors. To avoid charging an
extra price for them, take instead each of the $D_n$ coefficient
arrays in the original product basis. Each is a linear combination
of the $D_n$ evaluations with coefficients in $K$. By subadditivity
its price is at most $D_n\sup_{h\in S} Q(U(hg))^n$.
Each product basis vector has price one, so summing these arrays gives
\begin{equation}\label{eq:denseinterp}
 p_F(U^{\bp n})\le D_n^2\sup_{h\in S}Q(U(hg))^n .
\end{equation}
For $S=P(K)$ we can do better. At each site choose a basis of
$B_{i,n}^\vee$ consisting of evaluations on $G(K)$, using density
again. The product of these bases is an evaluation basis on $P(K)$
whose dual consists of pure tensors. In this case $Q(c_j)=1$ for each
$j$ and the direct interpolation formula gives the factor $D_n$,
proving \eqref{eq:interp}.

Taking roots in \eqref{eq:interp} gives the intrinsic limit
$\lim_n p_F(U^{\bp n})^{1/n}$. If the set where
$Q(U(hg))\le R_F(U)-\epsilon$ were dense, \eqref{eq:denseinterp}
and $D_n^{2/n}\to1$ would contradict the limit. The complement of its
closure is the desired open set. Finitely many such opens meet since
$P$ is irreducible, and their intersection has a $K$-point since $K$
is algebraically closed.
\end{proof}

\subsection{A reversible construction on the generic orbit}
The preceding simultaneous approximation is needed for both of the
semiring operations. Taking suprema of additive functions would
ordinarily give just an inequality. Here we can evaluate all inputs
at one translate with arbitrarily small loss.

Let $\mathcal Q_k(L,P)$ consist of integral characters on $L$-arrays
in the sense of Section~\ref{s:tann}, allowing the nonarchimedean
absolute value on $L$ to vary subject to being trivial on $K^\times$.
Require the character to be unchanged by translating all its coefficient
functions by any $h\in P(K)$. The absolute value is part of the
information in a character, since it is its restriction to scalars.
Let $\xi\in X(L)$ be the generic point and $\tilde\xi\in P(L)$ its
lift by the specified section.

\begin{thm}[Invariant characters on one function field]\label{th:canonical}
Evaluation on the generic framed states induces a homeomorphism
\[
 \mathcal Q_k(L,P)\longrightarrow D_k^{\rm inc}(G),\qquad
 R\longmapsto\bigl(T\longmapsto R(\widehat T)\bigr).
\]
Here $\widehat T$ is viewed as an array over $L$. Its inverse is
$R_F$ of Lemma~\ref{l:orbitavg} on $A$-arrays and on $L$-arrays is
given by $R_F(U)=R_F(aU)/R_F(a)$ for any nonzero common denominator
$a\in A$.
\end{thm}

\begin{proof}
The displayed map is the construction \eqref{eq:univmodel} at
$\tilde\xi$ with integral character $R$. It is continuous and has
values in the specified subspace. To construct its inverse, take
$F=F_{g,Q}$ and use Lemma~\ref{l:orbitavg}. For two arrays $U,V$,
each evaluation at $hg$ respects their external sum and product.
Taking the supremum gives the upper bounds by $R_F(U)+R_F(V)$ and
$R_F(U)R_F(V)$. Choosing a common translate within $\epsilon$ of
each supremum gives the reverse bounds in the limit. Monotonicity
under constant maps, ordinary subadditivity and the values at zero
and one follow directly from the definition. Translation invariance
holds by reindexing $P(K)$ in the supremum.

On scalars $a\in A$ this is the supremum of $|a(hg)|$ and hence is
ultrametric. For $a\ne0$ the function $h\mapsto a(hg)$ on $P_E$ is
nonzero, since right translation by $g$ is invertible and the original
pullback of $a$ to $P$ is nonzero. The set $P(K)$ is dense even for
testing regular functions over $E$. Expand the coefficients in a
finite linearly independent list over $K$ and use density for each
resulting $K$-function. Thus $R_F(a)>0$. Lemma~\ref{l:localize},
whose localization argument uses only the properties just verified,
extends $R_F$ uniquely to $L$ with integral monotonicity. Invariance
passes to fractions by translating numerator and denominator together.

For a framed tensor $\widehat T$, the values at $hg$ and $g$ differ
by the constant invertible local maps $\rho_i(h_i)$. Hence
$R_F(\widehat T)=F(T)$. Conversely if one begins with an invariant
$R$ on $L$ and realizes $F$ at $\tilde\xi$, the array $U(h\tilde\xi)$
is precisely a translate of the $A$-array $U$ entrywise. All values in the
supremum equal $R(U)$, proving the other composition is the identity
on regular arrays and thus on fractions.

Finally, for a fixed nonzero $A$-array $U$ the maximum entry bound
and positivity on nonzero scalars give $R_F(U)>0$. Taking logarithms
in \eqref{eq:interp} bounds the error between
$n^{-1}\log p_F(U^{\bp n})$ and $\log R_F(U)$ by
$b\log(n+1)/n$ independently of $F$. At each finite $n$ the former
is continuous since the chosen coefficient state is fixed and its
value positive. Uniform convergence gives continuity on every regular
array, including zero separately. Taking quotients by positive scalar
values gives continuity at every array over $L$.
\end{proof}

\subsection{What remains after retaining only scalars}
Write $\mathcal V_P(L)$ for real additive valuations on $L$ trivial
on $K^\times$ and invariant under $P(K)$, including the zero valuation.
Here $v(a)=-\log|a|$ for $a\ne0$, and the coordinates for the topology
are indexed by $L^\times$. The scalar projection has strong compactness
properties even though the space of possible valuations need not be
compact.

\begin{prop}[The invariant valuation map]\label{p:invval}
There is a continuous, closed surjection
\[
 D_k^{\rm inc}(G)\longrightarrow
 \Delta_k(\V)\times\mathcal V_P(L),\qquad
 F\longmapsto (f,v_F),\qquad v_F(a)=-\log R_F(a).
\]
Preimages of compact sets are compact. For fixed $f$ the fiber over
$(f,0)$ consists of the pullback of $f$ by the forgetful functor alone.
\end{prop}

\begin{proof}
Continuity follows from Theorem~\ref{th:canonical}, including for a
fraction $a/b$ since $v_F(a/b)=v_F(a)-v_F(b)$. For surjectivity,
fix $(f,v)$ and equip $L$ with $|\cdot|=e^{-v}$. Use the extension
assertion of Theorem~\ref{I} to obtain an integral character above $f$.
Evaluate at $\tilde\xi$. In computing $R_F(a)$ for $a\in A$ all
translates have the same absolute value by invariance of $v$.
The scalar projection is therefore $v$ on regular functions and then
on $L$. This argument does not require the initially chosen extension
of $f$ to be invariant.

For compactness let $C$ be compact in the target. On the preimage of
$C$ each $F(T)=R_F(\widehat T)$ is bounded above by the sum of
$\exp(-v_F(a))$ over the nonzero entries $a$ of $\widehat T$, by
the entry bounds of Lemma~\ref{l:localize}. Each of these finitely
many functions has a finite maximum on $C$. The whole preimage is
therefore contained in a product of compact real intervals, one for
each state in a small skeleton. The conditions of being a character,
monotonicity and invariance under inclusions are closed coordinate
conditions. Since $C$ is closed in the Hausdorff target, its preimage
is closed in this product and compact by Tychonoff's theorem.

For the closed-map assertion we check that the target is locally
compact. The ordinary spectrum is compact by the coordinate bounds
from the number of tensor entries and closedness of the character
conditions. Choose nonzero algebra generators $a_1,\ldots,a_s$ of
$A$. The sets $v(a_j)\ge-M$ for all $j$ bound the valuation of every
fixed nonzero $b\in A$ from below, using a polynomial expression in
the generators and $M>0$. To get an upper bound, the translates
$h\cdot b$ have no common zero on $X$ by transitivity on $K$-points.
The Nullstellensatz gives a finite identity
$1=\sum_l c_l(h_l\cdot b)$ with $0\ne c_l\in A$. Thus
$0\ge v(b)+\min_l v(c_l)$ by invariance and the valuation inequality.
The lower bounds for $v(c_l)$ furnish the required upper bound.
Taking differences bounds every fraction in both directions. The
valuation equations and inequalities, triviality and invariance are
closed coordinate conditions, so the simultaneous bounds $v(a_j)\ge-M$
define a compact set by the same product argument. Every point lies
in the interior of one such set for sufficiently large $M$. For any
closed set in the source its image intersected with one of these compact
neighborhoods, times the ordinary spectrum, is therefore compact and
closed. The interiors cover the target, proving closedness.

If $v_F=0$, the generic matrices $\rho_i(\tilde\xi_i)$ and their
inverses are integral in every representation. Integral monotonicity
in both directions gives $R_F(\widehat T)=R_F(\omega T)=f(\omega T)$.
Surjectivity gives existence, proving the last assertion.
\end{proof}

\subsection{Finite observations of the valuation}
A rational function is a ratio of regular functions and a state uses
only finitely many coefficients. Consequently it is useful to describe
the joint range of any finite list of valuation tests. The following
result gives such a description over a fixed ordinary character even
when the homogeneous space has no open Borel orbit.

\begin{cor}[Finite valuation images]\label{c:invpoly}
For $a_1,\ldots,a_r\in L^\times$ and fixed $f\in\Delta_k(\V)$, the
set of vectors $(v_F(a_1),\ldots,v_F(a_r))$ above $f$ is a finite union
of closed rational polyhedral cones. It is independent of $f$.
\end{cor}

\begin{proof}
It suffices first to treat nonzero regular $a_j$. The span of the
translates of each $a_j$ is finite-dimensional by local finiteness of
the left regular action, as in Section~\ref{s:tann} after inversion.
Choose a basis consisting of translates and including $a_j$. List
all these bases, keeping an index for each occurrence, and adjoin
a finite list of nonzero generators of $A$ as a $K$-algebra. This
gives a closed embedding of $X$ into an affine space. Intersect its
image with the coordinate torus to obtain a closed subvariety $Y$
of that torus. The generic point belongs to this open part of $X$.

Use the convention of negative log absolute values for tropicalization.
By Bieri--Groves \cite{HBG}, in the form of
\cite[Definition 3.2, Theorem 3.3 and Remark 3.4]{HGub}, the
tropicalization of $Y$ over the trivially valued base is a finite
union of rational polyhedral cones. Its points are coordinate values
over real-valued field extensions. In fact evaluation gives a
multiplicative seminorm, and conversely quotienting the coordinate ring
by the null ideal of such a seminorm and taking fractions gives the
corresponding valued point.

Intersect this tropicalization with the linear equations setting the
coordinates in each chosen orbit basis equal to one another.
Then project to the $r$ coordinates indexed by the original $a_j$.
For any $v_F$, the generic point with valuation $v_F$ satisfies these
equations by invariance. Conversely suppose a valued point $y$ realizes
a list satisfying the equations. Lift $y$ to $g\in P(E)$ by the section,
extend $f$ to the valued field $E$ by Theorem~\ref{I}, and form
$F=F_{g,Q}$. For a fixed $j$ every translate of $a_j$ is a $K$-linear
combination of its orbit basis. All basis entries at $y$ have the same
absolute value, so the ultrametric inequality bounds the absolute value
of every translate by $|a_j(y)|$. The identity attains this bound.
Lemma~\ref{l:orbitavg} on scalars proves that $v_F(a_j)$ is exactly
the specified coordinate. This proves both inclusions.

For fractions take the finite list of all nonzero numerators and
denominators, then subtract the relevant coordinates. Intersection with
rational linear equations and rational linear images preserve finite
unions of rational polyhedral cones. For the latter assertion apply
the map to finite rational generating sets of the individual cones.
\end{proof}

The finite image statement records all dependencies within the chosen
list. It does not assert that one finite list separates all invariant
valuations or that the scalar projection distinguishes all integral
characters. Theorem~\ref{th:canonical} retains arrays precisely where
the scalar data alone may leave room for further choices.

\section{Realizing tree metrics in every arity}\label{s:alltree}
The tree condition of Proposition~\ref{p:sltree} can be reversed
while prescribing the entire character on trivial representations.
We return to an algebraically closed field $K$ of characteristic zero,
$G=\mathrm{SL}_2(K)$, its category $\mathcal R$ of finite-dimensional
rational representations and $k\ge2$ sites. Theorem~\ref{I} lets us
choose the ordinary character independently of the valued field
coordinates used for the tree. Our task is to find a matrix at each
site so that every transformed bracket has the required norm.

\subsection{A lift with determinant-one matrices}
The correspondence between trees and the tropical Grassmannian of
planes is classical \cite[\S4]{SpeyerSturmfels}. Manon
\cite[Theorems~1.5--1.6]{ManonSL} constructs tropical points by
representation theory. Cueto, H\"abich and Werner
\cite[Theorem~1.1]{CHWTree} construct a continuous section of
tropicalization in the setting of the analytic Grassmannian.
The construction below follows the path sums of monomials used by
Cools \cite[proof of Theorem~1.5]{CoolsTree} and Iriarte Giraldo
\cite[Proposition~3.1]{GiraldoTree}. We keep the distances to a
chosen root and control every entry of the relative matrices, including
when labelled vertices coincide.

To allow arbitrary real lengths, take the group algebra $K[t^\R]$
of finite sums $\sum_h a_h t^h$ with $t^h t^j=t^{h+j}$. Set
\[
 E=\operatorname{Frac} K[t^\R],\qquad
 \nu\left(\sum_h a_h t^h\right)=\min\{h:a_h\ne0\},\qquad
 |z|=\exp(-\nu(z)).
\]
We use $\nu(0)=+\infty$ and $|0|=0$. The least term of a product
of two nonzero sums is the product of the least terms. The algebra
is therefore a domain, and $\nu(P/Q)=\nu(P)-\nu(Q)$ is well defined
and additive on $E^\times$. Addition can only increase the minimum
of the valuations, first for finite sums and then for fractions by
taking common denominators. This gives a nonarchimedean absolute
value on $E$ trivial on $K^\times$. We use $\|\cdot\|_{\max}$ from
Section~\ref{s:extval} for the maximum absolute value of the entries.

\begin{lem}[Relative matrices for a tree]\label{l:treematrices}
For every tree pseudometric $d$ on $\{1,\ldots,k\}$ there are
$g_i\in\mathrm{SL}_2(E)$ such that
\begin{equation}\label{eq:treepair}
 \log\|g_i g_j^{-1}\|_{\max}=d_{ij}\qquad(1\le i,j\le k).
\end{equation}
For $i\ne j$ the determinant of the two first rows, one from each
matrix, has absolute value $e^{d_{ij}}$.
\end{lem}
\begin{proof}
Root a realizing tree at a labelled vertex $o$, subdividing edges at
the marked positions if needed. For sites $i,j$ let
\[
 r_i=d_{io},\qquad c_{ij}=(r_i+r_j-d_{ij})/2.
\]
The paths from $o$ to $i$ and $j$ have a common initial segment.
If its length is $h$, the remaining two lengths are $r_i-h,r_j-h$
and their sum is $d_{ij}$. Hence $h=c_{ij}$,
$0\le c_{ij}\le\min(r_i,r_j)$ and
$c_{ij}\ge\min(c_{il},c_{jl})$ since both paths agree with the
path to $l$ up to this smaller height.

Let $H=\{c_{ij}:1\le i,j\le k\}$, including the endpoints
$c_{ii}=r_i$. For each $h\in H$ take the sites with $r_i\ge h$
and identify $i,j$ precisely if $i=j$ or $c_{ij}>h$. This is an
equivalence relation by the preceding inequality. Distinct labels
ending at height $h$ are in distinct classes there, even if they
mark the same vertex. Assign a different nonzero element of $K$ to
each class at height $h$, possible since the set is finite, and
write $\lambda_{i,h}$ for the element assigned to the class of $i$.
Put
\[
 y_i=\sum_{\substack{h\in H\\h\le r_i}}\lambda_{i,h}t^{2h},
 \qquad
 g_i=\begin{pmatrix}
  t^{-r_i}& y_i t^{-r_i}\\ 0&t^{r_i}
 \end{pmatrix}.
\]
For $i\ne j$, coefficients of $y_i,y_j$ coincide at all heights
strictly below $c_{ij}$. Both sums include height $c_{ij}$ and the
two coefficients there differ. Thus $\nu(y_i-y_j)=2c_{ij}$, also
when $c_{ij}=\min(r_i,r_j)$. The matrices have determinant one.
The determinant of their first rows is
$(y_j-y_i)t^{-r_i-r_j}$, of valuation $-d_{ij}$. Moreover
\[
 g_i g_j^{-1}=
 \begin{pmatrix}
 t^{r_j-r_i}&(y_i-y_j)t^{-r_i-r_j}\\
 0&t^{r_i-r_j}
 \end{pmatrix}.
\]
For distinct sites the off-diagonal entry has absolute value
$e^{d_{ij}}$ and the diagonal entries have absolute values at most
$e^{d_{ij}}$ by $|r_i-r_j|\le d_{ij}$. For $i=j$ the product is the
identity. This proves \eqref{eq:treepair}.
\end{proof}

\subsection{Evaluation of the transformed wires}
The first rows give a lift of the distance data by minors. The
second rows allow us to use the same matrices on every rational
representation, so tensor products, direct sums and local maps are
all compatible with the construction.

\begin{proof}[Surjectivity in Theorem~\ref{K}]
Every character gives an ordinary character by restriction to trivial
representations, and its wire rates form a tree pseudometric by
Proposition~\ref{p:sltree}. Conversely fix any
$f\in\Delta_k(\V)$ and any tree pseudometric $d$. Use the field $E$
above and the matrices from Lemma~\ref{l:treematrices}. By
Theorem~\ref{I} we may choose a monotone character $Q$ for integral
restrictions over $E$ that agrees with $f$ on constant arrays and
takes the value $|z|$ on a scalar $z$. For a state
$T\in(X_1\otimes\cdots\otimes X_k)^G$ write $\rho_i$ for the
representation on $X_i$, extended to $E$ when evaluated at $g_i$.
Set
\begin{equation}\label{eq:treetwist}
 F(T)=Q\left(\left(\bigotimes_i\rho_i(g_i)\right)T_E\right),
\end{equation}
where $T_E$ denotes scalar extension. We choose constant bases of
the $X_i$. Changes of such bases and their inverses are integral,
so the value is independent of the choices.

An equivariant local map intertwines the representations at $g_i$
after scalar extension. Indeed the intertwining equality is an
identity of rational representations over $K$, hence remains valid
on $E$-points. The matrix of the original map is constant and thus
integral. Consequently a restriction of invariant states gives an
integral restriction of the transformed arrays. Direct sums of
representations act by block matrices, and products act by tensor
products in the grouped coordinates. It follows that \eqref{eq:treetwist}
is additive and multiplicative. It preserves zero and the unit, and
on trivial representations the matrices act as identities, giving
$F|_{\V}=f$.

It remains to identify the wire rates. In the basis $X,Y$ the
coefficient matrix of $[ij]$ is
$J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
After transformation the coefficient matrix is
\[
 C_{ij}=g_i J g_j^{\mathsf T}=g_i g_j^{-1}J,
\]
since $gJg^{\mathsf T}=(\det g)J$ for a two-by-two matrix $g$.
Right multiplication by $J$ permutes and signs columns. Hence
$\|C_{ij}\|_{\max}=e^{d_{ij}}$ for $i\ne j$.
The image of $W_{ij,n}$ is the $n$th ordinary polynomial power
of the transformed bracket, because the group acts by algebra maps
on the symmetric algebra. Each coefficient of that power is a sum
of products of $n$ entries of $C_{ij}$. The ultrametric inequality
bounds its absolute value by $e^{nd_{ij}}$. Choose an entry of
maximum absolute value, say the coefficient of $U_i V_j$ with
$U,V\in\{X,Y\}$. The monomial $U_i^n V_j^n$ can arise only by
choosing $U_i V_j$ in every factor. Its coefficient attains the
bound without cancellation. In the monomial bases of the two copies
of $V_n$ there are $(n+1)^2$ entries. Applying
\eqref{eq:treebounds} yields
\[
 e^{nd_{ij}}\le F(W_{ij,n})\le(n+1)^2 e^{nd_{ij}}.
\]
The two logarithmic bounds divided by $n$ differ by
$2\log(n+1)/n$, which tends to zero. Thus the wire rates of $F$
are exactly $d_{ij}$, proving surjectivity.
\end{proof}

\subsection{A family invisible to all pair distances}
The construction of a tree chose one set of lifts of the branches.
We now vary those lifts without changing the lengths. The relevant
four-point function is a difference of products of Pl\"ucker
coordinates, as in the geometry of the Grassmannian of planes
\cite{SpeyerSturmfels,CHWTree}. The additional step is to realize
its order as a limit of values of actual invariant states. This step
removes any dependence on how a character on constant tensors was
extended to the valued field.

\begin{prop}[Independent four-site tests]\label{p:cross}
Fix $f\in\Delta_k(\V)$ and $k\ge4$. There are fixed four-site
invariants $C_j$ for $4\le j\le k$ and characters $F_\delta$ over
$f$, one for each $\delta\in(0,2)^{k-3}$, with
\[
 d_{il}=2\quad(i\ne l),\qquad
 \lim_{n\to\infty}\frac{\log F_\delta(C_j^n)}{n}=4-\delta_j .
\]
Here the powers are polynomial powers in symmetric algebras.
\end{prop}
\begin{proof}
Use the same valued field $E$ as above and one integral extension
$Q$ of $f$ from Proposition~\ref{p:treeextension} for the entire
family. Choose distinct $a_j\in K\setminus\{0,1\}$ for $4\le j\le k$.
Let $h_i$ have first row $r_i$, where
\[
 r_1=(1,0),\quad r_2=(0,1),\quad r_3=(1,1),\quad
 r_j=(1,a_j+t^{\delta_j})\quad(j\ge4).
\]
Use second row $(0,1)$ except for $i=2$, where it is $(-1,0)$.
These matrices have determinant one. Put
$g_i=\operatorname{diag}(t^{-1},t)h_i$ and use
\eqref{eq:univmodel}. A simultaneous right translation can normalize
the last frame without changing any value.

The coefficient of $X_iX_l$ in the transformed bracket is
$t^{-2}\det(r_i,r_l)$, with the rows in the indicated order.
The reductions of the rows represent distinct lines, so this
coefficient has absolute value $e^2$. Each of the two mixed
coefficients has absolute value at most one, and the coefficient
of $Y_iY_l$ has absolute value at most $e^{-2}$. The preceding
wire calculation gives $d_{il}=2$.

Now take the constant state
\[
 C_j=[12][3j]-(1-a_j)[13][2j].
\]
Its four sites are distinct and all other legs are units. The
coefficient of $X_1X_2X_3X_j$ after applying the frames is
\[
 t^{-4}\big((a_j+t^{\delta_j}-1)-(1-a_j)(-1)\big)
       =t^{-4+\delta_j}.
\]
Indeed the determinants for $12,3j,13,2j$ are respectively
$1,a_j+t^{\delta_j}-1,1,-1$. Every other coefficient has at
least one lower row and hence absolute value at most $e^2$ by
integrality of all rows of $h_i$. As $0<\delta_j<2$, the displayed
coefficient has strictly greater absolute value.

In the polynomial power $C_j^n$ the monomial using only the four
$X$ variables again has a unique product contributing to it.
All other coefficients are bounded by $e^{n(4-\delta_j)}$ by the
ultrametric inequality. The number of entries is $(n+1)^4$ since
there are four symmetric powers of the two-dimensional representation.
The entry bounds \eqref{eq:treebounds} give
\[
 4-\delta_j\le n^{-1}\log F_\delta(C_j^n)
       \le 4-\delta_j+4n^{-1}\log(n+1).
\]
This proves the limit and recovers every parameter from the
character. The states used to compare different parameters depend
on the fixed $a_j$ alone.
\end{proof}

We can now separate the image question from the fiber question.
The distances provide all existence constraints for the tree map, while the
polynomial powers above measure variation inside a single fiber.

\begin{proof}[Completion of the proof of Theorem~\ref{K}]
The wire map is continuous by the growth estimates in
Section~\ref{s:sl}. Its image lies in the tree space by
Proposition~\ref{p:sltree}. The lift constructed above proves
surjectivity. Proposition~\ref{p:cross} gives the asserted injection
into each specified fiber. We make no topological assertion about
this parametrized subset.
\end{proof}

\section{Central quotients, components and products of rank one}\label{s:rankone}

Throughout this section $K$ is algebraically closed of characteristic
zero. All algebraic groups are affine over $K$ and all representations
are finite-dimensional and rational, with the ordinary symmetry.
For a group $G$ and an abelian group $M$ put
\[
 S_k(G)=\Sp_k(\mathsf{Rep}_K(G)),\qquad
 D_k(G)=\Delta_k(\mathsf{Rep}_K(G)),\qquad
 L_k(M)=\ker\bigl(M^k\xrightarrow{\ \sum\ }M\bigr).
\]
All character spaces carry the topology of pointwise convergence.
We first prove two reductions valid for every $k\ge2$. A finite central
kernel gives a grading with finitely many degrees. A finite group of
components can permute the characters of the identity component.
The two phenomena lead to different operations on the spectrum.

\subsection{Removing a finite central kernel}
Consider a surjective homomorphism $\pi:\widetilde G\to G$ with finite
central kernel $Z$. By the quotient property
\cite[Summary~1.71 and Theorem~5.13]{MilneAG}, inflation identifies
$\mathsf{Rep}_K(G)$ with the full subcategory on which $Z$ acts
trivially. Indeed the groups in characteristic zero are smooth, so
surjectivity gives faithful flatness. A representation with $Z$ in
its kernel factors uniquely through $\pi$, and an intertwiner for the
inflated representations intertwines $G$ by surjectivity. We can
therefore evaluate any character on $S_k(G)$ on a state with all
legs trivial on $Z$.

\begin{prop}[Finite central isogeny]\label{p:centiso}
Evaluation on inflated states gives a homeomorphism
\[
 D_k(\widetilde G)\longrightarrow D_k(G).
\]
\end{prop}
\begin{proof}
The group $Z(K)$ is finite abelian. Its elements act by commuting
operators diagonalizable over $K$, since a polynomial $t^m-1$
annihilating any one of them has distinct roots. The common
eigenspaces are $\widetilde G$-subrepresentations by centrality.
Write $A=X^*(Z)$ additively, $e$ for its exponent (take $e=1$ for
the trivial group) and $D=|L_k(A)|$. Each invariant tensor $T$
decomposes into components $T_a$ with $a\in L_k(A)$, by projection to
the indicated weight on each leg. The sum of the weights is zero
because $Z$ fixes $T$. All local maps preserve these weights.

Fix $F\in D_k(G)$. If $U$ has homogeneous legs of weights $a$, put
\[
 \theta(U)=F(\pow Ue)^{1/e}.
\]
Every leg of this power is trivial on $Z$. Thus $\theta$ is
well-defined and monotone on homogeneous states of a given tuple.
Regrouping the $e$ copies shows that
$\theta(U\bp V)=\theta(U)\theta(V)$ for any two homogeneous states,
even with different tuples. In degree zero $\theta=F$. If $U,V$
have the same tuple, expand $(U\oplus V)^{\bp e}$ in words.
Every word has degree zero, so its $F$-value is its $\theta$-value,
the product of the values of its letters. The direct sum of these
words has value $(\theta(U)+\theta(V))^e$. Taking the nonnegative
root proves additivity on each homogeneous tuple, including zero.

For a general state define
\[
 m(T)=\max_a\theta(T_a),\qquad z(T)=\sum_a\theta(T_a).
\]
Both quantities are monotone under restrictions. Projection to the
two separate weight tuples in a product gives
$U_a\bp V_b\ord(U\bp V)_{a+b}$. Conversely each component of the
product is obtained by folding the direct sum of all terms having
the prescribed sum of tuples. All summands of this fold have the same
tuple, so homogeneous additivity applies. Consequently
\begin{equation}\label{eq:centbounds}
 m(U)m(V)\le m(U\bp V),\qquad
 z(U\bp V)\le z(U)z(V),\qquad m(T)\le z(T)\le Dm(T).
\end{equation}
The two limits of $m(\pow Tn)^{1/n}$ and $z(\pow Tn)^{1/n}$ coincide.
Indeed, if $m(T)=0$ then both sequences vanish. Otherwise the logarithms
before taking roots are superadditive and subadditive, respectively,
and differ by at most $\log D$. Dividing an index $n$ as $jh+r$ for
fixed $h$ and $0\le r<h$ gives the lower limit of the first normalized
logarithm at least $h^{-1}\log m(\pow Th)$, and the upper limit of the
second at most $h^{-1}\log z(\pow Th)$. Here the zeroth power has both
values one. Taking the supremum for $m$ and the infimum for $z$ proves
the assertion. Denote the common root limit by $\widehat F(T)$.
In particular,
\begin{equation}\label{eq:centapprox}
 m(T)\le\widehat F(T)\le z(T)\le D\widehat F(T).
\end{equation}

Regrouping $(U\bp V)^{\bp n}$ and using the first two inequalities
in \eqref{eq:centbounds} on the powers gives multiplicativity by
passing to the two limits. The function $z$ is additive because
projection to a tuple commutes with an external direct sum and
$\theta$ is additive at a fixed tuple. Hence
\[
 z((U\oplus V)^{\bp n})
 =\sum_{j=0}^n\binom nj z(\pow Uj\bp\pow V{n-j}).
\]
By multiplicativity and \eqref{eq:centapprox}, the sum lies between
$(\widehat F(U)+\widehat F(V))^n$ and $D$ times that quantity.
Taking roots and limits gives additivity. Monotonicity passes to
the limit, and the rule on homogeneous states gives the unit, zero
and the prescribed restriction $F$.

Any extension has the same value $\theta$ on homogeneous states by
the $e$th power identity. Projection and folding then bound its value
on $\pow Tn$ between $m(\pow Tn)$ and $z(\pow Tn)$ for every $n$.
Thus it equals $\widehat F$. The forward map is continuous by
evaluation. For fixed $T$ the extension is both the supremum of the
continuous functions $m(\pow Tn)^{1/n}$ and the infimum of the
continuous functions $z(\pow Tn)^{1/n}$ of $F$. This proves continuity
of the inverse even at a zero value.
\end{proof}

The kernel weights may be coupled to other representation labels.
Only the finiteness of the set of tuples and the existence of a common
power killing their weights enter the extension. No character of $Z$
needs to extend to a one-dimensional representation of $\widetilde G$.

\subsection{Finite orbits of characters}
We prove an ordered semiring lemma in preparation for the component
group. We use the idea of localizing an extreme positive functional,
as in the work of Handelman and the argument of Burgdorf, Scheiderer
and Schweighofer \cite[Proposition~4.1 and \S\S4.2--4.3]{PureRank}.
Here a finite orbit sum supplies a bound for each element. We give
the proof for the semiring itself, without passing to an ordered ring.

\begin{lem}[Extension from invariant elements]\label{l:orbitext}
Let a finite group $Q$ act by order-preserving semiring automorphisms
on a commutative preordered semiring $S$ with $0\ord x$ for all $x$.
Give $S^Q$ the induced order. Restriction gives a homeomorphism
\[
 \Delta(S)/Q\longrightarrow\Delta(S^Q),
 \qquad (q\varphi)(x)=\varphi(q^{-1}x),
\]
where $\Delta$ denotes the zero- and unit-preserving monotone real
characters with nonnegative values.
\end{lem}
\begin{proof}
Let $b\in\Delta(S^Q)$, $N=|Q|$ and $O(x)=\sum_{q\in Q}qx$.
Put $a(x)=b(O(x))/N$. This is additive, monotone, nonnegative and
normalized at one. For $s\in S^Q$ we have $O(sx)=sO(x)$ and hence
$a(sx)=b(s)a(x)$. Let $\mathcal P$ consist of all normalized
additive monotone maps $\psi:S\to\R_{\ge0}$ satisfying
\[
 \psi(sx)=b(s)\psi(x)\qquad(s\in S^Q,\ x\in S).
\]
This convex set contains $a$. Each such $\psi$ agrees with $b$ on
$S^Q$ by taking $x=1$. Since $x\ord O(x)$, we have
$0\le\psi(x)\le b(O(x))$. The defining equalities and inequalities
are closed in the product of the compact intervals with these bounds.
Thus $\mathcal P$ is compact in the locally convex Hausdorff space
$\R^S$ with its product topology. The Krein--Milman theorem
\cite{KMRk} supplies an extreme point $\varphi$.

For any $x,y$ the order and the defining identities give
\[
 0\le\varphi(xy)\le\varphi(xO(y))=\varphi(x)b(O(y)).
\]
In particular $\varphi(x)=0$ implies $\varphi(xy)=0$. If $\varphi(x)>0$,
the map $\varphi_x(y)=\varphi(xy)/\varphi(x)$ lies in $\mathcal P$.
Indeed multiplication preserves the order and sums, the normalization
is built in, and $\varphi(xsy)=b(s)\varphi(xy)$ for invariant $s$.
For this $x$ we have $b(O(x))\ge\varphi(x)>0$. Expanding
$\varphi(O(x)y)=b(O(x))\varphi(y)$ gives
\[
 \varphi=\sum_{q:\,\varphi(qx)>0}
      \frac{\varphi(qx)}{b(O(x))}\,\varphi_{qx}.
\]
The omitted terms vanish by the preceding bound and the coefficients
sum to one. Extremality implies $\varphi_x=\varphi$ by the term
$q=1$. This proves multiplicativity for every $x$. Additivity forces
$\varphi(0)=0$, so $\varphi$ is the required character extending $b$.

To separate orbits, fix $\varphi\in\Delta(S)$ and a finite nonempty
set $E\subset S$. Consider the nonnegative polynomial in evaluations
\[
 p_E(\psi)=\prod_{q\in Q}\left(
     \sum_{x\in E}(\psi(x)-(q\varphi)(x))^2\right).
\]
For every polynomial $p$ in finitely many evaluations the sum
$\sum_{q\in Q}p(q\psi)$ is a continuous function of $\psi|_{S^Q}$.
Indeed, a monomial in evaluations is evaluation on the product of
its arguments, with the empty product interpreted as one. Its orbit
sum is evaluation on $O$ of that product. Real linear combinations
give the assertion. For $p=p_E$ the sum vanishes at $\varphi$.
If $\psi$ lies outside the orbit, choose for each $q$ a coordinate
distinguishing $\psi$ from $q\varphi$ and collect them in $E$.
Then $p_E(\psi)>0$, so the restrictions differ.

Finally, let $U$ be any invariant open neighbourhood of the orbit of
$\varphi$. Since the orbit is finite, a common finite $E$ and
$\eps>0$ can be chosen so that the inequalities
$\sum_{x\in E}(\psi(x)-(q\varphi)(x))^2<\eps^2$ for some $q$
imply $\psi\in U$. Outside $U$ the orbit sum of $p_E$ is at least
$\eps^{2N}$ already from its identity term. Its strict sublevel set
at $\eps^{2N}$ therefore gives a neighbourhood of the restriction
whose inverse image lies in $U$. This proves continuity of the
inverse on the quotient. Continuity in the forward direction follows
from the coordinate definition of restriction.
\end{proof}

\subsection{Induction of invariant tensors}
Let $H\triangleleft G$ be closed and normal of finite index, with
$Q=G/H$ and $N=|Q|$. Over $K$ we may choose representatives $s_q\in G(K)$,
with $s_1=1$. The cosets are open and closed, since there are only
finitely many closed cosets. For an $H$-representation $X$, let
\({}^qX\) have action $h\mapsto X(s_q^{-1}hs_q)$, using $X$ also for
its action map. Twist all legs of an invariant vector by this rule.
An inner twist is isomorphic to the original state, by the action of
the twisting element on every leg and invariance of the tensor.
Thus twisting induces a well-defined left action of $Q$ on $S_k(H)$
that preserves both operations and restrictions.

\begin{prop}[Finite components]\label{p:compdesc}
Restriction of group actions induces a homeomorphism
\[
 D_k(H)/Q\longrightarrow D_k(G),\qquad
 [\varphi]\longmapsto\bigl(T\mapsto\varphi(T|_H)\bigr).
\]
\end{prop}
\begin{proof}
Write $R:S_k(G)\to S_k(H)$ for restriction. The local actions of
$s_q$ identify the twist of $R(T)$ with $R(T)$, so the image lies in
$S_k(H)^Q$. To compare this invariant semiring with $S_k(G)$, we use
induction and the coset decomposition underlying Mackey's tensor
product formula \cite{MackeyRank}. We spell out the tensor vectors
because the identifications must preserve the states as well as
the representations.

Write the induced leg as a sum of $N$ copies of $X$, with elements
$[g,v]$ in the copy at $gH$, subject to $[gh,v]=[g,hv]$ for $h\in H$.
The action is $g'[g,v]=[g'g,v]$. In the representatives $s_q$
its matrices on each coset are given by the action of
$s_{\overline{g'}q}^{-1}g's_q\in H$, where $\overline{g'}$ is the
class of $g'$. Hence the action is rational. For an $H$-state $x$,
let $J(x)$ be the sum over $q$ of $x$ inserted on all legs by
$v\mapsto[s_q,v]$. The simultaneous change of representative acts
on $x$ by a single element of $H$ and fixes it. Left translation
permutes these terms, giving a $G$-state. Inducing a local map by
$[g,v]\mapsto[g,u(v)]$ proves monotonicity and well-definedness on
classes. Distributing the copies over a direct sum proves additivity.

We have the following identities of states up to local isomorphisms,
where $C_Q$ is the regular diagonal inflated to $G$.
\begin{align}
 R J(x)&=O(x), & J(R(T))&=C_Q\bp T,\label{eq:indresrank}\\
 J(x)\bp J(y)&=\bigoplus_{q\in Q}J(x\bp{}^q y).
 \label{eq:indprodrank}
\end{align}
For the first equality the $H$-action on the $s_q$ copy is exactly
the twist. For the second use the map $[g,v]\mapsto e_{gH}\otimes gv$
on the induced restriction of a $G$-leg. This is well-defined,
equivariant and invertible on every copy. On the state, simultaneous
action by $g$ fixes $T$. For \eqref{eq:indprodrank}, split pairs of
cosets by their relative element $q$, so a pair is $(gH,gs_qH)$.
On each leg the map from the corresponding summand on the right is
\[
 [g,v\otimes w]\longmapsto[g,v]\otimes[gs_q,w].
\]
Replacing $g$ by $gh$ acts on the two vectors on the right by $h$
and $s_q^{-1}hs_q$, exactly as in the induced source. It is an
equivariant isomorphism onto that sum of pairs, and the inserted
states give every pair of cosets once. This proves the identities.

Let $F\in D_k(G)$. The augmentation on each regular leg gives
$\one\ord C_Q$, since the resulting scalar $N$ is nonzero.
Taking $x=y=\one$ in \eqref{eq:indprodrank} gives
$F(C_Q)^2=NF(C_Q)$ and hence $F(C_Q)=N$. Define
\[
 b(x)=N^{-1}F(J(x))\qquad(x\in S_k(H)^Q).
\]
It is normalized, additive and monotone. If both inputs are invariant,
the right hand side of \eqref{eq:indprodrank} has $N$ identical
classes, so $b$ is multiplicative. It preserves zero by additivity.
Equation \eqref{eq:indresrank} gives $b(R(T))=F(T)$. Conversely, if
$b$ is a character on the invariant semiring, then
$N^{-1}b(RJ(x))=b(x)$ for every invariant $x$. These inverse maps are
continuous by their evaluation formulas. Composing this identification
with Lemma~\ref{l:orbitext} proves the proposition.
\end{proof}

For a direct product $G=H\times Q$ the action on $S_k(H)$ is trivial,
so there is no additional parameter from the finite group. If instead
$Q$ acts on $H$ by a nontrivial outer action, the quotient can identify
distinct parameters. The proof used no section that was a group
homomorphism.

\subsection{Several rank-one factors and a split torus}
Put $B=\mathrm{SL}_2^r$, $A=\mathbb G_m^s$, and $\Lambda=X^*(A)$,
identified with $\Z^s$. Either $r$ or $s$ may be zero. The
weight-space decomposition for $A$ \cite[Theorem~12.12]{MilneAG}
is preserved by $B$ since the actions commute. Conversely an
$\Lambda$-graded $B$-representation acquires the $A$-action by these
weights. These inverse equivalences preserve direct sums and tensor
products, with the ordinary symmetry. Theorem~\mbox{A~\cite{companion1}} therefore gives
in every arity
\begin{equation}\label{eq:ranktorus}
 D_k(B\times A)\simeq
 D_k(B)\times\ch_{\Z}(L_k(\Lambda),\R).
\end{equation}
At three sites we can determine $D_3(B)$ by keeping all simple labels
at once. The same ordinary character has to be used for every factor,
since all restrictions agree on the trivial representations.

\begin{prop}[Products at three sites]\label{p:producttrip}
For $B=\mathrm{SL}_2^r$, restriction to the trivial representations
and the three arm lengths of each factor give a homeomorphism
\[
 D_3(B)\longrightarrow\Delta_3(\V)\times\R_{\ge0}^{3r}.
\]
\end{prop}
\begin{proof}
For $r=0$ the statement is the identity. For $r\ge1$ let
$F\in D_3(B)$, with ordinary restriction $f$. Inflate through the
$j$th projection $B\to\mathrm{SL}_2$ and evaluate by $F$ to obtain
$F_j$. Write $x_{ij}$ for its arm at site $i$. By Theorem~\ref{H}
these coordinates are continuous in $F$.

To prove injectivity, write $V_{\mathbf a}=\bigotimes_{j=1}^r V_{a_j}$
with the separate factor actions for $\mathbf a\in\Z_{\ge0}^r$.
Decompose a leg under the first factor by its evaluation map as in
Proposition~\ref{p:slrecover}. Each multiplicity space is a
representation of all remaining factors because their action commutes
with the first one. Repeating the decomposition for the remaining
factors expresses the leg as a sum of $V_{\mathbf a}$ tensored with
trivial multiplicity spaces. The Hom space between two such
$V_{\mathbf a}$ and $V_{\mathbf b}$ is the tensor product of the
individual equivariant Hom spaces. Indeed, invariants under a group
acting on just one tensor factor are computed by taking invariants
in that factor, as expansion in a basis of the others shows. Apply this
to the ordinary Hom space and each group in turn. Thus these Hom
spaces have dimension one for equal indices and zero otherwise.
A subrepresentation itself has the same decomposition by evaluation,
so the $V_{\mathbf a}$ are simple.

Fix a nonzero $B$-state $T$ with legs $X_i$ and let $b_{ij}$ be the
largest index for factor $j$ in $X_i$. In $X_i^{\otimes n}$ the index
$a_{ij}$ is at most $nb_{ij}$ by \eqref{eq:slcg}. Project $\pow Tn$
to a triple of isotypic summands indexed by the matrix
$\mathbf a=(a_{ij})_{i,j}$. Taking invariants successively in the
$r$ factors shows that the result vanishes unless every column
satisfies \eqref{eq:sltriple}. For an admissible matrix its form is
\[
 \left(\mathop{\boxtimes}_{j=1}^r C_j(\mathbf a)\right)
       \bp M^{(n)}_{\mathbf a},
\]
where $C_j(\mathbf a)$ is the bracket generator for column $j$
inflated to $B$ and $M^{(n)}_{\mathbf a}$ is an ordinary three-site
tensor on the multiplicity spaces. This uses the one-dimensionality
of the invariant line for each column. Scalar choices and multiplicity
basis changes preserve $f(M^{(n)}_{\mathbf a})$.

Let $B_n=1+n\sum_{i,j}b_{ij}$ and set
\[
 P_n=\max_{M^{(n)}_{\mathbf a}\ne0}
       \exp\!\left(\sum_{i,j}x_{ij}a_{ij}\right)
       f(M^{(n)}_{\mathbf a}),\qquad C_F=\sum_{j=1}^r A_{F_j},
\]
with $A_{F_j}$ as in Lemma~\ref{l:slcost}. There is a nonzero block
because $\pow Tn\ne0$. A nonzero multiplicity tensor restricts to
the unit by extracting a nonzero coefficient. On the maximizing block
multiply the $r$ lower bounds of that lemma, each with size parameter
at most $B_n$. In the upper bound each block contributes at most
$B_n^{3r}P_n$, and there are at most $B_n^{3r}$ blocks. Projection
and folding therefore give
\begin{equation}\label{eq:manytrip}
 B_n^{-C_F}P_n\le F(T)^n\le B_n^{6r}P_n.
\end{equation}
Since $\log B_n/n\to0$ and $C_F$ is fixed, $F(T)=\lim_nP_n^{1/n}$.
This proves uniqueness, also when one or more arms vanish.

For existence choose at each site $i$ and each factor $j$ the
cocharacter used in Proposition~\ref{p:slflags}, taking its negative
line distinct at the three sites for this $j$. The cocharacters at
one site commute because they lie in separate factors. Their joint
weight spaces give a $\Z^r$-grading at that site. Equivariant maps
preserve these spaces, direct sums respect the grading, and tensor
products add the weights. A state can have arbitrary joint weight
tuples because the cocharacters vary with the site.

For clarity, the grading calculation here uses the version of
Theorem~\mbox{A~\cite{companion1}} for arbitrary vectors from the proof of
Proposition~\mbox{3.1~\cite{companion3}}. Replace $\Z^k$ there by $(\Z^r)^3$ and
use only degree-preserving maps. The projections to tuples, folds
at a fixed tuple and regroupings of products are unchanged. In degree
$\mathbf h$ give a block the multiplier
$\exp(\sum_{i,j}x_{ij}h_{ij})$, which multiplies under addition
of tuples. The maximum and sum of the weighted $f$-values satisfy
the product inequalities of \eqref{eq:centbounds}, with the number
of nonzero tuples in place of $D$. For powers of a fixed tensor
having $u$ supported tuples this number is at most $(n+1)^u$ by
letter counts. Hence the two root limits agree. In the direct sum
argument the mixed products of $j$ copies of one state and $n-j$
of another have at most $(n+1)^{u+v}$ tuples, where $u,v$ are the
respective support sizes. This polynomial bound in place of $D$
gives additivity after taking roots. The supremum and infimum
formulas give continuity in $(f,x)$, including on the boundary.

Pull back this character to the $B$-states. Its ordinary restriction
is $f$ since trivial actions have only zero weights. On a wire from
factor $j$ all other weights vanish. The top pair of weights $(n,n)$
has nonzero coefficient by the distinct negative lines, and each
nonzero weight pair is a line state. The maximum and sum at the first
power therefore bound the value between $e^{n(x_{ij}+x_{lj})}$ and
$(n+1)^2 e^{n(x_{ij}+x_{lj})}$ for sites $i,l$. By
Lemma~\ref{l:slrate} the distance is $x_{ij}+x_{lj}$. Solving the
three equations as in \eqref{eq:slarms} recovers the prescribed
arms. This proves existence and continuity of the inverse.
\end{proof}

\subsection{The coupling of central and simple weights}
Let $H=(B\times A)/Z$ for a finite central subgroup $Z$. The
presentation can also be obtained from the structure of connected
reductive groups whose simple factors have type $A_1$, by taking
the rank-one covers and the central torus
\cite[Proposition~20.32, Theorem~21.51 and Proposition~21.60]{MilneAG}.
We work directly with the given presentation. A simple representation
upstairs has label $(\mathbf a,\mu)$, with $\mu\in\Lambda$, and is
$V_{\mathbf a}\otimes K_\mu$, where $K_\mu$ is the one-dimensional
$A$-module of weight $\mu$. The preceding successive decomposition
and the torus weight spaces exhaust the simple representations.
For $z=(\epsilon_1 I,\ldots,\epsilon_r I,t)\in Z$, each
$\epsilon_j\in\{1,-1\}$, the scalar of $z$ on this module is
$\mu(t)\prod_j\epsilon_j^{a_j}$. Thus the label descends precisely if
\begin{equation}\label{eq:rankparity}
 \mu(t)\prod_{j=1}^r\epsilon_j^{a_j}=1\qquad(z\in Z).
\end{equation}
Every simple downstairs occurs in this way because inflation is full
and preserves the invariant subspaces. On a triple of descending
simple labels the invariant line exists precisely when
$\mu_1+\mu_2+\mu_3=0$ and every column of the simple indices satisfies
\eqref{eq:sltriple}. Otherwise the invariant space is zero. Indeed
inflation preserves invariants, the torus acts on the tensor by the
sum of its weights, and the remaining invariant spaces factor as
in Proposition~\ref{p:producttrip}.

For the continuous parameters put $M=X^*(H)$. Pullback embeds $M$
in $\Lambda$. Each one-dimensional $B$-module is trivial, since in
the decomposition above all indices must be zero for dimension one.
Hence \eqref{eq:rankparity} identifies $M$ with the weights trivial
on the projection of $Z$ to $A$. In particular $e\Lambda\subset M$
for $e=|Z|$. Restriction is a linear homeomorphism
\[
 \ch_{\Z}(L_k(\Lambda),\R)\longrightarrow\ch_{\Z}(L_k(M),\R).
\]
Indeed a homomorphism $\ell$ on the right has unique extension
$\widetilde\ell(a)=\ell(ea)/e$. This is additive, agrees on the
sublattice and is continuous in $\ell$ at every evaluation.
The target has dimension $(k-1)s$ by using the first $k-1$
entries of the tuple and a basis of $M$.

These observations also give a direct evaluation procedure in the
presence of the congruences \eqref{eq:rankparity}. For any nonzero
three-site state of $H$ inflate to $B\times A$ and label the
multiplicity tensors in its $n$th power by
$(\mathbf a,\boldsymbol\mu)$, where
$\boldsymbol\mu=(\mu_1,\mu_2,\mu_3)$, retaining only nonzero tensors.
For the character with parameters $(f,x,\ell)$ the value is
\begin{equation}\label{eq:rankcoupled}
 \lim_{n\to\infty}\left(
 \max_{\mathbf a,\boldsymbol\mu}
 e^{\sum_{i,j}x_{ij}a_{ij}+\widetilde\ell(\boldsymbol\mu)}
 f(M^{(n)}_{\mathbf a,\boldsymbol\mu})\right)^{1/n}.
\end{equation}
To verify the formula, use Proposition~\ref{p:centiso} to evaluate
upstairs. A single weight tuple contributes the factor
$e^{\widetilde\ell(\boldsymbol\mu)}$ by \eqref{eq:ranktorus}, since
its state factors into the tuple of lines and a state with trivial
torus action. The remaining simple factors satisfy the bounds used
in \eqref{eq:manytrip}. If the $i$th original leg has $u_i$ distinct
torus weights, its $n$th power has at most $(n+1)^{u_i}$ distinct
weights by counting occurrences. Hence the lower bound for $F(T)^n$
is the maximum in \eqref{eq:rankcoupled} times $B_n^{-C_F}$, and
the upper bound is the same maximum times
$B_n^{6r}(n+1)^{\sum_i u_i}$. The constants $B_n,C_F$ refer to the
inflated state and character, with empty sums equal to zero. Taking
roots proves the formula. In particular the individual $\mu_i$
need not lie in $M$, which explains the extension of $\ell$ used
in this expression.

\subsection{Action on the parameters}
For a disconnected group the preceding descriptions must respect
conjugation. The relevant coordinates can be read on representations
of $H$ itself, even when the fundamental two-dimensional
representations fail \eqref{eq:rankparity}.

\begin{prop}[Action of the components]\label{p:charact}
Let $H=G^\circ$ have the preceding presentation and $Q=G/H$.
On the three-site parameters of $H$ the action of $Q$ fixes $f$,
permutes the $r$ triples of arms by its permutation of the simple
ideals of the derived Lie algebra, and sends $\ell$ to
$a\mapsto\ell(q^{-1}a)$, where $q\mu$ is the character
$h\mapsto\mu(s_q^{-1}hs_q)$ on $M$.
\end{prop}
\begin{proof}
The ordinary character is read on trivial representations, all fixed
by twisting. On tuples of lines with characters in $M$ the value is
$\exp\ell(a)$ by \eqref{eq:ranktorus}. The formula for the action
in Lemma~\ref{l:orbitext} gives the asserted dual action on $\ell$.

Write $\mathfrak h=\operatorname{Lie}(H)$. The differential of the
cover $B\times A\to H$ is an isomorphism. Its kernel is the tangent
space of the finite smooth kernel at the identity, hence zero, and
the groups have the same dimension by the dimension formula for
fibers, since the fibers are cosets of a finite group. Consequently
\[
 [\mathfrak h,\mathfrak h]=
 \mathfrak s_1\oplus\cdots\oplus\mathfrak s_r,\qquad
 \mathfrak s_j\simeq\mathfrak{sl}_2.
\]
For completeness, in the usual basis $E,F_0,D$ of
$\mathfrak{sl}_2$, with $E,F_0$ the upper and lower off-diagonal
matrix units and $D=\operatorname{diag}(1,-1)$, the brackets are
$[D,E]=2E$, $[D,F_0]=-2F_0$, $[E,F_0]=D$. They span the Lie algebra.
An ideal splits into its intersections with the three eigenspaces of
$\operatorname{ad}D$ by polynomial interpolation on $2,-2,0$. Any nonzero
ideal therefore contains a basis vector and the brackets give all
three. In the direct sum, bracketing an element with nonzero
$j$th component against the $j$th ideal gives a nonzero element
in that ideal for some choice of bracket, since the centre there
is zero. Thus any ideal with nonzero projection there contains that
entire summand. The minimal nonzero ideals are exactly the
$\mathfrak s_j$. Conjugation by $s_q$ permutes them via a permutation
$\pi_q$. Conjugation by $H$ preserves each by the product presentation,
so the permutation depends only on $q$.

Each $\mathfrak s_j$ with the adjoint $H$-action inflates to $V_2$
on factor $j$ with all other factors trivial. Indeed under that
factor a stable subspace is stable under the differentiated action
and hence is an ideal. Simplicity and dimension three then identify
it by the classification in Section~\ref{s:sl}. The differential of
conjugation by $s_q$ intertwines the twist of this module with
$\mathfrak s_{\pi_q(j)}$. In its $n$th tensor power the unique simple
summand of largest dimension is $V_{2n}$ on that factor with
multiplicity one. This follows inductively from \eqref{eq:slcg},
since only the preceding top summand can reach index $2n$. Twisting
preserves dimensions and direct summands. It therefore permutes the
even-index modules by $\pi_q$, and it permutes their coevaluations
by the same rule under the induced local isomorphisms.

For sites $i,l$, the distances in factor $j$ are recovered from
these coevaluations by taking logarithms divided by $2n$ and passing
to the limit in Lemma~\ref{l:slrate}. No odd-index module is needed.
Thus for $q\varphi$ the distances of factor $\pi_q(j)$ equal those
of factor $j$ for $\varphi$. Formula \eqref{eq:slarms} carries this
permutation to the triples of arms. This accounts for all parameters.
\end{proof}

We can now combine the two descent arguments with the rank-one
calculation. The finite congruences affect which simple labels occur
in a given tensor. Their effect on the real parameters is exhausted
by restriction to the finite-index character lattice.

\begin{proof}[Proof of Theorem~\ref{L}]
Propositions~\ref{p:centiso} and \ref{p:compdesc} give the two
homeomorphisms in arbitrary arity. The identity component $H=G^\circ$
is closed and normal with finite quotient, since conjugation preserves
the identity component and an algebraic group has finitely many
components. For $H=(B\times A)/Z$, Proposition~\ref{p:centiso},
\eqref{eq:ranktorus} and the restriction on lattices give
\[
 D_k(H)\simeq D_k(B)\times\ch_{\Z}(L_k(X^*(H)),\R).
\]
At $k=3$ apply Proposition~\ref{p:producttrip}. By
Proposition~\ref{p:charact} this homeomorphism is equivariant for
the stated action, so it and its inverse descend continuously to
the orbit spaces. Proposition~\ref{p:compdesc} gives
\[
 D_3(G)\simeq
 \bigl(\Delta_3(\V)\times\R_{\ge0}^{3r}\times
          \ch_{\Z}(L_3(X^*(H)),\R)\bigr)/Q .
\]
This proves Theorem~\ref{L}.
\end{proof}

For example, the map $(g,t)\mapsto tg$ from
$\mathrm{SL}_2\times\mathbb G_m$ to $\mathrm{GL}_2$ is surjective
by taking a square root of the determinant. Its kernel consists of
$(I,1)$ and $(-I,-1)$. Thus \eqref{eq:rankparity} says
$a+\mu\equiv0\pmod 2$, and $X^*(\mathrm{GL}_2)$ pulls back to
$2\Z$. At three sites the parameters are $f$, three nonnegative
arms and two unrestricted real coordinates. For a different example,
if a group of order two acts by inversion on $\mathbb G_m$, the
semidirect product has three-site parameter space
$\Delta_3(\V)\times(\R^2/\{\pm1\})$. The involution reverses the
two coordinates simultaneously. This exhibits an actual identification
by components.

\subsection{Compatible contractions for categories with arbitrarily many generators}
One benefit of describing the arm lengths intrinsically is that we
can compare the parameter spaces for different finite sets of objects.
The issue is whether shrinking all lengths at once respects restriction
to a smaller tensor subcategory. An affirmative answer gives a
topological consequence for categories that need not be generated
by any finite list.

\begin{cor}[Retraction onto the ordinary spectrum]\label{c:retract}
Let $\mathcal T$ be neutral Tannakian over an algebraically closed
field of characteristic zero. Suppose that for each finitely generated
full Tannakian subcategory closed under subquotients the identity
component of its group has the presentation in Theorem~\ref{L},
with $r,s,Z$ allowed to vary. Then $\Delta_3(\mathcal T)$ strongly
deformation retracts onto the copy of $\Delta_3(\V)$ obtained from
the fiber functor. In particular it is contractible over $\C$.
\end{cor}
\begin{proof}
At a finite stage with group $G$ and $H=G^\circ$, the maps
\[
 (f,x,\ell)\longmapsto (f,(1-u)x,(1-u)\ell),\qquad 0\le u\le1,
\]
commute with the component action by Proposition~\ref{p:charact}.
They induce a continuous homotopy on the quotient because the
orbit projection is open, as is its product with the identity on
the interval. At $u=1$ the character is the pullback of $f$.
Indeed that pullback has zero lattice parameter since every line
tuple becomes a scalar state. Its even wires have values between
one and $2n+1$ by projecting to one nonzero entry and expanding
the identity as a sum of $2n+1$ pure tensors. Hence every arm
vanishes, and Theorem~\ref{L} gives the assertion.

For two nested finite stages let $\pi:G'\to G$ be the faithfully
flat map of groups from the larger stage, as in
Lemma~\ref{l:liftLie}. The induced map $H'\to H$ on identity components
is surjective. Its image is closed by the algebraic group image
theorem \cite[\S5]{MilneAG} and has full dimension by surjectivity
of the differential, or because finitely many translates cover $G$.
As $H$ is connected, a closed subgroup of full dimension is all of
$H$. On connected groups restricting a character along inflation
fixes $f$ and sends $\ell'$ to the functional obtained by composing
with the pullback of balanced character tuples. This follows simply
by evaluating on the corresponding lines.

The differential maps the derived Lie algebra onto the derived Lie
algebra, since it is surjective and respects brackets. Each simple
ideal in the source therefore maps to zero or isomorphically onto
a simple ideal in the target. Indeed its image is an ideal by
surjectivity and its kernel an ideal in the simple source summand.
Two images cannot be the same nonzero ideal since distinct source
summands commute. Every target ideal is hit by one source summand.
On that summand the differential intertwines the adjoint actions
through $\pi$. The argument with the even modules in
Proposition~\ref{p:charact} now shows that the target triple of arms
is precisely the triple at the corresponding source summand.
In particular both maps on continuous parameters commute with
multiplication by $1-u$.

For disconnected groups first lift a character to the identity
component by Theorem~\ref{L}. Restricting a representation to $H'$
after inflation is the same as inflating its restriction to $H$.
The connected calculation therefore proves compatibility on the
quotients, independently of the lift. Corollary~\ref{c:pro} now
defines the homotopy on the inverse limit by its compatible
coordinates. Each output coordinate is continuous jointly in the
original character and $u$, so the homotopy is continuous in the
limit topology. All stages have the same ordinary restriction since
trivial representations occur in every stage. The endpoint is thus
the stated pullback, and every such pullback is fixed throughout.
Restriction to trivial objects is its continuous inverse on the
image. This proves the strong deformation retraction.

For $K=\C$ apply the contractibility theorem of Vrana and Zuiddam
\cite[Theorem~1.1]{VZ} to the ordinary three-site spectrum. Following
the retraction by a contraction of its image, with the two homotopies
rescaled to the two halves of the unit interval, gives the last
assertion.
\end{proof}

In this result each simple factor contributes only one triple of
nonnegative lengths, so restriction either retains or omits a
triple. In higher rank the first analogous question is how to
recognize a simultaneous collection of relative positions from
the values of states. We address that question for linear groups.

\section{Relative positions for general and special linear groups}\label{s:higher}

The field and the integral character in Theorem~\ref{I} need not be
canonical. One can nevertheless recover numerical data of a realizing
tuple from a small list of states. The states are ordinary identity
maps with their two ends assigned to specified sites. Their values
detect the invariant factors of relative position matrices, including
when the price of an ordinary shared label on that pair is zero.

Let $G=\mathrm{GL}_m$ or $\mathrm{SL}_m$, $m\ge2$, over an algebraically
closed field $K$ of characteristic zero. All representations in this
section are finite-dimensional and rational. Fix $k\ge2$, let $F$ be a
character of the $k$-site state semiring of $\mathsf{Rep}_K(G)$, and let
$f$ denote its restriction to trivial representations. Use a realization
from Theorem~\ref{I} with valued extension $E$, points $g_i\in G(E)$
and integral character $Q$ extending $f$, so $Q(c)=|c|$ on scalars.
Write $\mathcal O=\{c\in E:|c|\le1\}$. For $i\ne j$ and a representation
$V$ let $W_{ij}(V)$ denote the coevaluation in $V$ at $i$ and $V^\vee$
at $j$, with trivial lines elsewhere. Under the realization its matrix
is
\[
 \rho_V(g_i)\rho_V(g_j)^{-1}=\rho_V(A_{ij}),\qquad A_{ij}=g_i g_j^{-1}.
\]
This fixes the orientation of every matrix product below.

\subsection{The value of a padded matrix}
A sum taken on two sites generally has a different numerical rule from
a sum taken on all $k$ sites. We determine the parameter of this rule
from $f$ itself. This extends the diagonal calculation used in
\cite[\S1.2]{Sim} to arbitrary ordinary characters and allows a zero
parameter. Let $D_{ij}(a)$ be the ordinary identity matrix of size
$a$ on the two sites, padded by trivial lines. Put
$\beta_{ij}=\log f(D_{ij}(2))/\log2$.

\begin{lem}[Exact two-site evaluation]\label{l:hwire}
We have $0\le\beta_{ij}\le1$. A nonzero matrix $M$ over $E$ on the
two sites, padded as above, has value
\begin{equation}\label{eq:hwire}
 Q(M)=
 \begin{cases}
 \bigl(\sum_{u=1}^a s_u^{1/\beta_{ij}}\bigr)^{\beta_{ij}},
            &\beta_{ij}>0,\\
 \max_{1\le u\le a}s_u,&\beta_{ij}=0,
 \end{cases}
\end{equation}
where $s_1\ge\cdots\ge s_a>0$ are the absolute values of the nonzero
diagonal factors under integral invertible row and column operations.
\end{lem}

\begin{proof}
Write $b(a)=f(D_{ij}(a))$. Projection and folding give
$1\le b(a)\le a$. The upper bound uses a diagonal on all sites followed
by the maps sending every unused label to $1$. Also $b$ is
nondecreasing and $b(ac)=b(a)b(c)$ by reindexing. Put
$l=\lfloor n\log_2 a\rfloor$. Then $b(2)^l\le b(a)^n\le b(2)^{l+1}$.
Taking logarithms, dividing by $n$ and passing to the limit gives
$b(a)=a^{\beta_{ij}}$.

The pivot procedure of Lemma~\mbox{5.4~\cite{companion3}} works over any valuation
ring. At every step a largest entry exists among finitely many, and
all elimination ratios lie in $\mathcal O$. Invariance of $Q$ under
the row and column changes follows from integral monotonicity in both
directions. Discard zero rows and columns by coordinate projection
and reinsertion. In the $n$th power of the resulting diagonal, words
with letter counts $l_1,\ldots,l_a$ form a scalar diagonal of size
$M_l=n!/\prod_u l_u!$. Its value is
$M_l^{\beta_{ij}}\prod_u s_u^{l_u}$. Projection bounds the value of
the power below by the largest of these terms. The sum of all terms
bounds it above by folding the external sum, using integral maps
also at the unused sites. There are at most $(n+1)^a$ terms.

For $p_u=l_u/n$, the type estimate in Lemma~\mbox{6.1~\cite{companion3}} shows that
$n^{-1}\log M_l$ differs from $s(p)$ by at most $a\log(n+1)/n$.
Rounding probabilities to counts with denominator $n$ and using
continuity on the simplex gives
\[
 \log Q(M)=\max_p\bigl\{\textstyle\sum_u p_u\log s_u+
                                  \beta_{ij}s(p)\bigr\}.
\]
For $\beta_{ij}=0$ this is the largest logarithm. Otherwise the
entropy identity in Proposition~\mbox{7.1~\cite{companion3}} gives \eqref{eq:hwire}.
\end{proof}

\subsection{Intrinsic Cartan coordinates}
For a square invertible matrix $A$, write
$x(A)=(\log s_1,\ldots,\log s_m)$ in decreasing order, using the
same diagonalization. This convention orders the logarithms of
absolute values, so a large coordinate corresponds to a small
valuation. The sum of the first $r$ entries is the logarithm of the
maximum absolute value of an $r$-minor by Cauchy--Binet.
For the canonical realization of Theorem~\ref{th:canonical} this is
the negative of the minimum of $v_F$ on the corresponding minors
of the generic relative matrix. In particular the pair parameters
factor through the scalar valuation of Proposition~\ref{p:invval}.
These are the usual relative positions of two split norms, in
logarithmic coordinates. The interpretation of norms on fiber
functors in terms of buildings is developed by Ziegler
\cite{HNorm}. For invariant factors and matrix tropicalization see
Kaveh and Makhnatch \cite{HMatr}. Here the coordinates arise from
values of a state character.

\begin{prop}[Recovery of the pair data]\label{p:hc}
The vectors $x_{ij}=x(A_{ij})$ are independent of the realization
and vary continuously with $F$. If $x_{ij}=(x_1,\ldots,x_m)$ and
$\chi$ runs over the weights of the diagonal torus in $V\ne0$ with
multiplicities $m_\chi$, then
\begin{equation}\label{eq:hcartan}
 F(W_{ij}(V))=
 \begin{cases}
 \bigl(\sum_\chi m_\chi e^{\langle\chi,x_{ij}\rangle/\beta_{ij}}\bigr)^{\beta_{ij}},
                                                   &\beta_{ij}>0,\\
 \exp(\max_\chi\langle\chi,x_{ij}\rangle),&\beta_{ij}=0 .
 \end{cases}
\end{equation}
One has $x_{ji}=(-x_m,\ldots,-x_1)$. For $\mathrm{SL}_m$ the entries
sum to zero. For $k=2$ the full spectrum is homeomorphic to the
closed decreasing chamber, intersected with the zero-sum hyperplane
in the special linear case.
\end{prop}

\begin{proof}
Write $A_{ij}=U D V'$ with $D$ diagonal and $U,V'$ invertible over
$\mathcal O$. In the special linear case replace $U$ by
$U\operatorname{diag}((\det U)^{-1},1,\ldots,1)$ and multiply $V'$
on the left by the analogous correcting matrix. Compensate on $D$
by multiplying its first entry by $\det U\det V'$. This preserves the
absolute values and puts all three matrices in the special linear group.
For a rational representation, matrix entries are regular functions
on $G$, hence polynomials in the standard coordinates and, for the
general linear group, the inverse determinant. All coefficients in
$K$ have absolute value at most one. Thus both integral factors and
their inverses act by integral matrices in any fixed $K$-basis.
In a weight basis $D$ acts by the scalars $\chi(D)$. For
$\mathrm{SL}_m$ the choice of lift of a weight to $\Z^m$ has no effect
since $\sum_u x_u=0$. Now apply Lemma~\ref{l:hwire}. Inverting the
diagonal and reversing the order proves the reversal rule.

For $1\le r\le m$ put $V_{r,n}=\operatorname{Sym}^n(\bigwedge^r K^m)$.
The largest weight pairing in $V_{r,n}$ equals
$n\sum_{u=1}^r x_u$, attained by the $n$th power of the exterior
basis vector on the first $r$ indices. Every weight is a sum of $n$
weights of the exterior power. Consequently
\[
 0\le \frac{\log F(W_{ij}(V_{r,n}))}{n}-\sum_{u=1}^r x_u
 \le \frac1n\log\binom{n+\binom mr-1}{\binom mr-1}.
\]
The error tends uniformly to zero. Each displayed log value is
continuous because evaluations are positive by \eqref{eq:hcartan}.
Thus the partial sums and their successive differences are continuous
and intrinsic. Even the finitely many exterior powers at $n=1$
determine $x_{ij}$. For $\beta_{ij}=0$ they give the partial sums
after taking logarithms. For $\beta_{ij}>0$ raising their values
to $1/\beta_{ij}$ gives the elementary symmetric polynomials of
$e^{x_u/\beta_{ij}}$, determining their ordered list of roots.

For two sites the ordinary character is rank, by row and column
equivalence, and $\beta_{12}=1$. An invariant state is an equivariant
map from the dual of the second leg to the first leg. Splitting its
kernel and image by complete reducibility gives mutual restriction
with the coevaluation on its image, as in Proposition~\ref{p:slpair}.
This is the matrix case of Proposition~\ref{p:twoG}, here recovered
directly from the valued model. The representation-semiring
antecedent is discussed in
\cite{FritzSU}. Formula \eqref{eq:hcartan} therefore gives injectivity
and continuity of the inverse on the image. For any chamber vector $x$
use the fraction field of the group algebra $K[\R]$, with
$|t^a|=e^{-a}$ and the least-exponent valuation on nonzero finite sums.
This is multiplicative since the least term in a product is unique.
Take $g_1=\operatorname{diag}(t^{-x_1},\ldots,t^{-x_m})$, $g_2=1$.
In the special linear case the determinant is one. The converse
construction in Theorem~\ref{I} realizes the prescribed vector.
\end{proof}

\subsection{A joint description for any number of sites}
Pair coordinates obey simultaneous conditions because they come from
a single configuration. The next description uses only one algebraic
set for each $G,k$. It retains all mutual positions without choosing
a valuation or character in advance. Corollary~\ref{c:invpoly} already
implies polyhedrality by taking the minima on finitely many regions.
Here the complete list of minors permits a direct linear section
without an auxiliary projection.

Use a torus with a coordinate $z_{ij,I,J}$ for every ordered pair
$i\ne j$ and every two equally sized nonempty subsets $I,J$ of
$\{1,\ldots,m\}$. Define $X$ in this torus by the following equations.
Take the size-one coordinates as matrices $A_{ij}$, set $A_{ii}=1$,
impose $A_{ij}A_{jl}=A_{il}$ for all triples, and set $z_{ij,I,J}$
equal to the indicated minor of $A_{ij}$. Impose $\det A_{ij}=1$
for $\mathrm{SL}_m$. All the indicated minors must be nonzero since
the ambient space is a torus. Let $\operatorname{Trop}(X)$ use
coordinates $-\log|z|$ over the trivially valued base $K$. For an
array of decreasing vectors set
\[
 \Psi(x)_{ij,I,J}=-\sum_{u=1}^{|I|} x_{ij,u}.
\]

\begin{prop}[Joint image of the wire parameters]\label{p:htrop}
For every fixed ordinary character $f$, the achievable arrays $x$ are
exactly those with $\Psi(x)\in\operatorname{Trop}(X)$. In particular
their set is a closed finite union of rational polyhedral cones,
independent of $f$.
\end{prop}

\begin{proof}
We use the Bieri--Groves theorem \cite{HBG} in the form of
\cite[Definition 3.2, Theorem 3.3 and Remark 3.4]{HGub}.
The tropicalization is the image of the analytification and is a finite
union of rational polyhedral cones for this base. Equivalently its
points are valuation lists of points of $X$ over arbitrary
real-valued extensions. Indeed an evaluation in a valued extension
gives a multiplicative seminorm on the coordinate ring. Conversely
quotient that ring by the kernel of the seminorm and pass to its
fraction field with the induced absolute value. The torus coordinates
remain invertible. Thus if $\Psi(x)$ belongs to this image, take such
matrices over the resulting field and set $g_i=A_{ik}$, including
$g_k=1$. The product equations give $A_{ij}=g_i g_j^{-1}$. Each
maximum minor norm has the prescribed logarithm, so successive
differences recover $x$. Theorem~\ref{I} supplies a character over the
chosen $f$.

Conversely start with a realizing tuple. We can make every minor of
each size attain the maximum for that size by a common choice of
constant matrices $h_i\in G(K)$, replacing $g_i$ by $h_i g_i$.
We give the argument since requiring every minor to be nonzero could
otherwise lose configurations. Fix $i,j,r$ and divide the matrix
$\bigwedge^r A_{ij}$ by one of its entries of greatest absolute value.
The result is integral, with nonzero reduction $B$ over the residue
field, which contains $K$. After the replacements the reduced matrix
is $(\bigwedge^r h_i) B(\bigwedge^r h_j^{-1})$. For a prescribed
entry, nonvanishing is a nonempty open condition on $G^k$ over the
residue field. Signed permutation matrices of determinant one can move
a nonzero entry to that position since $i\ne j$. All finitely many
open conditions hold together on a nonempty open set by irreducibility
of $G^k$ over the residue field. Its $K$-points are dense there in
the sense that every such open set meets $G(K)^k$. Indeed any regular
function over the residue field vanishing on $G(K)^k$ can be expanded
in finitely many $K$-linearly independent coefficients. Each resulting
regular function over $K$ vanishes on $G(K)^k$ and is zero since $K$
is algebraically closed and the group is reduced. This proves the
density assertion. The lifted minors now have the required absolute
values, and the new relative matrices still satisfy all product
equations. Hence $\Psi(x)\in\operatorname{Trop}(X)$. Taking the inverse
image under the integral linear map $\Psi$ and imposing the chamber
inequalities preserves the asserted polyhedral form.
\end{proof}

\subsection{The three-site image}
For three sites the tropical condition has a familiar explicit
description. It is the invariant-factor form of Horn's inequalities.
For the history of the matrix problem and the role of Hall, Green,
Klein, Klyachko, Knutson and Tao see Fulton \cite[\S\S1--2]{HFulton}.
The building interpretation of generalized triangle inequalities is
developed by Kapovich, Leeb and Millson \cite{HKLM}. The application
here is to the image of the wire evaluations for each fixed $f$.

Recall Horn's recursive index sets \cite[(8)--(9)]{HFulton}.
For $1\le r<m$, take $r$-element subsets
$I=(i_1<\cdots<i_r)$, $J=(j_1<\cdots<j_r)$, $L=(l_1<\cdots<l_r)$
of $\{1,\ldots,m\}$. The triple belongs to $\mathcal T^m_r$ if
\[
 \sum_{a=1}^r(i_a+j_a-l_a)=r(r+1)/2
\]
and, for every $1\le p<r$ and $(A,B,C)\in\mathcal T^r_p$,
\[
 \sum_{a\in A}i_a+\sum_{b\in B}j_b-\sum_{c\in C}l_c\le p(p+1)/2.
\]
For $r=1$ there is only the first condition. Write $u(I)=\sum_{a\in I}u_a$
for a vector $u$, and $\tau(u)=\sum_a u_a$ for its signed sum.

\begin{cor}[Horn inequalities for the wire image]\label{c:hhorn}
With $k=3$, fix any ordinary character $f$. Three decreasing vectors
$x=x_{12}$, $y=x_{23}$, $z=x_{13}$ occur above $f$ exactly when
\begin{equation}\label{eq:hhorn}
 \tau(z)=\tau(x)+\tau(y),\qquad
 z(L)\le x(I)+y(J)\quad((I,J,L)\in\mathcal T^m_r,\ 1\le r<m).
\end{equation}
For $\mathrm{SL}_m$ each signed sum must also vanish.
\end{cor}

\begin{proof}
We first work in a discretely valued extension with uniformizer $\pi$
and $-\log|\pi|=h>0$. If $A=A_{12}$ and $B=A_{23}$ then $A_{13}=AB$.
The usual nonincreasing lists of valuations for the matrices
$A^{-1},B^{-1},(AB)^{-1}$ are precisely $x/h,y/h,z/h$.
The inversion here is important because our coordinates are logarithms
of absolute values. Choose integers $a,b$ large enough to make
$\pi^a A^{-1}$ and $\pi^b B^{-1}$ integral. Their valuation lists
are shifted by the constants $a,b$ and the product list by $a+b$.
Use the product in the order $B^{-1}A^{-1}$, interchanging the first
two index sets if necessary, which preserves the recursion. By
\cite[Theorem 7]{HFulton} the shifted lists satisfy all the Horn
inequalities. All shifts cancel because each index set has size $r$.
Multiplication by $h$ gives \eqref{eq:hhorn}.

For necessity over an arbitrary realizing field, apply
Proposition~\ref{p:htrop} followed by \cite[Proposition 3.8]{HGub}
to the algebraic closure of $K((t))$ with $-\log|t|=1$.
The valuation vector $\Psi((x_{ij})_{i\ne j})$ is a limit of coordinate
valuation vectors of points of $X$ over this algebraic closure. Each point
uses finitely many entries and lies in a finite extension of $K((t))$.
The induced valuation there is discrete. Indeed, representatives of
distinct value-group cosets modulo $\Z$ are linearly independent over
$K((t))$, since in a nonzero linear combination the term of least
valuation is unique. The number of cosets is therefore finite, so the
value group is contained in $\frac1N\Z$ for some positive integer $N$.
For each matrix the negative minimum of the valuations of its
$r$-minors is the sum of the first $r$ log sizes. This operation and
successive differences are continuous. Thus the tuples of log sizes
of the approximating points converge to the required tuple. The
discrete inequalities persist in the limit.

For sufficiency first take rational coordinates. Choose a positive
integer $D$ clearing all denominators. Over $K[[t]]$ use
\cite[Theorem 7]{HFulton} with the lists $Dy+b\mathbf1$, $Dx+a\mathbf1$
and $Dz+(a+b)\mathbf1$, with $\mathbf1$ here the all-ones vector.
Choose the integers $a,b$ large enough that all three lists are
nonnegative. The trace condition and every inequality are preserved
by this rescaling and translation.
We obtain integral matrices $P,R$ with those first two lists and product
$PR$ having the third. Set $B^{-1}=t^{-b}P$, $A^{-1}=t^{-a}R$
and use $-\log|t|=1/D$. Then $A,B,AB$ have the desired log sizes.
In the special linear case the determinants of $A,B$ are units.
Multiplying $A$ on the left and $B$ on the right by diagonal unit
matrices of respective determinants $(\det A)^{-1}$ and $(\det B)^{-1}$
makes both determinants one. The new product differs from $AB$ only
by integral invertible factors on its two sides. Hence all three lists
are unchanged. Now take $g_1=AB$, $g_2=B$, $g_3=1$ and apply
Theorem~\ref{I}.

Finally the chamber, trace and Horn conditions are finite rational
linear constraints. At any real solution keep all tight constraints
as equalities. Their solution space has a rational basis by
elimination, so one can approximate the given point by rational
points in this space while preserving all strict inequalities.
The image for fixed $f$ is closed by Proposition~\ref{p:htrop}.
This proves sufficiency over the reals.
\end{proof}

For $m=2$ and determinant one, writing each vector as $(d,-d)$
reduces \eqref{eq:hhorn} to the three ordinary triangle inequalities.
Thus the pair coordinates recover the distances used in
Theorem~\ref{H}. The assertion about the full three-site spectrum
in that theorem also uses the multiplicity analysis on trivalent
invariants.

\section{Integral characters at and near a cut}\label{s:cutrigidity}
A valuation determines the sizes of all minors of a matrix of
regular functions. We show how to use these numbers for higher-order
arrays when the ordinary character assigns value one to the wires
within each side of a cut. More generally they bound the variation
of a character over a fixed scalar valuation. We then give a separate
criterion for recovering the value on one array by interpolation.

\subsection{Grouping sites along wires of value one}
Let $k\ge2$, let $E/K$ be a valued extension as in
Section~\ref{s:extval}, and fix $f\in\Delta_k(\V)$. Write
$\mathcal E_k(f,E)$ for the space of all integral characters on
$E$-arrays extending $f$ and the prescribed absolute value, with
pointwise convergence. Proposition~\ref{p:treeextension} gives
nonemptiness. Use $D_{ij}(a)$ and $\beta_{ij}$ as in
Lemma~\ref{l:hwire}, with $\beta_{ii}=0$. These numbers come from
the ordinary character. They are distinct in meaning from the rates
$d_{ij}$ on representation wires in Theorem~\ref{K}. For ordinary
characters we use the wire transport of OpenAI \cite[\S2.2]{Euclid}
and the grouping argument of Zhou \cite[Lemmas~3.5--3.6]{ZhouCut}.
At a valued place the transport maps of \cite[\S1.2]{Sim} have
integral entries. We spell out their effect on the whole space of
extensions.

\begin{prop}[Grouping integral extensions]\label{p:cutgroup}
The numbers $\beta_{ij}$ form a pseudometric. Let $\pi$ be a
partition of the sites such that $\beta_{ij}=0$ inside every block.
There are at least two blocks. Write $l=|\pi|$ and let $G_\pi$
group all legs of each block into one leg. There is a unique
$f_\pi\in\Delta_l(\V)$ with $f=f_\pi\circ G_\pi$. The map
\[
 \mathcal E_l(f_\pi,E)\longrightarrow\mathcal E_k(f,E),
 \qquad Q'\longmapsto Q'\circ G_\pi
\]
is a homeomorphism. It restricts to a homeomorphism on the characters
invariant under any given group of absolute-value-preserving
$K$-automorphisms of $E$.
\end{prop}
\begin{proof}
By Lemma~\ref{l:hwire}, $f(D_{ij}(a))=a^{\beta_{ij}}$ for $i\ne j$
and $0\le\beta_{ij}\le1$.
A wire of size two from $i$ to $j$ is obtained from those from $i$
to $s$ and from $s$ to $j$ by the map
$e_p\otimes e_q\mapsto\delta_{pq}$ at $s$ for distinct $i,j,s$.
Thus $\beta_{ij}\le\beta_{is}+\beta_{sj}$, and symmetry and the
other triangle inequalities follow from the definitions.
In particular zero distance defines an equivalence relation.

A leg of dimension $a$ at $i$ can be moved to $j$ by tensoring
with $D_{ij}(a)$, using the same pairing at $i$ and leaving the
new leg at $j$. Existing factors at either site are carried by
identities, with local permutations as necessary. All entries of
the maps are zero or one. The reverse move has the same cost.
Thus for $Q\in\mathcal E_k(f,E)$ and the two placements $T,T'$
one has
\[
 Q(T')\le a^{\beta_{ij}}Q(T),\qquad
 Q(T)\le a^{\beta_{ij}}Q(T').
\]
This applies to $f$ on constant arrays as well. Inside a block the
values agree. If all sites were in one block, the full binary
diagonal could be moved to one site. That nonzero constant vector
has value one by mutual restriction with the unit, whereas the full
diagonal has value two. Hence $l\ge2$.

Choose a representative site in each block and write $J_\pi$ for
insertion of the grouped legs there with unit lines elsewhere. Moving
one leg at a time proves $Q=Q\circ J_\pi\circ G_\pi$ and the analogous
identity for $f$. Grouping respects products and integral maps,
since a tensor product of integral matrices is integral. For a
full sum $T\oplus U$, the grouped local space also contains terms
using both summands at different sites of the same block. Every
coordinate involving such a term is zero. Integral projection and
reinsertion give mutual restriction between $G_\pi(T\oplus U)$
and $G_\pi(T)\oplus G_\pi(U)$.

Now $Q'=Q\circ J_\pi$ preserves products, zero, one, scalar values
and integral restrictions. For additivity apply the preceding
grouping identity to $J_\pi(X)\oplus J_\pi(Y)$ and use
$Q=Q\circ J_\pi\circ G_\pi$. This gives
\[
 Q'(X\oplus Y)=Q(J_\pi(X)\oplus J_\pi(Y))=Q'(X)+Q'(Y).
\]
The same argument defines $f_\pi=f\circ J_\pi$ on constants.
Conversely composition with $G_\pi$ preserves all required operations
by the grouping identity, and $G_\pi J_\pi$ is the identity up to
permutations. This proves uniqueness and both inverse identities.
Both maps are continuous since each output coordinate is evaluation
at a fixed input array. They commute with automorphisms applied to
the coefficients, which proves the last assertion.
\end{proof}

\subsection{A bound from the minors of a flattening}
Take a cut $I|J$ with nonempty sides. For a nonzero array $T$ over
$E$ let $M$ be its flattening across this cut and $r=\rk M$. Put
\[
 m_0=1,\qquad m_a=\max_{|B|=|C|=a}|\det M_{B,C}|,\qquad
 s_a=m_a/m_{a-1}\quad(1\le a\le r).
\]
These are positive. By integral elimination and the minor formula
in the proof of Lemma~\mbox{5.4~\cite{companion3}}, the $s_a$ are the ordered
absolute values of the nonzero diagonal factors. The proof uses
only the existence of a largest absolute value among finitely many
entries, so it applies to arbitrary real value groups here. For
$0\le\beta\le1$ set
\[
 N_\beta(M)=
 \begin{cases}
 (\sum_{a=1}^r s_a^{1/\beta})^\beta,&\beta>0,\\
 s_1,&\beta=0.
 \end{cases}
\]
Write $r_u$ for the rank of the flattening of $T$ separating
site $u$ from the other sites. For $i\in I$, $j\in J$ define
\[
 B_{I,J;i,j}(T)=
 \sum_{u\in I}\beta_{ui}\log r_u+\sum_{u\in J}\beta_{uj}\log r_u .
\]

\begin{thm}[Cut estimate and rigidity]\label{t:cutrigidity}
For every $Q\in\mathcal E_k(f,E)$ one has
\begin{equation}\label{eq:cutrigidity}
 \big|\log Q(T)-\log N_{\beta_{ij}}(M)\big|
             \le B_{I,J;i,j}(T).
\end{equation}
Thus the diameter of $\{\log Q(T):Q\in\mathcal E_k(f,E)\}$
is at most twice the minimum of $B_{I,J;i,j}(T)$ over all cuts
and representatives. If zero distance for $\beta$ gives at most
two classes, these are precisely two classes $I,J$, and
\begin{equation}\label{eq:cutonly}
 f(X)=\rk\operatorname{Flat}_{I|J}(X)\quad(X\text{ constant}),
 \qquad Q(T)=\sum_{a=1}^r m_a/m_{a-1}.
\end{equation}
Conversely the ordinary rank character of a cut has exactly its
two sides as zero-distance classes.
\end{thm}
\begin{proof}
First compress the leg at $u$ to dimension $r_u$ by integral row
operations and deletion of zero rows. Indeed apply elimination to
its one-leg flattening. If $L M_u R$ has zero rows below $r_u$,
then so has $L M_u$ since $R$ is invertible. Thus the row operations
alone suffice, with no joint action on the other sites. The
compression is reversible on this array by zero padding and the
inverse row operations. It preserves $Q$ and every flattening rank.
It also preserves every $m_a$ for the chosen cut. Each map induces
integral matrices on its two sides, so Cauchy--Binet bounds the
maximum minor norm in each direction. Repeating this for each leg
therefore gives dimensions $r_u$ simultaneously and leaves the
quantities in \eqref{eq:cutrigidity} unchanged.

Move the compressed legs on each side to its representative,
keeping the other factors at each step. The two transport inequalities
in Proposition~\ref{p:cutgroup} bound the absolute change in logarithm
by $B_{I,J;i,j}(T)$. The result is the compressed flattening on
$i,j$ with trivial lines elsewhere. Its value is $N_{\beta_{ij}}(M)$
by Lemma~\ref{l:hwire}. This proves \eqref{eq:cutrigidity}.
Two extensions have the same center in that estimate, proving the
diameter bound.

If there are at most two classes, Proposition~\ref{p:cutgroup} gives
exactly two and reduces $f$ to an ordinary two-site character. Every
constant matrix of rank $a$ is mutually restrictive with the identity
of size $a$ by row and column operations, and that identity is the
full sum of $a$ units on two sites. Thus $f$ is cut rank and
$\beta_{ij}=1$ across the cut. The right side of
\eqref{eq:cutrigidity} is zero, giving \eqref{eq:cutonly}. In the
reverse direction the cut flattening of a binary wire has rank one
inside a side and rank two across the cut. This proves the converse.
\end{proof}

The estimate controls the approach to the cut as well. For
$0<\beta\le1$ the power mean inequality gives
$N_\beta(M)\le N_1(M)\le r^{1-\beta}N_\beta(M)$, and the same
inequalities at zero follow by bounding each summand by $s_1$.
Consequently
\[
 \big|\log Q(T)-\log N_1(M)\big|
 \le B_{I,J;i,j}(T)+(1-\beta_{ij})\log r .
\]
As $f$ tends pointwise to the cut character, the right side tends
to zero uniformly over nonzero arrays of bounded local dimensions,
even if the valued extension varies. Indeed all ranks are bounded
by the product of those dimensions and the finitely many wire
values converge.

\begin{cor}[The scalar fiber over cut rank]\label{c:cutfiber}
In the setting of Proposition~\ref{p:invval}, its restriction over
a fixed ordinary cut character is a homeomorphism onto
$\{f\}\times\mathcal V_P(L)$. For every nonzero state $T$ the
character above $(f,v)$ evaluates \eqref{eq:cutonly} on $\widehat T$
with the absolute value $e^{-v}$.
\end{cor}
\begin{proof}
Theorem~\ref{th:canonical} identifies the fiber with the invariant
extensions on $L$. Proposition~\ref{p:invval} gives existence and
Theorem~\ref{t:cutrigidity} gives uniqueness even among unrestricted
extensions for this valued field. The indicated restriction of the
closed continuous surjection is a closed bijection because $\{f\}$
is closed. The evaluation formula follows from the generic frame
description. The zero state has value zero.
\end{proof}

\subsection{The variation of a cut under free gradings}
For a split torus $G$ the character group $\Gamma$ is free of finite
rank. Return to the hypotheses of Section~\ref{s:invval} with this
$G$. A monomial of $P/H$ is indexed by a balanced tuple
$a\in\ker(\Gamma^k\to\Gamma)$. Write it as $\chi^a$. The function
$\ell(a)=-v(\chi^a)$ is additive. Every invariant valuation is
determined by these numbers. In fact
\begin{equation}\label{eq:cutmonomial}
 \left|\sum_a c_a\chi^a\right|
    =\max_{a:c_a\ne0} e^{\ell(a)}
\end{equation}
for a nonzero Laurent polynomial with distinct exponents. The
ultrametric inequality gives the upper bound. The characters are
linearly independent on $P(K)$, because a nonzero Laurent polynomial
over the infinite field cannot vanish on the whole torus. Hence
finitely many translates recover each term by constant linear
combinations. Invariance and the ultrametric inequality give the
reverse bound. Conversely every $\ell$ gives an absolute value by
this formula. To verify multiplicativity, fix a translation-invariant
lexicographic order on the lattice. The least maximizing exponent
in each factor gives a unique maximizing pair at the sum of those
exponents, so its contribution survives. The absolute value extends
to the fraction field and is invariant because translations multiply
monomials by constants of absolute value one.

Fix a nonzero state in homogeneous bases and write $X$ for its constant
cut matrix. Extend $\ell$ to the full tuple group by sending a tuple
to its balanced part obtained by subtracting its total in the last
component. Write $\alpha_p,\gamma_q$ for the resulting values on
the degree tuples of a row $p$ and a column $q$, respectively, with
the other sites set to zero. For $a=1,\ldots,\rk X$ put
\[
 H_a(\ell)=
 \max_{\substack{|B|=|C|=a\\\det X_{B,C}\ne0}}
 \left(\sum_{p\in B}\alpha_p+\sum_{q\in C}\gamma_q\right),
 \qquad H_0(\ell)=0 .
\]
Indeed the generic frames multiply rows and columns of $X$ by
monomials using the section with last component one. Each minor
is multiplied by their product. It follows from
Corollary~\ref{c:cutfiber} that the value is
\begin{equation}\label{eq:cutweights}
             \sum_{a=1}^{\rk X}\exp(H_a(\ell)-H_{a-1}(\ell)).
\end{equation}
Each $H_a$ is a maximum of finitely many integral linear forms.
Consequently the logarithms of the individual diagonal factors
are linear on the cones of a finite rational polyhedral subdivision.
The formula includes ties, since all maximizing choices give the
same number. On the line states $E_a$ of Theorem~\mbox{A~\cite{companion1}} the value
is $e^{\ell(a)}$, so these observations detect every change of
$\ell$. By uniqueness in Theorem~\mbox{A~\cite{companion1}}, \eqref{eq:cutweights}
and the rank-profile formula of Theorem~\mbox{C~\cite{companion1}} evaluate the same
character.

\subsection{An exact four-site evaluation}
The cut formula separates two different kinds of data in the
$\mathrm{SL}_2$ example of Proposition~\ref{p:cross}. With one
ordinary character fixed, the representation wire rates are
independent of the parameters. A single four-site state detects
each parameter without taking a limit.

\begin{prop}[Polynomial powers on the first cut]\label{p:cutcross}
Use the frames and notation of Proposition~\ref{p:cross}, with
$f$ the rank at the cut $\{1\}\mid\{2,\ldots,k\}$. For $4\le j\le k$
and every integer $n\ge1$,
\begin{equation}\label{eq:cutcross}
 F_\delta(C_j^n)=\sum_{a=0}^n
        \exp\big((n-a)(4-\delta_j)+a\delta_j\big).
\end{equation}
Here $C_j^n$ is the polynomial power. In particular
$F_\delta(C_j)=e^{4-\delta_j}+e^{\delta_j}$ determines $\delta_j$.
\end{prop}
\begin{proof}
Set $s=t^{\delta_j}$ and $a_0=a_j$ in the notation of the frames.
Write the transformed $C_j$ as $X_1 U+Y_1 V$ in the other three
pairs of variables. Let $M$ be the two-row matrix of the coefficients
of $U,V$. The columns with $X_3 X_j$ and respectively $X_2,Y_2$
form the submatrix
\[
 M_0=
 \begin{pmatrix}
 t^{-4}s&t^{-2}(1-a_0)(a_0+s)\\
 t^{-2}(a_0-1)&a_0(a_0+s)-1
 \end{pmatrix}.
\]
Indeed the row choices for sites $1,2$ are $(1,0),(0,1)$ and
$(0,1),(-1,0)$, respectively, before scaling. Substituting them
in $[12][3j]-(1-a_0)[13][2j]$, with $(1,1),(1,a_0+s)$ at
$3,j$, gives the displayed matrix. In particular the lower right
entry before scaling is $(a_0+s-1)-(1-a_0)(a_0+s)$.

An entry using $h$ lower rows has absolute value at most $e^{4-2h}$.
The upper left entry of $M_0$ has magnitude $e^{4-\delta_j}>e^2$
and hence is maximal in $M$. Both off-diagonal entries of $M_0$
have magnitude $e^2$ since $a_0\ne0,1$ and $|s|<1$.
Their product strictly dominates the diagonal product, so
$|\det M_0|=e^4$. Each product contributing to any two-row minor
uses a lower row at site $1$ and at least one more lower row
because its two columns differ. Thus it has magnitude at most
$e^4$. Both $M$ and $M_0$ consequently have the same two absolute
diagonal factors $s_1=e^{4-\delta_j}$ and $s_2=e^{\delta_j}$.

For the power, first regard $M^{\mathsf t}$ as the map from a
two-dimensional space to the trilinear forms sending a basis to
$U,V$. In monomial bases, the transpose of the cut matrix of the
transformed $C_j^n$ factors as
\[
 \operatorname{mult}\circ\operatorname{Sym}^n(M^{\mathsf t})
   \circ\operatorname{diag}\big(\tbinom n0,\ldots,\tbinom nn\big).
\]
More precisely its column indexed by $X_1^{n-a}Y_1^a$ is the
coefficient vector of $\binom na U^{n-a}V^a$. The binomial
coefficients are units since $K$ has characteristic zero and is
trivially valued. The multiplication map $\operatorname{mult}$ from the symmetric power of the
trilinear forms into the forms of multidegree $(n,n,n)$ is integral
in the indicated monomial bases. Integral changes of basis with
integral inverses remain so on symmetric powers, since their entries
there are polynomials with integer coefficients and the inverse
change induces the inverse map. Diagonalizing $M^{\mathsf t}$
before taking its symmetric power therefore gives absolute diagonal
factors $s_1^{n-a}s_2^a$ for $0\le a\le n$. By monotonicity on the
two grouped sites, the sum of these numbers bounds the value from
above.

Conversely project onto the coefficients of $X_3^nX_j^n$ with
arbitrary degree-$n$ monomials at site $2$. Only terms using
$X_3X_j$ in every factor survive. The projected transpose is
$\operatorname{Sym}^n(M_0^{\mathsf t})$ multiplied on the right
by the same diagonal of binomial units. Its absolute diagonal
factors are the same list. This integral projection gives the
reverse inequality by \eqref{eq:cutonly}. Finally the derivative
of $e^{4-x}+e^x$ is strictly negative for $0<x<2$, proving the
last assertion.
\end{proof}

\subsection{Recovering an individual array by translations}
There is a second way to force two lifts of $(f,v)$ to agree on an
array. It uses the action on the coefficients of its powers. The
condition below is local to the given array, even when other
coefficient spaces contain repeated simple representations. Its
finite-power error is independent of the valuation. The interpolation
is related to the coefficient calculation of OpenAI
\cite[Proposition~2.5]{Sim} and to Lemma~\ref{l:orbitavg}.

Use $P,A,L$ as in Section~\ref{s:invval}. For a nonzero array $U$
over $A$ choose a finite-dimensional $P(K)$-stable subspace $W$ of
$A$ containing its entries. Such a space exists since pulling each
entry back under the action $P\times X\to X$ expresses it as a
finite sum of products of a function on $P$ and a function on $X$.
Thus each translate orbit spans a finite-dimensional space.
Let $W_n$ be the span of products of $n$ members of $W$ and $B_n$
the span of the entries of $U^{\bp n}$. Then
\[
 B_n\subseteq W_n,\qquad D_n=\dim W_n\le(n+1)^{\dim W}.
\]
The bound counts products of basis elements by multiplicity. We use
$\tau_h$ for the translation operators on $A$, $h\in P(K)$.

\begin{prop}[Local coefficient projections]\label{p:cutinterp}
Suppose that for an unbounded set of positive integers $n$ there
is a basis $e_{n,1},\ldots,e_{n,b_n}$ of $B_n$ such that each
coordinate projection onto $K e_{n,j}$ along the other basis vectors
belongs to the $K$-span of $\tau_h|_{B_n}:B_n\to W_n$. Write
\[
 U^{\bp n}=\sum_{j=1}^{b_n}e_{n,j}C_{n,j},\qquad
 M_n=\max_j e^{-v(e_{n,j})} f(C_{n,j}),
\]
where the $C_{n,j}$ are constant arrays. Every invariant lift $R$
of $(f,v)$ on $L$ satisfies
\begin{equation}\label{eq:cutinterp}
 (b_nD_n)^{-1}M_n\le R(U)^n\le b_n M_n .
\end{equation}
In particular $R(U)=\lim M_n^{1/n}$ along the indicated indices.
The same conclusion for $U/a$, $0\ne a\in A$, is obtained by
multiplying the limit by $e^{v(a)}$.
\end{prop}
\begin{proof}
The upper bound follows by the scalar law and ordinary subadditivity.
The space $\operatorname{Hom}_K(B_n,W_n)$ has dimension $b_nD_n$.
Choosing a basis of the span from among the restricted translations,
we can express each of the indicated projections as a combination
of at most $b_nD_n$ of them. Apply the combination entrywise to
$U^{\bp n}$. Its output is $e_{n,j}C_{n,j}$. All nonzero scalar
coefficients of the combination have absolute value one, and
$R(\tau_h U^{\bp n})=R(U)^n$ by invariance and multiplicativity.
Subadditivity gives $e^{-v(e_{n,j})}f(C_{n,j})\le b_nD_n R(U)^n$.
This proves \eqref{eq:cutinterp}. The error in logarithms after
division by $n$ is at most $2(\dim W)\log(n+1)/n$ since
$b_n\le D_n$. This proves the limit and clearing the scalar
denominator gives the assertion on fractions.
\end{proof}

For example, the condition holds if the $P(K)$-module generated by
$B_n$ in $W_n$ is a direct sum of pairwise nonisomorphic simple modules
and $B_n$ itself is stable. Indeed the finite-dimensional density
theorem \cite[Theorem~3.2.2(ii)]{DensityCut} applied to the image of
$K[P(K)]$ on $B_n$ supplies the full product of the endomorphism
algebras of the summands. A basis respecting the direct sum has all
its coordinate projections in this product. More generally the same
argument applies when $B_n$ is a direct sum of subspaces of distinct
simple summands in such a module. Extend a basis of each subspace to
one of the corresponding simple and restrict its coordinate projections
back to $B_n$. In particular a multiplicity-free coordinate ring for
reductive $P$ gives \eqref{eq:cutinterp} on all arrays by using the
larger stable space $W_n$ itself in the expansion and allowing zero
coefficient arrays. In this last application the proof uses
$D_n^2$ in place of $b_nD_n$ and $D_n$ in place of $b_n$.

One can also apply the projection argument directly to Laurent
monomials. Suppose $u_1,\ldots,u_s\in L^\times$ are algebraically
independent and some subgroup of $P(K)$ acts on them by
$u_i\mapsto c_i u_i$ with tuples $(c_i)$ Zariski dense in
$(K^\times)^s$. For a polynomial array $Y$ in these variables of
degree at most $D$, the exponents of $Y^{\bp n}$ number at most
$M=\binom{nD+s}{s}$. Evaluation of these distinct monomials on the
dense set spans the full dual of their span. Indeed a linear relation
would give a polynomial vanishing on the torus. Consequently every
monomial term of $Y^{\bp n}$ is recovered by at most $M$ translates
with constant coefficients. The two bounds in the proof now give,
for $Y\ne0$,
\[
 \left|\log R(Y)-\frac1n\log\max_e
       \left(e^{-\sum_i e_i v(u_i)} f([u^e]Y^{\bp n})\right)\right|
 \le\frac{\log M}{n}.
\]
The same proof works over the indicated subfield even if some $u_i$
have poles on $X$. It forces the coefficient formula for every
invariant lift there. The argument uses the dense scaling action
to extract the coefficients. Prescribing only the absolute values
of the variables does not supply that step.

\section{Reduction to the field of Borel invariants}\label{s:boreltest}
To understand the fibers in Proposition~\ref{p:invval}, we locate
the part of an array that the group action cannot separate. In a
finite space of coefficient functions the selection of a highest
weight line acts simultaneously on all copies of a simple
representation. The coefficients left together by this selection
become invariant functions after division by one eigenfunction.
They live over a smaller field.

We retain the hypotheses of Section~\ref{s:invval} and assume in
this section that $G$ is reductive. Thus $P=G^k$,
$X=P/\operatorname{diag}G$, $A=K[X]$ and $L=K(X)$. Let $B$ be a
Borel subgroup of $P$ acting on functions by inverse substitution.
Put $E=L^B$ and
\[
 L_\lambda^{(B)}=\{a\in L:b\cdot a=\lambda(b)a\ (b\in B(K))\},
 \qquad \Lambda_X=\{\lambda\in X^*(B):L_\lambda^{(B)}\ne0\}.
\]
Multiplication and inversion make $\Lambda_X$ a subgroup of a
lattice, hence free of finite rank. Choose eigenfunctions on a
lattice basis and use products and inverses to obtain $e_\lambda$
with $e_0=1$ and $e_{\lambda+\mu}=e_\lambda e_\mu$. Two nonzero
eigenfunctions of the same weight have invariant ratio, so
$L_\lambda^{(B)}=e_\lambda E$.

The transcendence degree of $E/K$ is the complexity of the space
by Rosenlicht's theorem \cite{RosenlichtCat}, as recalled in
Timashev \cite{TimMult}. See also Timashev \cite{Timashev} for
the geometry of complexity one. Here values on arrays over $E$
supplement the classical scalar data, in arbitrary complexity.

\subsection{Measuring a finite list of highest weight arrays}
Take any integral character $q$ on $k$-site arrays over $E$, with
absolute value trivial on $K^\times$, and any
$\ell\in\ch_{\Z}(\Lambda_X,\R)$. Neither is assumed to come from
a character over $L$. For a regular array $H$ of eigenfunctions
of the same weight $\lambda$ set
\begin{equation}\label{eq:highestprice}
 b_{\ell,q}(H)=e^{\ell(\lambda)}q(H/e_\lambda).
\end{equation}
The zero array has price zero in every weight. Replacing
$e_\lambda$ by $c_\lambda e_\lambda$ with $c_\lambda\in E^\times$
multiplicative in $\lambda$ leaves this formula unchanged if one
adds $\log q(c_\lambda)$ to $\ell(\lambda)$.

Take a nonzero finite-dimensional $P$-submodule $W\subset A$.
Use complete reducibility and highest weight theory
\cite[\S22]{MilneAG} to write $W=\bigoplus_\lambda V_\lambda
\otimes M_\lambda$ for distinct simple types with trivial multiplicity
spaces. In each simple module the $B$-eigenvectors form a line
whose weight determines the type. Choose a basis $v_{\lambda,i}$
of $V_\lambda$ beginning with a highest vector. For an array $U$
over $W$ apply the matrix unit sending $v_{\lambda,i}$ to
$v_{\lambda,1}$ and all other basis vectors to zero, retaining the
multiplicity coordinates. Denote the resulting array by
$H_{\lambda,i}(U)$. Define
\[
 Z_W(U)=\sum_{\lambda,i}b_{\ell,q}(H_{\lambda,i}(U)).
\]
The choices are fixed when applying constant local maps and external
sums. These operations commute with extraction, so $Z_W$ is monotone
for such maps and additive on external sums. There are at most
$d=\dim W$ terms and $Z_W(U)>0$ for $U\ne0$ by projection to
a nonzero entry.

\begin{lem}[Extraction and its cost]\label{l:highest}
For an invariant integral character $R$ on $L$, put $q=R|_E$ and
$\ell(\lambda)=\log R(e_\lambda)$. Then
\begin{equation}\label{eq:highestbounds}
 d^{-2}R(U)\le Z_W(U)\le d^3 R(U).
\end{equation}
On a scalar $a\in W$ one has the exact formula
$R(a)=\max_{\lambda,i} b_{\ell,q}(H_{\lambda,i}(a))$.
\end{lem}
\begin{proof}
We recall the density argument \cite[Theorem~3.2.2]{DensityCut}.
In $\bigoplus_\lambda V_\lambda^{\oplus\dim V_\lambda}$ take the
vector listing the chosen bases in order. The span of its $P(K)$-orbit
is a submodule by density. If it were proper, some nonzero projection
to a simple quotient would kill that span. By Schur's lemma the
projection on the listed vector would then give a nontrivial linear
relation among the basis vectors of a single type. Thus the orbit
spans, and at most $\sum_\lambda(\dim V_\lambda)^2\le d^2$ orbit
vectors form a basis. Any prescribed simultaneous images of the
listed vectors consequently come from a linear combination of
these group elements. This realizes both the extracting and reverse
matrix units, acting identically on multiplicities.

Translation invariance and subadditivity give
$R(H_{\lambda,i}(U))\le d^2R(U)$. Scalar multiplicativity identifies
the left side with \eqref{eq:highestprice}. Summation gives the
upper bound. Applying the reverse units and summing recovers $U$,
so $R(U)\le d^2 Z_W(U)$. On scalars the ultrametric inequality
replaces both sums over group elements and the final sum over types
and indices by maxima. The two bounds give equality.
\end{proof}

\subsection{Which smaller-field data occur?}
We give a converse test involving only $q,\ell$, multiplication of
regular functions and linear algebra in finite representations.
For nonzero finite-dimensional $P$-submodules $W,W'\subset A$ the
span $WW'$ of their products is a nonzero submodule since $A$ is
a domain. Put $D=(\dim W)(\dim W')$. Call $(\ell,q)$ admissible
if for every such pair and arrays $U,V$ over $W,W'$ respectively,
\begin{equation}\label{eq:admissible}
 D^{-6}Z_W(U)Z_{W'}(V)\le Z_{WW'}(U\bp V)
             \le D^6 Z_W(U)Z_{W'}(V)
\end{equation}
for all choices in the three spaces, independently even when some
spaces coincide. Each test is finite. We do not bound the sizes of
the tests required.

\begin{thm}[Classification by Borel-invariant coefficients]\label{th:boreltest}
In the pointwise topologies $D_k(G)$ is homeomorphic to the
admissible pairs via
\[
 F\longmapsto(\ell,q),\qquad
 \ell(\lambda)=-v_F(e_\lambda),\qquad q=R_F|_E .
\]
For an array $U$ over $W$ the inverse first computes
\begin{equation}\label{eq:highestlimit}
 R(U)=\lim_{n\to\infty} Z_{W^n}(U^{\bp n})^{1/n}.
\end{equation}
It extends to fractions by a common denominator and gives
$F(T)=R(\widehat T)$. Above a fixed $(f,v)$ one fixes
$\ell(\lambda)=-v(e_\lambda)$, $q|_K=f$ on constant arrays and
$q(a)=e^{-v(a)}$ for $a\in E^\times$. The remaining choices are
exactly the $q$ satisfying \eqref{eq:admissible} with this $\ell$.
\end{thm}

\begin{proof}
If $R=R_F$, Lemma~\ref{l:highest} and $\dim WW'\le D$ prove
\eqref{eq:admissible}. The upper factor is at most $D^3D^2$,
and the lower at least $D^{-2}D^{-3}$. Products of $n$ basis
vectors span $W^n$, so $d_n=\dim W^n\le(n+1)^d$. Applying
\eqref{eq:highestbounds} to $U^{\bp n}$ gives
\eqref{eq:highestlimit}. Every finite list of regular functions
lies in some $W$ by local finiteness of translations. This proves
injectivity by Theorem~\ref{th:canonical}.

Conversely fix an admissible pair. For $U\ne0$ write
$a_n=\log Z_{W^n}(U^{\bp n})$. By the product test and constant
permutations of tensor factors,
\[
 |a_{m+n}-a_m-a_n|\le 6\log(d_md_n)
            \le 6d(\log(m+1)+\log(n+1)).
\]
At fixed $n$ the sequence $2^{-j}a_{2^jn}$ is Cauchy. The absolute difference between consecutive terms is bounded by
\[
 12d\,2^{-j-1}\log(2^jn+1).
\]
These bounds sum to at most $12d(\log(n+1)+\log2)$ by
$\sum_{j\ge0}j2^{-j-1}=1$. Denote the limit by $b_n$. Applying
the product estimate at $2^jm,2^jn$ and dividing by $2^j$ yields
$b_{m+n}=b_m+b_n$, so $b_n=n b_1$. Consequently
\begin{equation}\label{eq:highesterror}
 |a_n-nb_1|\le 12d\bigl(\log(n+1)+\log2\bigr).
\end{equation}
The full sequence in \eqref{eq:highestlimit} converges to $e^{b_1}$.
Set the value at zero equal to zero.

Two choices in $W^n$ can be compared by multiplying by the scalar
unit over $K\cdot1$, where $Z(1)=1$. The ratio is bounded by
$d_n^6$ in both directions. For $W\subset W_1$ extend decompositions
of $W^n$ to those of $W_1^n$ using invariant complements and the
same simple bases in repeated types. The extra multiplicity coordinates
are zero, so the two sums agree on $U^{\bp n}$ with these choices.
The basis bound gives equal limits for arbitrary choices. Passing to
$W+W'$ compares any two ambient spaces.

Apply the product test to $W^n,(W')^n$. The product space is
$(WW')^n$ and the logarithmic error is $O(\log(n+1))$ with
constants depending only on $W,W'$. Taking roots proves
multiplicativity, with zero inputs handled separately. The unit
has value one in $K\cdot1$. Monotonicity under constant maps holds
before passage to roots. To prove additivity put both arrays in
a single $W$. Choose the same decomposition of $W^n$ for each
word in the expansion of $(U\oplus V)^{\bp n}$. The extracted sum
is additive on external blocks. After constant permutations a word
with $j$ copies of $U$ contributes
$Z_{W^n}(U^{\bp j}\bp V^{\bp(n-j)})$. By the product test and
\eqref{eq:highesterror} this lies between
\[
 [2(n+1)]^{-36d} R(U)^j R(V)^{n-j}
 \quad\text{and}\quad
 [2(n+1)]^{36d} R(U)^j R(V)^{n-j}.
\]
Indeed $6\log(d_jd_{n-j})\le12d\log(n+1)$ and the two errors
in \eqref{eq:highesterror} add at most $24d\log(2(n+1))$.
Endpoints use the zeroth power one. A word with a zero factor
contributes zero. Summing with binomial multiplicities and taking
roots proves additivity. Folding gives ordinary subadditivity.

For $h\in P(K)$ the constant action matrix on each simple type
mixes its list of highest arrays by scalar linear combinations over
$K$. Thus $Z_{W^n}(h\cdot U^{\bp n})\le d_nZ_{W^n}(U^{\bp n})$.
Using $h^{-1}$ and taking roots proves translation invariance.
On $K$-arrays the construction in $K\cdot1$ gives exactly $q|_K$.
On all nonzero regular scalars it gives a positive value by
\eqref{eq:highesterror}. The scalar kernel is therefore zero.
The binomial and localization argument of Lemma~\ref{l:localize}
applies to the multiplicative, additive, constant-monotone value
just constructed. It gives a nonarchimedean absolute value on $L$
and integral monotonicity on $L$-arrays. Translation invariance passes
to quotients.

It remains to recover the input data. If $H$ has entries of weight
$\lambda$, their $n$th products have weight $n\lambda$ and occupy
only the highest lines of type $n\lambda$. There is only one
possibly nonzero highest array in the extraction, with all
multiplicities retained. Hence
$Z_{W^n}(H^{\bp n})=b_{\ell,q}(H)^n$ by the multiplicative section,
so $R(H)=b_{\ell,q}(H)$.

For an array $C$ over $E$ the ideal of $a\in A$ such that
$aC$ is regular is nonzero and $B$-stable. A nonzero element
spans under $B$ a finite-dimensional module inside the ideal.
Lie--Kolchin \cite[Theorem~16.30]{MilneAG} gives a nonzero
eigenvector $a$ there. Now $aC$ has the weight of $a$, so the
formula for regular eigenfunctions gives $R(aC)/R(a)=q(C)$.
The argument for $e_\lambda$ works because the ideal of denominators
of a rational eigenfunction is $B$-stable. If $a$ has weight $\mu$,
$ae_\lambda$ has weight $\mu+\lambda$. The factors $a/e_\mu$
cancel and $R(e_\lambda)=\exp\ell(\lambda)$. Theorem~\ref{th:canonical}
produces a character with exactly the prescribed pair.

The scalar formula of Lemma~\ref{l:highest} shows that the two
scalar restrictions determine the valuation everywhere on $A$,
and hence on $L$. For fixed $v$ compare with any character above
$v$ supplied by Proposition~\ref{p:invval}. The ordinary restriction
is exactly $q|_K$. Finally the forward map is continuous by
Theorem~\ref{th:canonical}. For fixed $U\ne0$ each $a_n$ is
continuous in the pair and the error in \eqref{eq:highesterror}
divided by $n$ tends uniformly to zero. Fractions involve only
positive scalar denominators. This proves continuity of the
inverse and the description of the fibers.
\end{proof}

The theorem classifies characters by tests on the smaller field.
A separate question is whether those tests admit exactly one
integral lift for a fixed pair of ordinary and scalar data.
When the field has transcendence degree zero even this remaining
choice disappears.

\begin{cor}[Complexity zero]\label{c:borelspherical}
If $B$ has a dense orbit on $X$, the map of Proposition~\ref{p:invval}
is a homeomorphism. For any $G$ in this section it is a homeomorphism
over every locus on which the ordinary character has a unique
integral lift to $(E,v|_E)$.
\end{cor}
\begin{proof}
A rational invariant is constant on the part of the dense orbit
where it is defined, so $E=K$ in the first case. There is then only
one choice $q=f$. In either case existence follows from
Proposition~\ref{p:invval}, and Theorem~\ref{th:boreltest} gives
uniqueness. A closed surjection remains closed when restricted to
the full preimage of a subspace of the target. A closed continuous
bijection is a homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{M}]
The map and its inverse are those of Theorem~\ref{th:boreltest}.
Apply \eqref{eq:highesterror} to the coefficient space in the
statement and divide by $n$. The dense orbit assertion is
Corollary~\ref{c:borelspherical}.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Valuations, restrictions and examples}}
{\centering\small\scshape Valuations, restrictions and examples\par}\nopagebreak
\section{Recovering a character from its ordinary part and its valuation}
\label{s:gradedrigid}

In Section~\ref{s:invval} the scalar valuation and the values on
constant tensors were extracted separately. To combine them, expand
a power of a tensor in a basis of its coefficient space. The valuation
measures the basis elements and the ordinary character measures the
constant tensors multiplying them. Adding these prices gives an
upper bound. The difficulty lies in extracting the individual terms
of the expansion without paying an exponential price.

Keep the hypotheses and notation of Section~\ref{s:invval}, in
particular $P=G^k$, $H=\operatorname{diag}G$, $A=K[P/H]$ and
$L=\operatorname{Frac} A$. Use the left action
$(h\cdot a)(x)=a(h^{-1}x)$ on functions. The inverse has no effect
on the set of translates. Fix $v\in\mathcal V_P(L)$ and put
$|a|=\exp(-v(a))$, with $v(0)=+\infty$. Write $\mathcal O_v$ and
$\kappa_v$ for the valuation ring and its residue field.

\subsection{Translation matrices and initial forms}
Translate each coefficient and divide by the original coefficient.
The resulting matrix has all entries of absolute value one. Whether
we can invert it over the valuation ring depends on relations among
the initial forms, including relations between different degrees.

For $C=A$ or $L$ write $C_{\ge\gamma}=\{a\in C:v(a)\ge\gamma\}$
and define $C_{>\gamma}$ in the same way with strict inequality.
Set
\[
 \operatorname{gr}_v C=
  \bigoplus_{\gamma\in v(L^\times)} C_{\ge\gamma}/C_{>\gamma},
 \qquad B_v=\operatorname{gr}_v A,\qquad
 D_v=\operatorname{Frac}(B_v).
\]
For $a\ne0$ let $a^*$ denote its class in degree $v(a)$.
Multiplicativity gives $(ab)^*=a^*b^*$ and products of nonzero
homogeneous elements are nonzero. Taking the lowest degree in each
finite sum proves that the graded rings are domains. Every nonzero
homogeneous element of $\operatorname{gr}_v L$ is invertible there.
In fact $(a/b)^*=a^*/b^*$ for $a,b\in A$ nonzero, so
$\operatorname{gr}_v L$ is the localization of $B_v$ at its nonzero
homogeneous elements. Its degree-zero field is $\kappa_v$. The
$P(K)$-action preserves all degrees and acts on $D_v$. Put
\[
                       C_v=D_v^{P(K)} .
\]

A $K$-basis of a finite-dimensional subspace $W\subseteq L$ is
\emph{adapted} if its initial forms are $K$-linearly independent.
This is the finite-dimensional version of the filtration terminology
of Kaveh and Manon \cite[Definition~2.27]{GradKM}. Such a basis always
exists here. Vectors of distinct values are independent, since a
nonzero combination with a unique term of least value has that value.
There are therefore at most $\dim_K W$ distinct values on $W\setminus
\{0\}$. Lift a basis of each successive quotient of this finite
filtration of $W$. Their union has the asserted independence and spans
by successive subtraction. For any adapted basis, the value of a
nonzero combination is the least value among its terms, since terms
of that value cannot cancel in the quotient. Hence its initial forms
span all initial forms from $W$.

\begin{lem}[Rank after reduction]\label{l:gradedrank}
For any $a_1,\ldots,a_d\in L^\times$ the rows
\[
 \left(\overline{(h\cdot a_j)/a_j}\right)_{1\le j\le d},
                   \qquad h\in P(K),
\]
span a space over $\kappa_v$ of dimension
$\dim_{C_v}\operatorname{span}_{C_v}\{a_1^*,\ldots,a_d^*\}$.
In particular the following conditions are equivalent.
\begin{enumerate}
\item $C_v=K$.
\item Every nonzero homogeneous element of $\operatorname{gr}_v L$
fixed by $P(K)$ belongs to $K^\times$.
\item For every adapted basis $a_1,\ldots,a_d$ of every nonzero
finite-dimensional $K$-subspace of $L$, some $h_1,\ldots,h_d\in P(K)$
give
\begin{equation}\label{eq:gradedmatrix}
       B=\left(\frac{h_i\cdot a_j}{a_j}\right)_{i,j=1}^d
                          \in\mathrm{GL}_d(\mathcal O_v).
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
We use the minimal-relation argument in Artin's fixed-field theorem
\cite[proof of Theorem~14]{GradArtin}. Let a group $\Gamma$ act by
automorphisms on a field $D$ with fixed field $C$. If $z_1,\ldots,z_r$
are independent over $C$, then the functions
$h\mapsto h\cdot z_j$ are independent over $D$. Otherwise choose a
relation holding at every $h$ with as few nonzero coefficients as
possible, and scale one such coefficient to $1$. For any $u\in\Gamma$,
apply $u$ to the relation at $u^{-1}h$ and subtract the relation
at $h$. The normalized coefficient disappears and no new index
occurs. Minimality forces every coefficient to be fixed by $u$.
At $h=1$ the original relation would then be one over $C$.
Conversely every relation over $C$ persists under all translations.
Selecting a maximal independent sublist proves the rank assertion
over $D$ for the matrix with rows $(h\cdot z_j)_j$. This proof
requires only finitely many columns, with no bound on the group.

Take $D=D_v$ and $z_j=a_j^*$. Dividing each column by $a_j^*$ does
not change rank. The entries are now in $\kappa_v$ and equal the
indicated reductions. Ranks over this field and over $D_v$ coincide
by the criterion using nonzero minors. This proves the formula.

The first condition implies the second. For the converse let
$0\ne p/q\in C_v$ with $p,q\in B_v$. In
$(h\cdot p)q=p(h\cdot q)$ take the lowest homogeneous terms of the
two products. The ratio of the lowest components of $p$ and $q$ is
a fixed homogeneous element of $\operatorname{gr}_v L$. If it equals
$c\in K^\times$, those two components have the same degree. Unless
$p=cq$, the fixed fraction $(p-cq)/q$ would give a fixed homogeneous
element of strictly positive degree by the same argument. This proves
the converse. The first condition gives the third by the rank
formula, since a determinant with nonzero residue is a unit. If the
second condition fails, write a nonconstant fixed homogeneous element
as $a^*$. Then $1,a$ are adapted, but both columns of the reduced
matrix are identically one. Thus the third condition implies the second.
\end{proof}

In particular, triviality of the fixed field in degree zero is only
part of the test. A fixed element of nonzero degree also gives equal
columns after normalization. We next measure what can be recovered
even when some of these dependencies occur.

\subsection{Quantitative recovery}
For a nonzero $L$-array $U$ with $b$ entries let $W_n$ be the
$K$-span of the entries of $U^{\bp n}$. Choose an adapted basis
$a_{n1},\ldots,a_{nd_n}$ and expand
\begin{equation}\label{eq:gradedcoeff}
 U^{\bp n}=\sum_{j=1}^{d_n} a_{nj} M_{nj},
 \qquad m_n=\max_j |a_{nj}| f(M_{nj}).
\end{equation}
Here the $M_{nj}$ are constant arrays and $f\in\Delta_k(\V)$.
The number of different monomials in the entries of $U$ bounds
$d_n$ by $(n+1)^b$. Define $\eta_n$ to be the infimum of
$\log\max_{i,j}|(B^{-1})_{ij}|$ over matrices of the form
in \eqref{eq:gradedmatrix} for this basis which are invertible over
$L$. These matrices need only have integral entries before inversion.

\begin{thm}[Rigidity from the associated graded algebra]
\label{th:gradedrigid}
For $F$ over $(f,v)$ put $R=R_F$ as in Theorem~\ref{th:canonical}.
Then $0\le\eta_n<\infty$ and
\begin{equation}\label{eq:gradedbounds}
         \frac{e^{-\eta_n}m_n}{d_n}
          \le R(U)^n\le d_n m_n .
\end{equation}
If $\eta_n/n\to0$ along an unbounded subsequence, then
$R(U)=\lim m_n^{1/n}$ along that subsequence, independently of $F$.
In particular, if $C_v=K$ the fiber over $(f,v)$ is a singleton and
\[
 R(U)=\lim_{n\to\infty}m_n^{1/n},\qquad
 \left|\log R(U)-\frac{\log m_n}{n}\right|
            \le \frac{b\log(n+1)}n .
\]
On the subspace of pairs satisfying $C_v=K$, the projection in
Proposition~\ref{p:invval}, restricted to its preimage, is a
homeomorphism.
\end{thm}

\begin{proof}
First $L^{P(K)}=K$. A fixed rational function has equal values at
any two $K$-points of its domain, since some constant group element
translates one point to the other and the two rational functions agree
where both are defined. These points are dense. Apply the field
argument of Lemma~\ref{l:gradedrank} to $L$ itself and the independent
list $a_{nj}$. It gives an invertible matrix over $L$. Its entries
have absolute value one and the identity $BB^{-1}=1$ forces an entry
of the inverse to have absolute value at least one.

Each nonzero array has positive price by coordinate projection. The
upper bound follows by ordinary subadditivity and
$R(a_{nj}M_{nj})=|a_{nj}|f(M_{nj})$. For the lower bound, apply the
chosen translates to \eqref{eq:gradedcoeff}. In column notation the
translated arrays are $B$ times the column with entries $a_{nj}M_{nj}$.
Inverting gives
\[
 |a_{nj}|f(M_{nj})\le
 \sum_i |(B^{-1})_{ji}|R(h_i\cdot U^{\bp n})
 \le d_n\max_{i,l}|(B^{-1})_{il}|R(U)^n
\]
by translation invariance. Take the maximum over $j$ and infimum
over $B$. The resulting bounds prove the subsequence assertion by
logarithms since $\log d_n/n\to0$. When $C_v=K$, Lemma~\ref{l:gradedrank}
gives $\eta_n=0$ for every $n$. All nonzero arrays are then determined
and the zero array has price zero. Theorem~\ref{th:canonical} gives
uniqueness and Proposition~\ref{p:invval} gives existence. A continuous
closed surjection remains closed upon restriction to the preimage
of a subspace, since the image of a relative closed set is the
intersection of the subspace with the image of an ambient closed
set. The resulting bijection is therefore a homeomorphism.
\end{proof}

For a single array it suffices that the initial forms of an adapted
basis of each $W_n$ remain independent over $C_v$ for arbitrarily
large $n$. This follows from the rank formula even if $C_v\ne K$.
More generally, if two lifts give distinct prices on $U$, then
\eqref{eq:gradedbounds} forces
\[
 \liminf_n \frac{\eta_n}{n}\ge
 \big|\log R_1(U)-\log R_2(U)\big|>0
\]
for every choice of adapted bases. Loss of rank at a single power
by itself gives no such conclusion.

\subsection{The geometry of the criterion}
The fixed field in Lemma~\ref{l:gradedrank} has a geometric meaning.
The initial algebra $B_v$ carries a rational $P$-action. Indeed each
$a\in A$ belongs to a finite-dimensional rational submodule, and
intersecting that submodule with the valuation filtration gives
stable subspaces. Their quotients are rational representations.
Every element of $B_v$ is a sum of finitely many such classes.
In particular $B_v$ is a union of finitely generated $P$-stable
graded subalgebras, obtained by taking the algebras generated by
finitely many of these finite-dimensional homogeneous submodules.

\begin{prop}[Open orbits on finite-dimensional models]\label{p:gradedorbit}
We have $C_v=K$ if and only if for every finitely generated
$P$-stable graded $K$-subalgebra $B'\subseteq B_v$ the affine variety
$Y=\operatorname{Spec}B'$ has an open $P$-orbit. If $B_v$ is finitely
generated it suffices to test $B_v$ itself.
\end{prop}

\begin{proof}
We give the needed case of the rational quotient principle of
Rosenlicht \cite{RosenlichtCat}. If $C_v=K$ then $K(Y)^{P(K)}=K$.
Consider the morphism
\[
                 P\times Y\longrightarrow Y\times Y,
                      \qquad(h,y)\longmapsto (h^{-1}y,y).
\]
An element of the kernel of its comorphism can be written as
$\sum_i b_i\otimes c_i$ with the $b_i\in B'$ linearly independent
over $K$. Vanishing after substitution gives
$\sum_i(h\cdot b_i)c_i=0$ in $K(Y)$ for all $h\in P(K)$.
The field argument of Lemma~\ref{l:gradedrank} gives $c_i=0$ for
every $i$. Hence the morphism is dominant. Its image is constructible
by Chevalley's theorem \cite[Tag 054K]{GradStacks}, applicable
because these are varieties of finite type over a field. A dense
constructible subset of the irreducible product contains a nonempty
open set, by writing it as a finite union of locally closed subsets
and taking one with dense closure. Choose a $K$-point $(z,y)$ there.
The section at $y$ is nonempty open in $Y$ and lies in the orbit
of $y$. Indeed every closed point of that section has a nonempty
fiber over $K$, hence a $K$-point in the fiber. Translates of the
section cover the orbit on $K$-points, giving the open orbit.

Conversely, on an open orbit a fixed rational function is constant
where defined, by the transitivity argument above. Every fraction in
$D_v$ has numerator and denominator in some such $B'$. A fixed
fraction lies in $K(Y)^{P(K)}$ and so belongs to $K$. The same
argument with $B'=B_v$ proves the last assertion.
\end{proof}

\subsection{A test on invariant spaces for reductive groups}
When $G$ is reductive one can check the criterion without constructing
the initial algebra. Choose a valued extension $E/K$ and $g\in P(E)$
realizing the scalar data in the sense that
\begin{equation}\label{eq:gradpoint}
    |a|=\sup_{h\in P(K)}|a(h^{-1}g)|_E \qquad (a\in A).
\end{equation}
For instance take $E=L$ and $g=\tilde\xi$ as in
Theorem~\ref{th:canonical}. Write $\kappa_E$ for the residue field.
For a nonzero vector $w$ over $E$, normalizing means dividing by a
coordinate of largest absolute value in a fixed constant basis and
then reducing. Write $[w]$ for this residue vector, defined up to
a nonzero residue scalar. Constant changes of basis preserve the
maximum norm, by integrality in both directions, and induce invertible
changes on reduction.

\begin{prop}[Independence on invariant spaces]\label{p:gradedmultiplicity}
Suppose $G$ is connected reductive. For every tuple of simple
$G$-modules put $V=\bigotimes_i V_i$, regarded as a $P$-module,
and $H_V=V^H$. Then $C_v=K$ if and only if for every such tuple
there is a $K$-basis $w_1,\ldots,w_r$ of $H_V$ for which
\[
                 [g w_1],\ldots,[g w_r]
       \quad\text{are linearly independent over }\kappa_E .
\]
The criterion is independent of the choice in \eqref{eq:gradpoint}.
In particular, if $A$ is multiplicity-free as a $P$-module,
Proposition~\ref{p:invval} is a homeomorphism onto the whole product.
\end{prop}

\begin{proof}
First we compare two fields of coefficients. On $E[P]$ give a
finite expansion in a $K$-basis of $K[P]$ the maximum absolute value
of its coefficients. This is independent of basis by constant
changes of coordinates. It is multiplicative since two elements
normalized to norm one reduce to nonzero elements in the domain
$\kappa_E[P]$ and their product stays nonzero. Here $P$ is geometrically
integral since it is a connected algebraic group over an algebraically
closed field of characteristic zero. The norm equals the supremum on
$P(K)$, since a nonzero residue function does not vanish on all
these points. To see this last fact expand its coefficients in a
finite independent list over $K$ and use density for the resulting
$K$-functions. Thus
\[
             a\longmapsto p_a(x)=a(x^{-1}g)
\]
is an isometric embedding of $A$ in $E[P]$ by \eqref{eq:gradpoint}.
It extends to fractions and embeds $\kappa_v$ in $\kappa_E(P)$.
Indeed a fraction of norm one reduces to the ratio of the reductions
of numerator and denominator divided by a common scalar of their
norm. Cross multiplication proves independence of presentation, and
the kernel on integral fractions consists of those of norm less than
one.

For nonzero $a_j\in A$ let $q_j\in\kappa_E[P]$ be the reductions
of $p_{a_j}$ after normalization. The reduced translation matrix
of Lemma~\ref{l:gradedrank} now has entries
$q_j(xh_i)/q_j(x)$, since $(xh_i)^{-1}=h_i^{-1}x^{-1}$.
It has full column rank for suitable translates if and only if the
$q_j$ are independent over $\kappa_E$. A dependence persists after
all substitutions $x\mapsto xh_i$ and column division does not
change rank. Conversely independence gives evaluation points
$h_i\in P(K)$ with $\det(q_j(h_i))\ne0$, by the density argument
above applied to the span. The numerator determinant
$\det(q_j(xh_i))$ is nonzero by evaluation at $x=1$. This use of
evaluation precedes division and so allows $q_j(1)=0$.

We next describe an adapted basis of $A$ in finite blocks. The
algebraic matrix coefficient decomposition and Frobenius reciprocity
give
\begin{equation}\label{eq:gradedpeterweyl}
 A=\bigoplus_V V^\vee\otimes H_V,
 \qquad \ell\otimes w\longmapsto
        \big(xH\longmapsto \ell(x w)\big).
\end{equation}
For the multiplicity interpretation see \cite[Proposition~8]{GradVin}.
Here is the argument over $K$. Finite-dimensional $P$-modules are
completely reducible by \cite[Theorem~22.42]{MilneAG}. A simple
module for a product is an external tensor product of simples.
Indeed the isotypic spaces for the first factor are preserved by all
the others, hence only one occurs. Evaluation identifies that space
with its simple factor tensored with the multiplicity space, by
Schur's lemma. This multiplicity space is simple for the remaining
factors, since a proper nonzero submodule would give one in the
product. Iterating proves the assertion. Conversely the same
isotypic description of submodules proves simplicity of such an
external product. Local finiteness and complete reducibility express
$A$ as the direct sum of the images of the evaluation maps
$V^\vee\otimes\operatorname{Hom}_P(V^\vee,A)\to A$. Indeed any
putative finite relation, and any element to be expressed, can be
tested in a finite-dimensional submodule, where the assertion is
Schur's lemma on each simple summand. Evaluating a homomorphism at
$1H$ gives a functional on $V^\vee$, hence a vector $w\in V$ fixed
by $H$. Equivariance gives exactly the formula in
\eqref{eq:gradedpeterweyl}, which conversely defines the homomorphism
for any $w\in H_V$. The argument with the trivial subgroup in place
of $H$ gives the decomposition of $K[P]$ using all of $V$ in the
second factor. Inversion of $x$ also preserves a basis of $K[P]$.

Fix bases $\ell_{V,i}$ of $V^\vee$. For a finite sum of blocks we
therefore have
\[
 \left\|\sum_{V,i}\ell_{V,i}(x^{-1}g w_{V,i})\right\|
          =\max_{V,i}\|g w_{V,i}\|_\infty ,
                  \qquad w_{V,i}\in H_V .
\]
Indeed the coordinates on the right are precisely the coefficients
in the inverted matrix coefficient basis on the left. Choose in each
$H_V$ a basis adapted to the norm $w\mapsto\|g w\|_\infty$, by the
finite filtration argument above applied to negative log norms.
The equality gives an adapted basis of every finite sum in
\eqref{eq:gradedpeterweyl}. In its normalized residue functions the
coordinates for each pair $(V,i)$ are exactly the columns $[g w_j]$
for that block, up to scalar. Different pairs occupy disjoint parts
of a basis over $\kappa_E$.

If $C_v=K$, Lemma~\ref{l:gradedrank} and the translation calculation
give independence of all these residue columns. Conversely, any
basis as in the proposition is adapted. Dividing a constant
combination by a scalar of largest term norm leaves a nonzero
combination of the corresponding independent residue columns.
The translation calculation and the rank formula then give
$C_v$-independence of the initial forms of the adapted basis of
each finite sum of blocks. If $a^*/b^*$ with $a,b\in A$ were a
nonconstant fixed homogeneous element, $a^*,b^*$ would be independent
over $K$ and dependent over $C_v$. Both are $K$-linear combinations
of the basis initial forms in a finite sum containing $a,b$.
Their independence over $K$ would persist over $C_v$ by a nonzero
two-row minor, a contradiction. Lemma~\ref{l:gradedrank} completes
the equivalence. If $A$ is multiplicity-free then $\dim H_V\le1$,
so the test always holds. Apply Theorem~\ref{th:gradedrigid}.
\end{proof}

The multiplicity-free case includes affine spherical homogeneous
spaces by the criterion of Vinberg and Kimel'fel'd
\cite{GradVK,GradVin}. For the direction used here, a Borel subgroup
with an open orbit suffices. If two copies of a simple module
occurred in $A$, a highest weight vector in each copy would give
two independent eigenfunctions with the same character. Their ratio
would be constant on the open orbit where defined, contradicting
independence. The test in Proposition~\ref{p:gradedmultiplicity}
also applies to higher multiplicities, and there the answer can
depend on the particular valuation.

\begin{ex}[Failure of necessity]\label{ex:gradedadditive}
Take $G=\mathbb G_a$ at two sites and $x$ the difference of the two
coordinates. The valuation $v(p/q)=\deg q-\deg p$ on $K(x)$ is
translation invariant since translation preserves the degree of a
nonzero polynomial. The homogeneous class $x^*$ of degree $-1$ is
fixed because translations add constants. Thus $C_v\ne K$, although
$\kappa_v=K$. Nevertheless the fiber is a singleton. In the generic
frame $(x,0)$ both invariant lines in Theorem~\ref{t:twoGa} are
fixed, so their values are one. The transformed bracket is
$[12]-xX_1X_2$. In its $p$th polynomial power the coefficient of
$X_1^pX_2^p$ is $(-x)^p$ and every coefficient has absolute value at
most $e^p$. The entry bounds put the value between $e^p$ and
$(p+1)^2e^p$, yielding wire rate one. Theorem~\ref{t:twoGa}
therefore gives uniqueness, with existence from
Proposition~\ref{p:invval}. This example separates the failure of
integral inversion of translation matrices from the existence of
different characters.
\end{ex}

\section{Four sites for \texorpdfstring{$\mathrm{SL}_2$}{SL(2)} and the cross-ratio field}\label{s:slfour}

We now determine exactly which array characters on one rational
function field occur at four sites. The answer involves a radius
read from the tree and inequalities for Taylor coefficients. At the
largest radius allowed by the scalar norm these inequalities recover
the character from the ordinary spectrum and the scalar valuation.
At a smaller radius they give a retraction onto the possible
extensions. In particular they describe the extra data needed in
the examples of Proposition~\ref{p:cross}.

Throughout this section $K$ is algebraically closed of characteristic
zero, $G=\mathrm{SL}_2$, $P=G^4$ and $L=K(P/\operatorname{diag}G)$.
For $F\in D_4(G)$ write $R_F$ for the invariant integral character of
Theorem~\ref{th:canonical}, $|\cdot|_F$ for its scalar absolute value,
and $d$ for the wire lengths. Complete reducibility permits use of
that theorem on the whole spectrum. We give a direct calculation of
the scalar data alongside the array calculation. For the relation
between semi-invariants and valuations in complexity one see
Timashev \cite[\S2.1]{Timashev}. Here we allow real lengths and keep
track of the values on tensors of arbitrary multiplicities.

\subsection{Tree coordinates and the rational parameter}
The tree has a convenient set of coordinates for each choice of the
split of the four labels. Relabel all data together so that
\begin{equation}\label{eq:fourpq}
 p=d_{12}+d_{34}\le q=d_{13}+d_{24}=d_{14}+d_{23}.
\end{equation}
This is possible by the four-point condition. The conclusions apply
to each such ordering, including a tie between all three sums.
Put $h=(q-p)/2$. The tree consists of a central edge of length $h$
with sites $1,2$ attached at one endpoint and $3,4$ at the other.
Write $s_i\ge0$ for the length of the segment to site $i$ from its
endpoint, allowing lengths zero. Explicitly, for $i$ with partner $j$
on its side and $l$ on the other side, set
$s_i=(d_{ij}+d_{il}-d_{jl})/2$. The equal sums in
\eqref{eq:fourpq} make this independent of $l$. The triangle
inequality gives nonnegativity and adding the two expressions on a
side gives $s_i+s_j=d_{ij}$. Across the split, if $m$ is the partner
of $l$, then
$2(d_{il}-s_i-s_l)=d_{jl}+d_{im}-p=2h$.
Thus $p=\sum_i s_i$ and $q=p+2h$. Define
\begin{equation}\label{eq:fourrad}
 \delta=\min_i s_i,\qquad D=\max_i\sum_{\substack{j<l\\ j,l\ne i}}d_{jl},
 \qquad R=e^{D-2q}=e^{-2h-2\delta}.
\end{equation}
Indeed the perimeter omitting $i$ is $2(p-s_i)+2h=p+q-2s_i$.
We have $0<R\le e^{-2h}\le1$.

Use the bracket polynomials from Section~\ref{s:sl} and put
\[
 U=[12][34],\qquad V=[13][24],\qquad V-U=[14][23].
\]
For a multihomogeneous invariant $C$ write $C_{*}$ for its evaluation
on the first rows of the four generic matrices. This is a regular
function on the quotient since the bracket is unchanged by a common
right multiplication. In particular, put $b_{ij}=[ij]_{*}$ and
$z=U_{*}/V_{*}\in L$. The parameter $z$ is transcendental over $K$.
For an indeterminate $t$, the four rows
\begin{equation}\label{eq:fourrows}
 (1,0),\qquad (1-t,-t),\qquad(0,1),\qquad(1,1)
\end{equation}
give $[12]=-t$, $[34]=-1$, $[13]=[24]=1$ and $[14][23]=1-t$.
They extend to determinant-one matrices over $K(t)$. Thus a polynomial
identity for $z$ over $K$ would hold for $t$.

The first rows also explain the Borel invariant field in this example.
Left multiplication by a lower triangular matrix of determinant one
rescales the first row and allows arbitrary addition of its multiples
to the second row. Two determinant-one matrices with proportional
first rows differ by such a left multiplication. The remaining common
right action acts projectively on the four row lines. For a general
tuple the first, third and fourth lines are distinct, and there is
a unique projective transformation taking these three to the
corresponding lines in \eqref{eq:fourrows}. Indeed choose the first
and third lines as coordinate axes and scale the two coordinates to
make the fourth line diagonal. The ratio $z$ is unchanged and forces
the remaining line to be $(1-z,-z)$. Over $K$ every projective
transformation lifts to $\mathrm{SL}_2$ by a scalar rescaling.
This identifies the invariant field with $K(z)$. To check the claim
for rational functions with poles, choose a constant left translate
of the family \eqref{eq:fourrows}, completed to matrices as below,
on which the function is defined generically. Such a translate exists
since the translates by the four lower triangular groups and common
right multiplication cover the general tuples. The restricted
function is rational in $t$, and invariance gives that same function
of $z$ on a dense open set.

\subsection{Simple blocks and values on the field}
The one-dimensional spaces in the proof of Theorem~\ref{H} are
replaced here by binary forms in $U,V$. The dimension of the forms
and the dimensions of all simple factors grow at most polynomially
in a tensor power. This leaves the multiplicity arrays as the terms
on which the full character of $K(z)$ is needed.

\begin{lem}[Four simple factors]\label{l:fourblocks}
For nonnegative $a_1,\ldots,a_4$ put $H_a=(\bigotimes_i V_{a_i})^G$.
It vanishes when $\sum_i a_i$ is odd. Otherwise put
\[
 N=\tfrac12\sum_i a_i,\quad e_{ij}=\max(0,a_i+a_j-N),\quad
 B=\prod_{i<j}[ij]^{e_{ij}},\quad
 r=\tfrac12\left(N-\sum_{j=2}^4|a_1+a_j-N|\right).
\]
Then $r$ is integral. If $r<0$ we have $H_a=0$. For $r\ge0$ a basis is
\begin{equation}\label{eq:fourbasis}
                B U^j V^{r-j}\qquad(0\le j\le r).
\end{equation}
\end{lem}
\begin{proof}
By \eqref{eq:slcg} and self-duality, $\dim H_a$ is the number of
common indices of simple summands for the pairs $12,34$. Odd total
degree makes the two parities different. For even total degree the
common range in steps of two has upper end
$\min(a_1+a_2,a_3+a_4)=N-|a_1+a_2-N|$
and lower end $\max(|a_1-a_2|,|a_3-a_4|)$. This last number equals
$|a_1+a_3-N|+|a_1+a_4-N|$ by
$|x|+|y|=\max(|x+y|,|x-y|)$. The difference of the endpoints
is $2r$, proving integrality and the dimension formula
$\max(0,r+1)$.

The sum of the three absolute values in the formula for $r$ is
unchanged if the distinguished index $1$ is replaced by $i$, since
complementary pairs have opposite signed differences from $N$.
Also $\sum_{j\ne i}(a_i+a_j-N)=2a_i-N$. Writing the positive
part of a real number $u$ as $(u+|u|)/2$ gives
$\sum_{j\ne i}e_{ij}=a_i-r$. Thus all the displayed monomials
are invariant and have the required degrees. Dividing a linear
relation by $BV^r$ in the rational function field gives a polynomial
relation in the cross-ratio, impossible by \eqref{eq:fourrows}.
This proves the basis assertion.
\end{proof}

Write $Q_F=R_F|_{K(z)}$ for restriction on arrays, and let
$|\cdot|$ denote its restriction on scalars. We first check the
normalization on brackets. At a generic frame the four entries of
the transformed $[ij]$ all have the same absolute value $|b_{ij}|_F$
by invariance under constant left translations. In the polynomial
power one of the extreme monomials has coefficient $b_{ij}^n$, and
the ultrametric inequality bounds all entries by its absolute value.
Applying \eqref{eq:treebounds} with $(n+1)^2$ entries and taking
roots gives $|b_{ij}|_F=e^{d_{ij}}$. In particular
\begin{equation}\label{eq:fourbase}
 |V_{*}|_F=e^q,\qquad |z|=e^{p-q}=e^{-2h},\qquad |1-z|=1.
\end{equation}

\begin{lem}[Recovery from one variable]\label{l:fourprofile}
Let a state on the simple factors of Lemma~\ref{l:fourblocks} and
trivial multiplicity spaces have the form
\[
 T=\sum_{j=0}^r BU^jV^{r-j}\bp M_j,\qquad
 A(t)=\sum_{j=0}^r t^j M_j,\qquad
 c=\exp\left(\sum_{i<j}e_{ij}d_{ij}+rq\right).
\]
Then
\begin{equation}\label{eq:fourprofile}
 c\,Q_F(A(z))\le F(T)\le
 \left(\prod_i(a_i+1)\right)c\,Q_F(A(z)).
\end{equation}
Consequently $(d,Q_F)$ determines $F$. The pair consisting of $d$
and the scalar norm on $K(z)$ determines the entire scalar valuation
$v_F$ on $L$.
\end{lem}
\begin{proof}
Evaluation on the four first rows extracts the highest monomial
in each simple factor of the generic transformed array. On the
multiplicities the result is $B_{*} V_{*}^r A(z)$. Its value gives the
lower bound by integral projection. Replacing the four first rows
by any fixed nonzero constant linear combinations of the respective
two rows gives the same value, by extending these combinations to
left translations in $P(K)$ and using invariance of $R_F$. At
site $i$ choose $a_i+1$ rows of the form $(1,t_i)$ with distinct
$t_i\in K$. Their evaluations on degree $a_i$ forms give an
invertible Vandermonde matrix over $K$. Its inverse is integral.
The tensor product of these basis changes expresses the transformed
array in coordinates whose multiplicity slices all have the lower
bound as their exact value. Inserting the slices and folding gives
the upper bound.

For an arbitrary nonzero state $T$ decompose each site of $\pow Tn$
into isotypic summands as in the proof of
Proposition~\ref{p:slrecover}. If $b$ bounds the original highest
indices, there are at most $(nb+1)^4$ tuples by \eqref{eq:slcg},
and $\prod_i(a_i+1)\le(nb+1)^4$. Write $m_n$ for the largest
$c\,Q_F(A(z))$ among nonzero components. Projection and folding give
$m_n\le F(T)^n\le(nb+1)^8m_n$. Roots give the determination of $F$.

For the scalar assertion let $a$ now denote a regular scalar function
on $P/\operatorname{diag}G$. It is a finite sum of coefficients
\[
          a(g)=\sum_{\mathbf b,u}
          \ell_{\mathbf b,u}\bigl(\rho_{\mathbf b}(g)C_{\mathbf b,u}\bigr),
          \qquad C_{\mathbf b,u}\in H_{\mathbf b},
\]
where $\rho_{\mathbf b}$ acts on $\bigotimes_i V_{b_i}$ and the
$\ell_{\mathbf b,u}$ run through the dual monomial basis. Indeed use
the finite function spaces of Lemma~\ref{l:framenorm}, decompose them
into simple factors and apply evaluation at the identity after right
translation. Expanding that functional in the dual bases and absorbing
the multiplicity coefficients gives the displayed expression.

For the finite list of indices at one site the span of the constant
group matrices on $\bigoplus_b V_b$ contains every matrix unit on
each summand, zero on the others. To see this, the span is an algebra
since group matrices multiply. For the largest $b$ the projection
onto weight $b$ is a linear combination of torus matrices, since the
distinct Laurent monomials on $K^\times$ are linearly independent.
It has rank one on $V_b$ and is zero on the other summands. Multiply
on both sides by group matrices. The translates of the image vector
and of the defining covector each span the corresponding simple
module or dual by irreducibility. Thus the resulting rank-one maps
span all matrix units on $V_b$. Subtracting the contributions on
$V_b$ from the original group matrices permits induction on the
remaining indices. Tensoring the four spans proves the assertion
for the product group.

It follows that the first-row evaluation $(C_{\mathbf b,u})_{*}$ of
each term is a constant linear combination of translates of $a$.
Indeed apply the unit which replaces the row indexed by $u$ by the
highest row and makes all other rows and summands zero. Thus
$|(C_{\mathbf b,u})_{*}|_F\le |a|_F$. Conversely each monomial
coefficient of $\rho_{\mathbf b}(g)C_{\mathbf b,u}$ has norm at
most $|(C_{\mathbf b,u})_{*}|_F$ by the same interpolation on rows
as above. Hence $|a|_F$ equals the maximum of these first-row norms.
By \eqref{eq:fourbasis} they are products of bracket norms with
absolute values of polynomials in $z$. Finally divide regular functions
to treat fractions in $L$.
\end{proof}

\subsection{A necessary inequality for Taylor coefficients}
The norm of $z$ alone does not describe how it changes when a row
moves. Keeping three rows fixed and varying the fourth gives a
fractional linear function. The determinant of its two linear forms
will give exactly the radius in \eqref{eq:fourrad}. For any polynomial
array $A(t)$ define its Hasse derivatives by the polynomial identity
\[
              A(t+w)=\sum_{j\ge0}w^j (D_jA)(t).
\]
Thus $D_j(t^l)=\binom lj t^{l-j}$ for $j\le l$ and is zero otherwise.
All assertions below apply entrywise to any format with four sites.

\begin{lem}[Taylor coefficient bound]\label{l:fourjets}
For every polynomial array $A(t)$ over $K$ of degree at most $r$,
every $r\ge0$ and $0\le j\le r$, the restriction $Q_F$ satisfies
\begin{equation}\label{eq:fourjets}
       R^j Q_F((D_jA)(z))\le (r+1) Q_F(A(z)).
\end{equation}
Its scalar norm satisfies
\begin{equation}\label{eq:fourradiuscondition}
       R\le \rho:=\min_{\lambda\in K}|z-\lambda|\le e^{-2h}.
\end{equation}
\end{lem}
\begin{proof}
Fix $i$ attaining the maximum in the definition of $D$.
Keep the first rows at the other sites, and at $i$ use the
combination $X$ times the first row plus $Y$ times the second.
Call the resulting linear forms $U(X,Y)=U_{*}X+U_{\circ}Y$ and
$V(X,Y)=V_{*}X+V_{\circ}Y$. Their coefficient determinant has absolute
value $e^D$. In fact for $i=1$ its value up to sign is
$b_{34}b_{24}b_{23}$, since taking the determinant of the two
functionals $w\mapsto[w\,2]$ and $w\mapsto[w\,3]$ gives $b_{23}$
and the matrix at the varying site has determinant one. For general
$i$, the factors independent of $i$ in $U,V$ use two different
edges of the remaining triple, and the determinant of the two
functionals gives its third edge by the same identity.
Consequently
\[
 c_i=V_{\circ}/V_{*},\quad |c_i|_F=1,\qquad
 \eta_i=(U_{\circ}-zV_{\circ})/V_{*},\quad |\eta_i|_F=e^{D-2q}=R.
\]
Here $V_{\circ}$ has the same norm as $V_{*}$ by constant row translation.

Consider the homogeneous polynomial array
$H(X,Y)=V(X,Y)^r A(U(X,Y)/V(X,Y))$. For $r+1$ distinct constants
$u\in K$ each $H(1,u)$ has value $e^{rq}Q_F(A(z))$ under $R_F$
by translation invariance. The coefficient of $Y^j$ in
$H(1-c_iY,Y)$ is an integral linear combination of these same
$r+1$ evaluations. Indeed first invert the constant Vandermonde
matrix to recover the homogeneous coefficients and then substitute
$X=1-c_iY$. The composite matrix has integral entries since
$|c_i|_F=1$. On the other hand the substituted array is
$V_{*}^r A(z+\eta_iY)$, whose coefficient at $Y^j$ is
$V_{*}^r\eta_i^j(D_j A)(z)$. Ordinary subadditivity and scalar
covariance give \eqref{eq:fourjets} after cancelling $e^{rq}$.

Apply \eqref{eq:fourjets} to the scalar $(t-\lambda)^n$ at $j=r=n$
and take $n$th roots. This gives $R\le |z-\lambda|$ for every
$\lambda$. Two distinct constants have distance one, so at most one
constant can have distance strictly below one from $z$. All distances
are at most one by \eqref{eq:fourbase}. Thus the minimum exists
and the choice $\lambda=0$ gives the asserted upper bound.
\end{proof}

\subsection{A weighted realization over the cross-ratio field}
Fix a tree $d$ with the ordering \eqref{eq:fourpq}. Equip $K(z)$ with
any nonarchimedean absolute value trivial on $K^\times$ such that
\begin{equation}\label{eq:fouradmissible}
             |z|=e^{-2h},\qquad |1-z|=1,\qquad
             |z-\lambda|\ge R\quad(\lambda\in K).
\end{equation}
Let $Q$ be any integral character on four-site arrays over this field.
We do not yet assume the Taylor bound. We shall construct a character
whose restriction to $K(z)$ is obtained by a specific operation on
$Q$. The construction first separates the geometric weights from
the entries of four matrices.

Let $H_i$ have first rows $\ell_i$ given by \eqref{eq:fourrows}
at $t=z$ and second rows $m_i$ respectively
\[
            (0,1),\qquad (1,1),\qquad(-1,0),\qquad(0,1).
\]
All entries are integral and the four determinants are one. Use
weights
\[
        w_1=s_1+h,\quad w_2=s_2+h,\quad w_3=s_3,\quad w_4=s_4.
\]
In particular $\sum_i w_i=q$. For each state first apply
$\bigotimes_i\rho_i(H_i)$, then use the ordinary diagonal weight
decomposition at every site. Take the character on these graded
arrays with underlying integral character $Q$ and potential
$\sum_i w_i l_i$ at the tuple of weights $l=(l_i)$. Denote the
result on states by $F^Q$.

To justify this operation, all original weight bases are chosen
over $K$. A local equivariant map commutes with $H_i$ after scalar
extension, and its original matrix is integral and weight preserving.
The grouped product uses the sum of weights and the ordinary
shuffle. We allow every tuple of weights, as in
Proposition~\mbox{3.1~\cite{companion3}}. The maximum and sum proof of
Lemmas~\mbox{4.1~\cite{companion1}} and \mbox{4.2~\cite{companion1}}, including the additivity argument in the proof of Theorem~\mbox{A~\cite{companion1}}, applies with $Q$ because
all projections, inclusions, folds and shuffles used there are
integral. Thus the limit of the $n$th roots of the largest weighted
block values in grouped powers defines a character. On a single
array it lies between the maximum and sum of its weighted block
values. This proves the assertion about $F^Q$, including
$F^Q|_{\V}=Q|_{\V}$.

For a multihomogeneous scalar polynomial $C$ in row variables,
replace the $i$th row by $X_i\ell_i+Y_i m_i$. Write $\|C\|_w$ for
the largest absolute value of a resulting coefficient times
$\exp(\sum_i w_i(a_i-2b_i))$, where $a_i$ is the degree at site $i$
and $b_i$ is the exponent of $Y_i$. This bound is submultiplicative
by the ultrametric inequality and addition of the weights.
For the transformed brackets the coefficients of $\prod X_i$
on their two sites have absolute value one except on $12$, where
the absolute value is $|z|$. Each use of a second row at $i$ lowers
the exponential weight by a factor $e^{-2w_i}$. All coefficients
are integral and $e^{-2w_i}\le e^{-2h}=|z|$ for $i=1,2$. Hence the
leading coefficient attains the bound on every bracket, and
\[
 \|[ij]\|_w=e^{d_{ij}},\qquad \|V\|_w=e^q,\qquad
 \|U\|_w=e^p .
\]
For a wire of index $n$ the pure first-row coefficient is the
$n$th power of that coefficient of the bracket and there are at
most $(n+1)^2$ weight blocks. The maximum and sum bounds show that
$F^Q$ has the prescribed lengths.

We also need the cancellation estimate
\begin{equation}\label{eq:fourcancel}
                        \|U-zV\|_w\le e^q R .
\end{equation}
The pure first-row term cancels. Every other coefficient of $zV$
has weighted absolute value at most $e^q|z|e^{-2\delta}$. For $U$,
if both rows at $1,2$ are first rows, the factor $[12]$ contributes
$|z|$ and at least one of the two other rows costs a factor at most
$e^{-2\delta}$. If a second row occurs at $1$ or $2$ it alone costs
a factor at most $e^{-2h-2\delta}$. Equation~\eqref{eq:fourrad}
now gives \eqref{eq:fourcancel}.

\begin{lem}[The induced operation on arrays]\label{l:fourlift}
Let $A(t)$ be a polynomial array over $K$ of degree at most $r$.
Write $A_n(t)=\pow{A(t)}n$ and define
\begin{equation}\label{eq:fourJ}
  (\mathcal J_R Q)(A(z))=
   \lim_{n\to\infty}
    \left(\max_{0\le j\le rn} R^j Q((D_j A_n)(z))\right)^{1/n}.
\end{equation}
The limit exists and equals $Q_{F^Q}(A(z))$. Its restriction to
scalars is the original absolute value. In particular division by
the absolute value of a common denominator gives a well-defined
integral character $\mathcal J_R Q$ on $K(z)$-arrays.
\end{lem}
\begin{proof}
Put $m=rn$ and form the invariant state
$Y_n=V^m A_n(U/V)$ by interpreting each coefficient of $A_n$ as
a multiplicity array. Thus the simple degree is $m$ at each site.
The polynomial powers in the brackets are taken in the symmetric
algebras, while $A_n$ uses grouped tensor powers. By
Lemma~\ref{l:fourprofile}, applied to $F^Q$ with $B=1$,
\begin{equation}\label{eq:fourliftfirst}
 Q_{F^Q}(A(z))^n\le e^{-mq} F^Q(Y_n)
       \le(m+1)^4 Q_{F^Q}(A(z))^n.
\end{equation}

Let $M_n$ denote the maximum under the root in \eqref{eq:fourJ}.
Over $K(z)$ expand the same state after the substitutions of rows
in the construction of $F^Q$. Its Taylor expansion is
\[
      \sum_{j=0}^m V^{m-j}(U-zV)^j\bp (D_j A_n)(z),
\]
with $U,V$ here evaluated on the substituted rows. The scalar
polynomial in the $j$th summand has weighted coefficient bound
$e^{mq}R^j$ by \eqref{eq:fourcancel}. For each tuple of weights there
is only one monomial in the simple factors. Subadditivity on its
multiplicity array therefore bounds the weighted block value by
$(m+1)e^{mq}M_n$. Summing at most $(m+1)^4$ blocks gives
\begin{equation}\label{eq:fourliftupper}
                    e^{-mq}F^Q(Y_n)\le(m+1)^5 M_n .
\end{equation}

For the reverse bound choose $i$ with $s_i=\delta$ and keep only
the first rows at the other sites. Let $X,Y$ denote the variables
at site $i$. Now $V(X,Y)=X+cY$ and $U(X,Y)=zX+uY$, since the
first-row values are exactly $1,z$. We have $|c|\le1$. Write
$\eta=u-zc$. The determinant computation in
Lemma~\ref{l:fourjets} gives $|\eta|$ equal to the product of the
three absolute bracket values on the other first rows. This is $1$
if $i=1,2$ and $|z|$ if $i=3,4$, since $12$ is the only pair with
a possibly nonunit determinant. In either case
\[
                        e^{-2w_i}|\eta|=R .
\]
Write the resulting form as $\sum_{l=0}^m X^{m-l}Y^l E_l$ with
multiplicity arrays $E_l$. These are weight blocks of the substituted
state, so $e^{mq-2w_i l}Q(E_l)\le F^Q(Y_n)$.
After setting $X=1-cY$ the form becomes $A_n(z+\eta Y)$.
The coefficient of $Y^j$ gives
\[
 \eta^j(D_j A_n)(z)=
   \sum_{l=0}^j\binom{m-l}{j-l}(-c)^{j-l} E_l.
\]
Every scalar multiplier on the right is integral. Multiplying the
value bound by $e^{-2w_i j}$ and using $w_i\ge0$ yields
\[
 R^j Q((D_j A_n)(z))
 \le\sum_{l=0}^j e^{-2w_i l}Q(E_l)
 \le(m+1)e^{-mq}F^Q(Y_n).
\]
Together with \eqref{eq:fourliftfirst} and \eqref{eq:fourliftupper}
these estimates give the limit, also for zero or constant arrays.

For a nonzero scalar polynomial $P$ factor
$P(t)=a\prod_l(t-\lambda_l)$ over $K$. The coefficient of $w^j$
in $P(z+w)$ is a sum of products obtained by omitting $j$ factors
from $P(z)$. Each omitted factor has absolute value at least $R$
by \eqref{eq:fouradmissible}. Thus $R^j|(D_jP)(z)|\le|P(z)|$
by the ultrametric inequality. Apply this to $P^n$ and use equality
at $j=0$. It follows that \eqref{eq:fourJ} preserves scalar norms.
The assertion for rational arrays follows by scalar covariance of
$Q_{F^Q}$ and the fact that $z$ is transcendental.
\end{proof}

\subsection{The fiber and its uniqueness locus}
We can now separate the scalar constraint from the condition on
multiplicity arrays. The latter can be expressed by inequalities
for individual polynomials or by a retraction defined using powers.

\begin{thm}[Four-site characters over the cross-ratio field]\label{th:fourfield}
Fix a tree pseudometric $d$ ordered as in \eqref{eq:fourpq}.
Give the character spaces the pointwise topology. The map
$F\mapsto Q_F$ is a homeomorphism from the characters with lengths $d$
onto the integral characters $Q$ on $K(z)$ whose absolute value
satisfies \eqref{eq:fouradmissible} and which, for every four-site
polynomial array $A(t)$ over $K$ of degree at most $r$, satisfy
\[
 R^j Q((D_j A)(z))\le(r+1)Q(A(z))
 \qquad (r\ge0,\ 0\le j\le r).
\]
Its inverse is $Q\mapsto F^Q$.
For each allowed absolute value and each $f\in\Delta_4(\V)$,
the set of all integral extensions of $f$ to $K(z)$ with this
absolute value is nonempty, and $\mathcal J_R$ of \eqref{eq:fourJ}
is a continuous retraction onto the subset satisfying these
inequalities. This subset parametrizes the entire fiber over $(f,v)$
for the unique invariant valuation $v$ with the given distances and
absolute value on $K(z)$.
\end{thm}
\begin{proof}
Necessity follows from \eqref{eq:fourbase} and
Lemma~\ref{l:fourjets}. Lemma~\ref{l:fourprofile} gives injectivity
for fixed $d$. For any $Q$ satisfying the displayed inequalities,
apply them to $A_n(t)$ of degree at most $rn$. The maximum in
\eqref{eq:fourJ} is at most $(rn+1)Q(A(z))^n$ and its term at
$j=0$ is $Q(A(z))^n$. Lemma~\ref{l:fourlift} gives
$Q_{F^Q}=Q$ on polynomial arrays and hence on rational arrays.

For any allowed absolute value and any prescribed $f$, first use
Proposition~\ref{p:treeextension} to get an integral extension $Q$.
The construction gives $F^Q$ with the prescribed distances and
ordinary character. By Lemma~\ref{l:fourlift} the new restriction
$Q_{F^Q}=\mathcal J_R Q$ has the prescribed scalar norm. Thus the
invariant valuation exists. By Lemma~\ref{l:fourprofile} any two
such valuations arising from characters agree, and by
Proposition~\ref{p:invval} every invariant valuation arises this way.
The newly obtained character $Q_{F^Q}$ satisfies the inequalities by
necessity. We have just proved that $\mathcal J_R$ fixes each such
character, which is the retraction assertion.

Continuity of $F\mapsto Q_F$ follows from Theorem~\ref{th:canonical}.
For fixed $d$ and a state $T$, the coefficients in the substituted
array defining $F^Q(T)$ belong to $K(z)$ independently of $Q$.
The finite maxima and sums in the weighted construction are continuous
in $Q$. By Lemma~\mbox{4.2~\cite{companion1}} their roots give the same value as
a supremum of lower bounds and an infimum of upper bounds. This proves
continuity of $Q\mapsto F^Q$ and of the composite $\mathcal J_R$.
\end{proof}

The Taylor inequalities recover the original character completely
when the radius equals the distance to the nearest constant. In this
case even the values on multiplicity arrays admit a formula in terms
of ordinary tensors.

\begin{cor}[Uniqueness at the limiting radius]\label{c:foursaturation}
Fix $f$ and $v$ as in Theorem~\ref{th:fourfield}. If $\rho=R$ in
\eqref{eq:fourradiuscondition}, the fiber over $(f,v)$ consists of
one character. More strongly, if a labelled point of the tree lies
on the path between two other labels, the fiber over $(f,d)$ is a
singleton, without specifying $v$.
\end{cor}
\begin{proof}
Choose $\lambda\in K$ with $|z-\lambda|=R$.
For each polynomial array $A$ of degree at most $r$ write
\[
 A_n(t)=\sum_{j=0}^{rn}(t-\lambda)^j M_{n,j},\qquad
 P_n=\max_{0\le j\le rn} R^j f(M_{n,j}).
\]
For a character $Q$ in the image of Theorem~\ref{th:fourfield},
subadditivity gives $Q(A(z))^n\le(rn+1)P_n$. For the reverse
comparison expand $A_n$ about $z$ and re-expand each $(t-z)^l$
about $\lambda$. This gives
\[
 M_{n,j}=\sum_{l=j}^{rn}\binom lj(\lambda-z)^{l-j}(D_l A_n)(z).
\]
The binomial coefficients are integral, so by the Taylor inequalities
\[
 R^j f(M_{n,j})\le\sum_{l=j}^{rn}R^l Q((D_l A_n)(z))
          \le(rn+1)^2 Q(A(z))^n.
\]
It follows that $Q(A(z))=\lim_n P_n^{1/n}$. Clearing denominators
shows that the whole of $Q$ is determined. This proves the first
assertion, including existence by Theorem~\ref{th:fourfield}.

If a labelled point lies on the path between two others, one of the
$s_i$ vanishes. Indeed $s_i$ is the minimum of
$(d_{ij}+d_{il}-d_{jl})/2$ over distinct $j,l$ other than $i$,
since the expression equals $s_i$ when one is its partner and
$s_i+h$ when both are on the opposite side. Hence $\delta=0$
and $R=|z|$. Taking $\lambda=0$ in the preceding formula shows
that the polynomial values are fixed by $f,d$. The same formula
for scalar polynomials fixes the norms used to clear denominators.
Lemma~\ref{l:fourprofile} proves the stronger uniqueness assertion.
\end{proof}

For a star with all four arms equal to one, the radius is $e^{-2}$.
In the four-site construction of Proposition~\ref{p:cross}, the
parameter $\delta_4\in(0,2)$ gives
$|z-(1-a_4)|=e^{-\delta_4}$ by the computed leading coefficient
and \eqref{eq:fourbase}. This is $\rho$ since it is less than one.
Thus those examples lie strictly outside the limiting-radius case.
For $R<\rho$, Theorem~\ref{th:fourfield} reduces uniqueness to whether
the retraction on extensions of a fixed ordinary character has a
single value. We have not proved this last assertion in general.

\subsection{Changing the radius and contracting the fiber}
There is a useful comparison even away from the uniqueness locus.
Keep the scalar absolute value fixed and vary the lengths of the four
outer segments. This varies the radius in \eqref{eq:fourJ} and
compares every possible extension to a common largest one.

\begin{cor}[A contraction of the four-site fiber]\label{c:fourcontract}
Fix a nonarchimedean absolute value on $K(z)$ trivial on $K^\times$
with $|z|\le1$ and $|1-z|=1$. Put
$\rho=\min_{\lambda\in K}|z-\lambda|$ and fix $f\in\Delta_4(\V)$.
On the space of all integral extensions of $f$ with this scalar
absolute value, \eqref{eq:fourJ} defines a jointly continuous family
$\mathcal J_a$ for $0<a\le\rho$, extending to $\mathcal J_0$ equal
to the identity. In the pointwise order,
\[
 Q\le\mathcal J_aQ\le\mathcal J_bQ\quad(0\le a\le b\le\rho),
 \qquad \mathcal J_a\mathcal J_b=\mathcal J_{\max(a,b)} .
\]
The map $\mathcal J_\rho$ is constant. Its value is the greatest
extension in the pointwise order.

Every fiber of $F\mapsto(f,v_F)$ for four sites and
$\mathrm{SL}_2$ admits a strong deformation retraction onto its
pointwise greatest character $F_{\max}$. The values of any fixed
state on the fiber form a compact interval. If $b_i$ bounds the
simple indices at site $i$ of $T$, then for every $F$ in this fiber
\begin{equation}\label{eq:fourwidth}
 F(T)\le F_{\max}(T)\le (\rho/R)^{\min_i b_i} F(T),
\end{equation}
where the labels are ordered as in \eqref{eq:fourpq} and the scalar
norm is the restriction of $e^{-v_F}$ to $K(z)$.
\end{cor}
\begin{proof}
The argument at the end of Lemma~\ref{l:fourjets} shows that the
minimum defining $\rho$ exists. It is strictly positive since $z$
is transcendental. For $0<a\le\rho$ set
\[
 h=-\tfrac12\log |z|,\qquad
 s_1=s_2=s_3=s_4=\tfrac12\log(|z|/a).
\]
These nonnegative lengths give a tree with $R=a$. Thus
Theorem~\ref{th:fourfield} applies for every such $a$. The formula
\eqref{eq:fourJ} depends on the tree only through $a$. In particular
$\mathcal J_a$ fixes exactly those extensions satisfying
\eqref{eq:fourjets} with $R=a$. These sets of fixed points decrease
as $a$ increases. Moreover the maximum in \eqref{eq:fourJ} contains
the term $Q(A(z))^n$, and every term is increasing in the weak sense
in both $a$ and the character in the pointwise order. The same order
relations hold for rational arrays by clearing a common denominator,
since the scalar norms agree.

If $0\le a\le b\le\rho$, the nesting gives
$\mathcal J_a\mathcal J_bQ=\mathcal J_bQ$. Applying $\mathcal J_b$
to $Q\le\mathcal J_aQ\le\mathcal J_bQ$ and using idempotence gives
$\mathcal J_b\mathcal J_aQ=\mathcal J_bQ$. At $a=\rho$ the tree just
constructed satisfies the hypothesis of
Corollary~\ref{c:foursaturation}. Hence the image consists of one
extension $Q_{\max}$, which dominates all the others.

For fixed positive $a$ continuity follows from
Theorem~\ref{th:fourfield}. If $A(t)$ has degree at most $r$, the
indices in the maximum for $A_n$ are at most $rn$. Comparing the
individual weights gives
\[
 (\mathcal J_aQ)(A(z))\le(\mathcal J_bQ)(A(z))
      \le (b/a)^r(\mathcal J_aQ)(A(z))
      \qquad(0<a\le b\le\rho).
\]
This gives joint continuity at every positive radius. At the other
endpoint, the identity $A_n(z+w)=\pow{A(z+w)}n$ and expansion by
words give
\[
 Q(A(z))\le(\mathcal J_aQ)(A(z))
       \le \sum_{j=0}^r a^j Q((D_j A)(z)).
\]
Indeed the weighted value of each coefficient of $A_n(z+w)$ is
bounded by the sum of the products for the words contributing to
it, by subadditivity and multiplicativity. Summing over all words
gives the $n$th power of the right side. Every term $Q((D_jA)(z))$
is bounded uniformly in $Q$ by the sum of its scalar entry norms
by \eqref{eq:treebounds}. The upper bound therefore converges
uniformly to $Q(A(z))$ as $a$ decreases to zero. Division by the
fixed absolute value of a common denominator proves joint continuity
on every rational array.

For a prescribed fiber over $(f,v_F)$ use the homeomorphism in
Theorem~\ref{th:fourfield}. The corresponding extensions are exactly
the fixed points of $\mathcal J_R$. The maps
$\mathcal J_{(1-t)R+t\rho}$, $0\le t\le1$, preserve this subspace
by the composition identity. They start at the identity there, end
at $Q_{\max}$ and fix $Q_{\max}$ throughout. To see the order bound
on the corresponding states, take a component of $\pow Tn$ as in
Lemma~\ref{l:fourprofile}. Its polynomial degree is at most
$\min_i a_i\le n\min_i b_i$, by the degree calculation for $B$ in
Lemma~\ref{l:fourblocks}. Apply the comparison of radii $R,\rho$
to this polynomial. The factor $c$ is the same for both characters,
so the maxima $m_n$ in the proof of Lemma~\ref{l:fourprofile} are
ordered and differ by at most a factor
$(\rho/R)^{n\min_i b_i}$. Taking roots and limits proves
\eqref{eq:fourwidth}, with the zero state treated separately.
This identifies the endpoint with a greatest character. The fiber
is compact by Proposition~\ref{p:invval} and path connected by the
contraction. Continuous evaluation therefore gives a compact interval.
\end{proof}

In particular, uniqueness for every four-site fiber over $(f,v)$
for $\mathrm{SL}_2$ is equivalent to uniqueness of integral
extensions of that $f$ to $K(z)$ for every nonarchimedean absolute
value trivial on $K^\times$. One implication follows from
Theorem~\ref{th:fourfield}. For the other, under the scalar
normalization of Corollary~\ref{c:fourcontract}, uniqueness on all
trees makes each $\mathcal J_a$ constant for $a>0$. Passage to
$a=0$ makes the identity constant. For an arbitrary absolute value
use the generator $1/z$ if $|z|>1$, and $1-z$ if $|1-z|<1$.
In the first case $|1-1/z|=1$ and in the second $|z|=1$ by the
ultrametric inequality. These choices cover the cases outside the
normalization and leave $K(z)$ unchanged.

\begin{proof}[Proof of Theorem~\ref{N}]
Theorem~\ref{th:fourfield} identifies the entire fiber at the
specified distances and scalar norm. The permissible radii satisfy
$R\le\rho$ by \eqref{eq:fouradmissible}. The interval and deformation
statements are Corollary~\ref{c:fourcontract}. At equality the
retraction to the admissible subset is already the constant map
of that corollary, as also proved in Corollary~\ref{c:foursaturation}.
\end{proof}

\section{A reduction to valued extensions in type A}\label{s:liftreduction}
The field of Borel invariants in Section~\ref{s:boreltest} bounds the
number of parameters needed to distinguish characters with a fixed
valuation. In type A we can also run the argument in reverse. We
will prescribe the values of independent flag coordinates, realize
numerators and denominators by invariant states, and make a chosen
coefficient dominate all the others. If two extensions differ on an array, this construction distinguishes them even when they agree on every scalar.

Throughout, $K$ is algebraically closed of characteristic zero,
$k\ge3$, and $f\in\Delta_k(\V)$. A valued extension has a real-valued
nonarchimedean absolute value trivial on $K^\times$. We allow the
trivial absolute value on the entire extension. We first work with
$G=\mathrm{SL}_m$, $m\ge2$, and take $B\subset P=G^k$ to be the product
of the lower triangular Borel subgroups. As before $X=P/H$ with
$H=\operatorname{diag}G$. Set
\begin{equation}\label{eq:flagcount}
        D(m,k)=(k-2)\binom{m-1}{2}+(k-3)(m-1).
\end{equation}

\subsection{Determinants of flags and a rational section}
We use the vertex functions of Fock and Goncharov
\cite[\S9, formula following (9.4) and Figure~9.6]{GradFG}, up to
inversion and choices of signs. For the other coordinates we compare
all remaining flags with the third flag along the same pair of
opposite flags. These ratios use the edge determinants of
\cite[\S9, Figure~9.7]{GradFG}. We give the elimination explicitly
because the converse direction requires actual frames over a possibly
nonclosed field at every tuple of nonzero coordinates.

For $i=3,\ldots,k$ and $a,b,c\ge0$ with $a+b+c=m$, stack the first
$a$ rows of $g_1$, the first $b$ rows of $g_2$ and the first $c$ rows
of $g_i$, in that order. Write $\Delta^{i}_{abc}$ for the determinant
with the following constant sign convention. Let $J$ be the matrix
with rows $e_m^t,e_{m-1}^t,\ldots,e_1^t$, changing the last row by
a sign if necessary to give determinant one. Choose the sign of
$\Delta^i_{abc}$ so that at $g_1=1,g_2=J$ it equals
\[
       D^i_{a,c}=\det g_i[1,\ldots,c\mid a+1,\ldots,a+c],
                   \qquad D^i_{a,0}=1 .
\]
Expansion along the first $a+b$ rows shows that exactly these columns
remain and that the required multiplier is a sign.

Each determinant is unchanged by common right multiplication. Under
left multiplication by $B$ it acquires the product of the first
$a,b,c$ diagonal entries at the three respective sites. Therefore
the following functions are $B$-invariant, since at each site the
multisets of prefix lengths above and below the fraction bar agree.
Use one function for each $i=3,\ldots,k$ and $a,b,c>0$ of sum $m$,
\begin{equation}\label{eq:flagvertex}
 z^i_{abc}=
 \frac{\Delta^i_{a+1,b-1,c}\Delta^i_{a,b+1,c-1}
                        \Delta^i_{a-1,b,c+1}}
      {\Delta^i_{a-1,b+1,c}\Delta^i_{a,b-1,c+1}
                        \Delta^i_{a+1,b,c-1}} .
\end{equation}
In addition, for $i=4,\ldots,k$ and $1\le a\le m-1$, put
\begin{equation}\label{eq:flagedge}
 u^i_a=
   \frac{\Delta^i_{a,m-a-1,1}\Delta^3_{a-1,m-a,1}}
        {\Delta^i_{a-1,m-a,1}\Delta^3_{a,m-a-1,1}} .
\end{equation}
There are $\binom{m-1}{2}$ positive compositions of $m$ into three
parts, by choosing two cuts among $m-1$ positions. Hence the total
number of functions is $D(m,k)$.

\begin{prop}[The field and its coordinates]\label{p:flagfield}
The functions \eqref{eq:flagvertex} and \eqref{eq:flagedge} form an
algebraically independent generating set of $K(X)^B$ over $K$.
Their joint map on frames admits a section on the entire coordinate
torus, defined over $K$, on which every determinant above is nonzero.
\end{prop}

\begin{proof}
Let the prescribed values be nonzero elements of a field extension
of $K$. Set $g_1=1,g_2=J$ and specify $D^i_{0,c}=1$ for
$0\le c\le m$. Take $D^3_{a,1}=1$ for $0\le a<m$. For $i\ge4$
set $D^i_{a,1}=u^i_aD^i_{a-1,1}$ successively, with $a$ increasing
from $1$ to $m-1$. This gives \eqref{eq:flagedge}. To prescribe
\eqref{eq:flagvertex}, proceed in order of increasing $c$ from $1$
to $m-2$. At this stage take $a=1,\ldots,m-c-1$ in increasing order
and $b=m-a-c$. Define
\[
 D^i_{a,c+1}=
  \frac{D^i_{a+1,c}D^i_{a,c-1}D^i_{a-1,c+1}}
       {z^i_{abc}D^i_{a-1,c}D^i_{a+1,c-1}} .
\]
Indeed this is the vertex identity solved for that minor. The only
term on the right with second index $c+1$ has smaller first index
and is already known. Induction gives all the required values, each
nonzero.

For each $i\ge3$ we construct an upper unitriangular matrix with the
specified minors. In row $s$ set the entries before column $s$ to
zero. For $a=0,\ldots,m-s$, solve successively for the entry in
column $a+s$ by expansion of $D^i_{a,s}$ along the last row.
Its coefficient is $D^i_{a,s-1}\ne0$ and all other entries used
have already been set. At $a=0$ the entry is one by the imposed
leading minors. This constructs the unique such matrix, including
determinant one at $s=m$. Every denominator in the recursion is
nonzero on the coordinate torus, since each specified minor is a
Laurent monomial in the parameters. We have obtained the section and
hence algebraic independence.

To verify generation, view an element of $K(X)^B$ on $P$ by pullback.
We show that over $K$ every tuple in the nonempty open set on which
all the determinants are nonzero is equivalent to the section at
its own coordinates. Left lower triangular transformations preserve
the successive row spans. The determinants with $c=0$ express that
the first two row flags are opposite. More explicitly, if their
prefix spaces are $F_a,F'_b$, then $F_a\oplus F'_{m-a}=K^m$.
The lines $F_a\cap F'_{m-a+1}$ have dimension one, since the two
spaces sum to the full space, and each line meets $F_{a-1}$ trivially.
Taking a nonzero vector in each line in order gives a basis adapted
to the first flag and, in reverse order, to the second. Rescale
one vector to make the basis matrix have determinant one. Common
right multiplication by its inverse and left lower triangular
changes of determinant one therefore bring the first two matrices
to $1,J$.

For $i\ge3$ the leading minors are nonzero, so lower triangular
elimination makes $g_i$ upper unitriangular. At stage $s$ the pivot
before row rescaling is the ratio of successive leading minors, as
follows by taking determinants of the triangularized leading squares.
The total lower triangular change has determinant one because the
original and final matrices do. The entries $x_j$ of the first row
of $g_3$ are all nonzero by the minors with $c=1$. Multiply on the
right by the diagonal with entries $t/x_j$, choosing
$t^m=\prod_j x_j$ in $K$. Undo the resulting diagonal changes on
the first two frames by left multiplication, using that conjugation
by $J$ preserves the diagonal. At the other sites rescale each row
to restore diagonal entries one. Each rescaling has determinant one
and the first row at site three is now all ones. The section's
normalizations hold and the two recursions prove uniqueness in this
form. The extraction of $t$ was used only to compare orbits over $K$.

Finally a rational invariant need not be defined on the fixed
section. Choose a point of the open set at which the invariant is
defined. Translate the section by a fixed left and right change
taking the normalized tuple for this point to the point itself.
The invariant composed with this translated section is a rational
function of the parameters, defined on a nonempty open subset of
their torus. Its pullback agrees with the original invariant wherever
both are defined on the specified open set, since the points are
in the same orbit. Density proves equality in the function field.
This proves generation also when the coordinate list is empty,
in which case the section is a single tuple.
\end{proof}

For $G=\prod_{\nu=1}^s\mathrm{SL}_{m_\nu}$ the construction applies
in each factor separately. The open sets and sections multiply, and
the orbit argument works simultaneously in each factor. Consequently
the union of the lists generates a purely transcendental field of
degree
\begin{equation}\label{eq:flagproductcount}
                   D=\sum_{\nu=1}^s D(m_\nu,k).
\end{equation}
This direct argument also shows that algebraic relations among
prescribed nonzero parameter values create no exception to the
existence of frames.

\subsection{Encoding an array in an invariant tensor}
We next explain why rational coordinates on a quotient produce a
test of spectral uniqueness. The key property of each numerator and
denominator above is that they use the same exterior powers at every
site. Thus powers of the two can be combined homogeneously even when
the field elements being prescribed have very different absolute
values.

For a factor $\mathrm{SL}_m$ write $W=K^m$ and use the cocharacter
\[
        d_m(S)=\operatorname{diag}(S^{m-1},S^{m-3},\ldots,S^{1-m}).
\]
The diagonal exponents sum to zero. In $\bigwedge^a W$ the largest
exponent is $\sum_{j=1}^a(m+1-2j)=a(m-a)$, attained only at
$e_1\wedge\cdots\wedge e_a$, with the empty wedge allowed. In a
product of groups take the indicated cocharacter in each factor.
In tensor products of these exterior powers the maximal exponents
add and the maximal weight space is still a line. Call the
coefficient along the corresponding basis vector the top coefficient.

\begin{lem}[A dominating coefficient]\label{l:flagencode}
Let $G=\prod_{\nu=1}^s\mathrm{SL}_{m_\nu}$, let $D$ be as in
\eqref{eq:flagproductcount}, and let $E/K$ be a valued extension.
Fix $c_1,\ldots,c_D\in E^\times$ and a nonzero $k$-site array $U$
with entries in $K(c_1,\ldots,c_D)$. There are a constant invariant
state $T$, a tuple $h\in P(E)$, an integer $N\ge0$, a scalar
$\alpha\in E^\times$ and a constant $C\ge0$ such that, writing
$g_i(S)=d(S)h_i$ for the product cocharacter, every integral extension
$Q$ of $f$ to $E$ satisfies
\begin{equation}\label{eq:flagerror}
  0\le\frac{F_{g(S),Q}(T)}{|S|^N}-|\alpha|Q(U)
       \le C|S|^{-1} \qquad (S\in E^\times,\ |S|\ge1).
\end{equation}
At each site $T$ may be taken in a simple representation tensored
with a trivial multiplicity space.
\end{lem}

\begin{proof}
For $a+b+c=m$, the equivariant exterior coproduct sends the fixed
volume vector $e_1\wedge\cdots\wedge e_m$ to the sum
\[
       \sum_{I,J',L'} \operatorname{sgn}(I,J',L')\,
                     e_I\otimes e_{J'}\otimes e_{L'} .
\]
The indices form an ordered partition of the standard basis indices
of sizes $a,b,c$, each list increasing. The sign is that of the
concatenation and $e_I$ denotes the wedge in the given order.
Equivariance follows by applying the same alternating formula to
arbitrary vectors before taking the top exterior power. Place the
three factors at sites $1,2,i$ with unit factors elsewhere. After
the frame change, the top coefficient of each summand is its sign
times three minors with the indicated column sets. Summing is the
Laplace expansion of the stacked determinant. Multiplying the
state by the chosen constant sign gives precisely $\Delta^i_{abc}$.

Products of the determinants are realized by grouped products of
these states, since the top coefficient is multiplicative on these
products. Thus each coordinate from Proposition~\ref{p:flagfield}
is the ratio of top coefficients of two states $B_j,A_j$ respectively.
Their representations agree after reordering the factors at each
site by equality of the multisets of exterior degrees. These
permutations preserve the top vectors. Use the section at the
prescribed tuple $c$ to fix $h$. With $b_j$ the top coefficient
of $h A_j$, the corresponding coefficient of $h B_j$ is $c_j b_j$,
where $b_j\ne0$.

Clear a common denominator to write
\[
     b U=\sum_{\mathbf p} c_1^{p_1}\cdots c_D^{p_D}M_{\mathbf p},
         \qquad b\in K(c_1,\ldots,c_D)^\times ,
\]
with finitely many constant arrays $M_{\mathbf p}$ and nonnegative
integer exponents. Pick $r_j\ge\max_{\mathbf p}p_j$ for each $j$.
Form the sum of states in a single fixed format
\[
 T=\sum_{\mathbf p}
   \left(\mathop{\boxtimes}_{j=1}^D
          \left(B_j^{\bp p_j}\bp A_j^{\bp(r_j-p_j)}\right)\right)
                  \bp M_{\mathbf p}.
\]
Zero powers and empty products denote the unit. Each summand is
invariant, because the ordinary factors carry trivial representations.
Projecting $hT$ at all sites onto the top coordinates of the
representation factors leaves the array
$\alpha U$, where $\alpha=b\prod_j b_j^{r_j}\ne0$.

For the optional simple factors, decompose each representation
before the multiplicity spaces into simple summands over $K$, using
\cite[Theorem~22.42]{MilneAG}. Each summand is stable under the
cocharacter, so the unique top line belongs to just one summand.
Project equivariantly onto this summand. The projection commutes
with $h_i$ after scalar extension and preserves the top coefficient,
since it fixes the top line and preserves every other weight space.
Take a constant weight basis in the retained summand starting with
the original top vector. This proves the assertion on representations.

Let $N$ be the sum of the maximal exponents. In $g(S)T$ the top
array is $S^N\alpha U$ and each other entry is a fixed entry of
$hT$ multiplied by $S^w$ for an integer $w\le N-1$. Constant
projection and reinsertion show that the array supported only on
the top coordinates has price $|S|^N|\alpha|Q(U)$, a lower bound
for the full array. By ordinary subadditivity and the entry bound,
the remaining array costs at most $C|S|^{N-1}$, where $C$ is the
sum of the absolute values of its corresponding entries before
scaling. This proves \eqref{eq:flagerror} with $C$ independent of $Q$.
\end{proof}

\subsection{An equivalence for each product of special linear groups}
Write $\mathcal E_k(f,E)$ for the space of integral extensions to the
valued field $E$. Its elements are compared for one fixed absolute
value at a time. Uniqueness below includes existence by
Proposition~\ref{p:treeextension}. The projection in
Proposition~\ref{p:invval} is considered over the fixed $f$ and all
invariant valuations.

\begin{thm}[Reduction to a rational function field]\label{th:liftreduction}
Let $G=\prod_{\nu=1}^s\mathrm{SL}_{m_\nu}$ with $m_\nu\ge2$ and
let $D$ be given by \eqref{eq:flagproductcount}. The following
conditions are equivalent.
\begin{enumerate}
\item Every fiber over $(f,v)$ in $D_k(G)$ is a singleton.
\item For every absolute value as above on the rational function field
$K(t_1,\ldots,t_D)$ the space $\mathcal E_k(f,K(t_1,\ldots,t_D))$
is a singleton.
\item For every valued extension $E/K$ generated as a field by at
most $D$ elements, $\mathcal E_k(f,E)$ is a singleton.
\end{enumerate}
The third condition permits algebraically dependent generators.
\end{thm}

\begin{proof}
By Proposition~\ref{p:flagfield} and its product version,
$K(X)^B$ is isomorphic over $K$ to the field in the second condition.
For two characters over the same $(f,v)$, their restrictions from
Theorem~\ref{th:canonical} to arrays over this field are integral
extensions with the same absolute value. Transporting the field
and its absolute value along the isomorphism, the second condition
identifies the two restrictions. The weights
$\ell(\lambda)=-v(e_\lambda)$ already agree. The injectivity in
Theorem~\ref{th:boreltest} identifies the characters, and
Proposition~\ref{p:invval} gives existence. The third condition
implies the second by taking the displayed generators.

Assume the first condition. Choose a field as in the third and two
extensions $Q,Q'$. Choose a generating list of nonzero elements,
padding with ones to length $D$ after discarding any zero elements.
If the valuation on $E$ is nontrivial, pick $s\in E^\times$ with
$|s|>1$ by inversion if needed. For a nonzero $E$-array $U$ use
Lemma~\ref{l:flagencode} with $S=s^n$. At each $n$ the two characters
defined by the same frame tuple and the two extensions have ordinary
part $f$. For every regular function $a$ the two scalar norms equal
\[
              \sup_{u\in P(K)} |a(u g(S))|_E
\]
by Lemma~\ref{l:orbitavg}. Taking quotients gives the same valuation
on all of $K(X)$, including when individual evaluations vanish.
Thus the first condition identifies the characters for each $n$.
Apply \eqref{eq:flagerror} to their common value on $T$ and let
$n\to\infty$. Since $\alpha\ne0$, we obtain $Q(U)=Q'(U)$.
Both extensions vanish on the zero array.

If $E$ is trivially valued, $Q$ and $Q'$ are ordinary spectral
characters over $E$, because all local matrices are integral.
Apply the extension assertion of Theorem~\ref{I} over the infinite
base $E$, as proved in Section~\ref{s:extval}, to extend each one
to $E((t))$ with $|t|=e^{-1}$. They still restrict to $f$ on $K$.
Use the same generating list for $E/K$ and the same $U$ over $E$
inside this larger field, now with $S=t^{-n}$. The encoding lemma
only asks that the entries of $U$ belong to the field of the chosen
parameters. The argument with common valuations and the limit
therefore applies without adding $t$ to the list. Restriction back
to $E$ proves equality. This also covers $D=0$, when $E=K$.
\end{proof}

The equivalence concerns all valuations together. In the proof the
common valuation of the two characters can vary with $n$. In
particular, the argument does not assign an arbitrary integral
extension to an arbitrarily prescribed invariant valuation.

\begin{cor}[Universal tests]\label{c:flaguniversal}
For fixed $k\ge3$ and $f$, uniqueness of integral extensions over
every valued field extension of $K$ is equivalent to uniqueness over
all $(f,v)$ for every connected affine algebraic group of finite
type, restricted to $D_k^{\rm inc}(G)$. It suffices to test the
simply connected type A groups $\mathrm{SL}_m$ for all $m\ge2$, or the products
$\mathrm{SL}_3^s$ for all $s\ge1$. For $k\ge4$ the products
$\mathrm{SL}_2^s$ also suffice.
\end{cor}

\begin{proof}
Uniqueness of integral extensions applies in particular to $K(X)$
with its prescribed valuation, giving the group assertion by
Theorem~\ref{th:canonical} and Proposition~\ref{p:invval}.
Conversely the numbers in \eqref{eq:flagproductcount} are unbounded
in each indicated family, since $D(3,3)=1$, $D(2,4)=1$ and
$D(m,3)=\binom{m-1}{2}$. Each individual array uses only finitely
many entries. Restrict two extensions to the valued subfield they
generate over $K$ and choose a group with $D$ at least the number
of entries. Theorem~\ref{th:liftreduction} gives equality there and
hence on the array. This proves the assertion without any hypothesis
on the transcendence degree of the original field.
\end{proof}

\subsection{Two one-parameter witnesses}
The smallest positive values of \eqref{eq:flagcount} occur at three
sites for $\mathrm{SL}_3$ and four sites for $\mathrm{SL}_2$.
There is a short direct realization in each case. It also shows how
all powers of one parameter can be tested in the same group.

For $\mathrm{SL}_3$ take $V=\mathfrak{sl}_3(K)$ with the conjugation
action. The pairing $(X,Y)\mapsto\operatorname{tr}(XY)$ identifies
$V$ with $V^\vee$. Indeed the orthogonal complement of traceless
matrices in all matrices consists of scalars, by testing off-diagonal
matrix units and differences of diagonal units, and its intersection
with $V$ is zero in characteristic zero. Let $A_0,B_0\in V^{\otimes3}$
correspond to the forms
\[
     \operatorname{tr}(XYZ),\qquad\operatorname{tr}(XZY).
\]
Both are invariant by cyclicity of trace. At rank-one arguments
$u_i v_i^t$ the first trace is
$(v_1^tu_2)(v_2^tu_3)(v_3^tu_1)$, by direct multiplication.
The reverse order gives the opposite cyclic product. Their ratio
on generic flags is the classical triple ratio, with the order
fixing the choice of reciprocal
\cite[formula (3.10)]{GradGon}, \cite[p.~5]{GradFG3}.

Given $c\in E$, set $N_i=e_i v_i^t$ with
\[
              v_1^t=(0,1,c),\qquad v_2^t=(1,0,1),
              \qquad v_3^t=(1,1,0).
\]
Each $N_i$ has rank one and square zero. Choose a vector $w$ with
$N_i w=e_i$ and complete $e_i$ to a basis $u,e_i$ of its kernel.
In the basis $w,u,e_i$ the matrix is $E_{31}$. Rescale $u$ to
make the change of basis have determinant one. Its inverse $h_i$
satisfies $h_i^{-1}E_{31}h_i=N_i$. The functional selecting the
$E_{13}$ coordinate is trace against $E_{31}$. Thus the coefficients
of $E_{13}^{\otimes3}$ in $h A_0,h B_0$ are respectively $1,c$.
Conjugation by $\operatorname{diag}(S,1,S^{-1})$ has largest exponent
two, attained only on $E_{13}$. This gives the desired two tensors
even at a nongeneric triple of flags.

For $\mathrm{SL}_2$ use four standard representations and the bracket
notation of Proposition~\ref{p:cross}. Take
\[
        A_0=-[14][23],\qquad B_0=A_0-[12][34].
\]
Choose first rows $(1,0),(0,1),(1,1),(c,1)$, with second row
$(0,1)$ at the first site and $(-1,0)$ elsewhere. The matrices have
determinant one. The first-row determinants for $14,23,12,34$ are
$1,-1,1,1-c$. Thus the coefficients of $X_1X_2X_3X_4$ are again
$1,c$. The diagonal $\operatorname{diag}(S,S^{-1})$ selects just
this coordinate at maximal total exponent four.

In either example, for $bU=\sum_{j=0}^r c^j M_j$ use
$\sum_j(B_0^{\bp j}\bp A_0^{\bp(r-j)})\bp M_j$ with unit factors
at any unused sites. The top array before scaling is $bU$.
The argument of Lemma~\ref{l:flagencode} gives
\eqref{eq:flagerror} with $N=6r$ and $N=4r$ respectively. The
coefficient gap explains why the one-variable tests concern prices
of arrays over a field, even though a single scalar coordinate
already describes the underlying flag parameter.

\begin{proof}[Proof of Theorem~\ref{O}]
Sum \eqref{eq:flagcount} over the factors to obtain
\eqref{eq:flagproductcount}. The first two conditions of
Theorem~\ref{th:liftreduction} give the asserted equivalence.
Corollary~\ref{c:flaguniversal} gives the test in unbounded rank.
\end{proof}

\section{Duality for the range of integral extensions}\label{s:dualext}

We give a comparison problem whose two answers are the largest and
smallest possible values of an array over prescribed scalar and
constant data. A second comparison measures the worst variation over
\emph{all} such data at once. For the invariant valuation map this
second comparison uses one preorder independent of the valuation.
Thus the criteria involve actual inequalities in a semiring and do
not require choosing an extension of the ordinary character.

\subsection{Relative comparisons in a preordered semiring}
Let $S$ be a commutative preordered semiring with $1>0$ and
$u\ge2=1+1$ power universal. Thus for each $x\ne0$ there exists
$m\ge0$ with $x\le u^m$ and $1\le xu^m$
\cite[Lemma~3.29]{Fritz}. Let $B\subseteq S$ be a subsemiring
containing $u$ and carrying the induced preorder. These same
inequalities make $u$ power universal in $B$. Temporarily we write
the semiring product by juxtaposition. All characters are monotone
and preserve zero and one.

For a real character $w:B\to\R_{\ge0}$ put
\[
 \mathcal F_w=\{\varphi:S\to\R_{\ge0}\text{ a character}:
                          \varphi|_B=w\}.
\]
Fritz's extension theorem \cite[Theorem~7.17]{Fritz} gives
nonemptiness. The fiber is compact, since each coordinate $x\ne0$ is
in the compact interval $[w(u)^{-m},w(u)^m]$ and the defining
conditions are closed. Write $B^\bullet=B\setminus\{0\}$. For $x\ne0$
put
\begin{equation}\label{eq:relbounds}
 \begin{aligned}
 L_w(x)&=\sup_{\substack{n\ge1,\ a,b\in B^\bullet\\ b\le x^n a}}
                  \left(\frac{w(b)}{w(a)}\right)^{1/n},\\
 U_w(x)&=\inf_{\substack{n\ge1,\ a,b\in B^\bullet\\ x^n a\le b}}
                  \left(\frac{w(b)}{w(a)}\right)^{1/n}.
 \end{aligned}
\end{equation}
Both sets of comparisons are nonempty by power universality. We keep
the factors $a$ in the order inequalities. Cancelling them in the
semiring would require an additional hypothesis.

\begin{thm}[Fiber extrema]\label{t:dualext}
For every nonzero $x\in S$,
\begin{equation}\label{eq:dualext}
 L_w(x)=\min_{\varphi\in\mathcal F_w}\varphi(x),\qquad
 U_w(x)=\max_{\varphi\in\mathcal F_w}\varphi(x).
\end{equation}
In particular $\mathcal F_w$ is a singleton if and only if for every
$x\ne0$ and every $\epsilon>0$ there are $n\ge1$ and
$a,b,c\in B^\bullet$ with
\begin{equation}\label{eq:fiberunique}
 b\le x^na\le c,\qquad
 \log w(c)-\log w(b)<n\epsilon .
\end{equation}
\end{thm}

The main input is Fritz's comparison theorem
\cite[Theorem~7.15(a)--(b)]{Fritz}. We detail the separation step
since a comparison on a single fiber gives no immediate information
about the tropical tests in that theorem.

\begin{lem}[Approximation by ratios]\label{l:dualapprox}
Let $\mathcal X$ consist of the real characters of $S$ together with
the characters into $(\R_{\ge0},\max,\cdot)$ normalized by
$\varphi(u)=e$. For $x\ne0$ define
\[
 \ell_x(\varphi)=\frac{\log\varphi(x)}{\log\varphi(u)}.
\]
Give $\mathcal X$ the topology of these coordinates. Let $\mathcal Y$
be the analogous space for $B$ and let $\pi:\mathcal X\to\mathcal Y$
be restriction. These spaces are compact Hausdorff and $\pi$ is a
continuous surjection. The functions
$(\ell_b-\ell_a)/n$, $a,b\in B^\bullet$, $n\ge1$, are uniformly
dense in $C(\mathcal Y,\R)$.
\end{lem}
\begin{proof}
This is the compact test spectrum and the approximation argument of
\cite[Proposition~7.9 and proof of Lemma~7.14]{Fritz}, written
with ratios in a semiring. We give the details for $S$.
Nonzero elements have positive values by power universality. Products
of nonzero elements are nonzero since $1\le xu^m$ and $1\le yu^l$
imply $1\le xyu^{m+l}$. Their sums are nonzero as well since
$1\ge0$ implies $x+y\ge x$. Each $\ell_x$ lies in $[-m,m]$.
The coordinate $t=\ell_2\in[0,1]$ distinguishes the two kinds of
characters. At $t>0$ we recover $\varphi(x)=2^{\ell_x/t}$,
and at $t=0$ we recover $\varphi(x)=e^{\ell_x}$. The image in the
product of the compact intervals is cut out by order inequalities,
$\ell_1=0$, $\ell_u=1$, the product rule $\ell_{xy}=\ell_x+\ell_y$
and
\[
 \ell_{x+y}=
 \begin{cases}
 t\log_2(2^{\ell_x/t}+2^{\ell_y/t})&t>0,\\
 \max(\ell_x,\ell_y)&t=0 .
 \end{cases}
\]
These conditions suffice by the recovery formulas, setting the value
at zero equal to zero. They are closed, since the first expression
differs from the maximum by at most $t$. This proves compactness and
the Hausdorff property. The same proof holds for $B$. Restriction is
continuous by the coordinates and surjective by
\cite[Theorem~7.17]{Fritz} for either target. It preserves $t$.

On $\mathcal Y$ the indicated ratios form a rational vector space,
using common denominators and products, and contain the constant
one since $\ell_u=1$. They separate points. To approximate the maximum
of two ratios, first write them with a common integer denominator $n$
and a common semiring denominator $a$, with respective numerators
$b,c$. Then
\[
 \frac{\ell_{b^j+c^j}-\ell_{a^j}}{nj}
\]
differs from their maximum by at most $1/(nj)$, by the addition rule.
Negation gives minima. The uniform closure is therefore a real vector
lattice. To see density directly, for a continuous $h$ and any two
distinct points $y,z$ choose a separating function and rescale and
translate it to agree with $h$ at both points. For $y=z$ use a constant.
Fix $y$. For each $z$ the resulting function is below $h+\epsilon$
on a neighborhood of $z$. Take the minimum for a finite cover to get
a function still equal to $h$ at $y$ and below $h+\epsilon$ everywhere.
It exceeds $h-\epsilon$ near $y$. Taking the maximum over a second
finite cover gives the required uniform approximation in the closure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:dualext}]
We work first in normalized logarithms. For $y\in\mathcal Y$ let
\[
 M_x(y)=\max_{\pi(\varphi)=y}\ell_x(\varphi),\qquad
 m_x(y)=\min_{\pi(\varphi)=y}\ell_x(\varphi).
\]
The maximum is upper semicontinuous and the minimum lower
semicontinuous. Indeed $\{M_x\ge r\}$ and $\{m_x\le r\}$ are images
of compact sets under $\pi$. At a chosen $y_0$ and for $\eta>0$
there is a continuous $h$ on $\mathcal Y$ majorizing $M_x+2\eta$
with $h(y_0)=M_x(y_0)+3\eta$. To construct it, take the constant
$M_x(y_0)+3\eta$ near $y_0$, within the open set
$M_x<M_x(y_0)+\eta$, and raise it to a constant larger than both
this initial constant and $\sup M_x+2\eta$ outside that set. A continuous
cutoff exists because a compact Hausdorff space is normal.

By Lemma~\ref{l:dualapprox} take a ratio
$(\ell_b-\ell_a)/n$ within $\eta$ of $h$. Thus
$\ell_{x^n a}\le\ell_b$ on $\mathcal X$, and the ratio is at most
$M_x(y_0)+4\eta$ at $y_0$. This compares $x^na$ with $b$ under
every real test and every tropical test with $\varphi(u)>1$, since
raising a tropical character to a positive power normalizes it without
changing comparisons. By \cite[Theorem~7.15(a)--(b)]{Fritz}, for every
sufficiently large $j$,
\[
 x^{nj} a^j\le u^{\lfloor n\eta j\rfloor}b^j.
\]
The right side belongs to $B^\bullet$. Its normalized log ratio to
$a^j$ divided by $nj$ is at most $M_x(y_0)+5\eta$ at $y_0$.
For the minimum apply the continuous majorant construction to
$-m_x$ and negate, obtaining a ratio at most $m_x$ everywhere and
at least $m_x(y_0)-4\eta$ at $y_0$. Comparing now in the reverse
order gives
$b^j\le x^{nj}u^{\lfloor n\eta j\rfloor}a^j$, with normalized
ratio at least $m_x(y_0)-5\eta$ at $y_0$.

Evaluating any admissible comparison on the fiber gives the opposite
bounds. Letting $\eta$ tend to zero proves equality in normalized
coordinates for every $y_0$, including tropical ones. At the real
point $y_0=w$, multiply by $\log w(u)$ and exponentiate to obtain
\eqref{eq:dualext}. If the two extrema agree, choose comparisons
approximating them in logs to within $\epsilon/2$ on each side.
Raise both to a common multiple of the lengths, then multiply each
inequality by the other denominator to put them over the same $a$.
This gives \eqref{eq:fiberunique}. Conversely that inequality bounds
the difference of the log values of any two characters in the fiber
by $\epsilon$ at $x$. Agreement at every $x$ is equality.
\end{proof}

\subsection{Simultaneous comparisons}
A stronger statement gives a single comparison that works on the
entire parameter space. It uses the power universal element as a
common scale. For $x\ne0$ set
\[
 \omega(x)=\max_{y\in\mathcal Y}\big(M_x(y)-m_x(y)\big).
\]
The maximum exists by upper semicontinuity when the test space is
nonempty, as it will be in both applications.

\begin{thm}[Uniform comparison]\label{t:dualuniform}
For nonempty $\mathcal Y$ one has
\begin{equation}\label{eq:dualuniform}
 \omega(x)=
 \inf\left\{\frac{r}{n}\ \middle|\
 n\ge1,\ r\in\Z_{\ge0},\ a,b\in B^\bullet,\quad
 b\le x^n a\le u^r b\right\}.
\end{equation}
If every tropical fiber is a singleton, the right side is zero for
every $x\ne0$ exactly when every real fiber is a singleton.
\end{thm}
\begin{proof}
Any displayed comparison gives the bound $r/n$ on the oscillation in
every fiber, since $\ell_u=1$. For the converse fix $\eta>0$. At
each $y$ the proof of Theorem~\ref{t:dualext} gives a pair of actual
comparisons with upper and lower normalized log ratios differing by
less than $\omega(x)+\eta$ there. This persists in a neighborhood
by continuity of the two ratios. Choose finitely many such pairs
covering $\mathcal Y$. Raising them to common lengths and clearing
denominators within each pair gives
\[
 b_i\le x^n a_i\le c_i,\qquad 1\le i\le q .
\]
For every $y$ at least one of these pairs satisfies
$\ell_{c_i}(y)-\ell_{b_i}(y)<n(\omega(x)+\eta)$.

To combine all the pairs, raise them to a further common power $j$,
put $N=nj$, and define
\begin{align*}
 A_-&=\prod_i a_i^j,&
 B_-&=\sum_i b_i^j\prod_{l\ne i}a_l^j,\\
 A_+&=\sum_i a_i^j\prod_{l\ne i}c_l^j,&
 B_+&=\prod_i c_i^j.
\end{align*}
Termwise addition gives $B_-\le x^N q A_-$ and $x^N A_+\le q B_+$.
Thus $b=B_- A_+$, $a=q A_- A_+$ and $c=q^2 B_+ A_-$ satisfy
$b\le x^N a\le c$. For every $i$ the $i$th terms of $B_-$ and $A_+$
give
\[
 \ell_c-\ell_b\le 2\ell_q+j(\ell_{c_i}-\ell_{b_i}).
\]
Here $\ell_q\le\log_2 q$ since $u\ge2$, and it is zero at tropical
points. Taking $j$ large ensures
$\ell_c-\ell_b\le N(\omega(x)+2\eta)$ everywhere on $\mathcal Y$.
Increase $j$ if necessary so that $N^{-1}<\eta$. Set
$r=\lceil N(\omega(x)+2\eta)\rceil$. The comparison $c\le u^r b$
now holds on all tests of $S$. Applying
\cite[Theorem~7.15(a)--(b)]{Fritz} once more yields, for large $h$,
\[
 b^h\le x^{Nh}a^h\le c^h\le u^{rh+\lfloor N\eta h\rfloor}b^h .
\]
The ratio of the overhead exponent to $Nh$ is at most
$\omega(x)+4\eta$. This proves \eqref{eq:dualuniform}. As restriction
preserves $t=\ell_2$, real and tropical points cannot belong to the
same fiber. The last assertion follows.
\end{proof}

The infimum in \eqref{eq:dualuniform} is also a limit over all
positive lengths. Indeed, let $r_n$ be the least admissible integer
$r$ at length $n$. For $x\le u^m$ and $1\le xu^m$ the comparison
$1\le x^nu^{mn}\le u^{2mn}$ gives $0\le r_n\le2mn$.
Multiplying two comparisons shows $r_{n+l}\le r_n+r_l$.
Writing $n=jl+i$ with $0\le i<l$ gives
$\limsup_n r_n/n\le r_l/l$, taking $r_0=0$. Hence
$r_n/n\to\omega(x)$. The analogous fixed-length infima and suprema
in \eqref{eq:relbounds} converge to $U_w(x)$ and $L_w(x)$,
respectively. Indeed before division by $n$, the infimum of the
log ratios is subadditive and the supremum is superadditive by
multiplication, and both are bounded in absolute value by
$mn\log w(u)$ by the power bounds and evaluation on the fiber.

\subsection{Ordinary extensions and the invariant valuation map}
We apply these statements first with a prescribed valued field and
then with a varying invariant valuation. In each case a tropical
character is already determined by its scalar restriction. Indeed
coordinate projection gives a lower bound by every entry, and
inserting the entries from their external direct sum gives the upper
bound by their tropical sum. Thus on a nonzero array $Z$ its value is
$\max_\alpha\varphi(Z_\alpha)$. The hypothesis on tropical fibers in
Theorem~\ref{t:dualuniform} follows whenever $B$ contains the scalar
arrays.

For a fixed valued extension $E/K$ take precisely the semiring $S$ and
the subsemiring $B=S_0$ of Proposition~\ref{p:treeextension}, with
$u=1\oplus1\oplus\tau$ as in its proof. In particular all comparisons
here use integral local maps. For the prescribed $f$ and absolute
value the real character on $B$ is
\begin{equation}\label{eq:dualw}
 w\left(\bigoplus_i a_i T_i\right)=\sum_i|a_i|f(T_i)
 \qquad(T_i\text{ constant}).
\end{equation}
The fiber is exactly the set of integral extensions with those data,
since scalar arrays and constants generate $B$. Hence
\eqref{eq:relbounds} computes the two extrema on any $E$-array,
and \eqref{eq:fiberunique} tests uniqueness for the prescribed pair.
This includes ordinary spectra over a field extension by taking
the trivial absolute value. For a nontrivial absolute value, taking
\emph{all} characters of $B$ in this example also allows varying
the scalar normalization, since the integral preorder alone does
not prescribe the numerical value of $\tau$.

We next construct a single semiring for the varying pairs in
Proposition~\ref{p:invval}. Resume the notation
$X=P/H$, $A=K[X]$, $L=K(X)$ and the hypotheses of
Section~\ref{s:invval}. Start with $k$-site arrays over $A$ with
constant local restrictions. Enlarge their preorder to the smallest
semiring preorder for which every array and each of its translates
under $P(K)$ are mutually comparable in both directions. In other
words one may replace an array by a translate in either direction,
also inside a sum or product, and compose such steps with constant
restrictions. The preorder exists by intersection. Denote the
semiring up to mutual comparison by $S_P$ and let $B_P$ consist of
all classes of external sums $\bigoplus_i a_i T_i$ with $a_i\in A$
and $T_i$ constant, carrying the induced preorder. This is a
subsemiring by distributivity. These comparisons may pass through
arbitrary arrays, even when both endpoints lie in $B_P$.

\begin{lem}[A common comparison order]\label{l:dualinvariant}
If $a_1,\ldots,a_s$ generate $A$ as a $K$-algebra, then
$u=1\oplus1\oplus\bigoplus_j a_j$ is power universal in $S_P$.
Its real characters are the invariant integral characters of
Theorem~\ref{th:canonical}, restricted to regular arrays.
The real characters of $B_P$ are precisely the pairs $(f,v)$ in
Proposition~\ref{p:invval}, acting by \eqref{eq:dualw} with
$|a|=\exp(-v(a))$ for $a\ne0$ and $|0|=0$.
\end{lem}
\begin{proof}
The function sending each nonzero array to one and zero to zero
is a monotone tropical character. Indeed $A$ is a domain, and
translations preserve nonvanishing. Thus no nonzero array becomes
zero in the generated preorder and $1>0$. Each monomial of degree
at most $n$ in the generators can be selected from $u^n$, padding
by ones. To realize a polynomial sum of $l$ such terms one may
multiply by a further power $u^m$ with $2^m\ge l$ to supply
separate copies, and fold with the constant coefficients. The same
method realizes any fixed array by inserting the finitely many terms
of each coordinate separately. This gives the upper power bound.

Project a nonzero array $Z$ to a nonzero entry $b$. Since $P(K)$
acts transitively on $X(K)$, the translates of $b$ have no common
zero. By the Nullstellensatz $1=\sum_i c_i(h_i\cdot b)$ for finitely
many $h_i\in P(K)$ and $c_i\in A$. Folding the external sum of these
terms gives the scalar one. Replacing each translate by $b$ inside
its term and distributing yields
\[
 1\le b\left(\bigoplus_i c_i\right)\le Z u^j
\]
for a sufficiently large $j$, by the upper power bound. This proves
power universality by \cite[Lemma~3.29]{Fritz}.

A real character on $S_P$ is positive on nonzero arrays by these
bounds. It is subadditive on ordinary array sums by folding and
monotone under constant local maps. The proof of
Lemma~\ref{l:localize} therefore applies with zero scalar kernel.
It gives an absolute value on $L$ and a unique character on fractions
monotone under all integral local maps. Invariance passes to fractions
by translating numerator and denominator together. Conversely an
invariant integral character restricts to $A$ and respects every
generating comparison, so the constructions are inverse. Every real
character of $B_P$ extends to $S_P$ by \cite[Theorem~7.17]{Fritz}.
Its values thus have form \eqref{eq:dualw}, and determine $f$ on
constants and $v$ first on regular functions and then on fractions.
Every prescribed pair occurs by Proposition~\ref{p:invval}.
\end{proof}

On framed states the comparison uses the same two extremal values.

\begin{cor}[A criterion on framed states]\label{c:dualframe}
Fix $(f,v)$ and use $w$ of Lemma~\ref{l:dualinvariant}.
For every nonzero invariant state $T$, the least and greatest values
of $F(T)$ above this pair are $L_w(\widehat T)$ and
$U_w(\widehat T)$ in $S_P$. The fiber of
Proposition~\ref{p:invval} is a singleton if and only if
\eqref{eq:fiberunique} holds for every nonzero framed state
$x=\widehat T$ and every $\epsilon>0$.
The map of that proposition is injective on its entire domain if and
only if for every such $x$ and $\epsilon>0$ there are $a,b\in B_P$
nonzero and integers $n\ge1$, $0\le r<n\epsilon$ such that
\begin{equation}\label{eq:dualframe}
                     b\le x^n a\le u^r b\qquad\text{in }S_P.
\end{equation}
\end{cor}
\begin{proof}
Theorem~\ref{th:canonical} identifies evaluation on $x$ with the
coordinate $F(T)$ and makes these coordinates jointly separating.
Apply Theorem~\ref{t:dualext} and then Theorem~\ref{t:dualuniform},
using the tropical entry formula above. In particular a comparison
in \eqref{eq:dualframe} bounds the difference of any two log values
above any one pair by $(r/n)\log w(u)$. Its witnesses do not depend
on the pair. This is a uniform bound after division by $\log w(u)$
and an ordinary uniform log bound on any set where $w(u)$ is bounded.
\end{proof}

There is also a way to compute the same extrema for one prescribed
$(f,v)$ using only integral restrictions over $L$ with its given
absolute value. Apply the first construction of this subsection to
$E=L$ and $x=\widehat T$. It permits every integral extension $Q$,
including those that are not invariant. Such a $Q$ gives a realization
at the generic frame. By Lemma~\ref{l:orbitavg} its invariant character
takes the same value on $\widehat T$, since each translate there acts
by invertible constant maps. On regular scalars the supremum over
translates equals the original absolute value by invariance of $v$,
so the pair remains unchanged. Conversely every invariant character
is among these extensions. The sets of values on the framed state
are therefore identical for the two calculations. This argument
does not identify their values on arbitrary unframed arrays.

\section{Extension, descent and an application to elliptic motives}\label{s:mot}

A character on a small category of realizations can be tested on a
larger category only after one knows that it extends. The inverse
limit in Corollary~\ref{c:pro} leaves this question open. We prove
extension on the subspace invariant under inclusions. We then describe
descent of the full spectrum under Galois extensions of the coefficient
field. These two results allow us to retain rational coefficients in
an application to motivated cycles.

Throughout this section $k\ge2$. We distinguish the coefficient field
in the notation
\[
 D_{k,K}(G)=\Delta_k(\mathsf{Rep}_K G),\qquad
 \mathcal D_k(K)=\Delta_k(\mathsf{Vect}^{\mathrm{fd}}_K).
\]
Here $G$ can be any affine group scheme over $K$. The superscript
$\mathrm{inc}$ denotes invariance under inclusions. We first work over
fields with real nonarchimedean absolute values, including the trivial
one. An extension of valued fields is always isometric.

\subsection{Extending a prescribed integral character}
Suppose that $E\subset L$ are valued fields. An integral character
on $E$ is as in Theorem~\ref{I}, with its scalar values given by the
specified absolute value on $E$. In extending such a character, we
have to preserve its value on every array over $E$. The local matrices
of a restriction over $L$ can contain entries transcendental over $E$.
We will only need to project a finite-dimensional span of coefficients
at each tensor power. The important point is that the operator norm
of the projection stays bounded as the dimension increases.

\begin{lem}[Projection onto the base field]\label{l:motprojection}
Suppose $E$ is complete and $W\subset L$ is a finite-dimensional
$E$-subspace containing $1$. There is an $E$-linear map $p:W\to E$
fixing $E$ with $|p(z)|\le 2|z|$ for all $z\in W$.
\end{lem}
\begin{proof}
Finite-dimensional subspaces over a complete nonarchimedean field are
complete in the induced norm \cite[\S2.3.3, Proposition~4]{BGRMot}.
We include the estimate for the extension of the projection. Start
with the identity on $E$. If $m=\dim_E W-1=0$ we are done. Otherwise
put $c=2^{1/m}$. Suppose the map on a subspace $U$ containing $E$
has norm at most $C$ and take $z\in W\setminus U$. Since $U$ is
complete, it is closed in $L$, so $\delta=\inf_{u\in U}|z-u|>0$.
Choose $u_0\in U$ with $|z-u_0|\le c\delta$ and set $w=z-u_0$.
Extend the map by sending $w$ to zero. For $u\in U$ and $a\in E$
we have $|u+aw|\ge |a|\delta$, by division by $a$ when $a\ne0$.
Consequently
\[
 |u|\le\max\{|u+aw|,|a||w|\}\le c|u+aw|.
\]
The new norm is at most $cC$. After $m$ steps it is at most $c^m=2$.
This proof requires neither a closest point in $U$ nor a projection
defined on all of $L$.
\end{proof}

For an integral character $Q$ and arrays of the same format one has
\begin{equation}\label{eq:motlip}
 |Q(U)-Q(V)|\le Q(U-V)\le\sum_\alpha|U_\alpha-V_\alpha|.
\end{equation}
Indeed folding the external sum gives subadditivity, multiplication by
$-1$ preserves the value, and inserting the individual entries gives
the last bound. In particular, field completion causes no ambiguity.

\begin{thm}[Extension over a valued field]\label{t:motextension}
Every integral character $Q$ on $E$ extends to an integral character
on $L$. For any such extension $Q'$ and any finite family of arrays
$U_j$ over $E$ and scalars $a_j\in L$ one has
\[
 Q'\left(\bigoplus_j a_j U_j\right)=\sum_j |a_j|\,Q(U_j).
\]
\end{thm}
\begin{proof}
First extend $Q$ by continuity, format by format, to the completion
$\widehat E$ using \eqref{eq:motlip}. The two semiring operations are
continuous in the entries, so the character identities pass to the
limit. For a restriction over $\widehat E$, approximate the input
array and all the local matrices over $E$. The latter can be chosen
integral since approximations with error less than one to integral
entries are integral. The corresponding outputs converge to the
given output. Thus monotonicity passes to the limit, as do the scalar
values. The isometry induces $\widehat E\subset\widehat L$, and a
character on $\widehat L$ can be restricted to $L$. It suffices,
therefore, to treat the case of complete $E$.

We verify that the required formula respects the order induced by
all integral $L$-matrices. Suppose
\[
 A=\bigoplus_{j=1}^{u}a_jU_j=(\otimes_{i=1}^k M_i)B,\qquad
 B=\bigoplus_{l=1}^{v}b_lV_l ,
\]
where $U_j,V_l$ are over $E$ and $M_i$ are integral over $L$.
Zero summands can be dropped by projection and reinsertion, and the
claim holds if $A=0$. Assume all the summands are nonzero. Put
$h_i$ equal to the number of entries of $M_i$ and $h=\sum_i h_i$.
We use the monomial expansion from Lemma~\ref{l:localize}, keeping
track of the external summands as well.

In the $n$th power of $A$ collect the words with a fixed count tuple
$\alpha=(\alpha_1,\ldots,\alpha_u)$ into the block $a^\alpha U_\alpha$.
Thus $a^\alpha=\prod_j a_j^{\alpha_j}$ and $U_\alpha$ is the external
sum of all ordered products with these counts, over $E$. Similarly
write $b^\beta V_\beta$ for the blocks of $\pow Bn$. There are at most
$(n+1)^u$ output tuples. Multiplicativity, additivity and the word
expansion give
\begin{align}
 \sum_\alpha |a^\alpha| Q(U_\alpha)&=\left(\sum_j|a_j|Q(U_j)\right)^n,
 \label{eq:motcounts}\\
 \sum_\beta |b^\beta| Q(V_\beta)&=\left(\sum_l|b_l|Q(V_l)\right)^n.
 \notag
\end{align}
The external sum over the words is a direct sum at all sites, even
when several words have the same counts.

Fix $\alpha$. Compose $M_i^{\otimes n}$ with inclusion from the
$\beta$ block and projection to the $\alpha$ block and call the
result $M_{i,\alpha\beta}$. The coordinate orderings can be chosen
using only permutations, so every entry is a degree-$n$ monomial in
the original entries or zero. Collect the positions of each formal
monomial to write
\[
 M_{i,\alpha\beta}=\sum_{\nu_i}m_{i,\nu_i}P_{i,\alpha\beta,\nu_i},
 \qquad |m_{i,\nu_i}|\le1,
\]
where $P_{i,\alpha\beta,\nu_i}$ is a zero-one matrix and there are
at most $(n+1)^{h_i}$ choices. Zero positions may be omitted. With
$\nu=(\nu_1,\ldots,\nu_k)$ and $m_\nu=\prod_i m_{i,\nu_i}$ this gives
\[
 U_\alpha=\sum_{\beta,\nu}
  \frac{b^\beta m_\nu}{a^\alpha}
   \left(\bigotimes_i P_{i,\alpha\beta,\nu_i}\right)V_\beta.
\]
Apply Lemma~\ref{l:motprojection} to the $E$-span of $1$ and the
displayed scalar coefficients. Apply $p$ entrywise to this identity.
The left side is fixed and each array multiplying a scalar on the
right is over $E$. Its $Q$-value is at most $Q(V_\beta)$ since the
zero-one maps are integral. Subadditivity and the norm bound now give
\[
 |a^\alpha|Q(U_\alpha)
 \le 2(n+1)^h\sum_\beta |b^\beta|Q(V_\beta).
\]
Summing over $\alpha$ and using \eqref{eq:motcounts} bounds the
$n$th power of the prescribed value on $A$ by $2(n+1)^{h+u}$ times
that on $B$. Taking $n$th roots and letting $n$ tend to infinity
proves the required order inequality.

Thus the formula is independent of presentations of mutually
restricting arrays. It gives a monotone character on the subsemiring
of classes admitting such a presentation, since concatenation
implements addition and distribution over pairs of blocks implements
multiplication. It preserves zero and one and already prescribes every
scalar of $L$. In particular the subsemiring contains the power universal
element $1\oplus1\oplus\tau$ of Proposition~\ref{p:treeextension}, using
$|\tau|>1$ if possible and $\tau=1$ for the trivial norm. The proof of
power universality there uses only the coordinate projections and
insertions and the scalar magnitudes in $L$. The induced order on the
subsemiring is precisely the one just checked, and $1\ge0$.
Fritz's extension theorem \cite[Theorem~7.17]{Fritz} gives a monotone
character on the whole semiring. Its scalar values are prescribed,
so it is integral and extends $Q$. The formula for any extension is
forced by the two character identities.
\end{proof}

\subsection{Lifting frames along a quotient}
We record the elementary valuation fact used to pass from a scheme
point to a valued point. Any field extension $L/E$ admits a real
nonarchimedean absolute value extending the given one. To see this,
choose a transcendence basis and put the maximum coefficient norm
on polynomials in those variables. This norm is multiplicative by
Gauss's lemma. Indeed, divide each of two nonzero polynomials by a
largest coefficient, then their reductions are nonzero with nonzero
product over the residue field. Extend the norm by quotients to the
rational function field $E_0$. For the algebraic extension $L/E_0$,
choose a valuation ring in $L$ dominating the valuation ring of $E_0$
\cite[Tag~00IA]{StacksMot}. Its intersection with $E_0$ is exactly
that ring, since the inverse of any excluded element belongs to its
maximal ideal. Thus the ordered value group contains the original
additive value group with its given embedding in $\R$. For $z\ne0$
algebraic, the minimum value among the nonzero terms of a polynomial
relation for $z$ occurs at least twice. Subtracting these two values
shows that a positive multiple of the value of $z$ lies in the
original group. Division by that integer embeds the whole group
in $\R$ compatibly with its order, since passing to a common multiple
preserves addition, order and independence of the chosen multiple.
Exponentiating the negative gives the desired absolute value.

\begin{prop}[Extension from a full tensor subcategory]\label{p:motlift}
Let $\mathcal T$ be neutral Tannakian over any field $K$. If
$\mathcal C\subset\mathcal T$ is a full Tannakian subcategory closed
under subquotients, then restriction gives a continuous surjection
\[
 \Delta_k^{\mathrm{inc}}(\mathcal T)\longrightarrow
 \Delta_k^{\mathrm{inc}}(\mathcal C).
\]
If $\mathcal T$ is semisimple this holds for the full spectra.
\end{prop}
\begin{proof}
Choose a fiber functor on $\mathcal T$ and its restriction to
$\mathcal C$. By reconstruction and the quotient criterion
\cite[Theorem~2.11 and Proposition~2.21(a)]{DM}, the inclusion is
inflation along a faithfully flat homomorphism $\pi:G\to H$ of
the corresponding affine group schemes. Fullness and closure under
subobjects are precisely the hypotheses of that criterion here.
For a character invariant under inclusions on $\mathcal C$, use
Theorem~\ref{I} to choose $E/K$, an integral character $Q$ and
$h_1,\ldots,h_{k-1}\in H(E)$ with last frame $h_k=1$.

Form the product over $E$ of the fibers of $\pi_E$ above the
first $k-1$ points. Each fiber is faithfully flat over $E$ by base
change. Their finite product is a nonempty affine scheme, since its
coordinate ring is a tensor product of nonzero $E$-algebras. Taking
a residue field $L$ at a point gives simultaneous lifts $g_i\in G(L)$.
Set $g_k=1$. No finite generation is required. Give $L$ a real
absolute value as above and extend $Q$ by Theorem~\ref{t:motextension}.
Theorem~\ref{I} applied to these frames gives a character on
$\mathcal T$ invariant under inclusions. On an inflated leg the
matrix of $g_i$ is that of $h_i$, so its restriction is the prescribed
character on every state. Restriction is continuous on coordinates
and preserves inclusion invariance by exactness. In a semisimple
category every inclusion splits, including in the full subcategory
under the stated assumptions. This proves the last assertion.
\end{proof}

\subsection{Changing the fiber functor}
There are two distinct uses of a comparison of realizations. A
single tensor isomorphism can transport a whole system of relative
frames by conjugation. When applied identically at all sites to a
state, it leaves its ordinary character unchanged. The following
statement separates these two conclusions.

\begin{prop}[Comparison through the isomorphism torsor]\label{p:mottorsor}
Let $\omega$ be a neutral fiber functor on $\mathcal T$ over $K$ and
let $\eta$ be a fiber functor with values in finite-dimensional
$K'$-spaces for a field extension $K'/K$. Write $H$ for the group
$\operatorname{Aut}^{\otimes}(\eta)$ over $K'$. Evaluation on the
$\eta$-states with their natural $H$-actions induces a continuous
surjection
\[
 D_{k,K'}^{\mathrm{inc}}(H)\longrightarrow
 \Delta_k^{\mathrm{inc}}(\mathcal T).
\]
For an ordinary character $f'\in\mathcal D_k(K')$ the pullback by
$\eta$ alone equals the pullback by $\omega$ of $f'|_K$, its
restriction to arrays defined over $K$.
\end{prop}
\begin{proof}
The functor to $H$-representations preserves tensor products and is
exact by the underlying fiber functor. Thus pullback takes characters
invariant under inclusions to characters with the same property, and
is continuous by evaluation. By the fiber functor theorem
\cite[Theorem~3.2(a)]{DM}, the affine scheme
$\operatorname{Isom}^{\otimes}(\omega_{K'},\eta)$ is faithfully flat
over $K'$. Taking a residue field gives an extension $D/K'$ and a
tensor isomorphism $a:\omega_D\to\eta_D$. In particular $a$ carries
the tensor of every state to the corresponding $\eta$-tensor and
conjugates the two tensor automorphism groups over $D$.

Represent the given character on $\mathcal T$ by frames $g_i$ of
$\omega$ over a valued extension $E/K$ and an integral $Q$, using
Theorem~\ref{I}. We need $D$ as a field of constants in a larger
valued field. Choose a transcendence basis of $D/K$ and identify
it with a set of indeterminates over $E$. On the rational function
field over $E$ use the maximum coefficient norm just constructed.
Extend it to an algebraic closure $L$. The embedding of the rational
function field over $K$ extends to an embedding $D\to L$ since
$D$ is algebraic over that field. Its image has trivial norm on
nonzero elements. Indeed this holds on the rational function field
over $K$, and a nonzero algebraic element of norm different from
one would give a unique term of largest norm in a polynomial
relation with nonzero constant term.

Extend $Q$ to $L$ by Theorem~\ref{t:motextension} and use the
frames $a g_i a^{-1}\in H(L)$ on the $H$-representations. Over $K'$
the norm is trivial, so Theorem~\ref{I} applies. On the image of a
state $T$ the transformed tensor equals
\[
 \left(\bigotimes_i a_{X_i}\right)
 \left(\bigotimes_i\rho_{X_i}(g_i)\right)\omega(T)_L .
\]
The matrices of the $a_{X_i}$ and their inverses have entries in $D$,
so are integral. Removing them and restricting the extended character
to $E$ recovers the prescribed value. This proves surjectivity.

Finally extend $f'$ to $D$ with the trivial norm by
Theorem~\ref{t:motextension}. The same maps $a_{X_i}$ are invertible
over $D$ and the untransformed states correspond under their tensor
product. Equality of their extended values gives
$f'(\eta T)=(f'|_K)(\omega T)$ as claimed.
\end{proof}

In particular for $\eta=\omega_{K'}$ the first conclusion is
surjectivity under scalar extension. The second shows that the
unframed values occupy just the ordinary copy of the spectrum. Each
ordinary character over $K$ occurs there by extension to $K'$ with
the trivial norm. A comparison preserving these values supplies no
integral lattice comparison at a place nontrivial on $K$.

\subsection{Descent of the spectrum along a Galois extension}
When the extension of constants is algebraic Galois, its action on
all states computes exactly the ambiguity of descent. We use
Lemma~\ref{l:orbitext} for the finite stages. Its proof is an
ordered semiring argument over the reals and imposes no restriction
on the characteristic of the coefficient field.

\begin{thm}[Galois descent]\label{t:motgalois}
Let $L/K$ be an algebraic Galois extension with group $\Gamma$ and
let $G$ be an affine group scheme over $K$. Evaluation on scalar
extensions of states induces homeomorphisms
\begin{align*}
 D_{k,L}(G_L)/\Gamma &\ \simeq\ D_{k,K}(G),\\
 D_{k,L}^{\mathrm{inc}}(G_L)/\Gamma
       &\ \simeq\ D_{k,K}^{\mathrm{inc}}(G).
\end{align*}
The action on characters is $(\sigma\varphi)(U)=
\varphi(\sigma^{-1}U)$, where conjugation of a state acts on the
coefficients of both the tensor and the representation coactions.
\end{thm}
\begin{proof}
First take $L/K$ finite of degree $d$. Write $S_L,S_K$ for the
semirings of states and $R:S_K\to S_L$ for extension of scalars.
Its image lies in $S_L^\Gamma$. For an $L$-state $x$ define $J(x)$
by descent of the external direct sum
$\bigoplus_{\sigma\in\Gamma}\sigma x$ with its permutation descent
datum. More explicitly, for each leg $X$ take the sum of its
conjugates with $\gamma$ carrying the $\sigma$ copy semilinearly
to the $\gamma\sigma$ copy. These maps satisfy the group law.
Finite Galois descent for vector spaces
\cite[Tag~0CDR]{StacksMot} identifies this space with the extension
of its fixed $K$-space. The coaction into the tensor product with
$K[G]\otimes_K L$ commutes with these semilinear maps, hence descends
as well. The coaction identities descend because scalar extension
is faithful. The sum of the indicated states is fixed, so the same
argument gives a $G$-state over $K$. Direct sums of conjugated local
maps descend and preserve inclusions, since injectivity can be tested
after scalar extension. Thus $J$ is well-defined on classes, additive
and monotone.

Writing $C=J(\one)$, we claim
\begin{align}
 RJ(x)&=\sum_{\sigma\in\Gamma}\sigma x,&
 J(R(T))&=C\bp T,\label{eq:motgdesc}\\
 J(x)\bp J(y)&=\bigoplus_{\sigma\in\Gamma}J(x\bp\sigma y).
 \label{eq:motgprod}
\end{align}
The first identity is the construction. In the second, each conjugate
of $R(T)$ has the same $K$-coefficients. Factoring out $T$ from every
copy leaves the diagonal with permutation descent, which is $C$.
For the product, label a pair of copies $(\gamma,\delta)$ by
$\sigma=\gamma^{-1}\delta$. Simultaneous left translation preserves
$\sigma$, and the state in this pair is
$\gamma(x\bp\sigma y)$. The rearrangement therefore respects the
descent data on every leg, proving \eqref{eq:motgprod} over $K$.

The legs of $C$ are trivial representations and $C$ is nonzero,
as can be checked after extension. A nonzero coordinate over $K$
and rescaling give $\one\ord C$. Applying \eqref{eq:motgprod} to
two units shows that every character $F$ on $S_K$ satisfies
$F(C)^2=dF(C)$, hence $F(C)=d$. This also works if the characteristic
divides $d$. As in Proposition~\ref{p:compdesc}, put
$b(x)=F(J(x))/d$ on $S_L^\Gamma$. It is additive, monotone and
normalized, and \eqref{eq:motgprod} gives multiplicativity because
all $d$ summands have the same class for invariant $y$.
The inverse is $b\mapsto b\circ R$ by \eqref{eq:motgdesc}, and
both maps are continuous. Lemma~\ref{l:orbitext} identifies this
spectrum with the indicated orbit space.

If $F=\varphi\circ R$ is invariant under inclusions and $y$ is
obtained from $x$ by local inclusions over $L$, then
\[
 \sum_\sigma\varphi(\sigma y)=F(J(y))=F(J(x))
     =\sum_\sigma\varphi(\sigma x).
\]
Every term on the left is at most its counterpart on the right.
Thus equality holds at the identity, proving inclusion invariance
of $\varphi$. The converse follows from preservation of inclusions
by $R$. These subspaces have the required quotient topology because
an orbit projection is open, and its restriction to an invariant
subspace is open onto the image in the relative topology.

Now allow $L/K$ infinite. Index by the finite Galois subextensions
$D/K$. Each representation over $L$ is given in a basis by finitely
many entries of $K[G]\otimes_K L$. Each such entry is a finite sum
with coefficients in $L$. These coefficients, the coordinates of
any specified state and those of finitely many local maps therefore
belong to a single $D$. Coaction, intertwining and invariance identities
hold over $D$ because extension to $L$ is injective on the underlying
vector spaces. Inclusions are detected by matrix ranks. The same
finite argument applies to changes of basis, so evaluation gives
\[
 D_{k,L}(G_L)\simeq\varprojlim_D D_{k,D}(G_D)
\]
and likewise for the inclusion-invariant subspaces. Indeed compatible
coordinates define each value at a field of definition, passing to
a common larger field proves independence and all the axioms, and
each evaluation in either description is continuous.

The action is jointly continuous. Each evaluation is defined over a finite Galois level, so on each coset of the open subgroup fixing that level the transformed evaluation is a single continuous coordinate.

For a fixed character over $K$ the finite-level fibers are nonempty
finite orbits by the finite case. Their inverse limit is nonempty.
In the product of the finite discrete fibers the compatibility
equations are closed, and any finite subsystem can be satisfied by
choosing a lift over the compositum of its fields and restricting.
Compactness proves the claim. This works also for the
inclusion-invariant spaces and with any one finite level prescribed,
by starting over that field and using the cofinal levels containing
it. If two lifts coincide over $K$, the sets of elements of $\Gamma$
carrying one to the other at each finite level are closed and have
the finite intersection property by the compositum argument and
surjectivity onto each finite Galois group. Compactness of $\Gamma$
gives a single automorphism carrying one lift to the other everywhere.

Finally, a basic open set upstairs can be taken to be the inverse
image of an open set at one finite level, again by taking a compositum.
Its image over $K$ is the image of that finite-level open set, by
the lifting assertion with a prescribed coordinate. The latter
image is open by the finite result and openness of orbit projections.
Hence the continuous surjection is open and gives the claimed
homeomorphism on orbits in both cases.
\end{proof}

\subsection{Recognizing a common torus from relative positions}
The Hodge bigrading in the application below comes from a single
diagonal torus. We first give a criterion that recognizes such
characters directly from the ordered Cartan vectors of
Proposition~\ref{p:hc}. In the language of split norms and buildings
\cite{HNorm}, the calculation places the norms in a common apartment.
We prove the matrix assertion and its consequence for tensor
characters directly. In rank one the criterion is also necessary.

\begin{prop}[Simultaneous diagonal frames]\label{p:motline}
Let $K$ be algebraically closed of characteristic zero and
$G=\mathrm{GL}_m$ or $\mathrm{SL}_m$, $m\ge2$. For a character
$F\in D_{k,K}(G)$ write $x_{ij}$ for its ordered Cartan vectors and
$x_{ii}=0$. Suppose there are distinct sites $r,s$ such that
\begin{equation}\label{eq:motsegment}
 x_{sr}=x_{si}+x_{ir}\qquad(1\le i\le k).
\end{equation}
Then $F$ is the pullback from the diagonal torus with ordinary
character $f=F|_{\mathsf{Vect}^{\mathrm{fd}}_K}$ and potential
$\sum_i\langle\chi_i,x_{ir}\rangle$ on tuples of weights $\chi_i$.
In particular, for $\mathrm{SL}_2$ in any arity, $F$ is a common-torus
pullback if and only if the wire pseudometric is realizable on the real
line. In that case $f$ and the pseudometric determine $F$.
\end{prop}
\begin{proof}
Use Theorem~\ref{I} to realize $F$ over a valued field with valuation
ring $\mathcal O$. A common right multiplication of all frames fixes
each invariant state. Independent left multiplications by
$G(\mathcal O)$ at the sites preserve its value since those elements
and their inverses act integrally, as in Proposition~\ref{p:hc}.
First normalize $g_r=1$ by a common right multiplication.
Write $g_s=UDV'$ with $U,V'\in G(\mathcal O)$ and $D$ diagonal with
decreasing absolute values, using the determinant corrections of
that proposition. Right multiply all frames by $(V')^{-1}$ and
left multiply at $s,r$ by $U^{-1},V'$, respectively. This gives
$g_r=1$, $g_s=D$ without changing the relative Cartan vectors.

Fix $i$ and write $A=g_i$, with columns $c_1,\ldots,c_m$. Put
$y=x_{ir}$, $z=x_{sr}$. Denote by $P_j$ the maximum absolute
$j$-minor on the first $j$ columns of $A$, and by $T_j$ the maximum
absolute $(m-j)$-minor on its last $m-j$ columns. An empty minor
has value one. For $0\le j\le m$,
\[
 P_j\le e^{\sum_{a\le j}y_a},\qquad
 e^{\sum_{a\le j}z_a}\frac{T_j}{|\det A|}
       \le e^{\sum_{a\le j}(z_a-y_a)}.
\]
The first bound uses all $j$-minors. For the second use the minors
on the first $j$ rows of $DA^{-1}$, whose Cartan vector is $z-y$
by \eqref{eq:motsegment}. Indeed for a set of columns $J$ of size
$j$, Jacobi's complementary minor identity gives the corresponding
minor of $A^{-1}$ as, up to sign,
the minor of $A$ on rows $J^c$ and columns $j+1,\ldots,m$ divided
by $\det A$. To see this, take the determinant with columns
$A^{-1}e_b$ for $b\in J$ followed by $e_{j+1},\ldots,e_m$,
then multiply its matrix by $A$ and expand along the first $j$
columns. The row scaling by $D$ gives the indicated exponential.

Since $|\det A|=e^{\sum_a y_a}$, we obtain
$T_j\le e^{\sum_{a>j}y_a}$. Expansion of $\det A$ along the
first $j$ columns gives $|\det A|\le P_jT_j$ by the ultrametric
inequality. The upper bounds multiply to $|\det A|$, so both hold
with equality. For $1\le j<m$ divide the two column blocks on the
right, each by its own square submatrix attaining the corresponding
maximum. The resulting two blocks have integral entries by Cramer's
rule and the maximality of the minors. Concatenating them gives a
matrix of determinant of absolute value $|\det A|/(P_jT_j)=1$.
Its inverse is integral as well. Left multiplication by this inverse
preserves all maximum minor norms for any fixed set of columns by
Cauchy--Binet in both directions. It sends the first $j$ columns
into the first $j$ coordinates and the rest into the complementary
coordinates. In these coordinates the largest minor on columns
$j,\ldots,m$ is the product of the largest entry of $c_j$ and the
largest minor on the remaining columns. The norm of $c_j$ itself is preserved by the same argument for a single column. Thus
\[
 \|c_j\|_{\max}=T_{j-1}/T_j=e^{y_j}.
\]
For $j=m$ this follows directly from $T_{m-1}$. Divide each column
by an entry of this absolute value. The resulting matrix is integral
with determinant a unit. In the special linear case absorb that unit
into the first diagonal entry, so both matrices have determinant
one. This writes $A$ as an integral invertible factor times a
diagonal with the prescribed logarithmic magnitudes.

Remove all the integral factors. In the $n$th power of a state the
projection to a weight tuple $\chi$ is now the original block times
a scalar of absolute value $\exp(\sum_i\langle\chi_i,x_{ir}\rangle)$.
This pairing is independent of lifts of weights for $\mathrm{SL}_m$
because each vector has sum zero. The original block is over $K$
in weight bases. Projection and folding bound the transformed value
between the maximum and the sum of these weighted $f$-values.
Their ratio on a nonzero state is bounded by $(n+1)^u$ for $u$
original weight tuples, by the count of words. Theorem~\mbox{A~\cite{companion1}}
identifies the common root limit as the stated character.

For $\mathrm{SL}_2$, Proposition~\ref{p:hc} on $V_n$ and
Lemma~\ref{l:slrate} give $x_{ij}=(d_{ij},-d_{ij})$. In a line
configuration take the two extreme sites for $r,s$, or any distinct
two if all distances vanish. Every site lies between them, giving
\eqref{eq:motsegment}. Conversely Proposition~\ref{p:slflags} gives
line distances for every common-torus pullback. For fixed distances
choose the same two endpoints to recover any character by the formula
just proved. This proves uniqueness.
\end{proof}

\subsection{Which characters can be obtained from the Hodge bigrading?}
We can now ask this question with rational coefficients in a category
where the comparison with Hodge tensors is known. Let $\mathcal M$
denote Andr\'e's category of pure motives over $\C$ with rational
coefficients and motivated correspondences, allowing all smooth
projective auxiliary varieties. Use the modified symmetry of
\cite[\S\S4.3--4.4]{AndreMot}, so that ordinary Betti realization
is symmetric. In fact the cohomological sign of the geometric
transposition is cancelled by the sign in this symmetry. By
\cite[Theorem~0.4]{AndreMot} this is a semisimple neutral Tannakian
category with Betti fiber functor. For a complex elliptic curve $E$
write $\mathcal M_E$ for the full tensor subcategory generated by
$h^1(E)$, with duals and subquotients.

For a state of $\mathcal M_E$ first take its rational Hodge
realization. After extension to $\C$ give it the grading
$\bigoplus_{p,q}H^{p,q}$ with degree $(p,q)\in\Z^2$ and the ordinary
symmetry. Hodge morphisms preserve the bidegrees and the unit has
degree $(0,0)$. Call a character obtained from this functor by
Theorem~\mbox{A~\cite{companion1}} a character from the Hodge bigrading. Both the
ordinary character over $\C$ and the additive functional on balanced
bidegrees may vary. This definition uses one common bigrading on
each object across all sites.

\begin{cor}[Elliptic motives with rational coefficients]\label{c:motell}
Every character of $\mathcal M_E$ extends to $\mathcal M$ in the
same arity. If $E$ has no complex multiplication, put $V=h^1(E)$
and $V_{2n}^0=\operatorname{Sym}^{2n}V\otimes(\det V)^{-n}$.
Let $W_{ij}(V_{2n}^0)$ denote its coevaluation at sites $i,j$.
For $F\in\Delta_k(\mathcal M_E)$ the limits
\[
 d_{ij}=\lim_{n\to\infty}\frac{\log F(W_{ij}(V_{2n}^0))}{2n}
 \qquad(i\ne j)
\]
exist. In every arity $F$ comes from the Hodge bigrading exactly
when these distances are realizable on a real line. At three sites
\[
 \Delta_3(\mathcal M_E)\simeq
 \mathcal D_3(\Q)\times\R_{\ge0}^3\times\R^2,
\]
and this locus is given by $\min_i x_i=0$ in the three nonnegative
coordinates $x_i$.
If $E$ has complex multiplication by an imaginary quadratic field
$D$, then in every arity
\[
 \Delta_k(\mathcal M_E)\simeq
 \left(\mathcal D_k(D)\times\R^{k-1}\times\R^{k-1}\right)
      /\operatorname{Gal}(D/\Q).
\]
The nonidentity automorphism acts by conjugation of the ordinary
character and simultaneously interchanges the two real factors.
Every character in this case comes from the Hodge bigrading.
\end{cor}
\begin{proof}
First identify the category. Write $V$ also for the Hodge
realization $H^1(E,\Q)$ of $h^1(E)$. Andr\'e's
Theorem~0.6.2 \cite{AndreMot} says that all Hodge cycles on abelian
varieties are motivated. Here this applies to every $E^n$.
We explain the passage from cycles to the whole tensor subcategory.
The alternating pairing $V\otimes V\to\Q(-1)$ induced by cup product
is perfect, giving $V^\vee\simeq V(1)$, and its motivic counterpart
is the duality of $h^1(E)$ in \cite[\S4.3]{AndreMot}. Thus, after
duality, morphisms between tensor words amount to Hodge classes
of type $(0,0)$ in sums of $V^{\otimes n}(m)$. Each such summand
lies in $H^n(E^n,\Q)(m)$ by K\"unneth. The type requires $n=2m$
unless the class is zero. Andr\'e's theorem applies to that class
and the motivated K\"unneth projectors return it to the required
summand. For $n=0$ the only surviving case is a rational scalar.
This gives fullness on tensor words and their finite sums. Faithfulness
holds by Betti realization. Every Hodge projector on such a sum now
lifts to a motivic endomorphism, which is idempotent by faithfulness.
Both categories split these projectors, since the motives and the
polarizable pure Hodge structures with finite sums of weights are
semisimple. Composing with projectors gives fullness on the summands
as well. Hence the Hodge realization identifies $\mathcal M_E$ with
the Hodge tensor category generated by $V$.

The latter is equivalent to
$\mathsf{Rep}_{\Q}\operatorname{MT}(V)$ by
\cite[Corollary~4.5]{MoonenMot}. The elliptic calculation
\cite[\S5.4]{MoonenMot} gives $\operatorname{GL}(V)$ in the absence
of complex multiplication and $\operatorname{Res}_{D/\Q}\mathbb G_m$
in the complex multiplication case. That calculation uses homology,
which generates the same category as its dual $V$. Dualizing replaces
the faithful matrix action by its contragredient. In particular the
group and its two weight lines over $\C$ have the descriptions just
given. The equivalences induce homeomorphisms of spectra by
Proposition~\mbox{3.1~\cite{companion1}}. The assertion about extension to $\mathcal M$
follows from Proposition~\ref{p:motlift} and semisimplicity.

Suppose first that the group is $\mathrm{GL}_2$. Lift $F$ to
$\overline\Q$ by Theorem~\ref{t:motgalois}. For its split presentation
$(g,t)\mapsto tg$ from $\mathrm{SL}_2\times\mathbb G_m$, use
Proposition~\ref{p:centiso} and \eqref{eq:ranktorus}. The lifted
character is determined by one character of $\mathrm{SL}_2$ and
a functional on balanced scalar weights. The inflated modules
$V_{2n}^0$ are precisely the even-index $\mathrm{SL}_2$-modules
with trivial scalar action. Their coevaluations recover the distances
of the rank-one character by Lemma~\ref{l:slrate}. In particular the
limits exist and are independent of the lift. The determinant lines
also descend to $\Q$, and they read all central parameters since the
determinant pulls back to $t^2$. At $k=3$ Theorem~\ref{L} identifies
the remaining parameters over $\overline\Q$ with the ordinary
character and three arms. Since the arms are computed from distances,
the Galois action at these three sites involves only
$\mathcal D_3(\overline\Q)$. Theorem~\ref{t:motgalois} for the group
and for the trivial group yields the claimed homeomorphism. The
product of the ordinary orbit projection with the identity on the
real parameters is open, so the product topology is the quotient
topology.

Over $\C$ the two Hodge lines of $V_\C$ form a basis decomposition
of weights $(1,0)$ and $(0,1)$. The Hodge bigrading is restriction
to the diagonal torus in this basis. Both constructions agree on
$V$, hence on tensor words and all their summands by naturality.
Choose an embedding $\overline\Q\subset\C$. We may compute using the
split torus of a rational basis instead of the Hodge basis after
extension to $\C$. Indeed a common change of basis in $\mathrm{GL}_2(\C)$
fixes the invariant tensor under simultaneous action and takes each
weight block to the corresponding block by invertible local maps.
Hence the ordinary character on each projected power is unchanged.
On the rank-one cover the diagonal entries are $tz,tz^{-1}$.
A weight $(p,q)$ thus has exponents $p-q$ for $z$ and $p+q$ for $t$.
These exponent changes have determinant of absolute value two, so
arbitrary real potentials on balanced pairs of exponents are
equivalent to arbitrary potentials on the original balanced bidegrees.
Concretely take real $u_i,v_i$ and use
\[
 \sum_{i=1}^k \bigl(u_i(p_i-q_i)+v_i(p_i+q_i)\bigr).
\]
Every additive functional has this form by taking differences
against the last site and inverting the two-by-two matrix. Computing
first on the covering group with these two sets of potentials gives
the same formula on inflated states. Indeed the map
$(p,q)\mapsto(p-q,p+q)$ is injective, so relabelling the blocks of
any power merges no tuples. On the $\mathrm{SL}_2$ factor this gives
the common-torus distances $|u_i-u_j|$ by
Proposition~\ref{p:slflags}. On a determinant tuple of powers $m_i$
it gives $2\sum_i v_i m_i$, freely prescribing the central functional.
Both measurements descend unchanged to the rational state category
by the even wires and determinant lines.

Conversely if the distances lie on a line, the rank-one character
of the chosen lift is a common-torus pullback by
Proposition~\ref{p:motline}. Take its $u_i$, choose $v_i$ for the
scalar functional independently and extend its ordinary character
from $\overline\Q$ to $\C$ with trivial norms by
Theorem~\ref{t:motextension}. In the rational basis the projected
powers of a state defined over $\overline\Q$ are defined over
$\overline\Q$ as well. Thus the resulting bigrading formula agrees
over $\overline\Q$ with the lift, by uniqueness in
Proposition~\ref{p:centiso} and \eqref{eq:ranktorus}. Its rational
restriction is $F$. At three sites a line configuration has one
triangle equality, so some $x_i=0$. Conversely if $x_i=0$ take
$u_i=0$ and the other coordinates $x_j,-x_l$. These give the
prescribed distances.

Finally suppose the group is $\operatorname{Res}_{D/\Q}\mathbb G_m$.
Over $D$ it is the split torus of rank two, since
$D\otimes_\Q D\simeq D\times D$ by the two embeddings. Conjugation
interchanges the two factors. By Theorem~\mbox{A~\cite{companion1}}, its spectrum over
$D$ is the ordinary spectrum times the real dual of $L_k(\Z^2)$.
The latter consists of two independent copies of $\R^{k-1}$, using
the first $k-1$ sites in each component. The action on the dual
interchanges these copies, while its action on ordinary tensors
conjugates coefficients. Theorem~\ref{t:motgalois} gives the second
homeomorphism. To realize any representative choose an embedding
$D\subset\C$ and extend the ordinary character along it, again with
trivial norms. The two eigenspaces for $D$ on $V_\C$ are the Hodge
lines, since the endomorphisms preserve the Hodge decomposition
and the two distinct embeddings each occur with multiplicity one.
The two weights form a basis of the split character lattice since
$V$ is of rank one over $D$ (dualizing may invert both characters).
Thus the two independent potentials can be prescribed by the Hodge
bigrading. On tensors defined over $D$ the graded formula has the
same value after extension because each projected power is extended
from $D$ in the eigenbasis. Restricting further to $\Q$ realizes
the desired orbit.
\end{proof}

For a non-CM curve, the choice $x_1=x_2=x_3=1$ and both determinant
coordinates zero gives a character that admits at least one extension to the ambient category. No extension can come from the common Hodge bigrading, since restriction would give such a realization on the elliptic subcategory. The full faithfulness used here comes from Andr\'e's
theorem on motivated cycles. The calculation gives no implication
from equality of spectral values to algebraicity of the cycles.

\begin{proof}[Proof of Theorem~\ref{P}]
The first assertion is Theorem~\ref{t:motextension}. Applying it
to lifted frames gives the surjectivity of Proposition~\ref{p:motlift}.
Semisimplicity of the motivated categories makes every inclusion
split. Thus the full spectrum is covered and the explicit formulas
and the assertion about the bigrading follow from
Corollary~\ref{c:motell}.
\end{proof}

\subsection{A common bigrading for products of elliptic curves}\label{s:ellfamily}
For one non-CM curve, the question about the bigrading is a question
about a single line metric. For two curves we can ask for two line
metrics, or we can ask that the same real potential produce both
metrics. The distinction is visible already on three sites. Complex
multiplication introduces an orientation of each potential, with a
Galois action relating the possible changes of orientation.

Fix a nonempty finite family $\mathcal A$ of pairwise nonisogenous
complex elliptic curves. Index its $r$ non-CM members by $a$ and
its $s$ CM members by $b$, with CM fields $D_b$. Let
$\mathcal M_{\mathcal A}$ be the full Tannakian subcategory
generated by their first motives, with the same conventions as
in Corollary~\ref{c:motell}. Put
\[
 W_k=\R^k/\R(1,\ldots,1),\qquad
 D=D_1\cdots D_s\subset\overline\Q\subset\C,
 \qquad \Gamma_D=\operatorname{Gal}(D/\Q).
\]
The product in this notation means compositum, with $D=\Q$ if
$s=0$. Fix the embedding of each $D_b$ on the $(1,0)$-line of
the corresponding first cohomology as its positive orientation.
Write $\chi_b(\sigma)=1$ if $\sigma$ fixes $D_b$ and $-1$ otherwise.

\begin{thm}[Elliptic families]\label{t:ellfamily}
All characters on $\mathcal M_{\mathcal A}$ extend to the ambient
category of pure Andr\'e motives. At three sites there is a
homeomorphism
\begin{equation}\label{eq:ellfamily}
 \Delta_3(\mathcal M_{\mathcal A})\simeq
 \left(\mathcal D_3(D)\times(\R_{\ge0}^{3})^r
       \times W_3\times W_3^s\right)/\Gamma_D .
\end{equation}
The action conjugates the ordinary character, fixes the arm triples
and the single central potential, and multiplies the $b$th remaining
potential by $\chi_b(\sigma)$.

In every arity $k\ge2$ use a lift to $\overline\Q$, let $d^a$ be
the distances of the even wires on non-CM factor $a$, and let
$w^b\in W_k$ be the oriented norm-one torus potentials defined in the
proof. The character comes from the common Hodge bigrading if and
only if for some lift there is one $u\in W_k$ with
\begin{equation}\label{eq:ellcommon}
 d^a_{ij}=|u_i-u_j|\quad\text{for all }a,i,j,\qquad
 w^b=u\quad\text{for all }b.
\end{equation}
There is no condition on the central potential. In
\eqref{eq:ellfamily} one can test \eqref{eq:ellcommon} on the
finite orbit, taking $d^a_{ij}=x_i^a+x_j^a$ for $i\ne j$.
\end{thm}

\begin{proof}
Let $V$ be the direct sum of the first rational cohomologies. It
is the first cohomology of the product abelian variety by
K\"unneth. The direct sum of the elliptic pairings gives
$V^\vee\simeq V(1)$, so duals can still be treated using Tate twists.
The argument with motivated projectors in
Corollary~\ref{c:motell} applies to this abelian variety and all
its powers. Hence the category is the representation category of
$\operatorname{MT}(V)$, and Proposition~\ref{p:motlift} gives
extension by semisimplicity.

By Imai's product theorem \cite[p.~367]{ImaiCat}, the Hodge group
of this product is the product of the individual Hodge groups.
For clarity, the Hodge group is generated as a rational algebraic
group by the Hodge circle. It acts with determinant one on each
two-dimensional summand. Together with the common scalar group
it generates the Mumford--Tate group, since the positive real
scalars and the circle generate $\C^\times$ and the weight is one.
The scalar group acts by the same scalar on every summand. The
individual groups of Corollary~\ref{c:motell} have determinant-one
subgroups $\mathrm{SL}_2$ and
$T_b=\ker(\operatorname{Res}_{D_b/\Q}\mathbb G_m
                \xrightarrow{\mathrm{Nm}}\mathbb G_m)$.
These are exactly the individual Hodge groups. Indeed over an
algebraic closure any determinant-one element written as a scalar
times a Hodge-group element has scalar $\pm1$, and both scalar
signs are in the Hodge circle. The product of these commuting
algebraic subgroups is closed, being the image of the multiplication
homomorphism from the direct product. We obtain a central isogeny
\[
 \widetilde G=\mathrm{SL}_2^r\times\prod_b T_b\times\mathbb G_m
       \longrightarrow\operatorname{MT}(V),\qquad
 ((g_a),(z_b),t)\longmapsto ((tg_a),(tz_b)).
\]
Here $z_b$ acts by field multiplication. In the kernel all factors
act by $t^{-1}$ and $t^2=1$. Both signs occur, so the kernel is
diagonal $\mu_2$. In particular there is only one independent
determinant.

Lift to $\overline\Q$ using Theorem~\ref{t:motgalois} and use the
unique character of the cover corresponding to the lift by
Proposition~\ref{p:centiso}. Each $T_b$ splits, with eigencharacters
$z_b,z_b^{-1}$ on the two lines in the chosen order. For the cover,
\eqref{eq:ranktorus} records a potential $w^b\in W_k$ on each
such factor and $v\in W_k$ on the common scalar. Explicitly the
logarithmic value on a balanced tuple of lines of exponents $m_i$
on factor $b$ is $\sum_i w^b_i m_i$. Differences of two coordinate
vectors generate the balanced lattice, proving that this identifies
the real dual with $W_k$. The remaining character belongs to
$D_k(\mathrm{SL}_2^r)$. The even wires descend, so their distances
are independent of the lift.

At $k=3$, Proposition~\ref{p:producttrip} gives the ordinary
character over $\overline\Q$ and $r$ arm triples. All constructions
commute with conjugation because the isogeny is defined over $\Q$.
Conjugation changes the sign of the lattice of $T_b$ exactly when it
exchanges the embeddings of $D_b$. The arms are unchanged by the
even-wire formula, and the scalar lattice is defined over $\Q$.
The subgroup $\operatorname{Gal}(\overline\Q/D)$ acts only on the
ordinary character, with quotient $\mathcal D_3(D)$ by
Theorem~\ref{t:motgalois} for the trivial group. That orbit map
is open, since the saturation of an open set is a union of its
translates. Its product with the identity is therefore a quotient
map. The residual finite quotient gives \eqref{eq:ellfamily},
including the topology. This argument retains any dependencies
among the quadratic characters $\chi_b$.

We now prove the criterion in every arity. In a Hodge basis write
the weights on the cover's split maximal torus as
$(m_1,\ldots,m_{r+s},l)$, with $l$ the common scalar exponent.
On every generating summand the two weights have $l=1$ and a
single nonzero $m_j=1$ or $-1$. For representations descending through the central isogeny,
restriction to the common Hodge torus gives
\[
                  p-q=\sum_j m_j,\qquad p+q=l .
\]
This holds on the generators, their duals, tensor products and
summands. The parity required to solve for integral $p,q$ follows
also from the diagonal kernel. For each non-CM factor we may
choose a determinant-one change of basis carrying its two rational
basis lines to the Hodge lines, by rescaling one column. Applied
simultaneously at every site this preserves all invariant states.
The CM eigenlines need no such change after extension to $\C$.

The restriction can merge several fine weight blocks. In the $n$th
grouped power of a fixed state the number of fine tuples is bounded
by $(n+1)^c$, where $c$ is the sum of the numbers of local weights
in its factors. Each tuple is specified by the counts of those
weights at each site. For any merged block, projection onto one
of its constituent fine tuples is local. In the reverse direction
the merged block is the sum of the inserted fine blocks, so folding
bounds its price by the sum of their prices. With a potential
factoring through $(p,q)$, all fine tuples in it have the same
exponential weight. Thus the maxima over coarse and fine tuples
differ by at most the factor $(n+1)^c$. Roots and limits in
Theorem~\mbox{A~\cite{companion1}} identify the two prices. This argument also applies
to weighted torus evaluation by diagonal frames, by the same
projection and fold bounds over the valuation ring.

A common Hodge potential has the form
$\sum_i (u_i(p_i-q_i)+v_i(p_i+q_i))$. The preceding computation
gives $w^b=u$ for each $b$ and the distances $|u_i-u_j|$ on
every rank-one factor. To get the indicated lift, use the diagonal
description in rational bases on the non-CM factors and the chosen
eigenbases on the CM factors over $\overline\Q$. Restrict the
ordinary complex character to $\overline\Q$ and apply the same
weight formula there. Its rational restriction equals the prescribed
character by the change of basis and the block estimate. This proves
necessity.

Conversely assume \eqref{eq:ellcommon} for one lift. Realize its
$\mathrm{SL}_2^r$ character by a single tuple of frames as in
Theorem~\ref{I}. The proof of Proposition~\ref{p:motline} applies to
each factor of this same tuple, using the minimum and maximum of
$u$ as endpoints. If $u$ is constant, take any two distinct sites.
The left integral changes and the common right changes can be
performed independently in the product group. The resulting
frames are simultaneous diagonal frames with logarithmic parameters
$u_i-\min_j u_j$ in every factor. Indeed the ordered position from
a minimizing endpoint has positive coordinate $u_i-\min_j u_j$.
Subtracting a common constant does not affect balanced weights.
Thus the entire product character is given by these torus weights,
including on states that involve several factors. Appending the
central and CM potentials using \eqref{eq:ranktorus} gives precisely
the fine expression above. Indeed the joint fine-weight formula defines a character by
Theorem~\mbox{A~\cite{companion1}} and restriction to the torus. Its restriction to
$\mathrm{SL}_2^r$-modules with trivial torus factors agrees by the
simultaneous diagonalization. Its values on balanced scalar and CM
lines agree by construction. These data determine the character on
the cover by \eqref{eq:ranktorus}. Extend the ordinary character
to $\C$ by Theorem~\ref{t:motextension} for trivial norms. The
coarse expression is the common Hodge bigrading and the two formulas
agree on the lift's rational states. This proves sufficiency.
\end{proof}

For two nonisogenous non-CM curves take the two arm triples to be
$(0,1,1)$ and $(0,1,2)$, with central potential zero and any ordinary
character. Formula~\eqref{eq:ellfamily} gives a character. Its
restriction to each individual curve is induced by the Hodge
bigrading, since each triple has a zero arm. Yet $d_{13}$ equals
one on the first curve and two on the second. These two restrictions
cannot arise from a common bigrading. This obstruction occurs in
the category of motivated cycles before one asks for compatibility
with integral comparison maps.

\section{Greatest characters and deformations over Gauss fields}\label{s:gauss}
The interval in Corollary~\ref{c:fourcontract} comes with an upper
endpoint realized simultaneously for all states. To produce such
an endpoint more generally, we separate two operations. First we
enlarge a valued field and maximize over changes of its coordinates.
Then we evaluate the result on a generic frame. When the relevant
coordinates are available only on the field of Borel invariants, we
perform a further extension before evaluating the frame. This last
step gives a maximum even though the extension need not be unique.

\subsection{The largest extension to independent variables}
Let $K$ be infinite and trivially valued, $k\ge2$, and let $C$ be
a valued extension with real nonarchimedean absolute value. For
$d\ge1$, independent variables $Y=(Y_1,\ldots,Y_d)$ and positive
real radii $w=(w_i)$ give $C(Y)$ the absolute value
\[
 \left|\sum_I a_I Y^I\right|_w=\max_I |a_I| w^I,\qquad
 w^I=\prod_i w_i^{I_i}.
\]
Indeed the lexicographically last maximizing indices of two nonzero
polynomials add to an index where only their product can attain the
product of the maxima. A second pair with the same sum would have a
larger maximizing index in one factor. The ultrametric inequality
gives equality there and the upper bound at every other index, proving
multiplicativity and permitting passage to fractions.

The coefficient construction is the Gauss construction for tensor
functionals of OpenAI \cite[Proposition~2.5]{Sim}. We include the
argument needed here for its extremal property and for continuous
variation of the base character. For scalar analytic background see
Berkovich \cite{Berk}. In the deformation below the absolute value
of every element of the original field stays fixed.

\begin{lem}[Maximum over a Gauss extension]\label{l:gaussmax}
Let $Q$ be an integral character on $C$. Among its integral
extensions to $(C(Y),|\cdot|_w)$ there is a greatest one
$\mathcal G_w Q$ in the pointwise order. On a polynomial array
$A$ of degree at most $b$ in each variable put
\[
 M_n(A)=\max_I w^I Q\bigl([Y^I]A^{\bp n}\bigr),\qquad
 N_n=(nb+1)^d.
\]
Then
\begin{equation}\label{eq:gausserror}
 N_n^{-1} M_n(A)\le (\mathcal G_w Q)(A)^n
                              \le N_n M_n(A).
\end{equation}
The construction is jointly continuous in $Q,w$ for fixed $C$ and
its absolute value.
\end{lem}
\begin{proof}
Choose any extension $Q'$ by Theorem~\ref{t:motextension}. For
$c\in(K^\times)^d$ let $cY=(c_iY_i)_i$. This substitution is an
isometry and hence preserves the integrality of local matrices.
Define
\[
 H(A)=\sup_c Q'(A(cY)).
\]
For a polynomial array the triangle inequality for arrays gives
$H(A)^n\le N_n M_n(A)$ by expanding $A^{\bp n}$ and using
$|c^I|=1$. For a rational array a common denominator multiplies
all evaluations by the same positive number. Thus $H$ is finite.

Let $S$ be any Zariski dense subset of the torus of $K$-points.
The $N_n$ monomials with individual degrees at most $nb$ are
linearly independent on $S$, since a polynomial vanishing there
is zero. Their evaluation vectors span $K^{N_n}$ by duality.
Choose a basis of these vectors and invert its matrix over $K$.
Each coefficient array $Y^I[Y^I]A^{\bp n}$ is a sum of at most
$N_n$ multiples over $K$ of $A(cY)^{\bp n}$ at the chosen points.
Consequently
\[
 M_n(A)\le N_n\sup_{c\in S} Q'(A(cY))^n .
\]
Combining the bounds and taking roots gives
$H(A)=\sup_{c\in S} Q'(A(cY))$. The assertion extends to fractions
by the common denominator argument. In particular the complement
of $\{c: Q'(A(cY))>H(A)-\epsilon\}$ is not dense for
$\epsilon>0$. Its closure has nonempty open complement.
Finitely many such requirements hold simultaneously by irreducibility
of the torus and density of its $K$-points.

Each evaluation before taking the supremum is a character. The sum
and product of separate suprema are upper bounds for $H$ on the
external sum and grouped product. Simultaneous approximation for
the two inputs gives the reverse bounds by letting $\epsilon$
decrease to zero. The unit, scalar values, restriction to $C$ and
integral monotonicity pass directly to $H$. The two estimates with
$S$ the full torus give \eqref{eq:gausserror}. In particular $H(A)$
is the limit of $M_n(A)^{1/n}$ and is independent of $Q'$. Taking
$c=(1,\ldots,1)$ shows that $H$ dominates every possible $Q'$.

For nonzero $A$ every $M_n(A)$ is positive, since a nonzero entry
of the power has a nonzero coefficient and projecting to a nonzero
entry gives a positive lower bound. The continuous functions
$n^{-1}\log M_n(A)$ differ from $\log H(A)$ by at most
$n^{-1}\log N_n$, uniformly in the parameters. At zero the answer
is identically zero. A nonzero scalar denominator has continuous
positive Gauss norm. These facts give the asserted continuity.
\end{proof}

\subsection{A path with the scalar absolute value fixed}
Now take $M=K(z_1,\ldots,z_d)$ with the Gauss norm of radii
$r_i>0$, and fix $f\in\Delta_k(\V)$. We include the case $d=0$
by taking $M=K$ and all the constructions below to be the identity.
Write $\widehat M$ for the metric completion.

\begin{thm}[Deformation of the extension space]\label{t:gausspath}
The space $\mathcal E_k(f,M)$ admits a strong deformation retraction
onto its greatest element $\mathcal G_r f$. The same is true over
$\widehat M$. For every isometric $K$-embedding of a valued field
$C$ into $\widehat M$, the space $\mathcal E_k(f,C)$ is path
connected and has a greatest element. The set of values on any
one $C$-array is a compact interval.
\end{thm}

\begin{proof}
For $0<t\le1$ put $w=tr$ and take the Gauss extension in new
variables $Y$ over $M$. The substitution $z_i\mapsto z_i+Y_i$
gives an isometric embedding $M\to M(Y)$. For a polynomial $a(z)$
the coefficient of $Y^0$ is $a(z)$, giving the lower bound.
The expansion of each monomial gives the reverse bound because
$w_i\le r_i$ and binomial coefficients have norm at most one.
Multiplicativity treats fractions. Thus
\[
 H_t(Q)(A)=(\mathcal G_{tr} Q)(A(z+Y)),\qquad H_0(Q)=Q
\]
defines integral extensions of $f$. The lower estimate in
\eqref{eq:gausserror} at $I=0$ gives
$H_t(Q)(A)^n\ge Q(A)^n/N_n$ on polynomial arrays. Letting $n$
increase proves $H_t(Q)\ge Q$, also on fractions by isometry.
Continuity for $t>0$ follows from the lemma.

For continuity at zero, write $A(z+Y)=\sum_I A_I(z)Y^I$.
The finite expansion gives
\[
 0\le H_t(Q)(A)-Q(A)\le \sum_{I\ne0} t^{|I|} r^I Q(A_I(z)).
\]
Each $Q(A_I(z))$ is bounded uniformly by the sum of the absolute
values of the entries. Indeed an array is the sum of its scalar
entries inserted at their coordinates by integral maps. The bound
therefore tends to zero uniformly in $Q$, also after division by
the fixed norm of a denominator. This proves joint continuity.

To identify $H_1$, let $A^{\bp n}=\sum_J B_J z^J$ and write
$A(z+Y)^{\bp n}=\sum_I C_I(z)Y^I$. Substituting $Y=Z-z$ for a
fresh tuple $Z$ and comparing coefficients gives
\[
 B_J=\sum_{I\ge J}\binom{I}{J}(-z)^{I-J} C_I(z),\qquad
 r^J f(B_J)\le N_n\max_I r^I Q(C_I(z)).
\]
Here $I\ge J$ is coordinatewise and $b$ in $N_n$ bounds each
degree of $A$. Taking the maximum and then roots in this inequality
and using Lemma~\ref{l:gaussmax} twice yields
$(\mathcal G_r f)(A)\le H_1(Q)(A)$. The reverse bound is maximality
over $M$. Since $H_t$ dominates the identity it fixes
$\mathcal G_r f$ at every time. This proves the assertion over $M$.

By \eqref{eq:motlip}, extension to the completion is unique.
Approximating each entry by elements of $M$ shows each completed
evaluation to be a uniform limit of evaluations over $M$ on the
whole character space. Thus extension and restriction are inverse
homeomorphisms preserving order, giving the claim over $\widehat M$.

Identify $C$ with its image. The restriction to $C$ is continuous
and surjective by Theorem~\ref{t:motextension}. Its image is path
connected, and the restriction of the greatest element dominates
every character on $C$. For compactness, on each array use the
closed interval from zero to the sum of its entry norms.
Monotonicity, the character identities and the prescribed values
are closed conditions in the product of these intervals. The
extension space is compact by Tychonoff's theorem. Its image on
each coordinate is a compact connected subset of the real line,
hence a closed interval, possibly a point.
\end{proof}

A continuous surjection from a contractible space gives paths in its
image by lifting individual endpoints and projecting paths. Constructing
a deformation of that image by the same argument would require
control of the simultaneous choices of lifts. For the whole generic
field a canonical lift is already available.

\subsection{Passing to invariant characters}
Resume the hypotheses of Section~\ref{s:invval}. Fix $(f,v)$ and
give $L$ the absolute value $e^{-v}$. For $Q\in\mathcal E_k(f,L)$
put
\[
 j(Q)(T)=Q(\widehat T).
\]
By Theorem~\ref{I} applied at the generic frame with last component
one this defines an inclusion-invariant character. It varies
continuously and preserves the pointwise order. The scalar valuation
is $v$ because all translates of a scalar function have the same
absolute value. More explicitly, Lemma~\ref{l:orbitavg} gives
\begin{equation}\label{eq:gaussretract}
 R_{j(Q)}(U)=\sup_{p\in P(K)}Q(p\cdot U)\ge Q(U).
\end{equation}
This holds first on regular arrays and then on rational arrays
because the denominator has constant absolute value on translates.
Moreover $j(R_F)=F$ by Theorem~\ref{th:canonical}.

\begin{prop}[Greatest character by restriction and translation]\label{p:gaussframe}
The following assertions hold for the fiber of $\pi$ over $(f,v)$.
\begin{enumerate}
\item If $L$ embeds as a valued $K$-field into $\widehat M$ as in
Theorem~\ref{t:gausspath}, this fiber has a greatest element, is
path connected and has a compact interval of values on each state.
If $L$ itself has rational Gauss coordinates, the fiber strongly
deformation retracts onto its greatest element.
\item For reductive $G$, existence of a greatest integral extension
of $f$ to $E=L^B$ with the induced absolute value suffices for
existence of a greatest element of the fiber. In particular an
isometric embedding of $E$ into such a completion suffices.
\end{enumerate}
\end{prop}
\begin{proof}
For the first part apply the continuous order-preserving surjection
$j$ to Theorem~\ref{t:gausspath} and use compactness from
Proposition~\ref{p:invval}. When $L=M$, take the homotopy
$F\mapsto j(H_t(R_F))$. It starts at $F$, ends at the same
greatest character for every $F$, and dominates $F$ at every
intermediate time. It therefore fixes the greatest character.
Joint continuity follows from Theorems~\ref{th:canonical}
and~\ref{t:gausspath}.

For the second part let $q_*$ be the greatest extension to $E$.
Extend it to $Q$ on $L$ by Theorem~\ref{t:motextension}.
Set $F_*=j(Q)$. By \eqref{eq:gaussretract}, the restriction of
$R_{F_*}$ to $E$ dominates $q_*$. It is itself an extension with
the prescribed scalar norm, so equality holds. For any other $F$ in
the fiber we have $R_F|_E\le q_*$. The weights $\ell$ in
Theorem~\ref{th:boreltest} are common to both characters. In each
highest weight sum every term for $F$ is at most the corresponding
term for $F_*$. Taking roots and limits in \eqref{eq:highestlimit}
gives $R_F\le R_{F_*}$ on all regular arrays. Applying this to
$\widehat T$ proves $F\le F_*$. In particular the answer is
independent of the choice of extension of $q_*$ to $L$.
\end{proof}

The distinction between the two fields makes the conclusion useful
even when no coordinates adapted to $v$ are known on $L$. For
example, a valuation nontrivial on a large set of weight vectors
can be trivial on all ratios of equal weight.

\begin{proof}[Proof of Theorem~\ref{Q}]
The general assertions follow from Theorem~\ref{t:gausspath} and
Proposition~\ref{p:gaussframe}. For the two special cases observe
that $X\simeq G^{k-1}$ is rational over $K$ for connected reductive
$G$. The big cell expresses a dense open subset of $G$ as the
product of a split torus with two products of root groups, each
root group an affine line \cite[Theorem~21.84 and Summary~21.86]{MilneAG}.
Thus $E$ is a subfield of a purely transcendental field over $K$.
When $v|_E=0$, equip that ambient rational field with the trivial
absolute value, which is Gauss with every radius one. The embedding
is isometric on $E$.

In complexity zero $E=K$. In complexity one the multivariate extension of
L\"uroth's theorem, due to Gordan in characteristic zero and
Igusa in general, gives $E=K(z)$ \cite[Theorem~3, p.~15]{SchinGauss},
\cite[p.~2]{ChezeGauss}. A nontrivial absolute value on $K(z)$
trivial on $K^\times$ has some $|z-c|\ne1$ by factorization over
$K$. If this norm exceeds one, $|z|>1$ and $u=1/z$ has norm
less than one. Otherwise take $u=z-c$ of norm less than one.
Distinct powers of $u$ have distinct absolute values, so a polynomial
in $u$ has norm equal to its largest term. This gives Gauss
coordinates and proves the claim.
\end{proof}

For example, both minimal positive-dimensional cases in
Section~\ref{s:liftreduction} have a simultaneous maximum on every
fiber. For a triple of $\mathrm{SL}_3$ it can be calculated by taking
the largest extension in a Gauss coordinate obtained from the triple
ratio by translation or inversion if necessary, followed by
the highest weight limit. For a quadruple of $\mathrm{SL}_2$ the
sharper result of Theorem~\ref{N} gives a path inside the fiber
from every point to this maximum with a uniform bound for each
fixed state.

\section{Ordinary spectra under arbitrary field extensions in characteristic zero}\label{s:fieldfive}

There are two ways in which extending the coefficient field could
introduce new choices. Algebraic conjugation can change the value
of a character on a tensor with algebraic entries. A tensor varying
in a family can also have a value at the generic point different
from the supremum over the closed points. We show that the former
possibility accounts for all connected components of a restriction
fiber. For the latter we obtain a simultaneous contraction and a
topological criterion for uniqueness.

In this section all ground fields have characteristic zero and carry
the trivial absolute value. Auxiliary Gauss fields will have explicit
radii. Fix $k\ge2$ and write $\cD_k(F)$ for the space of ordinary
characters on $k$-tensors over $F$, with the pointwise topology.
The value on a nonzero array with $m$ entries lies in $[1,m]$.
Projection onto a nonzero entry gives the lower bound, and insertion
of the entries followed by folding gives the upper bound.
In particular these spaces are compact Hausdorff, since each
character identity and each restriction inequality cuts out a closed
subset of the corresponding product of compact intervals. The order
on characters used below is pointwise.

\subsection{The largest extension from an algebraically closed field}
A fixed array has exponentially many entries in its successive
powers. The linear span of their scalar values grows at most
polynomially. This is the interpolation principle behind the
polynomial characterization and closed sublevel sets of Christandl,
Hoeberechts, Nieuwboer, Vrana and Zuiddam
\cite[Corollary~2.4 and \S3]{CHNVZField}. See also
\cite[Lemma~2.38]{ZhouCut}. We need the estimates for a prescribed
character, uniformly in this character, with the coordinate ring
allowed to vary.

\begin{lem}[Generic specialization]\label{l:fieldgeneric}
Let $K$ be algebraically closed, $E/K$ any extension and
$f\in\cD_k(K)$. Given an array $A$ over $E$, choose a finitely
generated $K$-subalgebra $B\subset E$ containing its entries. Then
\begin{equation}\label{eq:fieldsup}
 S_{E/K}(f)(A)=
 \sup_{x\in\operatorname{Hom}_{K\text{-alg}}(B,K)} f(A(x))
\end{equation}
is independent of $B$. It defines the greatest extension of $f$ to
$E$. The map $S_{E/K}$ is continuous and compatible with restriction
to intermediate fields.
\end{lem}
\begin{proof}
Let $W_n\subset B$ be the $K$-span of the products of at most $n$
entries of $A$, including the empty product. If $A$ has $m$ entries
then $d_n=\dim_K W_n\le(n+1)^m$ by counting exponent vectors. Fix
a basis $e_1,\ldots,e_{d_n}$ of $W_n$ and write
\[
 A^{\bp n}=\sum_{j=1}^{d_n} e_j C_j,\qquad
 M_n=\max_j f(C_j),
\]
where $C_j$ are arrays over $K$. Let $X=\operatorname{Spec}B$.
Its $K$-points are dense by the Nullstellensatz
\cite[Tag~00FV]{FieldStacks}, applied to each nonzero localization
$B[1/b]$ at a single element $b$. On any Zariski dense subset
$U\subset X(K)$ evaluations span $W_n^\vee$. Otherwise a nonzero
element of $W_n$ vanishes on a dense subset of the reduced scheme
$X$. Select $d_n$ points whose evaluations form a basis of the dual.
Inverting their evaluation matrix expresses each $C_j$ as a linear
combination of the $d_n$ specialized powers. Subadditivity for
arrays of the same format and invariance under nonzero scalar
multiplication give
\begin{equation}\label{eq:fieldint}
 d_n^{-1}M_n\ \le\ \sup_{x\in U} f(A(x))^n\ \le\ d_n M_n.
\end{equation}
The right inequality uses the original expansion at each point.
The coefficient arrays are determined by $A$ and the chosen basis
inside $E$. Taking roots proves independence of $U$ and $B$.

In particular, for any threshold strictly below the supremum the
points at or below that threshold lie in a proper closed subset
after taking their Zariski closure. Hence finitely many suprema can
be approximated from below at the same point. Indeed, take one ring
containing all entries, intersect the resulting nonempty open sets
in its irreducible spectrum, and choose a $K$-point there. Applying
this to two arrays proves both additivity on external sums and
multiplicativity on grouped products. In each case the upper bound
holds at every point and simultaneous approximation proves the
opposite bound. For a restriction, include the matrix entries of
all local maps in the ring. Specialization preserves the restriction
and gives monotonicity. Constant arrays recover $f$.

If $Q$ is any extension of $f$, the original expansion over $E$
gives $Q(A)^n\le d_n M_n$, so \eqref{eq:fieldint} proves maximality.
For $A\ne0$ some $C_j$ is nonzero for each $n$, and
\[
 \left|\log S_{E/K}(f)(A)-n^{-1}\log M_n\right|
 \le n^{-1}\log d_n.
\]
This is uniform in $f$ and the approximants are continuous. The zero
array gives a constant function. Compatibility with intermediate
fields follows by taking the ring generated by the entries alone.
\end{proof}

\subsection{An order bound for Taylor coefficients}
To move a character towards \eqref{eq:fieldsup}, we use a Taylor
expansion at the generic point. In a rational function field ordinary
degree bounds suffice after denominators are cleared. For a finite
algebraic extension we need a bound that survives cancellation among
different algebraic functions. The field norm supplies such a bound,
including after arbitrary linear combinations over the larger field.

Fix a transcendence basis $(z_i)_{i\in I}$ for $E/K$. Translation
$z_i\mapsto z_i+Y_i$ determines a $K$-algebra homomorphism
\[
 \tau:E\longrightarrow
 \bigcup_{\substack{J\subset I\\J\ \mathrm{finite}}}
 E[[Y_j:j\in J]]
\]
reducing to the identity at $Y=0$. On rational functions denominators
have nonzero constant term. For an element algebraic over the
rational function field, lift its separable minimal equation with
the given constant root. In each successive total degree the new
unknown homogeneous part is multiplied by the nonzero derivative
at that root, while all other terms are already determined. This
gives existence and uniqueness. On a finite extension a primitive
element gives a homomorphism by this construction, since nonzero
elements have invertible images. Uniqueness on each element gives
compatibility on composita. Every equation uses finitely many
variables, and adjoining further variables leaves its unique lift
unchanged. This also proves that any finite family of elements is
contained in a field
\[
 K(z_1,\ldots,z_d)\subset F\subset E,\qquad
 [F:K(z_1,\ldots,z_d)]<\infty,
 \qquad \tau(F)\subset F[[Y_1,\ldots,Y_d]]
\]
after relabeling the necessary variables. Write $D_J$ for the
coefficient of $Y^J$ in $\tau$, with $J$ now a multi-index. These
are the Hasse derivatives for the chosen coordinates.

\begin{lem}[Linear order of jets]\label{l:fieldjets}
Keep $K$ algebraically closed. For each array $A$ over $E$, choose
$F$ as above containing its entries and use $W_n$ from
Lemma~\ref{l:fieldgeneric}. There is an integer $C\ge0$, independent
of $n$, for which the map
\[
 E\otimes_K W_n\longrightarrow E[[Y_1,\ldots,Y_d]]/(Y)^{Cn+1},
 \qquad a\otimes b\longmapsto a\,\tau(b)\bmod (Y)^{Cn+1}
\]
is injective for every $n\ge1$.
\end{lem}
\begin{proof}
First, $E\otimes_K F$ is a domain. Write two nonzero elements using
$K$-independent second factors in each separate expansion. Form a
finitely generated subalgebra of $E$ containing all first coefficients
and the inverses of one nonzero coefficient from each expansion.
A $K$-point exists by the Nullstellensatz and specializes both sums
to nonzero elements of $F$. Their product therefore cannot have
been zero. Here the tensor product of the subalgebra with $F$
injects into $E\otimes_K F$ by flatness over $K$.

Write $Z_i=1\otimes z_i$, keeping these coordinates distinct from
$z_i\otimes1$. The $Z_i$ are algebraically independent over $E$
by scalar extension of the polynomial subalgebra. Localizing the
domain at the nonzero polynomials of $E[Z]$ gives
\[
 E(Z)\otimes_{K(z)}F,
\]
a domain of dimension $h=[F:K(z)]$ over $E(Z)$, hence a field.
Use a fixed $K(z)$-basis of $F$ to represent multiplication in it.
The matrices for multiplication by $1$ and by the entries of $A$
in the second factor have a common denominator $p(Z)\in K[Z]$
with $p\ne0$, and numerator entries of total degree at most $b$,
for some integer $b$. Every nonzero $w\in E\otimes_K W_n$ thus has
a multiplication matrix of the form $p^{-n}P$, with entries of $P$
in $E[Z]$ of degree at most $bn$. Using $1$ among the generators
pads all shorter products to length $n$.

The constant term of the characteristic polynomial of this matrix
is $\pm\det(P)/p^{hn}$, with nonzero numerator of degree at most
$hbn$. All coefficients belong to $E[Z,1/p]$. By Cayley--Hamilton
the equation for $w$ already holds in $E\otimes_K F$, which contains
$1/p$ and injects into the localized field. Apply $a\otimes u\mapsto
a\,\tau(u)$ to this equation. The denominator has nonzero constant
term $p(z)$. Translation $Z\mapsto z+Y$ is an isomorphism of
polynomial rings over $E$, so the translated numerator is nonzero
and has order at most $hbn$. The equation expresses the translated
constant coefficient as a multiple of the image of $w$ in the
power series ring. Its order bounds the order of that image from
above. This proves the assertion with $C=hb$, also for $d=0$.
\end{proof}

\subsection{A canonical deformation over algebraically closed constants}
The two estimates have different roles. Polynomial interpolation
describes the desired endpoint using only constants. The order bound
allows us to recover those constants from the Taylor expansion at
a cost tending to one as the radius increases. We use the Gauss
construction of \cite[Proposition~2.5]{Sim} in the form of
Lemma~\ref{l:gaussmax}.

\begin{thm}[Relative Taylor deformation]\label{t:fieldhomotopy}
Let $K$ be algebraically closed and $E/K$ arbitrary. There is a
continuous map
\[
 [0,1]\times\cD_k(E)\longrightarrow\cD_k(E),\qquad
 (u,Q)\longmapsto H_u Q
\]
over $\cD_k(K)$ with
\[
 H_0 Q=Q,\qquad H_1 Q=S_{E/K}(Q|_K),\qquad
 H_s H_t Q=H_{\max(s,t)} Q.
\]
It is increasing in $u$ and order preserving in $Q$, and commutes
with embeddings of extensions over $K$ and automorphisms of the
pair $(E,K)$. In particular it is a strong deformation retraction
onto the greatest section. For a nonzero array $A$ and $C$ as in
Lemma~\ref{l:fieldjets}, one has for $0<u<1$
\begin{equation}\label{eq:fieldend}
 u^C S_{E/K}(Q|_K)(A)\le (H_u Q)(A)\le S_{E/K}(Q|_K)(A).
\end{equation}
\end{thm}
\begin{proof}
Choose the coordinates used for $\tau$. For $0<u<1$ give the
variables occurring in $\tau(A)$ common Gauss radius $u$. Set
\[
 (H_u Q)(A)=(\mathcal G_{(u,\ldots,u)} Q)(\tau(A)),
\]
using the extension to the completion given by \eqref{eq:motlip}.
Each series converges there since coefficients have trivial norm.
Adding finitely many unused variables changes no polynomial value
by \eqref{eq:gausserror} and passage to roots. The same holds for
series by continuity. In the absence of variables use $Q$ itself.
The map $\tau$ preserves the trivial absolute value, since a nonzero
element has nonzero constant term and higher terms have smaller
norm. Consequently all local restriction matrices over $E$ map to
integral matrices. Pullback gives an ordinary character, and $\tau$
fixes the coefficients in $K$.

If $A$ has $m$ entries, truncation at total degree $a$ changes the
value by at most $mu^{a+1}$ by \eqref{eq:motlip}. Thus continuity
for polynomials in Lemma~\ref{l:gaussmax} gives joint continuity on
$0<u<1$ by locally uniform approximation. The case $a=0$ gives
joint continuity at zero.

We record a formula for this homotopy that uses only finitely many
coefficients at each power. Suppose $A\ne0$, put $B_n=A^{\bp n}$
and take an integer $L\ge\max(1,C)$ with $mu^L<1$. Write
\[
 T_n(u,Q,L)=\max_{|J|\le Ln} u^{|J|}Q(D_J B_n),
 \qquad N_n=(Ln+1)^d.
\]
The term $J=0$ has value $Q(A)^n\ge1$. Truncating $\tau(B_n)$ at
total degree $Ln$ gives a polynomial $P_n$ with error in character
value at most $m^nu^{Ln+1}<1$. Apply \eqref{eq:gausserror} to
$P_n$ with exponent one. Since $(H_u Q)(A)^n\ge1$ as well, we get
\begin{equation}\label{eq:fieldtaylor}
 (2N_n)^{-1}T_n(u,Q,L)\le (H_u Q)(A)^n\le 2N_n T_n(u,Q,L).
\end{equation}
Indeed $T_n/N_n$ is bounded above by the polynomial value, which
is at most $(H_u Q)(A)^n+1$, and the upper bound follows by
interchanging the two values in the error estimate. Hence
$(H_u Q)(A)=\lim_n T_n(u,Q,L)^{1/n}$. The constant term proves
$H_u Q\ge Q$. Taking $L$ large enough for two radii at once proves
monotonicity in the radius. The same formula proves monotonicity
in the character.

To handle radius one, put $f=Q|_K$ and expand $B_n=\sum_j e_j C_j$
as in Lemma~\ref{l:fieldgeneric}. The matrix
$(D_J e_j)_{|J|\le Cn,j}$ has full column rank over $E$ by
Lemma~\ref{l:fieldjets}. Multiplying the array of derivatives
$D_J B_n$ by a left inverse expresses each $C_j$ as an
$E$-linear combination of at most $(Cn+1)^d$ such derivatives.
Thus
\[
 M_n\le (Cn+1)^d u^{-Cn} T_n(u,Q,L).
\]
Taking roots and using \eqref{eq:fieldint} gives the first bound
of \eqref{eq:fieldend}. The second follows from maximality. Since
$S_{E/K}(f)(A)\le m$, the endpoint error is at most $m(1-u^C)$
uniformly in $Q$. Lemma~\ref{l:fieldgeneric} proves joint continuity
at one. Monotonicity extends to the endpoints, and every point of
the section stays fixed since it is already greatest in its fiber.

We next verify independence of the transcendence basis. Let $\tau'$
be the translation from a second basis. On the chosen finite field
extension $F/K(z_1,\ldots,z_d)$, substitute
$Y_j\mapsto\tau'(z_j)-z_j$ in $\tau$ while keeping coefficients
in $E$ fixed. The substituted series have zero constant term, so
this is defined coefficient by coefficient. It agrees with $\tau'$
on the rational function field and has the prescribed reduction
on $F$. Uniqueness of the lifts proves equality on $F$. A coefficient
of total degree $a$ in $\tau'(B_n)$ is consequently an $E$-linear
combination of at most $(a+1)^d$ coefficients in $\tau(B_n)$ of
degree at most $a$. Each of the latter has weight at least $u^a$.
With $L$ valid for both choices this bounds $T'_n$ by
$(Ln+1)^d T_n$. The reverse comparison with the other number of
variables proves equality after taking roots. For an embedding
over $K$, extend the smaller transcendence basis to one of the
larger field. Formula \eqref{eq:fieldtaylor} then proves compatibility
with restriction. An automorphism preserving $K$ transports a basis
to a basis, and transports the unique lifts and their coefficients.
Independence gives equivariance, also when the action on $K$ is
nontrivial.

Finally fix $0<s,t<1$ and write $r=\max(s,t)$. Choose $L$ for $r$.
In computing $T_n(s,H_t Q,L)$, truncate the Taylor expansion of
each $D_I B_n$ at degree $Ln$. The error is at most
$m^n t^{Ln+1}<1$. Two translations of the same coordinates compose
by addition of their formal variables. On the algebraic part this
again follows by uniqueness of the lift. Coefficient comparison
therefore gives the Hasse derivative identity
\[
 D_JD_I B_n=\binom{I+J}{I}D_{I+J}B_n.
\]
For $|I|,|J|\le Ln$ the weight $s^{|I|}t^{|J|}$ is at most
$r^{|I+J|}$. The binomial coefficient has absolute value one.
Bounding the truncated polynomial by the sum of the character
values of its terms now gives
\[
 T_n(s,H_t Q,L)\le 1+(Ln+1)^d T_n(r,Q,2L).
\]
Taking roots proves $H_s H_t Q\le H_r Q$. For the reverse bound,
$H_s H_t Q\ge H_t Q$ by the constant term and $H_s H_t Q\ge H_s Q$
by order preservation. The endpoint cases follow by continuity.
\end{proof}

\subsection{Algebraic components of a restriction fiber}
The preceding construction fixes every algebraic coefficient over
the base. We can therefore carry it out after adjoining all such
coefficients and descend it by Galois symmetry. This separates the
connected part of the problem from the algebraic part even when the
original extension is neither normal nor finitely generated.

\begin{thm}[Components of ordinary restriction fibers]\label{t:fieldcomponents}
Let $E/K$ be any extension in characteristic zero and let $D$ be
the algebraic closure of $K$ in $E$. Restriction
$\cD_k(E)\to\cD_k(D)$ has a continuous greatest section. There is
a strong deformation retraction onto its image over $\cD_k(D)$.
For $f\in\cD_k(K)$ put
\[
 \mathcal F_E(f)=\{Q\in\cD_k(E):Q|_K=f\}.
\]
The space $\mathcal F_D(f)$ is profinite. The connected components
and the path components of $\mathcal F_E(f)$ coincide and are
exactly the fibers of its restriction to $\mathcal F_D(f)$.
Each is contractible, with a greatest element.
\end{thm}
\begin{proof}
Choose an algebraic closure of $E$, let $\bar K$ be the algebraic
closure of $K$ in it, and set $L=E\bar K$. The extension $L/E$ is
Galois. Restriction identifies $\Gamma=\operatorname{Gal}(L/E)$
with $\operatorname{Gal}(\bar K/D)$. Indeed it is injective, its
image is compact and hence closed, and the fixed field in $\bar K$
is $\bar K\cap E=D$. Infinite Galois correspondence
\cite[Tag~0BML]{FieldStacks} gives the
identification. By Theorem~\ref{t:motgalois} for the trivial group
the horizontal maps in the commutative square
\[
 \begin{array}{ccc}
 \cD_k(L)/\Gamma&\xrightarrow{\ \sim\ }&\cD_k(E)\\
 \downarrow&&\downarrow\\
 \cD_k(\bar K)/\Gamma&\xrightarrow{\ \sim\ }&\cD_k(D)
 \end{array}
\]
are homeomorphisms. The left map is restriction. Apply
Theorem~\ref{t:fieldhomotopy} to $L/\bar K$. Equivariance descends
the section and the deformation through this square. Continuity of
the descended deformation follows because the quotient map times
the identity on $[0,1]$ is a continuous surjection from a compact
space to a Hausdorff space, hence a quotient map. To check greatestness
lift any character on $E$ to $L$, compare it with the greatest
extension of its restriction to $\bar K$, and restrict back to $E$.
The resulting upper bound depends only on the character on $D$.

By the same Galois theorem the lifts of $f$ to $\bar K$ are a
single orbit of the profinite group $\operatorname{Gal}(\bar K/K)$.
This compact orbit is totally disconnected. Indeed its projections
onto finite Galois subextensions take values in finite orbits, and
these projections separate its points. Thus it embeds as a closed
subspace of a product of finite discrete spaces and has a clopen
basis. The quotient by $\Gamma$ is still profinite. To see this,
separate two disjoint compact $\Gamma$-orbits by a clopen set
containing the first and missing the second, using a finite cover
by clopen neighborhoods. Its saturation is open as a union of
translates and closed as the compact image of a product with
$\Gamma$. Such invariant clopen sets separate points in the compact
quotient, which consequently embeds in a product of two-point
spaces. This quotient is precisely $\mathcal F_D(f)$.

A connected subset of $\mathcal F_E(f)$ maps to a single point of
$\mathcal F_D(f)$. Conversely the descended deformation contracts the
entire inverse image of each point to its greatest extension. This
proves both component assertions.
\end{proof}

\subsection{Uniqueness and the topology of the complex spectrum}
A contraction does not determine whether a component has more than
one point. We now reduce this question to one transcendental
parameter over countable fields. A failure of uniqueness would
force a large disjoint family of open sets in the complex spectrum.
Recall that the countable chain condition means that every pairwise
disjoint family of nonempty open sets is countable.

The closed sublevel theorem also gives a countability statement
that does not require uniqueness. It is important here to distinguish
a section defined over a countable field chosen for each character
from a single countable field working for every character.

\begin{prop}[Countable fields of definition]\label{p:fieldcount}
Let $E$ be algebraically closed of characteristic zero. Any countable
set of points of $\cD_k(E)$ lies in the image of $S_{E/K}$ for some
countable algebraically closed $K\subset E$. Every separable subset
therefore has metrizable closure. Moreover, if a point belongs to
the closure of an arbitrary subset, a sequence from that subset
converges to the point.
\end{prop}
\begin{proof}
For $g\in\cD_k(E)$ the sublevel set $g(A)\le r$ in each fixed
format is Zariski closed by \cite[Corollary~2.4]{CHNVZField}.
Here is the interpolation argument in our conventions. If $A$ lies
in the Zariski closure of this set, $A^{\bp n}$ lies in the linear
span of the powers of its members. Indeed every linear equation
vanishing on these powers pulls back to a polynomial vanishing on
the set. This span has dimension at most $(n+1)^m$ for $m$ entries,
since the coordinates of the power are monomials of degree $n$ in
the entries and the number of possible exponent vectors is at most
$(n+1)^m$. Thus $g(A)^n\le(n+1)^m r^n$ for $r\ge0$, which gives
the claim.

For each of the given characters, each format and each nonnegative
rational threshold, take finitely many defining polynomials of the
sublevel set by the Hilbert basis theorem. Their coefficients
generate a countable field over $\Q$. Let $K$ be its algebraic
closure in $E$. When $A$ lies in a sublevel, the defining equations
persist under all $K$-specializations of its entries. Formula
\eqref{eq:fieldsup} gives $S_{E/K}(g|_K)(A)\le r$ for every rational
$r\ge g(A)$. Maximality gives the reverse comparison with $g(A)$,
so $g=S_{E/K}(g|_K)$. The same argument works after enlarging $K$
to any algebraically closed intermediate field. The section image
is a compact metrizable subspace, being homeomorphic to $\cD_k(K)$
by restriction. It therefore contains the closure of the original
countable set, proving the assertion for separable subsets.

Suppose $g$ belongs to the closure of $U\subset\cD_k(E)$. Start with
a countable field $K_1$ as above for $g$ and enumerate its finite
arrays. At step $n$, fields $K_1\subset\cdots\subset K_n$ and their
enumerations have been chosen. Pick $g_n\in U$ within $1/n$ of $g$
on the first $n$ arrays of each of the first $n$ enumerations.
This is possible by the closure hypothesis. Enlarge $K_n$ to a
countable algebraically closed $K_{n+1}$ containing defining
coefficients for $g_n$ and enumerate its arrays. The union $K_\infty$
is an algebraically closed countable field. On its arrays $g_n$
converges pointwise to $g$, since each array eventually occurs among
the tested coordinates. All the characters are in the image of
$S_{E/K_\infty}$. Continuity of this one section proves convergence
on all arrays over $E$.
\end{proof}

For the global criterion, fix once and for all the countable
algebraically closed field
$K_*=\overline{\Q(t_1,t_2,\ldots)}$ on countably many independent
indeterminates. An extra variable $t$ will always be independent
over this field.

\begin{thm}[A countability criterion for uniqueness]\label{t:fieldccc}
For fixed $k\ge2$ the following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Restriction $\cD_k(E)\to\cD_k(K)$ is injective whenever
$K$ is algebraically closed and $E/K$ is any extension in
characteristic zero.
\item For every countable algebraically closed field $K$ of
characteristic zero, restriction from $K(t)$ to $K$ is injective.
\item Restriction $\cD_k(\C)\to\cD_k(\overline\Q)$ is injective.
\item The space $\cD_k(\C)$ is metrizable.
\item The space $\cD_k(\C)$ is separable.
\item The space $\cD_k(\C)$ satisfies the countable chain condition.
\item Every automorphism of $\C$ fixing $\overline\Q$ acts trivially
on $\cD_k(\C)$.
\item Restriction $\cD_k(K_*(t))\to\cD_k(K_*)$ is injective.
\item Every point of $\cD_k(\C)$ is a countable intersection of
open sets.
\end{enumerate}
If these conditions fail, there are $|\C|$ pairwise disjoint
nonempty open subsets of $\cD_k(\C)$, all meeting a single
restriction fiber over $\overline\Q$.
\end{thm}
\begin{proof}
Clearly (i) implies (ii) and (iii), (ii) implies (viii), and
(iv) implies (ix) by using open balls. We first prove (ii) implies (i).
Given a failure of (i), Lemma~\ref{l:fieldgeneric} gives $Q$ and
an array $A$ with
\[
 Q(A)<(Q|_K)(A(c))
\]
for some $K$-point $c$ of the ring generated by the entries over
$K$. Take the algebraic closure inside $K$ of the field generated
over $\Q$ by the finitely many entries of $A(c)$. This is a
countable algebraically closed field $K_0$. Restrict $Q$ to
$E_0=K_0(\text{entries of }A)$. The point $c$ restricts to a
$K_0$-point of the smaller coordinate ring, so the strict
inequality still exhibits a character below the greatest extension
from $K_0$. In particular uniqueness fails already on $E_0/K_0$.

Embed $E_0$ in its algebraic closure $\Omega$ and extend characters
using Theorem~\ref{t:motextension}. Choose a transcendence basis
$t_1,\ldots,t_d$ of $E_0/K_0$ and let $K_j$ be the algebraic
closure of $K_0(t_1,\ldots,t_j)$ in $\Omega$. All these fields are
countable and $K_d=\Omega$. Assume (ii). At the step from $K_{j-1}$
to $K_{j-1}(t_j)$ the extension of any prescribed $f$ is unique.
At the next step to $K_j$ all its lifts form one Galois orbit by
Theorem~\ref{t:motgalois}. This orbit contains $S_{K_j/K_{j-1}}(f)$,
which is fixed by the entire Galois group since each automorphism
preserves the order and the set of extensions of $f$. The orbit
is therefore a singleton. Iteration gives uniqueness on $\Omega$
and hence on $E_0$, a contradiction.

By compactness and the Hausdorff property, (iii) embeds the complex
spectrum homeomorphically in the spectrum over $\overline\Q$.
There are countably many finite arrays over $\overline\Q$, so this
last space is metrizable. A compact metrizable space has a countable
dense set, obtained by taking finite $1/n$-nets. A countable dense
set must meet each member of a disjoint family of nonempty open
sets. This proves (iii) through (vi) in succession. Also (iii)
implies (vii), since conjugation by the indicated automorphisms
preserves restriction.

We show that failure of (ii) contradicts (vi)--(ix).
Embed the countable field $K$ in $\C$ and choose
$Q\in\cD_k(K(t))$ below the greatest extension of $f=Q|_K$ on
some array. Multiplying through by a common denominator gives a
polynomial array $A(t)$ with the same strict inequality since
nonzero scalars have value one. Use the ring $K[t]$ in
\eqref{eq:fieldsup} to find $c\in K$ and real numbers $b,a$ with
\[
 Q(A(t))<b<a<f(A(c)).
\]
Every such $K$ embeds into $K_*$ by mapping a transcendence basis
to a subset of the countably many indeterminates and extending
algebraically. Transport $Q$ under the resulting embedding of
rational function fields and extend to $K_*(t)$ by
Theorem~\ref{t:motextension}. The displayed strict inequality
persists, so the extension is below the greatest one from its
restriction to $K_*$. This contradicts (viii).

Let $d$ be the maximum degree of the entries of $A$. Choose a
transcendence basis $(z_i)_{i\in I}$ of $\C/K$. Its cardinality
is $|\C|$, since $K$ is countable and algebraic extension of an
infinite field does not increase its cardinality. Define open sets
\[
 U_i=\{g\in\cD_k(\C):g(A(z_i))<b,\quad g(A(c))>a\}.
\]
Each meets the same fiber $\mathcal F_\C(f)$ by transporting $Q$
along $t\mapsto z_i$ and applying Theorem~\ref{t:motextension}.

Choose $n$ such that $(dn+1)b^n<a^n$ and put $q=dn+1$.
No character lies in $q$ of the sets with distinct indices.
Otherwise interpolation of the polynomial $A(t)^{\bp n}$ at those
$q$ distinct points expresses $A(c)^{\bp n}$ as a linear combination
of $q$ specialized powers, implying
\[
 a^n<g(A(c))^n\le\sum_{j=1}^q g(A(z_{i_j}))^n<q b^n,
\]
a contradiction. Thus a character in one $U_i$ lies outside some
other $U_j$. Interchanging the two basis elements extends to an
automorphism of $\C$ over $K$, which contains $\overline\Q$.
This automorphism moves the character, contradicting (vii).

Take $p$ maximal for nonempty intersections of distinct indexed
sets in the entire spectrum, so $1\le p\le q-1$. Choose one such
intersection and one point $g_0$ in it. Every $p$-fold intersection
meets the fiber of $g_0|_K$ by permuting the transcendence basis
over $K$. Partition $I$ into $|I|$ disjoint blocks of size $p$.
The intersections associated to distinct blocks are disjoint by
maximality of $p$. All meet the fiber of $g_0|_{\overline\Q}$, as
claimed. This contradicts (vi).

Finally, consider $g_*=S_{\C/K}(f)$. Given countably many open
neighborhoods of $g_*$, choose a basic neighborhood inside each.
All the arrays tested by these basic neighborhoods have coefficients
in a single countable algebraically closed subfield $L\subset\C$
containing $K$. Choose $z\in\C$ transcendental over $L$ and let
$D$ be the algebraic closure of $K(z)$ in $\C$. Transport $Q$ to
$K(z)$, extend it to $h$ on $D$ by Theorem~\ref{t:motextension},
and put $g'=S_{\C/D}(h)$. Then
\[
 g'(A(z))=Q(A(t))<f(A(c))\le g_*(A(z)).
\]
We claim that $g'$ and $g_*$ agree on $L$. First $L$ and $D$ are
linearly disjoint over $K$. Indeed $L\otimes_K D$ is a domain by
the specialization argument of Lemma~\ref{l:fieldjets}. The map
into $\C$ is injective on $L[z]$ by transcendence. After inverting
the nonzero elements of $L[z]$ the domain is algebraic over
$L(z)$ and hence a field, so the map is injective on the entire
domain. Now for an array over $L$ any $K$-basis of $W_n$ in
Lemma~\ref{l:fieldgeneric} remains a basis of the corresponding
span over $D$. The coefficient arrays and their values under
$f$ and $h$ coincide. Formula \eqref{eq:fieldint} gives the claim.
Thus $g'$ belongs to all the given neighborhoods, contradicting
(ix). This finishes the proof.
\end{proof}

The criterion also detects uniqueness for regular extensions in
characteristic zero. Indeed, if (i)
holds then Theorem~\ref{t:fieldcomponents} and its Galois square
give uniqueness whenever $K$ is algebraically closed in $E$.
Conversely this class of extensions includes all those in (i).
The theorem does not determine which alternative holds for a given
higher arity. For $k=2$ Gaussian elimination identifies every array
with its rank diagonal and all the conditions hold.

\subsection{Absolute contraction and elliptic families}
The relative contractions above leave the character on the base
unchanged. To contract that base as well, we use the interpolation
of Vrana and Zuiddam \cite[Theorem~2.10, Corollary~2.12 and
Theorem~3.1]{VZ}. We give the coefficient argument explicitly
because the spectra of the motivic examples involve number fields,
and the Galois actions must commute with the contraction.

\begin{prop}[Vrana--Zuiddam contraction over characteristic-zero fields]
\label{p:fieldabsolute}
For each fixed site $i$, the complex contraction to the $i$th
flattening rank induces a contraction of $\cD_k(F)$ to that rank
for every field $F$ of characteristic zero. These contractions
commute with restriction along arbitrary field embeddings.
\end{prop}
\begin{proof}
Write $R_i$ for the $i$th flattening rank. The case $k=2$ is
immediate. For $k\ge3$, fix positive leg dimensions $d_j$ for an
array $A\ne0$. Decompose each rational permutation module
$(\Q^{d_j})^{\otimes n}$ under the action of the symmetric group
$\mathfrak S_n$ permuting tensor factors into irreducible summands.
They stay irreducible over $\C$. Indeed the Young symmetrizer
models $\Q[\mathfrak S_n]c_\lambda$ complexify to all the complex
simple modules by \cite[Theorem~5.12.2 and Corollary~5.12.4]{DensityCut}.
A rational simple module has a nonzero map after complexification
to one of these models by semisimplicity. The equations defining
an equivariant map have rational coefficients, so a nonzero map
exists already over $\Q$. Both rational modules are simple, the
target by simplicity after complexification, and the map is an
isomorphism.

Project $A^{\bp n}$ independently on the chosen summands in each
leg. Denote by $\mathcal B_n(A)$ the list of nonzero projected
arrays, using rational bases in the summands. Over $\C$,
\cite[Lemma~3.4]{VZ} places these blocks in the class on which the
interpolation to $R_i$ has the prescribed values. More explicitly,
each block is fixed by the simultaneous action of $\mathfrak S_n$
and has full support on each irreducible leg. The number of blocks
is at most $P_n=(n+1)^{\sum_j d_j^2}$. By
\cite[Theorem~2.10(iv) and the proof of Theorem~3.1]{VZ}, at time
$s\in[0,1]$ the interpolated character starting at $g$ takes the
value $g(B)^{1-s}R_i(B)^s$ on each block $B$. Put
\[
 M_n(g,s,A)=\max_{B\in\mathcal B_n(A)}g(B)^{1-s}R_i(B)^s.
\]
Each block is a local restriction of the power. Conversely the
power is a sum of the included blocks. Hence for the complex
interpolated character $J_s g$ one has
\begin{equation}\label{eq:fieldvz}
 M_n(g,s,A)\le (J_s g)(A)^n\le P_n M_n(g,s,A).
\end{equation}

Now let $g\in\cD_k(F)$. The subfield generated by the coefficients
of $A$ over $\Q$ embeds in $\C$ by choosing images of a finite
transcendence basis and extending algebraically. Transport the
restriction of $g$ to that subfield and extend it to $\C$ by
Theorem~\ref{t:motextension}. The rational projections give the
same list of blocks under this embedding, all block values agree
by restriction, and the ranks agree by invariance of nonvanishing
minors. Consequently $M_n(g,s,A)^{1/n}$ converges by
\eqref{eq:fieldvz}. Use the limit to define $(J_s g)(A)$ and set
the value at zero to zero. The same argument for any finite list
of arrays and local matrices, using one subfield containing all
their entries, transfers each character identity and inequality
from $\C$. It transfers the endpoint and fixed point identities
as well. The error on the logarithmic scale is at most
$n^{-1}\log P_n$, uniformly in $g,s$, proving joint continuity.
The formula involves only rational projections, evaluations and
ranks, so it commutes with every field embedding.
\end{proof}

For elliptic realizations the contraction must preserve the common bigrading.

\begin{cor}[Contraction respecting the common bigrading]\label{c:fieldelliptic}
For the family in Theorem~\ref{t:ellfamily} the full three-site
spectrum and its common Hodge bigrading locus admit a simultaneous
contraction to the same character.
\end{cor}
\begin{proof}
On the presentation \eqref{eq:ellfamily} multiply every arm and
every potential, including the central potential, by a common
factor decreasing continuously from one to zero. This map commutes
with the action of $\Gamma_D$ and preserves \eqref{eq:ellcommon}
because the witnessing $u$ may be multiplied by the same factor.
The image at zero is $\cD_3(D)/\Gamma_D\simeq\cD_3(\Q)$ by
Theorem~\ref{t:motgalois} and belongs entirely to the common locus,
with witness zero. Follow this deformation by the contraction of
Proposition~\ref{p:fieldabsolute} on the remaining ordinary factor,
keeping all parameters zero. Both stages fix the point represented
by a chosen flattening rank and vanishing parameters. Reparametrizing
the stages onto successive halves of the unit interval proves the
assertion.
\end{proof}

The conclusion concerns the topology of monotone characters.
It imposes no additional algebraicity condition on a Hodge class.
For the relation to fullness questions one must also track which
maps of tensor categories induce the maps of spectra.

\begin{proof}[Proof of Theorem~\ref{R}]
Apply Theorem~\ref{t:fieldcomponents} to the relative algebraic closure and Theorem~\ref{t:fieldccc} to the spectrum with trivial norm.
\end{proof}

\section{One invariant valuation as a test for uniqueness}\label{s:extfive}

The proof of Theorem~\ref{th:liftreduction} varies a cocharacter
parameter to recover the price of each array. We now fix the norm
on the field of Borel invariants in advance. When the coordinate
derivations are bounded, one can stop the cocharacter at a finite
scale chosen independently of the array and the ordinary character.
A positive Taylor radius measures the resulting loss of information.
Convexity will show that this loss can never turn a nontrivial
extension space into a singleton at an interior radius.

Throughout these two sections $K$ is algebraically closed of
characteristic zero, $k\ge2$, and $f\in\Delta_k(\V)$. All absolute
values are real, nonarchimedean and trivial on $K^\times$.
We use $\mathcal E_k(f,E)$ with its pointwise order and topology.
It is nonempty by Theorem~\ref{t:motextension} and compact Hausdorff.
Indeed the bounds \eqref{eq:treebounds} put each coordinate in a
compact interval and all character identities, prescribed values
and restriction inequalities are closed conditions.

\subsection{A quantitative Taylor retraction}

Put $E=K(z_1,\ldots,z_D)$ with $D\ge1$ and the $z_i$ independent.
Choose $r_i>0$ such that
\begin{equation}\label{eq:extder}
       r_i|\partial_i a|\le |a| \qquad(a\in E),\qquad
       \partial_i=\partial/\partial z_i .
\end{equation}
For $r=(r_1,\ldots,r_D)$ this condition says precisely that
$z\mapsto z+Y$ is isometric into $E(Y)$ with the Gauss norm of
radii $r$ in $Y$. Indeed iteration bounds the coefficient
$\partial^I a/I!$ of a translated polynomial by $|a|/r^I$,
since every nonzero integer has norm one. The constant term
attains the required norm. Passing to quotients gives the isometry.
Conversely the terms of degree one give \eqref{eq:extder} on
polynomials and the quotient rule extends it to the field.

For the Gauss norm in $z$ we can take the given Gauss radii,
by differentiating monomials. Existence of some positive radii
persists under a rational change of generators. Each new partial
derivative is a fixed $E$-linear combination of the original ones
by the chain rule. For an arbitrary norm the condition can fail.
For example, in $K((t))$ choose $0<|t|<1$ and
$u=\sum_{j\ge1} t^{j!}$. The truncations $u_n$ through $j=n$
satisfy $|u-u_n|=|t|^{(n+1)!}$. If a nonzero polynomial
$P(t,U)$ of bidegree $(a,b)$ vanished at $u$, the polynomial
$P(t,u_n)$ would be divisible by $t^{(n+1)!}$ and have degree
at most $a+b n!$. It would vanish for all large $n$, giving
infinitely many roots over $K(t)$. Thus $t,u$ are independent,
and $\partial_u(u-u_n)=1$ precludes a positive bound in
\eqref{eq:extder}.

For $0<s\le1$ define
\[
 (J_sQ)(A)=(\mathcal G_{sr}Q)(A(z+Y)),\qquad J_0Q=Q,
\]
using the Gauss construction of \cite[Proposition~2.5]{Sim} in
the form of Lemma~\ref{l:gaussmax}. The isometry ensures that
these characters lie in the original extension space. The same
formula at Gauss norms gave the path of Theorem~\ref{t:gausspath}.

\begin{prop}[Composition and convexity in the radius]\label{p:extconvex}
The operators $J_s$ are jointly continuous in $s,Q$, preserve the
pointwise order and satisfy
\[
 Q\le J_sQ\le J_tQ\quad(0\le s\le t\le1),\qquad
 J_sJ_t=J_{\max(s,t)}.
\]
For a nonzero array $A$ the function
$x\mapsto\log (J_{\exp x}Q)(A)$ is convex on $(-\infty,0]$.
If the extension space has at least two points, so does
$\operatorname{Fix}(J_s)$ for every $s<1$.
\end{prop}

\begin{proof}
Clear a common polynomial denominator. Its norm is independent
of $s,Q$, so it suffices to treat a polynomial array $A$ of
individual degrees at most $b$. Put
\[
 B_{n,I}(z)=[Y^I]A(z+Y)^{\bp n},\qquad N_n=(nb+1)^D.
\]
By \eqref{eq:gausserror},
\begin{equation}\label{eq:extconvex}
 (J_sQ)(A)=\lim_{n\to\infty}
       \left(\max_I (sr)^I Q(B_{n,I})\right)^{1/n}.
\end{equation}
The maximum before taking the root differs from $(J_sQ)(A)^n$
by a factor between $N_n^{-1}$ and $N_n$. The constant term
gives the lower bound $Q(A)$ after roots. The maxima are
nondecreasing in both arguments. For $A\ne0$, omit zero coefficient
arrays and take logarithms. The functions before passage to the
limit are maxima of affine functions of $x$ with slopes $|I|/n$.
Their pointwise limit retains the convexity inequality.
Continuity at positive radii follows from Lemma~\ref{l:gaussmax}.
At zero the expansion with $n=1$ gives
\[
 0\le (J_sQ)(A)-Q(A)\le
             \sum_{I\ne0}(sr)^I Q(B_{1,I}).
\]
The fixed entry bounds make convergence uniform in $Q$.

For $0<s\le t$, introduce a second tuple $W$. The two expansions
of $A(z+W+Y)^{\bp n}$ give
\[
 B_{n,I}(z+W)=\sum_{J\ge I}\binom{J}{I} W^{J-I}B_{n,J}(z).
\]
Apply $\mathcal G_{tr} Q$ in $W$. Subadditivity, scalar covariance
and \eqref{eq:gausserror} yield
\[
 (sr)^I(J_tQ)(B_{n,I})
 \le\sum_{J\ge I}(tr)^J Q(B_{n,J})
 \le N_n^2 (J_tQ)(A)^n .
\]
Taking the maximum and roots in \eqref{eq:extconvex} proves
$J_sJ_tQ\le J_tQ$. Extensivity gives equality. In the other order
apply $J_t$ to $Q\le J_sQ\le J_tQ$ and use idempotence.
The cases involving zero follow from the definition.

Suppose $\operatorname{Fix}(J_s)$ is a singleton for $0<s<1$.
Both $J_sQ$ and $J_1Q$ lie in it for every $Q$. For each nonzero
array the convex nondecreasing function above is constant on
$[\log s,0]$. Every secant slope to the left is bounded above by
the zero slope on that interval and below by zero. Consequently
the function is constant everywhere. Passing to radius zero shows
$Q=J_sQ$ for every $Q$. The assertion for $s=0$ is immediate.
\end{proof}

The last argument also gives an explicit separation estimate in the
Gauss case. Write $Q_{\max}=\mathcal G_r f=J_1Q$ by
Theorem~\ref{t:gausspath}. If $0<u<s<1$ and $A\ne0$, the chord
between $\log u$ and $0$ gives
\begin{equation}\label{eq:extgap}
 \log\frac{Q_{\max}(A)}{(J_sQ)(A)}
 \ \ge\ \frac{\log s}{\log u}
               \log\frac{Q_{\max}(A)}{(J_uQ)(A)} .
\end{equation}
Thus a strict gap at radius zero remains strict at every interior
radius, by continuity at zero and the displayed inequality.

\subsection{Uniform control of the flag coordinates}

Return to $k\ge3$, $G=\prod_\nu\mathrm{SL}_{m_\nu}$,
$P=G^k$, $X=P/\operatorname{diag}G$ and the lower triangular
Borel $B$ in $P$. Identify $E=K(X)^B$ with the field in
Proposition~\ref{p:flagfield} in the coordinates of
\eqref{eq:flagvertex} and \eqref{eq:flagedge}, using the products
in \eqref{eq:flagproductcount}. We assume $D>0$. For an invariant
valuation $v$ on $K(X)$ let $\mathcal F(f,v)$ be the fiber of
$D_k(G)$ over $(f,v)$. The following result fixes a single $v$
for every $f$ once the norm and an interior radius are prescribed.

\begin{thm}[A single invariant valuation]\label{t:extsingle}
Give $E$ an absolute value satisfying \eqref{eq:extder} and fix
$0<s<1$. There exists a $P(K)$-invariant valuation $v_*$ of
$K(X)$ inducing this absolute value on $E$, independent of $f$,
such that restriction $F\mapsto R_F|_E$ gives closed embeddings
\[
 \operatorname{Fix}(J_s)\ \subseteq\
 \mathcal F(f,v_*)\ \subseteq\ \mathcal E_k(f,E)
\]
after identifying the middle space with its image. The first
inclusion admits a continuous retraction. In particular the fiber
over $(f,v_*)$ is a singleton if and only if the entire extension
space for this absolute value is a singleton.
\end{thm}

\begin{proof}
Write the flag coordinates as $z_j=b_j/a_j$ with $a_j,b_j$
products of signed determinants on $X$. In each pair the multisets
of row prefix lengths agree separately in each factor and at each
site, as in Lemma~\ref{l:flagencode}. These are the flag coordinates
adapted there from Fock and Goncharov \cite[\S9]{GradFG}.
Use the section of Proposition~\ref{p:flagfield} to take $h\in P(E)$
such that $a_j(h)\ne0$ and $b_j(h)=z_j a_j(h)$ for all $j$.
Let $S$ be an independent indeterminate with Gauss norm
$|S|=T>1$ over $E$. Set $g=d(S)h$, using in every factor and
at every site the cocharacter preceding Lemma~\ref{l:flagencode}.

For $p\in P(K)$ one has finite Laurent expansions
\begin{align*}
 S^{-N_j} a_j(pg)&=c_j(p)a_j(h)+\alpha_j(p,S),\\
 S^{-N_j} b_j(pg)&=c_j(p)b_j(h)+\beta_j(p,S).
\end{align*}
Here $N_j$ is the sum of the integers $a(m-a)$ for the prefixes
of lengths $a$ in factors of size $m$. Indeed, expanding a wedge
of the first $a$ rows of $p d(S)h$ gives a sum over sets of $a$
rows of $h$. The coefficient is the corresponding minor of the
first $a$ rows of $p$ times the power of $S$ for the selected
rows. Only the first $a$ rows attain exponent $a(m-a)$.
Multiplying the resulting leading principal minors of $p$ gives
$c_j(p)$, the same on both sides by equality of the multisets.
All remaining terms have strictly negative powers after division
by $S^{N_j}$. Their coefficients are polynomials in the entries
of $p$ over $E$, so each is bounded by the maximum norm of its
finitely many coefficients over $E$, uniformly in $p$.

The common open set $\Omega$ where all $c_j$ are nonzero contains
the identity. On $\Omega(K)$ one has $|c_j(p)|=1$. Choose $T$
large enough that for every $p$ and $j$
\[
 |\alpha_j|<|a_j(h)|,\qquad
 \max\{|\beta_j|,|z_j|\,|\alpha_j|\}<s r_j|a_j(h)|.
\]
The uniform bounds just proved make this possible. Therefore for
$p\in\Omega(K)$,
\[
 |a_j(pg)|=T^{N_j}|a_j(h)|,\qquad
 \xi_j(p)=\frac{b_j(pg)}{a_j(pg)},\qquad
 |\xi_j(p)-z_j|\le s r_j .
\]
In particular $\xi_j(1)=z_j$ since a diagonal matrix preserves
the prefix sets and the powers cancel.

For $Q\in\mathcal E_k(f,E)$ put $Q'=\mathcal G_T Q$ on $E(S)$
and $F_Q=F_{g,Q'}$ as in \eqref{eq:univmodel}. By
Lemma~\ref{l:orbitavg} and Theorem~\ref{th:canonical},
\[
 e^{-v_*(a)}=\sup_{p\in P(K)} |a(pg)|
                  \qquad(0\ne a\in K[X])
\]
defines the scalar norm of $R_{F_Q}$ on regular functions, with
extension to the field by quotients. Its independence of $Q$ and
$f$ follows from the formula. The same lemma permits computing
the supremum for any regular array on $\Omega(K)$, since every
nonempty open set giving an approximation meets $\Omega$ in a
$K$-point by irreducibility.

If $A(z)$ is a polynomial array of coordinate degrees at most
$d_j$, put $c=\prod_j a_j^{d_j}$. Both $c$ and $cA(b/a)$ are
regular, and $|c(pg)|$ is constant and positive on $\Omega(K)$.
Dividing the two orbit formulas hence gives
\begin{equation}\label{eq:extsand}
 R_{F_Q}(A)=\sup_{p\in\Omega(K)} Q'(A(\xi(p))).
\end{equation}
For a scalar polynomial, \eqref{eq:extder} bounds every Taylor
term on this set by the norm of the polynomial at $z$. The
ultrametric inequality gives the same upper bound for the value.
Equality is attained at $p=1$, so $v_*$ induces the given norm
on $E$, also on quotients.

For an array the identity element gives the lower bound $Q(A)$.
Expand the $n$-th grouped power at $z$ with the coefficients
$B_{n,I}$ of \eqref{eq:extconvex}. Since $Q'$ extends $Q$,
\[
 Q'(A(\xi(p)))^n
       \le N_n\max_I (sr)^I Q(B_{n,I}).
\]
This bound is uniform on $\Omega(K)$. Taking the supremum and
then roots gives
\[
                  Q\le R_{F_Q}|_E\le J_sQ .
\]
The inequalities extend to all arrays by clearing denominators,
using the scalar equality already proved.

The restriction on $\mathcal F(f,v_*)$ is injective by
Theorem~\ref{th:boreltest} since the weights are prescribed by
$v_*$. It is a closed embedding by continuity and compactness.
For $J_sQ=Q$ the inequalities above put $Q$ in its image.
The fixed set is closed, and $J_s$ restricted to that image is
the required retraction by Proposition~\ref{p:extconvex}. The
same proposition proves the equivalence for singletons.
\end{proof}

In particular this applies to every Gauss norm and to every norm
in one variable. For the latter, if $|z|>1$ use $1/z$.
Otherwise either some $z-\lambda$ has norm below one or every
linear factor has norm one. In the first case every other linear
factor has norm one, so factorization gives the Gauss norm in
$z-\lambda$. In the second case the norm is trivial. The chain
rule then suffices in the original coordinate. These cases include
$D(3,3)=D(2,4)=1$. For higher $D$ the example above explains
why the argument does not replace the full quantifier over
absolute values in Theorem~\ref{th:liftreduction}.

\section{Valued descent, curves and the four-site dichotomy}\label{s:extorbit}

In one variable the radius can change under passage to a finite
cover. To compare such radii we need to descend integral characters
through extensions where a change to a basis of invariants may
have unbounded cost as the tensor power grows. We keep that cost
bounded by performing descent after taking each power. We then
examine the action of changes of uniformizer on the resulting
spaces. This will give a single alternative for all interior
four-site fibers with rationally proportional logarithmic radii.

\subsection{Descent with a prescribed absolute value}

Let $M/E$ be an algebraic Galois extension of valued extensions of
$K$. In this subsection the entire group
$\Gamma=\operatorname{Gal}(M/E)$ preserves the specified absolute
value on $M$. Thus it acts on characters by
$(\sigma Q)(A)=Q(\sigma^{-1}A)$. We use the semilinear descent
underlying Theorem~\ref{t:motgalois} and
\cite[Tag~0CDR]{StacksMot}, with an estimate that also permits
ramification.

\begin{thm}[Galois descent at a fixed norm]\label{t:extgalois}
Restriction induces a homeomorphism
\[
             \mathcal E_k(f,M)/\Gamma
                       \ \simeq\ \mathcal E_k(f,E).
\]
If $\mathcal E_k(f,M)$ is connected, the two extension spaces
are singletons simultaneously.
\end{thm}

\begin{proof}
Restriction is continuous and surjective by
Theorem~\ref{t:motextension}, and is constant on orbits. First
suppose the degree $d$ is finite. Fix two characters $Q,Q'$ with
the same restriction. For an $M$-array $A$ put
$B=\bigoplus_{\sigma\in\Gamma}\sigma A$. For $n\ge1$ each leg
of $B^{\bp n}$ is the sum of blocks indexed by $\Gamma^n$.
Left multiplication on all $n$ labels defines a free action.
On each leg let $P_{\tau,i}$ permute blocks by this action and keep
the internal indices fixed. Then
\[
   \left(\bigotimes_i P_{\tau,i}\right)
             \tau(B^{\bp n})=B^{\bp n}.
\]
Indeed the entry in the block labeled by $(\sigma_1,\ldots,\sigma_n)$
is sent to its conjugate in the block with labels
$(\tau\sigma_1,\ldots,\tau\sigma_n)$.

Choose $\theta\in M$ with pairwise distinct conjugates. The
equalities $\sigma\theta=\tau\theta$ for distinct automorphisms
cut out finitely many proper $E$-linear subspaces, whose union
cannot cover the space over the infinite field $E$.
The matrix
\[
 D_{\sigma,j}=(\sigma\theta)^j
          \qquad (\sigma\in\Gamma,\ 0\le j<d)
\]
is invertible by its Vandermonde determinant. On each orbit of
blocks, identify the labels with $\Gamma$ using a representative,
and on each internal coordinate use $D$ as a basis matrix.
This gives matrices $D_i$ on the legs with
$P_{\tau,i}\tau(D_i)=D_i$. The array
$C_n=(\bigotimes_i D_i^{-1})B^{\bp n}$ therefore has entries
in $E$, since
$\tau(D_i^{-1})=D_i^{-1}P_{\tau,i}$.

Choose $\lambda\in M^\times$ with norm the largest among one
and all entry norms of $D,D^{-1}$. This one scalar controls all
blocks on every leg at every $n$. The matrices
$\lambda^{-1}D_i$ and $\lambda^{-1}D_i^{-1}$ are integral, so
\[
 |\lambda|^{-k} Q(B)^n
               \le Q(C_n)\le |\lambda|^k Q(B)^n .
\]
The same inequalities hold for $Q'$. Since $Q(C_n)=Q'(C_n)$,
taking roots and passing to the limit gives
\[
        \sum_{\sigma\in\Gamma} Q(\sigma A)
             =\sum_{\sigma\in\Gamma} Q'(\sigma A).
\]
Applying this identity to grouped products of arbitrary powers
of a finite list of arrays gives equality of the sums of every
real polynomial in their evaluation coordinates over the two
orbits, with multiplicities. If $Q'$ were outside the orbit of
$Q$, choose one separating array for each point of that finite
orbit. In the resulting finite coordinate space let $V$ be the
set of vectors for the orbit of $Q$. The polynomial
$\prod_{v\in V}\sum_j (x_j-v_j)^2$ vanishes on that orbit and
is strictly positive at $Q'$. Nonnegativity contradicts the
identity for the sums. This proves the finite assertion.

For infinite algebraic Galois $M/E$, any finite list of arrays
lies in a finite Galois subextension. The finite result and
surjectivity of restriction of Galois groups give a conjugation
matching the two characters on that list. These conditions are
closed in the compact Krull topology, since each depends only on
a finite quotient. Their finite intersection property gives a
single conjugation on all arrays. The action is continuous by
the same finite-coordinate argument. Compactness of the source
and the Hausdorff property of the target give the homeomorphism.

If the lower space is a singleton, the upper space is one orbit.
Its restriction to any finite Galois subextension is a finite
Hausdorff space, hence a singleton by connectedness. Such
restrictions determine the characters, giving uniqueness upstairs.
The reverse implication follows by surjectivity.
\end{proof}

One can recover the scalar parameter of a valued curve directly
from its value group. Write
\[
      \mathcal U_r=\mathcal E_k(f,K(t)),\qquad |t|=r
                  \quad(0<r\le1),
\]
where the norm is Gauss in $t$. In particular $r=1$ denotes the
trivial absolute value.

\begin{cor}[Curves and rational multiples of the logarithmic radius]
\label{c:extcurve}
For positive integers $a,b$, $\mathcal U_r$ is a singleton if and
only if $\mathcal U_{r^{a/b}}$ is a singleton. If $C/K$ is a
finitely generated field of transcendence degree one with a
nontrivial absolute value, there is a largest value $r<1$ of a
nonzero element of norm below one. Choosing a uniformizer of
norm $r$ identifies $\mathcal E_k(f,C)$ homeomorphically with
$\mathcal U_r$. A finite extension of such valued function fields
preserves the answer to the uniqueness question.
\end{cor}

\begin{proof}
For $m\ge1$, the inclusion $K(t^m)\subset K(t)$ is Galois of
degree $m$ with automorphisms $t\mapsto\zeta t$, $\zeta^m=1$.
The distinct substitutions give the lower degree bound and the
equation of $t$ gives the upper bound. All substitutions preserve
the norm, and the restriction is Gauss of radius $r^m$.
Theorems~\ref{t:gausspath} and~\ref{t:extgalois} give simultaneous
uniqueness for $r,r^m$. Apply this twice starting at $r^{1/b}$.

Choose $x\in C^\times$ with $|x|<1$. It is transcendental over
$K$, and $C/K(x)$ is finite by finite generation. The norm on
$K(x)$ is Gauss of radius $|x|$ since the nonzero monomials of a
polynomial have distinct norms. Elements with norms in distinct
cosets modulo $|x|^{\Z}$ are linearly independent over $K(x)$,
as a nonzero linear combination has a unique largest summand.
Thus $|C^\times|/|x|^\Z$ has finite order $e$. Taking $e$-th
powers puts all norms in $|x|^\Z$, so the value group is a
nontrivial subgroup of $|x|^{\Z/e}$. It is generated by its
largest element $r$ below one.

The residue field of $K(x)$ is $K$, by dividing numerator and
denominator by their lowest powers of $x$. Elements of the
valuation ring of $C$ with linearly independent residues over
$K$ are independent over $K(x)$. Indeed divide a proposed
relation by a coefficient of largest norm and reduce. At least
one coefficient survives, giving a contradiction. The residue
field is therefore finite over $K$ and equals $K$ by algebraic
closedness. Choose $\pi$ with $|\pi|=r$. For an integral element
subtract its residue in $K$ and divide by $\pi$. The result is
integral by discreteness. Iteration gives polynomial approximants
with error at most $r^n$ after $n$ steps. Scaling by a power of
$\pi$ treats every element of $C$. Hence $K(\pi)$ is dense in
$C$ and both completions are $K((\pi))$. Restriction to the
dense field is injective by \eqref{eq:motlip}, surjective by
Theorem~\ref{t:motextension}, and a homeomorphism by compactness.
For a finite valued extension the old generator is a positive
integral power of the new one. The first assertion now applies.
\end{proof}

\subsection{Orbits and arcs at a fixed radius}

The group $K^\times$ acts by $D_cQ(A)=Q(A(ct))$ on $\mathcal U_r$.
Write $Q_{\max}=\mathcal G_r f$ and normalize the Taylor parameter
by $r$, so $J_s$ uses a perturbation of radius $sr$. The operators
$D_c$ commute with $J_s$ since the change of variable multiplies
the coefficient of Taylor degree $j$ by a scalar of norm one
after substitution. They fix the greatest point. The next estimate
makes convergence to that point uniform in the number of exceptional
parameters.

\begin{lem}[A bound for exceptional dilations]\label{l:extdilate}
Let $A(t)$ be a polynomial array of degree at most $b$ and
$0\le L<Q_{\max}(A)$. For every $n\ge1$ with
$(nb+1)^2 L^n<Q_{\max}(A)^n$ and every $Q\in\mathcal U_r$,
\[
 \#\{c\in K^\times:(D_cQ)(A)\le L\}\le nb.
\]
Consequently $D_cQ$ tends to $Q_{\max}$ as $c$ leaves finite
subsets of $K^\times$. Every $Q\ne Q_{\max}$ has finite stabilizer.
\end{lem}

\begin{proof}
If there were $nb+1$ distinct such $c$, interpolate
$A(ct)^{\bp n}$ as a polynomial in $c$ at these points. The
inverse Vandermonde matrix is over $K$, so each coefficient
$t^j[t^j]A(t)^{\bp n}$ costs at most $(nb+1)L^n$ under $Q$.
By scalar covariance this cost is
$r^j f([t^j]A(t)^{\bp n})$. Applying \eqref{eq:gausserror} over
$K$ gives $Q_{\max}(A)^n\le(nb+1)^2 L^n$, a contradiction.
An admissible $n$ exists by exponential decay of
$(L/Q_{\max}(A))^n$. The upper bound by $Q_{\max}$ and the
estimate give convergence on polynomial arrays, hence on rational
arrays since denominators have unchanged norms. For a nonmaximum
point choose a polynomial array with a strict gap and take
$L=Q(A)$. Its stabilizer is contained in the exceptional set.
\end{proof}

The arcs below come with an explicit topology at their shared
endpoint. For an infinite discrete set $C$ write $C^+$ for its
one-point compactification with added point $\infty$. Define
\[
  W(C)=
  (C^+\times[0,1])\big/
  \big((C^+\times\{1\})\cup(\{\infty\}\times[0,1])\big),
\]
collapsing the indicated closed subset to one point. Each remaining
vertical interval becomes an arc to that point. Every neighborhood
of the common endpoint contains all but finitely many entire arcs,
by compactness of the interval.

\begin{thm}[Dichotomy at every interior radius]\label{t:extarcs}
If $\mathcal U_r$ is not a singleton, then for each $0\le s<1$
the fixed space $\operatorname{Fix}(J_s)$ contains a closed copy
of $W(C)$ with $|C|=|K|$ and common endpoint $Q_{\max}$.
It also has an indexed family of $|K|$ nonempty open subsets
with a uniform finite bound on the number containing any given
point. For uncountable $K$, it is nonseparable and fails to be
first countable at the common endpoint.
\end{thm}

\begin{proof}
By Proposition~\ref{p:extconvex}, choose
$Q\ne Q_{\max}$ in $\operatorname{Fix}(J_s)$. Define
\[
       a(Q)=\max\{u\in[0,1]:J_uQ=Q\}.
\]
Continuity gives the maximum, and $s\le a(Q)<1$ since
$J_1Q=Q_{\max}$. Order shows that the fixed radii form the
initial interval $[0,a(Q)]$. If $a(Q)<u<v\le1$, equality
$J_uQ=J_vQ$ would make every convex logarithmic evaluation
constant on $[\log u,\log v]$, hence constant at all smaller
radii by the secant argument in Proposition~\ref{p:extconvex}.
It would follow that $J_uQ=Q$, a contradiction. Equality
between the point at $a(Q)$ and any later point is excluded by
definition. Thus $u\mapsto J_uQ$ is injective on $[a(Q),1]$,
and composition gives $a(J_uQ)=u$ on this interval.

Take one representative per coset of the roots of unity in
$K^\times$, forming a set $C$. The roots of unity are countable,
so $|C|=|K|$ for uncountable $K$. For countable $K$ the positive
integers already lie in pairwise different cosets. For $c\in C$
use the arcs
\[
   (c,x)\longmapsto D_c J_{a(Q)+(1-a(Q))x}Q,\qquad 0\le x\le1.
\]
They lie in $\operatorname{Fix}(J_s)$ by commutation and composition.
The invariant $a$ recovers the parameter before the endpoint,
since it is unchanged by dilations. At equal parameters below one
a coincidence would place the ratio of the representatives in
the finite stabilizer of a nonmaximum point by
Lemma~\ref{l:extdilate}. Every element of that stabilizer is a
root of unity, so the representatives coincide.

Give the entire interval over $\infty$ the value $Q_{\max}$.
For each array the bounds
$D_cQ\le D_cJ_uQ\le Q_{\max}$ and Lemma~\ref{l:extdilate} give
convergence uniformly in $u$ as $c$ leaves finite sets. Hence
the map is continuous on the product and descends to a continuous
injection of the compact quotient into the Hausdorff fixed space.
This proves the closed embedding. A countable neighborhood base
at the endpoint would contain all but countably many entire arcs
in its intersection, impossible in a Hausdorff space if $K$ is
uncountable.

Finally choose $A,L$ with $Q(A)<L<Q_{\max}(A)$ and use the open
sets $\{P:(D_cP)(A)<L\}$ in the fixed space for $c\in K^\times$.
Each contains $D_{c^{-1}}Q$. Lemma~\ref{l:extdilate} gives the
uniform bound on multiplicities. A countable dense set would
meet at most countably many members of this indexed family,
which proves the claim about separability.
\end{proof}

\subsection{Compatibility of the retractions with finite power maps}

There is more structure in the comparison between $r$ and $r^m$.
A map between the two spaces can identify finitely many points.
It cannot identify two distinct stages along one Taylor path.
Here each operator $J_s$ is normalized by the Gauss radius in
its own field.

\begin{prop}[Quotient at each normalized radius]\label{p:extpower}
For $m\ge1$, let $\pi_m:\mathcal U_r\to\mathcal U_{r^m}$ be
restriction along $u=t^m$. Then $\pi_mJ_s=J_s\pi_m$ for
$0\le s\le1$, and $\pi_m$ induces a homeomorphism
\[
 \operatorname{Fix}(J_s\text{ on }\mathcal U_r)/\mu_m(K)
   \ \simeq\ \operatorname{Fix}(J_s\text{ on }\mathcal U_{r^m}),
\]
where $\mu_m(K)$ acts by dilations of $t$. Moreover
$a(\pi_m Q)=a(Q)$ for the largest fixed parameter above.
\end{prop}

\begin{proof}
The case of $s=0$ for commutation follows from the definition.
Take a polynomial array $A(u)$ of degree at most $b$. Write the
two Taylor expansions of its $n$-th grouped power as
\[
 A(u+Z)^{\bp n}=\sum_{i=0}^{nb} C_i Z^i,\qquad
 A((t+Y)^m)^{\bp n}=\sum_{j=0}^{mnb} B_j Y^j,
\]
where we identify $u$ with $t^m$ in the coefficients. Put
$X=Y/t$, $W=Z/t^m$, and $P(X)=(1+X)^m-1$. Comparison gives
\[
       \sum_j t^j B_j X^j=\sum_i t^{mi} C_i P(X)^i .
\]
Since $P$ has order one at the origin, its $i$-th power contributes
to degree $j$ only if $i\le j$. Thus
\[
 \max_j (sr)^j Q(B_j)
     \le (nb+1)\max_i (sr^m)^i(\pi_m Q)(C_i).
\]
Here we used $s^j\le s^i$ for $j\ge i$, subadditivity, and the
trivial norm on nonzero coefficients in $K$. Conversely $P$
has a formal inverse $H(W)\in WK[[W]]$, since the nonzero
linear coefficient $m$ allows recursive solution of
$P(H(W))=W$ coefficient by coefficient. Substituting $X=H(W)$
and comparing degrees $0\le i\le nb$ gives
\[
 \max_i (sr^m)^i(\pi_m Q)(C_i)
     \le (mnb+1)\max_j (sr)^j Q(B_j).
\]
Only finitely many coefficients of $H$ enter these identities.
The two estimates, roots and \eqref{eq:extconvex} prove commutation
on polynomial arrays, and common denominators give it on the field.

If $\pi_mQ$ is fixed by $J_s$, order implies that it is fixed
by all $J_v$ for $0\le v\le s$. The continuous path
$v\mapsto J_vQ$ on this interval stays in the single finite
fiber over $\pi_m Q$ by commutation and
Theorem~\ref{t:extgalois}. It is constant because a connected
subset of a finite Hausdorff space is a singleton. This proves
$J_sQ=Q$. The reverse implication follows by commutation, proving
equality of the largest fixed parameters. Surjectivity of $\pi_m$
and its orbit description in Theorem~\ref{t:extgalois} now give
the quotient homeomorphism by compactness.
\end{proof}

\subsection{Changes of uniformizer and the tree parameter}

For $0<r<1$ we may compute $Q\in\mathcal U_r$ on $K((t))$ by
completion. The parameter $a(Q)$ from the preceding proof measures
exactly the substitutions tangent to the identity which fix this
character. In particular the Taylor condition imposed by some
four-site trees admits a description using a single automorphism.

\begin{prop}[Stabilizers of changes of uniformizer]\label{p:extstabil}
Let $0<r<1$. A substitution
$h(t)=t+c t^m+O(t^{m+1})$ with $c\in K^\times$, $m\ge2$, fixes
$Q$ on $K((t))$ if and only if $J_{r^{m-1}}Q=Q$. For
$Q\ne Q_{\max}$ the set of linear coefficients of all changes of
uniformizer fixing $Q$ is a finite subgroup of $K^\times$.
\end{prop}

\begin{proof}
A series with nonzero linear coefficient and zero constant term
induces an isometric automorphism. Its inverse is constructed
coefficient by coefficient, dividing at each stage by the nonzero
linear coefficient. For the stated $h$ the inverse starts with
$t-c t^m$. If $J_{r^{m-1}}Q=Q$, expand $A(h(t))^{\bp n}$ about
$t$ for a polynomial array $A$ of degree at most $b$. Since
$|h(t)-t|=r^m$, subadditivity gives
\[
 Q(A(h(t)))^n\le (nb+1)\max_j r^{mj} Q(B_{n,j}),
\]
where $B_{n,j}$ is the Taylor coefficient of
\eqref{eq:extconvex}. Taking roots gives $Q(A(h(t)))\le Q(A)$.
The same inequality holds for the inverse. Each extends to
rational arrays by isometry and then to the completion by
\eqref{eq:motlip}. Composing the two inequalities gives equality.

Conversely suppose $h$ fixes $Q$. Its $\ell$-fold iterate has
initial expansion $t+\ell c t^m+O(t^{m+1})$ by induction on
$\ell$. Thus for $0\le\ell\le nb$ the elements
$x_\ell=(h^{\circ\ell}(t)-t)/t^m$ are integral with pairwise
distinct residues $\ell c$. The inverse Vandermonde matrix at
these points is integral, since its determinant is a unit.
Interpolate the polynomial $A(t+t^m X)^{\bp n}$ in $X$. Every
evaluation costs $Q(A)^n$ by invariance, so every coefficient
satisfies $r^{mj} Q(B_{n,j})\le(nb+1)Q(A)^n$. Taking the maximum
and roots proves $J_{r^{m-1}}Q\le Q$, which forces equality.

The linear coefficient is multiplicative under composition.
If infinitely many different coefficients occurred in the
stabilizer, choose $nb+1$ corresponding substitutions $h_\ell$
for each $n$. Interpolate $A(t X)^{\bp n}$ at $h_\ell(t)/t$,
again with distinct residues. The same estimate bounds every
$r^j f([t^j]A(t)^{\bp n})$ by $(nb+1)Q(A)^n$. Now
\eqref{eq:gausserror} and passage to roots yield $Q_{\max}\le Q$,
contradicting the hypothesis.
\end{proof}

In the normalized coordinate of Corollary~\ref{c:fourcontract}
choose $\lambda\in K$ minimizing $|z-\lambda|$ and put
$t=z-\lambda$. The absolute value in this coordinate is Gauss
of radius $r=\rho$. Translation by a constant identifies the
coefficient of $Y^j$ in $A(z+Y)$ with that in the translated
polynomial at $t+Y$, so the retraction of \eqref{eq:fourJ} is
exactly $J_{R/\rho}$ by \eqref{eq:extconvex}.

\begin{cor}[One nonsaturated four-site fiber suffices]\label{c:extfour}
For $G=\mathrm{SL}_2$, $k=4$ and $R<\rho$, the fiber over
$(f,v)$ is a singleton if and only if $\mathcal U_\rho$ is a
singleton. For fixed $f$ this answer holds simultaneously for
all admissible nonsaturated fibers with radii $\rho^{a/b}$,
$a,b$ positive integers. In the other case all these fibers
contain the closed space of arcs of Theorem~\ref{t:extarcs}
and admit the open families of that theorem. If $R=\rho^m$
with $m\ge2$ an integer and $\rho<1$, the fiber is identified
with the fixed set of $t\mapsto t+t^m$ on completed characters.
For $R=\rho$ uniqueness holds unconditionally.
\end{cor}

\begin{proof}
Theorem~\ref{th:fourfield} identifies the fiber homeomorphically
with $\operatorname{Fix}(J_{R/\rho})$ in $\mathcal U_\rho$.
Proposition~\ref{p:extconvex} and Theorem~\ref{t:extarcs} apply
when $R/\rho<1$. Corollary~\ref{c:extcurve} transfers the
alternative to the indicated radii. For $R=\rho^m$ the Taylor
parameter is $\rho^{m-1}$, exactly the parameter in
Proposition~\ref{p:extstabil}. At equality $R=\rho$ the
retraction is the constant $J_1$.
\end{proof}

There is also a map of fibers. Choose translated coordinates as
above and identify the second with the $m$-th power of the first.
Whenever both pairs of parameters $(\rho,R)$ and
$(\rho^m,\rho^{m-1}R)$ occur, the second fiber is the quotient
of the first by the action of $\mu_m(K)$ transported through
Theorem~\ref{th:fourfield}. Indeed both normalized parameters
equal $R/\rho$, so Proposition~\ref{p:extpower} applies directly.

Theorem~\ref{t:extsingle} and Corollary~\ref{c:extfour} together
prove Theorem~\ref{S}. The corollary tests a whole family of
invariant valuations by any one nonsaturated member. It leaves open which alternative occurs for
a general ordinary character. In particular, the many arcs in the
second alternative are a consequence of a strict gap on one
array. Their construction supplies no example of such a gap.

\subsection{A simultaneous criterion for all Gauss radii}

For a fixed number $D\ge1$ of variables one can test the entire
family of Gauss norms using one space over $\C$. The numerical
radii vary in this space. This avoids any assumption about the set
of radii at which a strict difference between two extensions might
occur. We use only Gauss norms in the given variables, so the
absolute values of all scalar polynomials are already determined by
$D$ positive real numbers.

Write $\mathfrak U_D$ for the space of pairs $(r,Q)$ with
$r\in(0,\infty)^D$ and $Q$ an integral character on $\C(z_1,\ldots,z_D)$
with Gauss norm of radii $r$ over the trivially valued constants.
The ordinary restriction $f=Q|_\C$ is free to vary. Give the pairs
the subspace topology of the product of the space of radii and
all real evaluation coordinates. Write
$K_*=\overline{\Q(t_1,t_2,\ldots)}$ as in Theorem~\ref{t:fieldccc}.

\begin{thm}[A countability test with variable radii]\label{t:extall}
For fixed $k,D$ the following are equivalent.
\begin{enumerate}
\item For every algebraically closed $K$ of characteristic zero,
every $f\in\Delta_k(\V)$ and every positive vector $r$, there
is exactly one extension to the Gauss field $K(z_1,\ldots,z_D)$.
\item The first assertion holds for the single field $K_*$,
for all $f,r$.
\item The space $\mathfrak U_D$ is second countable.
\item The space $\mathfrak U_D$ is separable.
\item The space $\mathfrak U_D$ satisfies the countable chain
condition.
\end{enumerate}
If the first assertion fails, $\mathfrak U_D$ contains $|\C|$
pairwise disjoint nonempty open sets meeting one common fiber
over a fixed $(r,f)$. For $D=1$ the first assertion is equivalent
to uniqueness over every absolute value on $K(t)$ trivial on $K$.
\end{thm}

\begin{proof}
The first assertion gives the second. With all radii equal to
one, the second gives uniqueness over the trivially valued
$K_*(z_1)$ for each ordinary character of $K_*$. Indeed extend
any such character on the smaller field to all $D$ variables
by Theorem~\ref{t:motextension} and then restrict back. Thus by
Theorem~\ref{t:fieldccc} the ordinary complex spectrum is
metrizable. It is also compact, hence second countable.

We verify directly that failure of the first assertion contradicts
the second. By Lemma~\ref{l:gaussmax}, failure gives an integral
character $Q$ with $f=Q|_K$ and a polynomial array $A$ such that
\[
              Q(A)<(\mathcal G_r f)(A).
\]
A common denominator gives this polynomial witness from a rational
one. Take the algebraic closure in $K$ of the field generated over
$\Q$ by the coefficients of $A$. This is a countable algebraically
closed field $K_0$. Restricting $Q$ to $K_0(z)$ preserves the
strict inequality since all coefficient arrays of every power
of $A$ lie over $K_0$, and \eqref{eq:gausserror} computes the
right side from those arrays alone. Embed $K_0$ into $K_*$ and
extend the restricted character to $K_*(z)$ with the prescribed
Gauss norm by Theorem~\ref{t:motextension}. The same coefficient
calculation preserves the gap with respect to its new ordinary
restriction. This contradicts the second assertion.

Under the first assertion the map $(r,Q)\mapsto(r,Q|_\C)$ is
a homeomorphism onto the product of the space of radii and the
ordinary complex spectrum. Its inverse is $(r,f)\mapsto
(r,\mathcal G_r f)$, continuous by Lemma~\ref{l:gaussmax}.
Both factors have countable bases by the preceding argument.
This proves the third assertion, which implies the fourth by
choosing one point of each nonempty basic open set. The fourth
gives the fifth since a dense set meets every nonempty open set.

To finish, assume failure of the first assertion again and
transport the countable witness to $\C(z)$ just as for $K_*(z)$.
Choose real numbers $L,H$ and a pair $(r,Q)$ with
\[
              Q(A)<L<H<(\mathcal G_r(Q|_\C))(A).
\]
Let $b\ge1$ bound the individual degrees of $A$. Fix $n$ such
that, writing $p=nb+1$ and $N=p^D$, one has $N^2 L^n<H^n$.
For $c\in\C^\times$ act on the variables by
\[
          \delta_c z=(c z_1,c^{p}z_2,\ldots,c^{p^{D-1}}z_D).
\]
This action preserves every Gauss norm, and its pullbacks act by
homeomorphisms on $\mathfrak U_D$ preserving $(r,f)$. The sets
\[
 U_c=\{(w,P):P(A(\delta_c z))<L,\quad
                         (\mathcal G_w(P|_\C))(A)>H\}
\]
are open by joint continuity, and nonempty by the action applied
to the chosen pair. Every point belongs to at most $N-1$ of
these indexed sets. Indeed in $A(\delta_c z)^{\bp n}$ the
exponents of $c$ encode the multi-indices of $z$ as base-$p$
digits, all in $\{0,\ldots,p-1\}$. The resulting polynomial
has degree at most $N-1$. Interpolation at $N$ distinct parameters
would bound every coefficient price
$w^I (P|_\C)([z^I]A^{\bp n})$ by $NL^n$. By
\eqref{eq:gausserror} this gives
$H^n<(\mathcal G_w(P|_\C))(A)^n\le N^2 L^n$, a contradiction.

Choose a largest number $q$ of distinct indices having nonempty
intersection, and one such set of indices $I$. The multiplicative
translates $cI$ give nonempty intersections meeting one common
fiber, by applying the inverse dilation to a point in the first
intersection. Two distinct translated index sets give disjoint
intersections by maximality of $q$. There are $|\C|$ translated
sets since the stabilizer of a finite nonempty set of nonzero
scalars is finite. This contradicts the fifth assertion. Finally,
for $D=1$ the coordinate changes following
Theorem~\ref{t:extsingle} put every allowed norm in Gauss form.
\end{proof}

For four sites and $\mathrm{SL}_2$, taking $D=1$ gives an exact
topological criterion for simultaneous uniqueness in
Theorem~\ref{th:liftreduction}. The same holds at three sites for
$\mathrm{SL}_3$. For $D>1$ the criterion ranges over Gauss norms
and their transports by changes of rational generators. The
valuation from the lacunary series at the beginning of
Section~\ref{s:extfive} remains outside this class.

\begin{proof}[Proof of Theorem~\ref{S}]
Theorem~\ref{t:extsingle} provides the fixed valuation. Corollary~\ref{c:extfour} and Theorem~\ref{t:extarcs} give the simultaneous assertion at four sites, including the common endpoint.
\end{proof}

\section{A greatest extension at every absolute value}\label{s:curves7}
The coefficient bound of Lemma~\ref{l:gaussmax} involves a list
of monomials. It is useful to know what replaces that list when a
valuation has no Gauss coordinates, as happens for the lacunary
series in Section~\ref{s:extfive}. We use the normed span of the
entries of a tensor power. An interpolation argument with an
approximately orthogonal basis works even when the scalar norms
cannot be realized exactly at any specialization. This gives a
greatest section in the full valued problem. It also makes it
possible to pass through algebraic closures when testing uniqueness.

Fix $k\ge2$. In these sections the absolute values are real and
nonarchimedean and the fields contain a trivially valued copy of
$\overline\Q$. Write $\mathcal E(P,E)$ for the space of integral
characters on $E$ extending a specified integral character $P$
on a valued subfield $F$, always keeping the scalar norm fixed.
We use the notation also when the absolute value on $F$ is
nontrivial. The compactness argument of Section~\ref{s:extfive}
still applies, by the coordinate bounds in \eqref{eq:motlip}.
Gauss extension over an arbitrary such field uses the infinite
constant subfield in Lemma~\ref{l:gaussmax}.

\subsection{Interpolation with approximate norms}
Suppose first that $F$ is complete, algebraically closed and
nontrivially valued, and $E/F$ is a valued extension. For a nonzero
array $A$ with $m$ entries over $E$ let $W_n$ be the $F$-span of all
products of at most $n$ entries, including $1$. Then
$d_n=\dim_F W_n\le(n+1)^m$. Choose a basis $e_1,\ldots,e_{d_n}$
in this space with
\begin{equation}\label{eq:orth7}
 \tfrac12\max_j|a_j||e_j|\ \le\
 \left|\sum_j a_j e_j\right|\ \le\ \max_j|a_j||e_j|
 \qquad(a_j\in F).
\end{equation}
For existence, start with zero and, at each step, take a vector
outside the current subspace. Its distance to that subspace is
positive by completeness and finite dimension
\cite[\S2.3.3, Proposition~4]{BGRMot}. Subtract a vector of the
subspace so that the resulting $e$ has norm at most $2^{1/d_n}$
times that distance. For any $v$ in the subspace,
$|v+ae|\ge2^{-1/d_n}|a||e|$ and hence
$|v|\le 2^{1/d_n}|v+ae|$. Iteration proves \eqref{eq:orth7}.

\begin{thm}[Approximate specialization and greatest extension]\label{t:maximum7}
With these hypotheses write
\[
 A^{\bp n}=\sum_{j=1}^{d_n} e_j C_j,\qquad
 M_n=\max_j |e_j| P(C_j),
\]
where the coefficient arrays are over $F$. There is a greatest
extension $S_{E/F}P$, and it satisfies
\[
 (4d_n)^{-1} M_n\le (S_{E/F}P)(A)^n\le d_n M_n .
\]
Its value is the limit of $P(A(x))$ as $F$-specializations approach
the norms of every element of the $F$-algebra generated by the entries.
The greatest section is continuous and order preserving in $P$.
\end{thm}
\begin{proof}
We use the model completeness theorem of Robinson
\cite{RobinsonSeven,MarkerSeven}, in the language of valued fields
with the relation $|a|\le |b|$. A finite system of polynomial
equalities and strict norm comparisons over $F$ solvable in $E$ is
solvable in $F$. Indeed pass to a valued algebraic closure of $E$
and apply model completeness to its inclusion of $F$.
The value group $|F^\times|$ is dense in the positive reals because
it contains the rational powers of one element of norm greater
than one. Consequently, for a finitely generated $F$-subalgebra
$B\subset E$, a finite list in $B$ and arbitrarily small open
intervals about their norms, there is an $F$-algebra homomorphism
$x:B\to F$ with all the norms in those intervals. To see this,
present $B$ by finitely many generators and relations by the
Hilbert basis theorem, use their actual images in $E$ as the
solution, and bound each nonzero norm between elements of
$|F^\times|$ inside its interval. Zero entries are imposed by
equations. Order the resulting neighborhoods by refinement.

Take $B$ generated by the entries of $A$, or any larger finitely
generated algebra. The values $P(A(x))$ are eventually bounded by
\eqref{eq:motlip}. Let $h$ be a cluster value along these
neighborhoods, meaning that arbitrarily close values occur in
every such neighborhood. At least one exists by compactness of a
bounded closed real interval and the finite intersection property.
For any $\epsilon>0$ restrict attention to points with
$|P(A(x))-h|<\epsilon$. They still meet every norm neighborhood.
For fixed $n$, specialize the displayed expansion of $A^{\bp n}$.
Subadditivity and passage to the limit give $h^n\le d_n M_n$.

Put $d=d_n$. Among $d$-tuples of these points with
$|e_j(x)|\le2|e_j|$ for every $j$, take the supremum of the
absolute determinants of the matrices $(e_j(x_i))_{ij}$. It is
finite by the entry bounds and positive since the rows span
$F^d$. In fact any nontrivial $F$-linear combination of the $e_j$
has nonzero norm, which can be approximated at the permitted
points. Choose a tuple with determinant greater in absolute value
than half that supremum, giving a matrix $D$. For every permitted
row $v(x)$ each coordinate of $v(x)D^{-1}$ has norm at most two
by the formula for replacement of one row in a determinant.
Approximating the norm of each corresponding linear combination
of the $e_j$ and using \eqref{eq:orth7} now yields
\[
 |e_j|\, |(D^{-1})_{ji}|\le4\qquad\text{for all }i,j .
\]
Thus solving for $C_j$ in terms of the $d$ specialized powers
gives $M_n\le4d(h+\epsilon)^n$. Let $\epsilon$ decrease to zero.
The use of an almost maximal determinant avoids a loss exponential
in the dimension of $W_n$.

Taking roots shows that every cluster value equals
$\lim_n M_n^{1/n}$. This proves convergence, including independence
of $B$ and of the bases. Set the value on zero to zero. A common
algebra for two arrays gives simultaneous convergence and therefore
preserves direct sums and products. For an integral restriction
include all entries of its matrices in the algebra. At the
specializations, the norm of each matrix entry is eventually at
most $c$ for any fixed $c\in |F^\times|$ greater than one.
Dividing each matrix by a scalar of that norm gives the required
inequality with factor $c^k$. Let $c$ decrease to one. Scalars have
the specified norm by construction, and constant arrays retain $P$.
We have obtained an integral character. Any other extension has
$n$th power on $A$ at most $d_n M_n$ by the same expansion, so
this character is greatest. The normalized logarithms of $M_n$
converge to its log value with error at most $\log(4d_n)/n$,
uniformly in $P$. They are continuous and order preserving since
at least one $C_j$ is nonzero. This proves the remaining assertions.
\end{proof}

\subsection{Removing completeness and nontriviality}
The trivial norm on the base requires attention because the
specializations above need not exist there. A single auxiliary
Puiseux variable makes the base nontrivially valued without
choosing a lift of the character under study.

\begin{cor}[Greatest sections for arbitrary valued extensions]\label{c:generalmax7}
For $F$ algebraically closed, with possibly trivial norm, and
any valued extension $E/F$, the map of greatest extensions
$P\mapsto S_{E/F}P$ exists, is continuous and order preserving,
and is compatible with restriction to every intermediate field.
\end{cor}
\begin{proof}
For a nontrivial norm, pass first to the completions. The completion
of an algebraically closed field is algebraically closed. Indeed for
a monic polynomial of positive degree $d$ approximate its coefficients
by monic polynomials of the same degree over the original field.
All roots of the approximants have a common norm bound by the
ultrametric inequality. Starting with a root, evaluate the next
polynomial at the current root. The value tends uniformly to zero
by the coefficient error and the common bound. The factorization
of that polynomial gives a next root within the $d$th root of this
error in absolute value. The resulting sequence is Cauchy by the
ultrametric inequality and its limit is a root. Completion preserves
character spaces homeomorphically and in order by
\eqref{eq:motlip} and Theorem~\ref{t:motextension}, since each
completed evaluation is a uniform limit of original evaluations.
Thus the theorem applies.

For trivial $F$, fix $0<r<1$ and use the fields
\[
 F'=\bigcup_{n\ge1} F((u^{1/n!})),\qquad
 E'=\bigcup_{n\ge1}\widehat{E(u^{1/n!})},
\]
where the rational fields in the second union have Gauss norms
$|u^{1/n!}|=r^{1/n!}$. The inclusions are isometric by substitution
of powers, and $F'\subseteq E'$ because the completion of each
rational field over the trivially valued constants is the indicated
Laurent series field. The Newton--Puiseux theorem
\cite[Corollary~5.16]{MarkerSeven} makes $F'$ algebraically closed
in characteristic zero. Extend $P$ to $P'$ on $F'$ by greatest
Gauss extension at each level and completion. These extensions
agree on the smaller levels by \eqref{eq:gausserror}, since replacing
the variable by a power just inserts zero coefficients between
the previous coefficients and preserves all weights. The resulting
map is continuous and order preserving coordinatewise.
For every extension of $P$ to $E$ the same construction extends
that character to $E'$ over $P'$, since the coefficient formula
commutes with restriction to constants. Hence the restriction to
$E$ of $S_{E'/F'}P'$ dominates every extension of $P$. It has both
asserted regularity properties. Finally for any intermediate field
every extension there lifts to $E$ by Theorem~\ref{t:motextension}.
This proves compatibility by maximality.
\end{proof}

We need one consequence of greatestness in a situation where the
ground field of the algebraic extension need not be algebraically
closed. This is where the use of a fixed absolute value matters.

\begin{lem}[Algebraic steps above a greatest section]\label{l:algebraic7}
Let $F$ be algebraically closed, $E/F$ valued and $L/E$ algebraic
with the given norm. The only lift of $S_{E/F}P$ to $L$ is
$S_{L/F}P$.
\end{lem}
\begin{proof}
Embed $\widehat E$ in $\widehat L$ and form $L\widehat E$ there.
It is algebraic over $\widehat E$. Choose an algebraic closure $N$
of this compositum, hence also of $\widehat E$, with an extending
absolute value. The whole group $\operatorname{Gal}(N/\widehat E)$
acts by isometries. For the nontrivial norm this follows from
Hensel's lemma and uniqueness of the extended valuation
\cite[Theorems~2.2 and~5.6]{MarkerSeven}. The real normalization
is forced as well, since a power of each norm in a finite extension
belongs to the base value group by the linear independence of
distinct value cosets. A trivial norm remains trivial on every
algebraic extension, by the polynomial equation of each nonzero
element.

Lift any proposed character on $L$ to $N$ by
Theorem~\ref{t:motextension}. Its restriction to $\widehat E$ agrees
with that of $S_{N/F}P$, by compatibility and continuity from $E$.
The orbit argument of Theorem~\ref{t:extgalois} now places the two
lifts in one Galois orbit. That argument compares characters with
the same restriction and applies also with a nontrivially valued
base, or by taking the trivial constant subfield $\overline\Q$.
The greatest extension from $F$ is fixed by the group, which
preserves the set of extensions and their pointwise order. Its
orbit is a singleton. Restricting to $L$ proves the assertion.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Symmetry and finite tests}}
{\centering\small\scshape Symmetry and finite tests\par}\nopagebreak
\section{One unit Gauss variable over a valued base}\label{s:unit7}
We next reduce a general failure of uniqueness to a precise
failure of invariance in one variable. The base in the new test
can itself be valued. This qualification permits both residual
parameters and several independent value-group directions in the
original field. The new variable always has radius one.

\subsection{Moving the center without assuming a nearest point}
Suppose that $F$ is algebraically closed and $x$ is transcendental
over $F$ in a valued extension. Set
$r=\inf_{a\in F}|x-a|$. If $r=0$, the subfield $F$ is dense in
$F(x)$ by approximation of numerators and denominators, so the
extension is unique by \eqref{eq:motlip}. Assume $r>0$ and give
$F(x)(Y)$ the Gauss norm of radius $r$ in $Y$. Set $y=x+Y$.
For each $a\in F$ we have
\[
 |y-a|=\max\{|x-a|,r\}=|x-a|.
\]
By factorization of univariate polynomials this identifies $F(y)$
isometrically with $F(x)$ over $F$. The next lemma explains how
two lifts that differ on $x$ can be made to agree on $y$.

\begin{lem}[Translation at the infimum]\label{l:center7}
For every $Q\in\mathcal E(P,F(x))$, the restriction of
$\mathcal G_r Q$ to $F(y)$ is $S_{F(y)/F}P$. Moreover $x-y$ is
a Gauss variable of radius $r$ over $F(y)$.
\end{lem}
\begin{proof}
Choose $a_n\in F$ with $R_n=|x-a_n|\to r$. A constant sequence
is allowed. For a polynomial array $A(T)$ over $F$ the values
\[
     (\mathcal G_{R_n}Q)(A(x+Y))
           =(\mathcal G_{R_n}P)(A(a_n+Y))
\]
are independent of $Q$. Indeed translation of a Gauss variable
by $x-a_n$ preserves the norm of radius $R_n$ by the ultrametric
inequality and the inverse translation. This automorphism fixes
the greatest extension of $Q$, and restriction of the coefficient
formula to $F$ gives the equality. Continuity in the radius from
Lemma~\ref{l:gaussmax} proves independence at $r$. Polynomial
arrays suffice by clearing denominators. For each $Q$ this
restriction dominates $Q$ under the isometry $x\mapsto y$.
In fact the constant coefficient of $A(x+Y)^{\bp n}$ is
$A(x)^{\bp n}$, so the lower estimate in \eqref{eq:gausserror}
and passage to roots give the inequality. Independence and
domination prove greatestness.

To check the second assertion, take $B(T,U)\in F[T,U]$ of
total degree at most $b$. For a one-variable polynomial $p$ of
degree at most $b$, one has
\[
 (r/R_n)^b |p(a_n+Z)|_{R_n}
           \le |p(x)|\le |p(a_n+Z)|_{R_n}.
\]
Here $Z$ is Gauss of radius $R_n$. For a factor $T-c$ its norm
on the right is $\max(R_n,|a_n-c|)$. If $|a_n-c|>R_n$ this equals
$|x-c|$, and otherwise $r\le |x-c|\le R_n$. Multiplication of
the bounds proves the claim. The same argument holds for $y$.

Compare both $|B(x+Y,-Y)|$ and the formal Gauss norm of $B(y,U)$
in $U$ at radius $r$ with the number
\[
                 D_n=|B(a_n+Z,U)|_{(R_n,R_n)} .
\]
For the second norm the preceding bounds on each coefficient and
$r^j/R_n^j\ge(r/R_n)^b$ for $j\le b$ put the norm between
$(r/R_n)^{2b}D_n$ and $D_n$. For the first norm apply the same
argument to $B(T+U,-U)$ at $T=x$. Its comparison number is again
$D_n$ since $(Z,U)\mapsto(Z+U,-U)$ and its inverse preserve the
equal-radius Gauss norm. Letting $n$ increase proves equality
of the two norms. Clearing denominators in $y$ gives the Gauss
assertion over $F(y)$.
\end{proof}

\subsection{A normalized test and its quantifiers}
The comparison now has a fixed radius and a fixed automorphism.
Use $K$ algebraically closed of characteristic zero with trivial
absolute value and $f\in\cD_k(K)$. For any extension $F/K$ the
notation $S_{F/K}f$ refers to Corollary~\ref{c:generalmax7},
with the prescribed absolute value on $F$.

\begin{thm}[A single dilation tests universal uniqueness]\label{t:unit7}
The following conditions are equivalent.
\begin{enumerate}
\item For every valued extension $E/K$, the space
$\mathcal E(f,E)$ is a singleton.
\item For each nontrivially valued algebraically closed extension
$F/K$ of finite transcendence degree and every Gauss variable $z$
of radius one over $F$, each integral character on $F(z)$ above
$S_{F/K}f$ is fixed under $z\mapsto2z$.
\end{enumerate}
In the second test one may also require that the character on
$K(z)$ be the greatest extension of $f$ for the trivial norm.
\end{thm}
\begin{proof}
Uniqueness over $F(z)$ forces invariance under the indicated
isometric automorphism. For the converse we prove that failure of
the first test supplies a counterexample even with the extra
requirement on $K(z)$.

Choose a distinguishing array, restrict to the field generated by
its entries and lift both characters to a common valued algebraic
closure by Theorem~\ref{t:motextension}. Choose a finite
transcendence basis and adjoin its elements successively, taking
the relative algebraic closure in this common field after each
step. At the first step with nonuniqueness let $B$ be the preceding
algebraically closed field and $x$ the new element. The extension
on $B$ is uniquely $P=S_{B/K}f$. On $B(x)$ there must already be
at least two extensions of $P$, since otherwise the only one would
be $S_{B(x)/B}P$ and Lemma~\ref{l:algebraic7} would give uniqueness
on the algebraic closure. In particular $r=\inf_{a\in B}|x-a|>0$.

Apply Lemma~\ref{l:center7} over $B$ to both extensions. They
give distinct characters on $B(x,y)$ with common restriction
$S_{B(y)/B}P$ to $B(y)$. Adjoin a fresh independent Gauss variable
$u$ of radius $r$ over $B(x,y)$ by greatest extension. If $r=1$
also adjoin an independent Gauss variable of radius $1/2$ by
greatest extension. Let $D$ be $B(y,u)$ with this extra variable
included when used. The two new characters agree on $D$ and their
common restriction is $S_{D/K}f$. To justify this, greatest
sections compose along the present tower. For the first step every
lift above $f$ restricts to $P$ on $B$. For a Gauss step any lift
is bounded by the Gauss extension of its own restriction, which in
turn is bounded by that of the greatest restriction by the
order preservation in \eqref{eq:gausserror}. Each chosen extension
restricts to this Gauss extension by the same coefficient formula.

The variable $z=(x-y)/u$ has Gauss norm of radius one over $D$.
Indeed $x-y$ and $u$ are independent Gauss variables of radius
$r$ over $B(y)$, and replacing the former by $uz$ just reindexes
Laurent monomials without collision, preserving the stated weights.
The additional independent variable makes no difference. Also
$D(z)$ contains $x=y+uz$, so the two characters remain distinct.
Their restrictions to $K(z)$ are both greatest. For a polynomial
array $\sum_j C_j z^j$ with coefficients in $K$, substitute
$z=(x-y)/u$ and clear the power of $u$. In the Gauss estimate at
power $n$, the coefficient indexed by $j$ before this clearing is
$(x-y)^j [z^j]A(z)^{\bp n}$ times $u^{-j}$. The scalar norm
$r^j$ cancels the weight $r^{-j}$. Thus \eqref{eq:gausserror}
gives exactly the greatest Gauss extension of $f$ of radius one.
The same holds on fractions.

Take a valued algebraic closure of $D(z)$ and let $F$ be the
relative algebraic closure of $D$ therein. Lift the two characters
to the common closure and restrict to $F(z)$. Their values on
$F$ coincide with $S_{F/K}f$ by Lemma~\ref{l:algebraic7}. The
residue of $z$ is transcendental over the residue field of $D$,
since a polynomial relation would contradict Gauss evaluation
after lifting the coefficients. It remains transcendental over
the residue field of $F$, which is algebraic over that of $D$.
Indeed independent residues lift to linearly independent elements
over the smaller field by scaling any relation by a largest
coefficient and reducing, and each finite list lies in a finite
extension. Reducing a polynomial in $z$ over $F$ after dividing by
a largest coefficient proves it still has Gauss norm. The field
$F$ has finite transcendence degree over $K$ and nontrivial norm.

Finally, a character $R$ on $F(z)$ invariant under $z\mapsto2z$
is necessarily $\mathcal G_1(R|_F)$. For a polynomial array $A$
of degree at most $b$, interpolate $A(cz)^{\bp n}$ at
$c=2^j$, $0\le j\le nb$. The inverse interpolation matrix has
entries in the trivially valued field $\Q$, and each power costs
$R(A)^n$. Put $B_j=[Z^j]A(Z)^{\bp n}$. Interpolation
in $c$ gives $z^j B_j$, whose cost by scalar homogeneity is
$|z|^j (R|_F)(B_j)=(R|_F)(B_j)$. By subadditivity this is at
most $(nb+1)R(A)^n$.
Using \eqref{eq:gausserror} and taking roots yields
$\mathcal G_1(R|_F)(A)\le R(A)$. The reverse inequality follows
from maximality, and denominators are harmless. Two distinct lifts
with the same restriction cannot both be invariant. This proves
the claimed failure of the second condition.
\end{proof}

The proof uses arbitrary finite transcendence degree for the
valued base, even though the test itself has only one variable.
Together with Corollary~\ref{c:flaguniversal} this gives another
equivalent test for fixed ordinary part and invariant valuation
in all the connected groups there. The quantifier over bases
cannot simply be dropped from this argument.

\begin{cor}[A witness over a countable field]\label{c:count7}
For a fixed arity, to test the first condition of
Theorem~\ref{t:unit7} simultaneously for all $K,f$, it suffices
to require invariance under $z\mapsto2z$ over all nontrivially
valued algebraically closed fields of finite transcendence degree
over $\Q$ containing trivially valued $\overline\Q$, for all
integral characters on the unit Gauss field over them.
\end{cor}
\begin{proof}
Any failure of the dilation test is witnessed by a rational array
and its transform. Retain the finitely many coefficients from the
base field needed for that array and one element of norm strictly
between zero and one. Take their relative algebraic closure over
$\overline\Q$ inside the base field. The restriction still witnesses
failure. This field is countable. Conversely, any failure there
contradicts universal uniqueness with $K=\overline\Q$ by comparing
the character and its transform. In particular the implication
works without a hypothesis on the restriction of the witness to
the countable valued base.
\end{proof}

\section{Which one-variable tests can see a curve character?}\label{s:slopes7}
We return to the original trivially valued $K$ and fixed $f$.
The two-variable construction in Theorem~\ref{t:unit7} has an
exact converse for the curve problem. It also specifies many
additional restrictions that can be imposed simultaneously
without reducing the original space. In particular, recording
every monomial direction except one has a precise limitation.

\subsection{An isometric change of parameter with nonconstant reduction}
Use a bar for residue. Suppose $C$ contains the trivial constants
and $v$ has Gauss norm of radius one over $C$. The residue
$\bar v$ is transcendental over $\bar C$, and the residue field
of $C(v)$ is $\bar C(\bar v)$ by normalizing numerators and
denominators. An element of norm one can have nonconstant reduction
even when it is a nonlinear rational function of $v$.

\begin{lem}[Restriction along a residual parameter]\label{l:residual7}
Let $w\in C(v)$ have norm one and $\bar w\notin\bar C$.
For every integral character $P$ on $C$, the restriction of
$\mathcal G_1P$ to $C(w)$ is the greatest Gauss extension in $w$
of radius one.
\end{lem}
\begin{proof}
A nonconstant rational function of $\bar v$ is transcendental
over $\bar C$, since $\bar v$ is algebraic over the field
generated by the function. Thus $w$ has Gauss norm by reduction.
Write $w=p(v)/q(v)$ with both polynomials of norm one, dividing
by a coefficient of maximal norm in the denominator. Write $h$
for the maximum of their degrees.

Let $A(W)$ be a polynomial array of degree at most $b$, and put
$B(v)=q(v)^b A(w)$. At the $n$th power with $d=nb$, multiplication
by the coefficient matrix whose columns are the coefficients of
\[
             p^j q^{d-j},\qquad 0\le j\le d,
\]
takes the coefficient list of $A(W)^{\bp n}$ to that of
$B(v)^{\bp n}$. This matrix is integral. Its reduction has full
column rank because division by $\bar q^d$ reduces any linear
relation to a polynomial relation on $\bar w$. An invertible
maximal minor modulo the maximal ideal gives an integral left
inverse by the adjugate formula and projection onto those rows.
Consequently the maximum of $P$ on the first list is at most
$(hd+1)$ times the maximum on the second. In reverse the factor
is at most $d+1$, by the original matrix. Apply
\eqref{eq:gausserror} in each variable and take roots to obtain
equality of the two Gauss evaluations. The denominator $q$
has norm one. Clearing another scalar denominator treats every
rational array.
\end{proof}

\subsection{A fixed locus with all transverse directions prescribed}
Give $K(u,z)$ the joint Gauss norm with $|u|=r$, $|z|=1$,
where $0<r\le1$. Put $t=uz$, $v=1/z$. These are joint Gauss
variables of radii $r,1$, since the change of Laurent exponents
is invertible and preserves weights. Set $C=K(t)$, and use the
residue description above for $C(v)$. For every $a\in C(v)^\times$
there exists $h\in\Z$ with $|a|=r^h$, by the Gauss formula.
Call $a$ transverse here if $\overline{a/t^h}\notin\bar C$.
This condition is independent of the choice for $r=1$ because
the possible normalizing factors are units of $C$.

\begin{thm}[A curve as a space of simultaneous lifts]\label{t:slopes7}
Consider the integral characters on $K(u,z)$ over $f$ with the
following conditions.
\begin{enumerate}
\item They are invariant under $(u,z)\mapsto(2u,z/2)$.
\item For each transverse $a$, the restriction to $K(a)$ is the
greatest Gauss extension of $f$ with radius $|a|$.
\end{enumerate}
Restriction to $K(t)$ is an order-preserving homeomorphism
from this space to $\mathcal U_r$ of Section~\ref{s:extorbit},
with order-preserving inverse. In fact the first condition forces
the second. In particular all monomial restrictions to
$K(u^i z^j)$ with $i\ne j$ are prescribed, including the two axes.
The curve space is a singleton exactly when every such simultaneous
lift is also invariant under $(u,z)\mapsto(u,2z)$.
\end{thm}
\begin{proof}
In the coordinates $(t,v)$ the first substitution fixes $t$ and
doubles $v$. The last interpolation in Theorem~\ref{t:unit7}
forces any fixed character to be $\mathcal G_1 Q$ in $v$, where
$Q$ is its restriction to $K(t)$. Conversely this Gauss extension
is fixed by every norm-preserving dilation over $C$ by maximality.
Restriction is continuous, and the inverse is continuous and
order preserving by Lemma~\ref{l:gaussmax}.

For transverse $a$, put $w=a/t^h$. By Lemma~\ref{l:residual7},
the character on $C(w)$ is the greatest Gauss extension of $Q$.
Hence on $K(a)$ the substitution $a=t^h w$ has the effect of
multiplying the coefficient of degree $j$ in every tensor power
by $t^{hj}$. This gives exactly the weight $|a|^j$ in
\eqref{eq:gausserror}. The transcendental residue ensures the
corresponding scalar norm is Gauss, and taking roots proves the
required restriction. For $a=u^i z^j=t^i v^{i-j}$ the residual
parameter $v^{i-j}$ is nonconstant for $i\ne j$.

The second substitution in the last assertion sends $(t,v)$ to
$(2t,v/2)$. It therefore acts on the fixed locus by the dilation
$t\mapsto2t$ on $\mathcal U_r$, by uniqueness of the first
dilation-invariant lift. If $Q$ is fixed by doubling, interpolate
$A(ct)^{\bp n}$ at $c=2^i$, $0\le i\le nb$, for any polynomial
array $A(T)$ over $K$ of degree at most $b$. The coefficient
of $c^j$ is $t^j B_j$ with $B_j=[T^j]A(T)^{\bp n}$, so
\[
       r^j f(B_j)=Q(t^j B_j)\le (nb+1)Q(A(t))^n.
\]
Taking roots in \eqref{eq:gausserror} gives
$\mathcal G_r f(A(t))\le Q(A(t))$. Maximality gives equality
and scalar denominators preserve it. Conversely, doubling fixes
the greatest lift by maximality. This proves both implications.
\end{proof}

The theorem gives a reconstruction result for the space of
characters, including all the indicated nonlinear restrictions.
For an arbitrary $f$ it does not establish the extra dilation
invariance or a violation of it. The same issue remains for
the unit-radius variable over the valued bases of
Theorem~\ref{t:unit7}. Thus the reductions isolate a specific
automorphism problem in each case.

\subsection{Detecting invariance by a linear system on the legs}
One can rule out individual witnesses in both dilation problems
without computing a character. A change in the scalar parameter
gives an infinitesimal variation of an array. If local matrices
produce that variation, their sizes bound the possible gap between
any extension and the greatest one. The key point is that the
number of terms needed after taking a tensor power is polynomial
in its exponent.

Let $x$ be a Gauss variable of radius $r>0$ over a valued field
$C$ as in Section~\ref{s:curves7}, and set $D=x\,d/dx$. For a
square matrix $B$ on leg $i$, write $B\cdot_i A$ for its action
with identity matrices on all other legs. Write $\|B\|$ for the
largest absolute value of an entry.

\begin{prop}[A bound from the Euler derivative]\label{p:euler7}
Let $A=A(x)$ be a polynomial array of degree at most $b$ over
$C$. Suppose that matrices $B_i$ over $C(x)$ satisfy
\[
           DA=\sum_{i=1}^k B_i\cdot_i A,\qquad
           L=\max(1,\|B_1\|,\ldots,\|B_k\|).
\]
For every integral character $P$ on $C$ and each integral
extension $Q$ to $C(x)$,
\[
             Q(A)\le(\mathcal G_r P)(A)\le L^b Q(A).
\]
In particular, if the system admits an integral solution then
all extensions agree on $A$ and $Q(A(2x))=Q(A(x))$.
\end{prop}
\begin{proof}
Introduce a formal variable $Y$. Every coefficient of
$g((1+Y)x)$ for $g\in C(x)$ has absolute value at most $|g(x)|$.
For polynomials this follows by the binomial formula and the
Gauss norm. For a nonzero polynomial denominator divide its
series by the constant term, giving a series with constant term
one and integral coefficients. Successive comparison of
coefficients in the product with its inverse shows that the
inverse is integral. Multiplication by the numerator proves the
assertion for fractions.

For each leg solve formally
\[
        U_i'(Y)=\frac{B_i((1+Y)x)}{1+Y}U_i(Y),
        \qquad U_i(0)=I.
\]
All coefficients of the matrix multiplying $U_i$ have norm at
most $L$. Given the coefficients through degree $j$, divide the
coefficient of degree $j$ on the right by $j+1$ to determine
the next one. Since $|j+1|=1$, induction and the ultrametric
inequality give $\|[Y^j]U_i\|\le L^j$. The product rule gives
\[
 A((1+Y)x)=\bigl(U_1(Y)\otimes\cdots\otimes U_k(Y)\bigr)A(x).
\]
Indeed both sides have initial value $A(x)$ and satisfy the
same linear differential equation obtained from the hypothesis
by substituting $(1+Y)x$ and dividing by $1+Y$. The recursion
just used proves uniqueness.

In the grouped $n$th tensor power the local matrices become
$U_i(Y)^{\otimes n}$. Each coefficient of degree $h_i$ of this
matrix has norm at most $L^{h_i}$, since each summand in each
entry has that bound. The coefficient $C_h$ of $Y^h$ in the
powered array is a sum over $h_1+\cdots+h_k=h$. For each tuple
the associated local operation costs at most $L^h Q(A)^n$.
Indeed divide each nonzero local matrix by a largest entry,
apply integral monotonicity, then restore the scalars. A zero
local matrix contributes zero. Consequently
\[
                    Q(C_h)\le(h+1)^k L^h Q(A)^n.
\]
The array on the left of the product identity raised to this
power is polynomial of degree at most $nb$. We can therefore
replace $Y$ by $W-1$ in that polynomial, without making this
substitution in any infinite series. Comparing coefficients of
$W^j$ gives
\[
 x^j [T^j]A(T)^{\bp n}
     =\sum_{h=j}^{nb}(-1)^{h-j}\binom hj C_h.
\]
The left side has cost $r^j P([T^j]A(T)^{\bp n})$, so its cost
is at most $(nb+1)^{k+1}L^{nb}Q(A)^n$. Apply
\eqref{eq:gausserror} and take $n$th roots followed by the limit.
This proves the upper bound. The lower bound is maximality. When
$L=1$ apply equality also to the pullback of $Q$ by doubling,
which extends the same $P$ by the Gauss isometry.
\end{proof}

The integral condition is a finite linear algebra test. Scale
$A$ by a nonzero constant multiple of a monomial in $x$ so that
its largest entry has norm one. This is possible by the Gauss
formula, and the logarithmic derivative of the scaling factor is
an integer, absorbed on the first leg by a scalar matrix.
The new array may be Laurent polynomial, and its Euler derivative
is integral. In the matrix of the linear system choose a nonzero
entry of largest norm as pivot. After row and column permutations
its row and column can be cleared by integral operations with
integral inverses, since every entry divided by the pivot is
integral. Repeat on the remaining block, applying the row
operations also to the right side. In the diagonal system one
checks divisibility by the diagonal entries and vanishing in
zero rows. This works without a discrete value group.

For example, take three legs of dimension two, and suppose that an
integral array reduces to $e_{000}+e_{111}$, with subscripts
denoting the basis indices. In the reduced linear system a matrix
unit on one leg selects one summand and can change its selected
index. This produces each basis vector with at most one index
different from $000$ or from $111$, hence all eight. A maximal
minor is a unit, so the linear system has an integral solution
for every integral right side. Thus arbitrary polynomial
perturbations of this diagonal by entries of norm strictly less
than one cannot witness a gap. Failure of the linear test alone
does not produce a gap.

\begin{proof}[Proof of Theorem~\ref{AH}]
Corollary~\ref{c:generalmax7} constructs the greatest lift.
The two implications of Theorem~\ref{t:unit7} give the asserted
equivalence with all its field quantifiers. For the curve test
use the inverse homeomorphisms of Theorem~\ref{t:slopes7}.
They transport uniqueness to invariance under the second dilation.
\end{proof}

\section{All characters through a pro-reductive envelope}\label{s:radical7}
The obstruction in Theorem~\ref{J} concerns a particular choice of
coordinate ring. In the proof of Theorem~\ref{I}, inclusions were
needed to put the same array of functions into different finite
pieces of a regular representation. It suffices that the inclusions
\emph{between those pieces} split. We can arrange this even when
the category of interest is far from semisimple. The price is that
a scalar seminorm may now have a prime kernel and the functions
coming from a single site must satisfy inequalities. Both features
carry information on nonsplit morphisms.

\subsection{The coefficient ring and the one-site conditions}
Let $K$ be algebraically closed of characteristic zero, let $G$
be a connected affine algebraic group, and take $k\ge2$.
We invoke the pro-reductive envelope of Andr\'e and Kahn
\cite[Theorem~19.3.1 and Proposition~19.3.4]{AKCat},
with the characterization by indecomposables in the latter result.
Write $\lambda:G\to R$ for the envelope map. Here $R$ can be
pro-algebraic. All its finite-dimensional representations are
semisimple and restriction gives a bijection from the isomorphism
classes of simple $R$-modules to those of indecomposable $G$-modules.
The usual direct-sum decomposition of finite-dimensional modules
therefore gives a lift of every $G$-module, up to isomorphism. We
use the full collection of morphisms between the restricted modules.
An individual $G$-morphism need have no lift to an $R$-morphism.

The finite-type quotient groups $D$ of $R$ are connected. Indeed the
map from $G$ to the finite component group of $D$ is trivial. If the
component group were nontrivial, its regular representation in
characteristic zero would contain a nontrivial simple summand.
Inflation gives a nontrivial simple $R$-module whose restriction to $G$
is trivial, contradicting the stated bijection and indecomposability.
Every finite collection of representations and regular functions
of $R$ factors through a common such $D$. For functions use finite
right subcomodules as in Section~\ref{s:tann}, take all their matrix
coefficients, and use evaluation at the identity to recover the
functions. The group generated in the Tannakian construction by
this finite list is a finite-type quotient
\cite[Propositions~2.20--2.21]{DM}. Its coordinate ring embeds in
$K[R]$. We order these quotients by domination.

Put $B=K[R]$ and
\[
 A=(B^{\otimes k})^G,\qquad
 A_i=K[R]^G\quad\text{in the $i$th variable}.
\]
The action is simultaneous right translation through $\lambda$.
Left translation, meaning substitution $r\mapsto hr$, preserves
$A$ and each $A_i$. Translation of a finite list of entries may
always be taken by $h\in D(K)^k$ at a common finite stage. A larger
quotient gives exactly the same set of translates, since a quotient
map between the two finite stages is surjective on points over $K$.
Indeed its nonempty fibers are of finite type over an algebraically
closed field.

An \emph{admissible seminorm} is a multiplicative nonarchimedean
seminorm $\nu:A\to\R_{\ge0}$ trivial on $K^\times$, invariant under
all the left translations just defined, with
$\nu(a)\le1$ for $a\in A_i$ at every site. We impose $\nu(0)=0$.
Set $L_\nu=\operatorname{Frac}(A/\ker\nu)$ with its induced absolute
value. A translation and its inverse preserve the kernel within the
finite stage, so they can also be used on fractions from that stage.

For each $\nu$ take all integral characters $Q$ on arrays over
$L_\nu$ with this absolute value on scalars, as in
Section~\ref{s:tann}. Require $Q$ to be invariant under translation
of any finite list of numerators and denominators at a common stage.
The space of pairs $(\nu,Q)$ has the topology of pointwise values
$Q(\bar U)$ on arrays $U$ over $A$, bars denoting passage to
$L_\nu$. These coordinates determine the pair by taking scalars and
then clearing denominators. On a fixed seminorm this is the usual
pointwise topology on the field. For an invariant state $T$ on
restrictions of $R$-modules $X_i$, write
\[
  U_T(r_1,\ldots,r_k)=(\otimes_i\rho_{X_i}(r_i))T.
\]
Every entry lies in $A$. There is no last-site normalization in this
formula, since only the simultaneous action of $G$ fixes the state.

\begin{thm}[Envelope classification]\label{t:radclass7}
For the above $K,G,k$ the map
\[
 (\nu,Q)\longmapsto \bigl(T\longmapsto Q(\overline{U_T})\bigr)
\]
is a homeomorphism onto the full space $D_k(G)$. The character is
invariant under inclusions exactly when $\nu(a)=1$ for every
nonzero $a\in A_i$ and every $i$. The projection of the parameter
space to the ordinary character on constant arrays and the
admissible seminorm is onto their product.
\end{thm}

We prove the assertion in three steps. First we recover an integral
evaluation without translation invariance. We then construct an
invariant evaluation and prove uniqueness. Finally we locate the
subspace of Theorem~\ref{I} and treat the projection to scalars.

\begin{lem}[Evaluation without invariance]\label{l:radeval7}
Every $F\in D_k(G)$ has the form $F(T)=Q_0(\eta U_T)$ for a
$K$-algebra map $\eta:A\to E$ to a valued extension of $K$ and an
integral character $Q_0$ over $E$, with $|\eta(a)|\le1$ on all
$A_i$. Conversely every such choice defines a character.
\end{lem}
\begin{proof}
For an $A$-array $U$ of format $(d_i)$ choose finite right
$R$-submodules $B_i\subset B$ containing its functions at each
site, so $U$ becomes a $G$-state on $B_i\otimes K^{d_i}$.
Write $p_F(U)$ for its value. Inclusions into larger such $B_i$
split $R$-equivariantly, hence $G$-equivariantly. Comparing in the
sum of any two choices gives independence, including for a zero
array. Constant local linear maps and folding prove monotonicity
and ordinary subadditivity. Taking common function spaces for the
summands proves external additivity, and multiplication of functions
on each leg proves submultiplicativity, since those multiplications
are equivariant. The constant line gives $p_F(1)=1$.

On a lifted module $X$ the map
\[
 B\otimes X\longrightarrow B\otimes K^{\dim X},\qquad
 b\otimes x\longmapsto\bigl(r\mapsto b(r)\rho_X(r)x\bigr)
\]
is an $R$-isomorphism for the right regular action and the
diagonal action on the source. Substitution of $rs$ for $r$
verifies equivariance and multiplication by $\rho_X(r^{-1})$
gives the inverse. The image of a finite $B_i\otimes X$ is
contained in $B_i'\otimes K^{\dim X}$ for a finite right
$R$-submodule $B_i'$, and its inclusion there splits. Applying
these maps to the $k$ legs proves
\[
                  p_F(U\bp U_T)=p_F(U)F(T).
\]
Here the product of entries is taken in $A$. Include all choices
of lifts among the framed states in this identity. They are closed
under tensor product and external sum by using the corresponding
operations on the lifts. The precise hypotheses of
Lemma~\ref{l:minimal} on $p_F$ now hold. Its proof and
Lemma~\ref{l:localize} give $Q_0,\eta$ as stated with
$Q_0(\eta U)\le p_F(U)$ and equality on each $U_T$. For $a\in A_i$
the coefficient state representing it is obtained from the unit by a
single $G$-map sending $1$ to an invariant function. Thus
$|\eta(a)|\le p_F(a)\le1$.

For the converse let $u:X\to Y$ be any $G$-map between restrictions.
The entries of
\[
          r\longmapsto\rho_Y(r)u\rho_X(r)^{-1}
\]
belong to $K[R]^G$ by equivariance of $u$. Placed at site $i$,
this matrix therefore has integral entries after $\eta$. Applying
it to $U_T$ produces the framed local image. Integral monotonicity
proves the restriction inequality, and an isomorphism gives equality
by using its inverse. This also gives independence of the lifts and
of the identifications with the original legs. Direct sums, products,
zero and the unit have the stated values by choosing compatible
lifts and using the corresponding properties of $Q_0$.
\end{proof}

\subsection{Interpolation at a finite stage of the envelope}
The field point in the preceding lemma is a point of
$\operatorname{Spec}A$, and lifting it to a tuple of matrices in
$R$ would impose an unwarranted condition. Translation still makes
sense on all the functions evaluated at that point. This permits us
to use the interpolation argument of Lemma~\ref{l:orbitavg} including
when the evaluation has a nonzero kernel.

\begin{lem}[Canonical regular-array values]\label{l:radinterp7}
With the notation of Lemma~\ref{l:radeval7} put
\[
 q_F(U)=\sup_{h\in D(K)^k}Q_0\bigl(\eta(U(h\,\cdot))\bigr)
\]
at any common stage for $U$ and the $B_i$. With $b=\sum_i\dim B_i$,
\[
 q_F(U)^n\ \le\ p_F(\pow Un)\ \le\
                (n+1)^b q_F(U)^n\qquad(n\ge1).
\]
The supremum can be approached simultaneously on every finite list
of arrays at a common stage.
\end{lem}
\begin{proof}
Take the $B_i$ nonzero, adjoining constants if needed. In $K[D]$
let $B_{i,n}$ span products of $n$ members of $B_i$. It is stable
under right translation and $\prod_i\dim B_{i,n}\le(n+1)^b$ by
monomial counting. The coefficient state for $\pow Un$ has legs
$B_{i,n}$ with ordinary coordinate factors and these are actual
$R$-modules. Its framed array, as a tensor of coefficients in the
function variables $h$, is precisely the expansion of
\[
                  h\longmapsto \bigl(U(h\,\cdot)\bigr)^{\bp n}.
\]
Indeed the right regular action replaces $h_i$ by $h_i r_i$.
The coefficient functions in $r$ are invariant under simultaneous
right translation through $G$ by comparing coefficients in $h$.
Thus one may apply $\eta$ to them. The resulting coefficient tensor
has value $p_F(\pow Un)$ under $Q_0$ by the preceding lemma. At
every $h$, evaluation acts by constant maps at the separate sites,
proving the first inequality.

Write $d_n=\prod_i\dim B_{i,n}$. At each site choose a basis of the
dual of $B_{i,n}$ consisting of evaluations. This is possible because
the $K$-points of the smooth affine group $D$ are dense. In the
corresponding product bases the $d_n$ coefficient arrays are the
evaluations at the product grid. Each has value at most $q_F(U)^n$.
Inserting these coefficients separately and adding proves the upper
bound. If the points must instead belong to an arbitrary dense
subset $S\subset D(K)^k$, choose $d_n$ evaluations spanning the
dual of the tensor product, using the same density argument.
Each product-basis coefficient is a $K$-linear combination of at most
$d_n$ such evaluations. The upper bound becomes $d_n^2$ times the
$n$th power of the supremum restricted to $S$. Taking roots shows
that this restricted supremum equals $q_F(U)$.

Consequently the set where the value is at most $q_F(U)-\epsilon$
cannot be dense for any $\epsilon>0$. The complement of its closure
is nonempty open. The group $D$ is connected and smooth, hence
irreducible, so finitely many of these open sets at a common stage
have a common $K$-point. This proves simultaneous approximation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:radclass7}]
The inequalities of Lemma~\ref{l:radinterp7} show that $q_F(U)$ is
the limit of $p_F(\pow Un)^{1/n}$ and thus is independent of every
choice in the preliminary evaluation. The supremum gives
subadditivity for ordinary sums and monotonicity for constant local
maps. For products it gives the upper bound by the product of the
suprema. Simultaneous approximation with errors tending to zero
gives the reverse bound. The same argument proves external
additivity. The values at zero and the unit are immediate and
translation invariance follows by reindexing at one common stage.
For $a\in A_i$ all translates are in $A_i$ and have preliminary
absolute value at most one. The supremum on scalars is ultrametric,
so $\nu=q_F|_A$ is admissible. The coordinate estimates and clearing
of denominators in Lemma~\ref{l:localize} extend $q_F$ uniquely to
an integral character $Q$ over $L_\nu$. This step also works with a
nonzero prime kernel. Translation invariance extends by translating
numerators and denominators together.

Left translation of a framed state $U_T$ only applies the constant
invertible matrices $\rho_{X_i}(h_i)$, using a stage through which
the $X_i$ factor. It follows that $Q(\overline{U_T})=F(T)$.
Conversely, given an invariant pair, use it as the preliminary
evaluation in Lemma~\ref{l:radeval7}. All translates in the supremum
then have identical values, recovering the given character first
on regular arrays and then on fractions. This proves bijectivity.
The forward map is continuous by the definition of the topology.
For the inverse, $q_F(U)$ is the infimum of the continuous functions
$p_F(\pow Un)^{1/n}$ and the supremum of the continuous functions
$(n+1)^{-b/n}p_F(\pow Un)^{1/n}$, since both sequences converge to it
from the indicated sides. Hence it is continuous even at a zero.

Suppose $F$ is invariant under inclusions. For $0\ne a\in A_i$ the
function $a^n$ is nonzero since it belongs to a reduced coordinate
ring. Its coefficient state is given by an injection of the unit.
Therefore $p_F(a^n)=1$ and $\nu(a)=1$. Conversely suppose this last
condition holds for all nonzero single-site functions. In the
transformed matrix of an injective $u$ in Lemma~\ref{l:radeval7}
some maximal column minor is nonzero at the identity, hence has norm
one. Its square submatrix has integral inverse by the cofactor
formula. Projecting to these rows and applying this inverse provides
an integral left inverse. For an empty source the left inverse is
the zero map. Applying the forward matrices and their left inverses
gives equality for inclusions at every site.

Finally start with an ordinary character $f$ and an admissible
seminorm $\nu$. By Theorem~\ref{I} extend $f$ to an integral
character over $L_\nu$. It need not be invariant. Use this
character with the quotient map $A\to L_\nu$ in
Lemma~\ref{l:radeval7} and apply the construction above.
On scalars the supremum is exactly $\nu$ by invariance, and on
constant arrays it is $f$. This proves surjectivity.
\end{proof}

The same kernel of a seminorm may have many different associated
values. There is, however, an elementary description of the possible
kernels. Each is a prime ideal stable under translations, since the
nonarchimedean seminorm is multiplicative and invariant. Conversely
on the domain modulo any such proper prime use the trivial absolute
value. This is admissible and has precisely that prime as kernel.
The projection just proved then realizes it above every ordinary
character.

\begin{cor}[Two sites and arbitrary characteristic-zero groups]\label{c:radtwo7}
For $G$ connected as above, $D_2(G)$ is homeomorphic to the space
of admissible seminorms on $K[R^2]^G$, with pointwise topology.
For every $k\ge2$, the classification in
Theorem~\ref{t:radclass7}, finite orbits, scalar descent and inverse
limits together describe the full spectrum of any neutral Tannakian
category in characteristic zero.
\end{cor}
\begin{proof}
On two-site arrays over any nonarchimedean valued field, integral
invertible row and column operations preserve value. Select an entry
of maximum absolute value, move it to the first position and clear
its column and row by subtracting integral multiples. All new entries
have norm at most that pivot norm. Iterate on the complementary
rectangle, stopping when it is zero. A diagonal array has value
the sum of the absolute values of its nonzero entries by external
additivity. Thus the seminorm fixes every field-array value. For
continuity on a fixed regular matrix $U$, set $m_0=1$ and let $m_j$
be the largest seminorm of its minors of order $j$. These are
continuous, and are unchanged by integral invertible operations by
Cauchy--Binet in both directions. On the diagonal they are products
of the first $j$ pivot norms, taking missing norms as zero. Thus
the $j$th norm is $m_j/m_{j-1}$ when $m_{j-1}>0$ and zero otherwise.
For $j\ge2$ it is bounded above by $m_{j-1}^{1/(j-1)}$ by the
ordering of pivots. This proves continuity across a rank drop.
The sum of the norms is therefore continuous, proving the asserted
homeomorphism by Theorem~\ref{t:radclass7}.

For a possibly disconnected algebraic group over an algebraically
closed field, apply Proposition~\ref{p:compdesc} to its identity
component. For an arbitrary characteristic-zero ground field apply
Theorem~\ref{t:motgalois} over an algebraic closure. On the parameter
spaces the actions in both quotients are transported by evaluation
and the inverse formula of Lemma~\ref{l:radinterp7}, so no
equivariant choice of envelope section is required. Finally use
Corollary~\ref{c:pro} over the original field with the finitely
generated tensor subcategories, each given by a group of finite
type. The transition maps are restriction on evaluated states.
This gives the claimed description without assuming that a
character on a single subcategory extends to the entire category.
\end{proof}

In particular the description at two sites has no unspecified
integral tensor character. At higher arity the remaining parameter
over each seminorm is an invariant extension problem on an ordinary
field. Classifying the possible extensions by their restrictions
to constants would require a uniqueness result beyond this
parametrization. Even in characteristic zero the pro-reductive
envelope need not be of finite type.

\section{Modular spectra of finite groups}\label{s:marks7}
The modular exception in Section~\mbox{7~\cite{companion1}} already has two types
of characters. To organize the general case we first ask which
diagonal states on finite sets have positive value. This is the
classical marks calculation of Burnside \cite{BurnsideRadVII}.
The relation to induction and minimal subgroups is also familiar
from the theory of species of the Green ring
\cite{BensonParkerRadVII}. At two sites the value on identity
arrows gives a nonnegative species. Here we need the descent of a
character on arbitrary invariant tensors, including nonsplit arrows.

\subsection{Subgroup marks and arbitrary invariant states}
Let $G$ be a finite group, $K$ any field of characteristic $p>0$,
and $k\ge2$. For a finite $G$-set $X$ put
$C_X=\sum_{x\in X} e_x^{\otimes k}$ on permutation legs. For a
subgroup $P$ write $R_P^G$ for restriction and $J_P^G$ for the
operation of inducing an invariant state. Its legs are the usual
induced modules and its tensor is the sum of the copies of the
original tensor on matching cosets, as in the proof of
Proposition~\ref{p:compdesc}. Thus $J_P^G(\one)=C_{G/P}$.
Put
\[
 \mathcal E_k(P)=
 \{\varphi\in D_k(P):\ \varphi(C_{P/L})=0
                        \text{ for every proper } L<P\}.
\]
The group $N_G(P)/P$ acts on this space by conjugation.

\begin{thm}[Modular decomposition by subgroup marks]\label{t:radmarks7}
Restriction of representations induces a homeomorphism
\[
 \coprod_{[P]}\mathcal E_k(P)/(N_G(P)/P)
             \longrightarrow D_k(G),\qquad
 [\varphi]\longmapsto \varphi\circ R_P^G ,
\]
where $[P]$ runs over conjugacy classes of $p$-subgroups including
the trivial subgroup. The summand of $P$ is characterized by
$F(C_X)=|X^P|$ for every finite $G$-set $X$.
\end{thm}
\begin{proof}
The diagonal construction takes disjoint union to external sum and
Cartesian product to grouped product by the basis bijections.
Choose $P$ of least order with $F(C_{G/P})>0$, possible since
$C_{G/G}$ is the unit. In $G/P\times X$ the orbits correspond to
$P$-orbits of $X$, with stabilizer in $P$ equal to that of the
chosen $x$. All orbits with smaller stabilizer have value zero.
Every fixed point of $P$ contributes one $G/P$. Cancelling its
positive value in the reals gives $F(C_X)=|X^P|$.
For another minimal subgroup $P'$ the positivity on $G/P'$ forces
$P$ into a conjugate of $P'$, hence conjugacy by minimal order.
If $S$ is a Sylow $p$-subgroup, augmentation of $C_{G/S}$ at all
sites gives the nonzero scalar $[G:S]$. Thus $F(C_{G/S})\ge1$
and $P$ lies in a conjugate of $S$. In particular
$F(C_{G/P})=|N_G(P)/P|=:N$. Each stratum is open and closed since
there are finitely many such marks and their coordinates distinguish
the strata.

We give the induction argument without assuming normality.
Write $R=R_P^G$, $J=J_P^G$, $Q=N_G(P)/P$ and $S_P=\Sp_k(\mathsf{Rep}_K P)$.
The formulas $JR(T)=C_{G/P}\bp T$ and $J({}^q x)=J(x)$ for $q\in Q$
follow respectively from $[g,v]\mapsto e_{gP}\otimes gv$ and
$[g,v]\mapsto[gq,v]$, using a representative for $q$. These are
local isomorphisms on induced legs. Inner changes of representative
fix the state. For $L<P$ and any $L$-state $z$, $J_L^G(z)$ has
$F$-value zero. Indeed the product with $C_{G/L}$ restricts to
$J_L^G(z)$ by the equivariant maps retaining an induced vector
only when its coset agrees with the permutation basis label and
then removing this label. The first factor has value zero by
minimality. Induction in stages on states follows by
$[g,[a,v]]\mapsto[ga,v]$ and the induced bijection of labels.

In the product $J(x)\bp J(y)$ split pairs of cosets by
$P\backslash G/P$. For a representative $a$ the stabilizer of
$(P,aP)$ is $L=P\cap aPa^{-1}$. The summand is induced from the
product of $x$ restricted to $L$ and $y$ with action transported
by $h\mapsto a^{-1}ha$ for $h\in L$. Indeed
$[g,v\otimes w]\mapsto[g,v]\otimes[ga,w]$ respects the defining
relations, is a bijection on the corresponding sums of copies,
and matches every inserted tensor. This is Mackey's decomposition
\cite{MackeyRank} at the level of states. Exactly the cosets in
$Q$ have $L=P$. The others give zero after evaluating $F$. Thus
\[
             F(J(x))F(J(y))=\sum_{q\in Q}F(J(x\bp{}^q y)).
\]
For $x,y\in S_P^Q$ this proves multiplicativity of
$b(x)=F(J(x))/N$ on $S_P^Q$. Induction is additive and monotone
by inducing the local maps, and $b(1)=1$. Apply
Lemma~\ref{l:orbitext} to obtain a unique orbit of extensions
$\varphi$ to $S_P$. The element $R(T)$ is fixed by $Q$ and the
identity for $JR$ gives $\varphi(R(T))=F(T)$. For $L<P$, every
conjugate of $C_{P/L}$ induces a diagonal for a smaller subgroup
and hence has zero induced value. Applying $b$ to the orbit sum
and using nonnegativity gives $\varphi(C_{P/L})=0$.

Conversely every $\varphi\in\mathcal E_k(P)$ gives the prescribed
mark by decomposing a $P$-set into its orbits. It kills each
$J_L^P(z)$ for $L<P$ by the matching-label restriction above.
Restricting $J(x)$ to $P$ splits its labels into $P$-orbits in
$G/P$. The orbit of $aP$ gives induction from $P\cap aPa^{-1}$
of the twist of $x$ on that subgroup by $h\mapsto a^{-1}ha$,
via $[u,v]\mapsto[ua,v]$. Thus only the $N$ fixed labels survive,
and $\varphi(RJ(x))=\sum_q\varphi({}^q x)$. For invariant $x$
this recovers $b(x)=\varphi(x)$. The unique-orbit statement
proves injectivity. The inverse is continuous on each stratum by
the coordinate formula for $b$ and Lemma~\ref{l:orbitext}.
The stratum in the quotient has the subspace topology since a
finite-group quotient is open and the subspace is invariant.
Continuity of the forward map holds by evaluation.
\end{proof}

\subsection{Removing all transfers from proper subgroups}
The vanishing condition can be imposed on the category itself.
Let $\mathcal J_P$ consist of the morphisms factoring through
finite sums of modules induced from proper subgroups of $P$.
It is an additive ideal stable under tensor product with arbitrary
objects, since the same leg isomorphism as in $JR$ identifies
$\operatorname{Ind}_L^P(X)\otimes Y$ with
$\operatorname{Ind}_L^P(X\otimes R_L^P Y)$. Write
$\mathcal A_P=(\mathsf{Rep}_K P)/\mathcal J_P$ for the additive
quotient with unchanged objects and morphisms modulo the ideal.

\begin{prop}[Relative quotient]\label{p:radrelative7}
Pullback gives a homeomorphism
$\Delta_k(\mathcal A_P)\simeq\mathcal E_k(P)$ for every $p$-group $P$.
\end{prop}
\begin{proof}
For a state with legs $Y_i$, let $Y=\bigotimes_i Y_i$.
A map $\one\to Y$ factoring through one induced module from
$L<P$ sends $1$ to a sum $\sum_{aL} a y$ for some $y\in Y^L$.
Indeed an invariant vector of the induced module is determined
by an $L$-fixed component at the identity coset, and the subsequent
map to $Y$ is determined by its restriction to that component's
copy. This sum is the local image of $J_L^P(y)$ using on each
leg the map $[a,v]\mapsto av$ from the induction of $R_L^P Y_i$.
Every $\varphi\in\mathcal E_k(P)$ vanishes on this state by the
matching-label argument. It vanishes on finite sums by folding.
If two states differ by an element of the ideal, their values
therefore agree by subadditivity in both directions, using
invariance under multiplication by $-1$. Every quotient state and
every local map lift, and a relation between their lifts modulo
the ideal preserves this equality of values. This gives a
well-defined monotone character on the quotient. Conversely
$C_{P/L}$ has zero legs in the quotient for $L<P$, since the
permutation module is induced. The constructions are inverse and
continuous by choosing a lift for each coordinate.
\end{proof}

\subsection{Cyclic Sylow subgroups and the two-site count}
When $P$ is cyclic, the relative quotient still contains nonsplit
maps. The key observation is that tensor powers of the remaining
negligible maps vanish in this quotient. Consequently they are
invisible to every character. We use the trace-ideal construction
of semisimplification as in Andr\'e--Kahn \cite{AKCat} and
Etingof--Ostrik \cite[\S2]{EO}. We recall the relevant description
directly over $K$ to avoid any splitting-field hypothesis.

In a symmetric category of representations let $\mathcal N$ consist
of maps $a:X\to Y$ with $\operatorname{tr}(ba)=0$ in $K$ for every
$b:Y\to X$. It is an additive ideal by the trace identity for a
product in the two orders. It is a tensor ideal since
$\operatorname{tr}(b(a\otimes1_Z))=\operatorname{tr}((\operatorname{tr}_Z b)a)$,
where the partial trace uses the equivariant evaluation and
coevaluation of $Z$. Factoring an arbitrary tensor of two maps
into two such steps proves the assertion. We denote the quotient
by $\overline{\mathsf{Rep}}_K P$.

\begin{lem}[A tensor power in the relative ideal]\label{l:radnil7}
If $P$ is cyclic of order $n=p^a$, the quotient by $\mathcal N$
is split semisimple with simple objects the images of the Jordan
blocks of lengths $1\le j\le n$ prime to $p$. One has
$\mathcal J_P\subseteq\mathcal N$ and
$a^{\otimes 2n}\in\mathcal J_P$ for every $a\in\mathcal N$.
Consequently
\[
       \mathcal E_k(P)\simeq\Delta_k(\overline{\mathsf{Rep}}_K P)
\]
by pullback.
\end{lem}
\begin{proof}
For a generator $s$ the group algebra is $K[t]/(t^n)$ with
$t=s-1$, by the $p$-power binomial identity. Use blocks
$M_j=K[t]/(t^j)$, whose decomposition is given by nilpotent
Jordan form. For the subgroup of index $p^e$, induction sends
a block of length $j$ to $M_{p^e j}$, since the subgroup
parameter $s^{p^e}-1$ equals $t^{p^e}$ and extension of scalars
takes the cyclic presentation to this presentation.
Thus the blocks through which $\mathcal J_P$ factors are exactly
the sums of lengths divisible by $p$, including the empty family
if $n=1$.

A map $M_i\to M_j$ sends the generator to a polynomial divisible
by $t^{\max(j-i,0)}$. A composition returning to its initial
block by way of a different length has zero constant term.
On $M_j$ multiplication by $b(t)$ has trace $j b(0)$. Testing
one entry at a time and pairing arbitrary multiplicity matrices
therefore gives the following description of the quotient. Discard
blocks of length divisible by $p$, retain just the matrices of
constant terms between blocks of each remaining equal length, and
discard all other entries. These matrices are unrestricted and
multiply in the usual manner since terms through different lengths
have zero constant term. This proves semisimplicity and the
containment of ideals.

In a composition of $m$ negligible maps expand along block paths
of lengths $j_0,\ldots,j_m$. A path through a discarded length
already factors through the relative ideal. On any other path,
a nonzero step of $t$-order $b_i$ satisfies
$2b_i\ge j_i-j_{i-1}+1$. For a strict increase this follows from
the required divisibility, for a decrease from $b_i\ge0$, and
for equality from the vanishing constant term. Composition
multiplies the representatives with intermediate reductions,
so a nonzero composition has order at least
$(m+j_m-j_0)/2$. For $m=2n$ this is at least $j_m$, making the
path zero. Factoring $a^{\otimes 2n}$ into $2n$ successive maps
acting on one factor at a time now proves the tensor assertion,
since every step is negligible by the tensor ideal property.

Any $\varphi\in\mathcal E_k(P)$ vanishes on each negligible state
by taking this tensor power and applying Proposition~\ref{p:radrelative7}.
The interleaving of legs is an isomorphism, so it preserves the
ideal. Folding, lifting quotient maps and choosing representatives
as in that proposition give the homeomorphism. In the reverse
direction, the containment of ideals ensures the required vanishing.
\end{proof}

Cyclic Sylow subgroups let us enumerate the remaining possibilities and test compatibility.

\begin{thm}[Cyclic Sylow classification]\label{t:radcyclic7}
Let the Sylow $p$-subgroups of $G$ be cyclic of order $p^a$, and
choose their nested representatives $P_j$ of order $p^j$ for
$0\le j\le a$ in a single Sylow subgroup. For all $k\ge2$,
\[
  D_k(G)\simeq
  \coprod_{j=0}^a
  \Delta_k(\overline{\mathsf{Rep}}_K P_j)/(N_G(P_j)/P_j).
\]
At two sites this is a discrete set of exactly $a+1$ points.
For an arrow $u:X\to Y$ its value at $P_j$ is
\[
 \sum_{\substack{1\le d\le p^j\\p\nmid d}}
    \operatorname{rank}_K(C_d(u|_{P_j}))\,\operatorname{FPdim}(M_d),
\]
where $C_d$ is the equal-length constant matrix in the preceding
proof and the dimension is taken in the semisimplification of
$P_j$. These dimensions are the spectral radii of finite
multiplication matrices in the simple basis.
\end{thm}
\begin{proof}
All subgroups of order $p^j$ are conjugate by the Sylow theorem
and uniqueness of such a subgroup in a cyclic group. Twisting
preserves the trace ideal, so the preceding identification is
equivariant. Apply Theorem~\ref{t:radmarks7}.

For the two-site statement, in a split semisimple rigid category
with finitely many simples and simple unit the image-of-arrow
argument of Proposition~\ref{p:twoG} identifies characters with
nonnegative unital characters of the semiring of objects.
We give the Frobenius--Perron argument for this setting
\cite[\S3.3]{EGNORadVII}. Let $N_i$ be the matrix of left
multiplication by the $i$th simple in the simple basis.
These matrices commute by symmetry. The sum $N=\sum_i N_i$ has
strictly positive entries. Indeed for simples $X,Y$ the object
$Y\otimes X^\vee$ is nonzero, since the unit splits off
$X^\vee\otimes X$ by rigidity and semisimplicity. A simple
summand $Z$ of $Y\otimes X^\vee$ yields a nonzero map from
$Z\otimes X$ to $Y$. Thus every ordered pair occurs.
The Perron--Frobenius theorem gives a unique positive left
eigenline for $N$. Its generator $v$ normalized to one at the
unit satisfies $v N_i=c_i v$, since each multiplication preserves
that eigenline and is nonzero on it by evaluation on the unit.
The scalars $c_i=v_i>0$ are the spectral radii of the $N_i$,
as is also seen by conjugating with the positive diagonal of
$v$ to give constant column sums $c_i$. Extending $v$ additively
therefore gives a character. Any nonnegative character is strictly
positive on the simples by the unit summand in the product with
the dual, and gives a positive left eigenvector for $N$. It must
be $v$. This proves uniqueness and the formula by taking the image
of the stated multiplicity matrices. The normalizer consequently
acts trivially at two sites. The marks separate the $a+1$ points.
\end{proof}

The multiplicities and fusion matrices in this formula are
computable over the prime field. On a pair of blocks with nilpotents
$D_i,D_j$ the generator minus the identity acts as
$D_i\otimes1+1\otimes D_j+D_i\otimes D_j$. The differences of
the successive nullities of its powers count the numbers of
Jordan blocks of length at least each integer, as is seen on
each individual chain. Taking differences once more gives exact
lengths, after which one deletes the multiples of $p$. For $a=1$
the second stratum is the semisimplification usually denoted by
$\mathsf{Ver}_p$ over an algebraically closed field
\cite[Example~2.7]{EO}. For $p=2$ that stratum has one simple,
recovering the second realization in Section~\mbox{7~\cite{companion1}}.

\subsection{An infinitesimal group}
The distinction between the two types of evaluation is also
present when the group has just one geometric point. We spell
this out for $\alpha_p=\ker(F:\mathbb G_a\to\mathbb G_a)$,
where $F$ is Frobenius. Denote its representation category by
$\mathcal C$ and its trace quotient by $\overline{\mathcal C}$.

\begin{prop}[The first additive Frobenius kernel]\label{p:radalpha7}
For every field of characteristic $p>0$ and every $k\ge2$ there
is a homeomorphism
\[
 D_k(\alpha_p)\simeq
      \Delta_k(\V)\ \amalg\ \Delta_k(\overline{\mathcal C}).
\]
The two maps into $D_k(\alpha_p)$ are pullback by forgetting the
action and by the trace quotient, respectively. At two sites there
are exactly two characters.
\end{prop}
\begin{proof}
The dual of the coordinate Hopf algebra $K[x]/(x^p)$ is
$H=K[t]/(t^p)$ with $t$ primitive. In fact the functional dual
to $x$ has $j$th power equal to $j!$ times the functional dual
to $x^j$ for $0\le j<p$, by the binomial formula, and its
coproduct is primitive by multiplication of monomials.
Representations are therefore modules with operator $D$ satisfying
$D^p=0$ and tensor product operator the sum of the operators.
On regular legs $H^{\otimes k}$ consider
\[
             C=(t_1+\cdots+t_k)^{p-1}.
\]
It is invariant since the $p$th power of the sum is zero and is
nonzero by its first pure monomial.

For any invariant $T$ on $X_i$ there is a local isomorphism
$C\bp T\simeq C\bp T_{\rm triv}$, with the second copy of $T$
on modules with trivial action. On $H\otimes X_i$ substitute
$t_i-D_i$ for $t_i$ in vector polynomials, with $D_i$ acting on
the coefficients. The substitution is well-defined by the $p$th
power identity, is inverted by $t_i+D_i$ and sends the source
operator $t_i+D_i$ to multiplication by $t_i$. The transformed
tensor is $(\sum_i t_i-\sum_i D_i)^{p-1}T=CT$ by invariance.
Any character with positive value on $C$ consequently comes from
forgetting, by cancellation in the reals. Every such pullback has
value at least one there, by ordinary coordinate projection.

If the value is zero, the character kills every state factoring
through a free $H$-module. Indeed a map from the unit to $H$ takes
values in $K t^{p-1}$, and a map from $H$ to the tensor product of
the legs sends $1$ to some vector $v$. The resulting state, up
to scalar, is $(\sum_i D_i)^{p-1}v$. Write $v$ as a sum of pure
tensors. For each such tensor $\otimes_i v_i$ this state is a
local image of $C$ by the module maps $t^j\mapsto D_i^j v_i$.
Folding proves the vanishing for the sum. The trace and block-path
calculations of Lemma~\ref{l:radnil7} apply verbatim to
$K[t]/(t^p)$ with $n=p$ and the discarded blocks exactly the
free ones. Here the tensor ideal property still follows by
partial trace. Thus every negligible state has zero value by
taking its $2p$th tensor power. As before this gives descent to
the trace quotient. Conversely that quotient kills the regular
legs. Each of the two pieces is open and closed by the gap
between zero and one on $C$, and the inverses are continuous by
restriction to trivial legs or evaluation on lifts. The two-site
count follows by the same finite semisimple argument as above.
\end{proof}

The relative quotient in Proposition~\ref{p:radrelative7} can
retain infinitely many indecomposables. The block-path argument
does not classify it for arbitrary noncyclic $p$-groups. The
positive-characteristic calculations also leave open the general
case of representations of connected smooth groups beyond the
inclusion-invariant part of Theorem~\ref{I}.

\begin{proof}[Proof of Theorem~\ref{AI}]
Apply Theorem~\ref{t:radclass7} with all morphisms between
the restricted representations. Corollary~\ref{c:radtwo7}
computes the two-site case by minors and supplies the reductions
for the general neutral case.
\end{proof}

\section{Uniqueness from the variation of a Gauss radius}\label{s:variable8}
The retractions in Section~\ref{s:extorbit} change an extension
while fixing all scalar norms. We now vary the scalar norm itself.
This is useful even for a question about a \emph{single} radius.
The greatest extension gives a convex function of the logarithmic
radius. A smaller value at one radius will require a positive jump
in its derivative there. In fact one jump must pay for the losses
at every distinct dilation of the array. The proof combines the
coefficient estimates of the Gauss construction
\cite[Proposition~2.5]{Sim} with ordinary Hermite interpolation.

\subsection{A bound for all directions out of a disc}
Let $C$ be a nonarchimedean valued field containing an infinite
trivially valued field $K$ of characteristic zero. Fix an integral
character $P$ over $C$, in arity $k\ge 2$. Let $H(Z)$ be a
nonzero polynomial array with coefficients in $C$, of degree at
most $b$. For $c\in K^\times$ put
\[
 \psi(s)=\log(\mathcal G_{\exp s}P)(H(Z)),\qquad
 \lambda_c(s)=\log(\mathcal G_{\exp s}P)(H(c+Z)).
\]
Both functions have slopes in $[0,b]$ and are convex on the real
line. Indeed \eqref{eq:gausserror} describes each as the limit
of maxima of affine functions with those slope bounds. At radius
one the translation by $c$ is an isometry with inverse translation
by $-c$, so maximality gives $\lambda_c(0)=\psi(0)$. As
$s\to-\infty$, the exponentiated second function tends to
$P(H(c))$. The constant coefficient gives the lower bound by
\eqref{eq:gausserror} on powers, and the sum of all positive-degree
costs at that radius tends to zero by subadditivity. This includes
$H(c)=0$. Define
\[
 \sigma_c=\lambda'_{c,-}(0),\qquad
 W=\psi'_+(0)-\psi'_-(0).
\]
The slopes are the one-sided derivatives in the real parameter $s$.
In particular $\sigma_c=0$ precisely when
$P(H(c))=\exp(\psi(0))$, by convexity and monotonicity.

\begin{lem}[Sum of the outgoing slopes]\label{l:branch8}
With the preceding notation,
\[
                     \sum_{c\in K^\times}\sigma_c\le W ,
\]
where the sum means the supremum over finite subsets.
\end{lem}
\begin{proof}
Write $a=\psi'_-(0)$ and $d=\psi'_+(0)$. Suppose there are
distinct $c_1,\ldots,c_m$ and $0<\tau_i<\sigma_{c_i}$ with
$\sum_i\tau_i>d-a$. Fix $\epsilon>0$ so small that
$\sum_i\tau_i>d-a+2\epsilon$. For each $n$ write
\[
 H(Z)^{\bp n}=\sum_{j=0}^{nb} Z^j B_{n,j},
 \qquad H(c_i+Z)^{\bp n}=\sum_{\ell=0}^{nb} Z^\ell B^{(i)}_{n,\ell}.
\]
There is a constant $\delta>0$, independent of $n$, for which
\begin{align*}
 P(B_{n,j})&\le (nb+1)\exp(n(\psi(0)-\delta))
       &&\text{if } j/n\notin[a-\epsilon,d+\epsilon],\\
 P(B^{(i)}_{n,\ell})&\le(nb+1)\exp(n(\psi(0)-\delta))
       &&\text{if }0\le\ell\le n\tau_i .
\end{align*}
For the first line choose $s_-<0<s_+$ close enough to zero that
the secant slopes from $0$ to these points are respectively
larger than $a-\epsilon/2$ and smaller than $d+\epsilon/2$.
Equation~\eqref{eq:gausserror} bounds the coefficient by
$(nb+1)\exp(n\psi(s)-js)$. Use $s_-$ on the left tail and
$s_+$ on the right. This saves at least
$\epsilon\min(|s_-|,s_+)/2$ in the exponent divided by $n$.
For the second line choose $s_i<0$ with secant slope from $0$
for $\lambda_{c_i}$ larger than $\tau_i$. The saving is at least
$\lambda_{c_i}(0)-\lambda_{c_i}(s_i)+s_i\tau_i>0$.
Take the minimum of these finitely many savings.

Remove both tails from the first polynomial. All Taylor
coefficients in the second line for the remaining polynomial
are bounded by $(nb+2)(nb+1)\exp(n(\psi(0)-\delta))$, since
the coefficients of $(c_i+Z)^j$ belong to $K$ and there are at
most $nb+1$ removed terms. The remaining exponents, allowing zero
coefficients, form an interval of length at most
$n(d-a+2\epsilon)+1$ in number of integers. If it is nonempty,
call its endpoints $p,q$. On the span of $Z^p,\ldots,Z^q$ the
map of Taylor coefficients at $c_i$ through order
$\lfloor n\tau_i\rfloor$ for every $i$ is injective for all
large $n$. Indeed a polynomial in the kernel is $Z^p V$ with
$\deg V\le q-p$. All $c_i$ are nonzero, so $V$ is divisible by
$\prod_i(Z-c_i)^{1+\lfloor n\tau_i\rfloor}$ of degree greater
than $q-p$. Thus $V=0$.

A left inverse over $K$ expresses each remaining array coefficient
by at most $m(nb+1)$ terms at no scalar cost. All original
coefficients, including the tails, therefore cost at most a
polynomial in $n$ times $\exp(n(\psi(0)-\delta))$. The conclusion
also holds for an empty interval. This contradicts the upper
bound for $\exp(n\psi(0))$ in \eqref{eq:gausserror} at radius one.
\end{proof}

\subsection{A single curve}
For an integral character $P$ over $C$ as above, consider a
Gauss variable $T$ over $C$ of norm $e^x$ for arbitrary $x\in\R$.
We write $\mathcal U_x(P;C)$ for the space of all integral
extensions of $P$ to this field with that scalar norm. The
subscript here is logarithmic, so when $C=K$ and $x\le0$ this
is the space $\mathcal U_{\exp x}$ of Section~\ref{s:extorbit}.
For a nonzero polynomial array $A$ over $C$ let
\[
                 \Phi_A(x)=\log(\mathcal G_{\exp x}P)(A).
\]
To estimate the size of a failure we will use the number $m$ of
array entries, the number $h$ of nonzero coefficient arrays and
the following constants for $\epsilon>0$,
\[
 u_\epsilon=\frac{1-e^{-\epsilon}}{2mh+1-e^{-\epsilon}},
 \qquad
 \delta_\epsilon=\frac{\log(2/(1+e^{-\epsilon}))}
                         {\log(1/u_\epsilon)}>0 .
\]

\begin{thm}[Uniqueness off the derivative jumps]\label{t:curve8}
If $\Phi_A$ is differentiable at $x$, all
$Q\in\mathcal U_x(P;C)$ agree on $A(T)$ and its dilates $A(cT)$
for $c\in K^\times$. More precisely, for any such $Q$,
\[
 \delta_\epsilon\,
 \#\{c\in K^\times: Q(A(cT))\le \exp(\Phi_A(x)-\epsilon)\}
 \ \le\ \Phi'_{A,+}(x)-\Phi'_{A,-}(x).
\]
Consequently for fixed $A$ of degree at most $b$ there are at most
$b/\delta_\epsilon$ different $x$ at which any extension can
lose $\epsilon$ in logarithmic value on $A$.
\end{thm}
\begin{proof}
Apply Lemma~\ref{l:branch8} over $C(T)$ with character $Q$
to $H(Z)=A(TZ)$. Its function $\psi(s)$ is exactly
$\Phi_A(x+s)$. Indeed the degree $j$ coefficient in its $n$th
power is $T^j[T^j]A(T)^{\bp n}$ and has cost
$e^{jx}P([T^j]A(T)^{\bp n})$. The two expressions agree after
taking roots and limits in \eqref{eq:gausserror}.

Write $A(T)=\sum_i A_iT^i$ and $G=\exp(\Phi_A(x))$.
Every entry of $A$ has Gauss norm at most $G$ by projection
onto that entry. It follows that $e^{ix}P(A_i)\le mG$, where
$i$ is the integer index in the sum. Every positive-degree
coefficient of $H(c+Z)$ has cost at most $mhG$ by the binomial
formula. For a $c$ in the displayed set,
\[
 \exp(\lambda_c(\log u_\epsilon))
 \le \left(e^{-\epsilon}+mh\,\frac{u_\epsilon}{1-u_\epsilon}\right)G
 =\tfrac12(1+e^{-\epsilon})G .
\]
The secant to zero bounds $\sigma_c$ below by
$\delta_\epsilon$. Summing proves the displayed estimate. Finally,
the sum of the derivative jumps of a convex function with slopes
in $[0,b]$ is at most $b$, by ordering any finite list of points.
For each exceptional $x$ choose one witnessing $Q$ and use $c=1$.
\end{proof}

This bound uses the motion of the greatest extension alone, even
though the other extensions in the statement can be chosen
independently at each radius. At a derivative jump it is only a
necessary condition for a loss. The scalar polynomial $1+T$
already has a jump at $x=0$ and is fixed by the absolute value.

\begin{cor}[All but countably many radii for a fixed character]\label{c:curve8}
Suppose $K$ is algebraically closed of characteristic zero and
trivially valued. Fix $f\in\cD_k(K)$. There is a countable set
$B_1(f)\subset\R$ such that $\mathcal U_x(f;K)$ has more than
one element exactly for $x\in B_1(f)$. The set is invariant under
multiplication by $\Q^\times$. For every nontrivially valued
function field of a curve over $K$, uniqueness holds whenever the
logarithm of its uniformizer norm is outside $B_1(f)$.
Every nonsaturated four-site fiber in Corollary~\ref{c:extfour}
with $\log\rho\notin B_1(f)$ is a singleton. At each exceptional
radius to which that corollary applies the full alternative with
arcs holds.
\end{cor}
\begin{proof}
Let $B_1(f)$ be the actual failure set. If a character differs
from the greatest one, it does so on a polynomial array by clearing
a scalar denominator. To control all these arrays at once, take
a countable algebraically closed field $K_0\subseteq K$ with
$f=S_{K/K_0}(f|_{K_0})$ by Proposition~\ref{p:fieldcount},
which uses the closed sublevel theorem
\cite[Corollary~2.4]{CHNVZField}. An automorphism of $K$ fixing
$K_0$ must preserve $f$, since it maps the set of extensions of
$f|_{K_0}$ to itself in an order-preserving way and therefore
fixes its greatest element. No invariance under all automorphisms
of $K$ is needed.

In any fixed finite length there are only countably many orbits
of tuples in $K$ under these automorphisms. To see this, the
ideal of relations over $K_0$ is finitely generated in a countable
polynomial ring. Equal ideals give a $K_0$-isomorphism of the
fields generated by the two tuples. The transcendence degrees
of $K$ over the two generated fields coincide. For finite
transcendence degree over $K_0$ this follows by subtraction,
and for infinite degree adjoining a finite tuple leaves the
infinite cardinal unchanged. Match the two remaining transcendence
bases and extend the isomorphism to the algebraic closures,
which are $K$ in both cases. This proves the orbit assertion.

There are countably many formats and degrees. On an orbit of
coefficient tuples the function $\Phi_A$ stays the same by
\eqref{eq:gausserror} and invariance of $f$. For each such function
there are at most countably many jumps, by the final argument
in Theorem~\ref{t:curve8} or by disjointness of the open derivative
intervals at distinct jumps. The union contains $B_1(f)$ and is
countable. Inversion $T\mapsto T^{-1}$ changes the sign of $x$.
Corollary~\ref{c:extcurve} gives invariance under positive rational
multiples and the assertion for curves. The final claims follow
from Theorem~\ref{t:extarcs} and Corollary~\ref{c:extfour}.
\end{proof}

For a countable valued base the same countability conclusion,
without the assertions about the original curves and four sites,
follows directly by counting polynomial arrays in
Theorem~\ref{t:curve8}. It also holds for a valued base with a
countable dense subset. A strict gap at a fixed radius persists
under sufficiently close approximation of the finitely many
coefficients, by \eqref{eq:motlip} applied to both extensions
at that radius. Thus one can choose a witness with coefficients
in the countable subset enlarged by zero. This observation does
not exclude a gap at the distinguished radius one in
Theorem~\ref{t:unit7}. Nor does countability combined with the
rational scaling symmetry exclude a nonempty dense exceptional
set on the real line.

\section{The locus of exceptional Gauss radii in several variables}\label{s:multivar8}
A derivative jump in a single coordinate already restricts the
possible radii in higher dimension. To obtain a sharper conclusion
we first remove all failures inherited from smaller monomial
fields. We will show that any failure left over requires a
full-dimensional subdifferential. The integer directions used
to test it may be very long, so the estimates must be independent
of the degrees along those directions.

\subsection{Restriction to monomial fields}
Retain the valued base $C$, trivial subfield $K$ and integral
character $P$ of Section~\ref{s:variable8}. For $x\in\R^D$ put
the Gauss norm with radii $e^{x_i}$ on $C(T_1,\ldots,T_D)$.
Write $\mathcal G_{\exp x}P$ for its greatest extension and again
use $\Phi_A(x)=\log(\mathcal G_{\exp x}P)(A)$ for nonzero
polynomial arrays. For $L\le\Z^D$ put
\[
                 C(T^L)=C(T^u:u\in L).
\]
A basis $u_1,\ldots,u_d$ of $L$ gives independent Gauss variables
$T^{u_i}$ of logarithmic radii $\langle u_i,x\rangle$.
Indeed the exponent map is injective, so distinct monomials do
not merge, and their weights are preserved. This proves the claim
for Laurent polynomials and then fractions. The restriction of
the greatest extension is the greatest one on the monomial field,
either by the same coefficient calculation in powers, or by
lifting every extension from that field via
Theorem~\ref{t:motextension} and using maximality.

Call $x$ a \emph{primitive exception} for $P$ if some extension
$Q$ differs from the greatest one but agrees with it on every
$C(T^L)$ with $\rk L<D$. This definition concerns the one witness
$Q$. It does not require that all other extensions agree on
smaller fields.

For an array $A$ of degree at most $b$ in each variable define
its subdifferential at $x$ by
\[
 \partial\Phi_A(x)=
 \{y\in\R^D:\Phi_A(z)\ge\Phi_A(x)+\langle y,z-x\rangle
                                      \text{ for all } z\in\R^D\}.
\]
We recall the elementary facts about this convex set that we need,
in the terminology of \cite{RockVarEight}. The bounded coefficient
formula \eqref{eq:gausserror} proves convexity and shows that
$\Phi_A$ is nondecreasing with slopes at most $b$ in each
coordinate. Thus $\partial\Phi_A(x)$ is closed, convex and
contained in $[0,b]^D$. The right directional derivative
$g(w)=\lim_{s\downarrow0}(\Phi_A(x+sw)-\Phi_A(x))/s$
is finite by the coordinate bounds and exists by convexity. It
is positively homogeneous and subadditive, the latter by applying
convexity to the midpoint of $x+2sw_1,x+2sw_2$. In particular
$g(w)+g(-w)\ge0$. The linear functional on the line of $w\ne 0$
taking value $g(w)$ at $w$ is dominated by $g$ on that line.
The Hahn--Banach theorem gives an extension so dominated on all
of $\R^D$. Its representing vector belongs to the subdifferential
because $g(u)\le\Phi_A(x+u)-\Phi_A(x)$. Conversely its value at
$w$ is the largest possible for a subgradient by taking the limit
in the defining inequality. Applying the same argument to $-w$
shows that the jump of the derivative of $\Phi_A(x+sw)$ at zero
is exactly the width
\[
  W_x(w)=\max_{y,z\in\partial\Phi_A(x)}\langle y-z,w\rangle .
\]

\begin{lem}[Integer directions with a uniform lower bound]\label{l:width8}
Suppose $Q$ restricts to the greatest extension on every monomial
field of rank less than $D$, and
$Q(A(T))\le e^{\Phi_A(x)-\epsilon}$ for $\epsilon>0$.
With the constants of Theorem~\ref{t:curve8} computed from the
number of entries and nonzero multivariate coefficient arrays,
\[
                       W_x(v)\ge\delta_\epsilon
                   \quad(0\ne v\in\Z^D).
\]
\end{lem}
\begin{proof}
Write $A(T)=\sum_I T^I A_I$ and set
$p=\min_{A_I\ne0}\langle I,v\rangle$. Over $C(T)$ consider
\[
 H(Z)=Z^{-p}A(T_1 Z^{v_1},\ldots,T_D Z^{v_D}).
\]
It is polynomial in $Z$. For $\ell\ge0$ the coefficient of $Z^\ell$
in $H(Z)^{\bp n}$ equals
\[
       B_{n,\ell}=
        \sum_{\langle I,v\rangle=np+\ell}T^I[T^I]A^{\bp n}.
\]
If it is nonzero, divide by any occurring monomial $T^{I_0}$.
The entries then lie in $C(T^L)$ for
$L=\ker(v:\Z^D\to\Z)$, of rank $D-1$. By the hypothesis and
the scalar norm, $Q(B_{n,\ell})$ thus equals the greatest
extension on $B_{n,\ell}$. Apply \eqref{eq:gausserror} at power
one to this last polynomial array in the $T_i$, of individual
degrees at most $nb$. This estimates its value within factors
$(nb+1)^{\pm D}$ by
\[
 \max_{\langle I,v\rangle=np+\ell}
                   e^{\langle I,x\rangle}P([T^I]A^{\bp n}),
\]
with empty maximum zero. Multiply by $e^{s\ell}$ and maximize
over $\ell$. The unrestricted maximum over $I$ results, with
logarithmic weight vector $x+sv$ and an overall factor $e^{-nps}$.
By \eqref{eq:gausserror} in both sets of variables and passage
to roots this proves
\[
      \log(\mathcal G_{\exp s}Q)(H)=\Phi_A(x+sv)-ps .
\]
Here the degree of $H$ is fixed for each $v$ while $n$ tends to
infinity. There is no need for uniform convergence in $v$.

What must be uniform is the estimate at $Z=1$. The coefficients
of $H(1+Y)$ are sums of the same $h$ arrays $T^I A_I$ with
integer multipliers, irrespective of the degree in $Z$.
Their costs are at most $mh\,e^{\Phi_A(x)}$ as in the one-variable
proof, while $H(1)=A(T)$. The secant estimate at $\log u_\epsilon$
therefore gives $\sigma_1\ge\delta_\epsilon$ with the same positive
constant for every $v$. Lemma~\ref{l:branch8} proves the claim,
since subtraction of $ps$ has no effect on the derivative jump.
\end{proof}

\subsection{An exact description by projections to countably many points}
We turn the directional bound into a volume estimate. Although
integer vectors need not be close to a given unit vector, some
integer vector is close to a bounded multiple of it, with a bound
depending on the prescribed accuracy.

\begin{prop}[A finite bound for one polynomial array]\label{p:finitewidth8}
Fix $P,A,\epsilon$ as in Lemma~\ref{l:width8} and let $b\ge1$
bound the degrees of $A$ in each variable. Choose an integer
\[
        N>\max\{\sqrt D,2Db/\delta_\epsilon\}.
\]
The number of distinct $x$ satisfying the hypotheses of the lemma
with some $Q$ is at most
\[
                   D!\left(\frac{4bN^D}{\delta_\epsilon}\right)^D.
\]
In particular every such $x$ has $\partial\Phi_A(x)$ of nonempty
interior.
\end{prop}
\begin{proof}
Fix a unit vector $w\in\R^D$ and an eligible $x$. Put the
$N^D+1$ fractional parts of $jw$, $0\le j\le N^D$, into the
$N^D$ half-open cubes of side $1/N$ in the unit cube.
Subtracting two in a common cube yields $1\le q\le N^D$ and
$v\in\Z^D$ with $\|qw-v\|_2\le\sqrt D/N<1$. Thus $v\ne0$.
The subdifferential has diameter at most $b\sqrt D$. By the lemma,
\[
 \delta_\epsilon\le W_x(v)\le qW_x(w)+Db/N,\qquad
 W_x(w)\ge\delta_\epsilon/(2N^D).
\]
Start at any point in $\partial\Phi_A(x)$ and choose successive
vertices there as follows. If the affine span so far has dimension
less than $D$, take a unit normal $w$ to it. The extremal
projections in direction $w$ differ by at least the last bound.
One of their realizing points has distance at least
$\delta_\epsilon/(4N^D)$ from the span. Use that point as the
next vertex. The resulting $D$-simplex lies in the subdifferential
and has volume at least $(\delta_\epsilon/(4N^D))^D/D!$ by the
base and height formula at each step.

For distinct $x,x'$ the interiors of the subdifferentials are
disjoint. Indeed every $y$ in both sets must satisfy
$\langle y,x'-x\rangle=\Phi_A(x')-\Phi_A(x)$ by the two
subgradient inequalities. This describes a proper hyperplane.
The simplices have disjoint interiors in $[0,b]^D$, so their
volumes sum to at most $b^D$ on every finite subcollection.
This proves the asserted bound.
\end{proof}

We use this control of the radii to locate parameters where the lift can fail to be unique.

\begin{thm}[Exceptional logarithmic radii]\label{t:locus8}
Let $K$ be algebraically closed of characteristic zero with
trivial absolute value and fix $f\in\cD_k(K)$. Denote by
$B_D(f)\subset\R^D$ the set where the integral extension with
the prescribed Gauss radii is not unique, and by $E_D(f)$
the primitive exceptions. Then every $E_D(f)$ is countable,
$E_1(f)=B_1(f)$, and
\[
 B_D(f)=
 \bigcup_{d=1}^D\
 \bigcup_{\substack{M\in\Z^{d\times D}\\\rk M=d}}
                         \{x:Mx\in E_d(f)\}.
\]
Thus the full set is a countable union of proper affine subspaces
with rational direction spaces. Its complement is dense, comeager
and of full Lebesgue measure. The same conclusions hold for a
fixed integral $P$ over a valued $C$ with a countable dense subset
and an infinite trivially valued subfield of characteristic zero.
\end{thm}
\begin{proof}
For $E_D(f)$ a strict gap can be witnessed on a polynomial array
and with $\epsilon=1/j$ for some positive integer $j$. Use the
countable set of representatives of coefficient tuples from
Corollary~\ref{c:curve8}. A witnessing character transports by the
corresponding constant field automorphism, which extends isometrically
by fixing $T$ and preserves the greatest extension and every monomial
field. Proposition~\ref{p:finitewidth8} leaves finitely many points
per representative and $j$. Over a valued base with a countable
dense subset use the coefficient approximation explained after
Corollary~\ref{c:curve8}. The witnessing character itself stays
unchanged and so continues to be greatest on the smaller fields.
This proves countability in both cases.

For any failure choose a witnessing character and a subgroup
$L\le\Z^D$ of least rank $d$ on whose monomial field the restriction
is not greatest. Rank zero is excluded by the prescribed base
character. A basis of $L$ gives the rows of an integer matrix $M$
of rank $d$. The restriction is primitive in these coordinates
by minimality, since any smaller monomial field corresponds to
a subgroup of $L$ of smaller rank. Thus $Mx\in E_d(f)$.
Conversely any primitive witness at $Mx$ transports to the monomial
field determined by the rows of $M$. It extends to the full field
by Theorem~\ref{t:motextension}, and the extension still differs
from the greatest one by restriction. This proves equality. The
same argument applies to $P$. Each subspace in the displayed
union has codimension $d\ge1$ with direction $\ker M$. A countable
union of these is meager and null, so cannot contain a nonempty
open ball.
\end{proof}

The quantifier on the original character is important. For a
countable family one can take the union of the exceptional sets
and retain the same conclusion. The argument does not supply
one exceptional set independent of every character. It also
does not show that a derivative jump suffices to produce an
exception. If all the lower-dimensional tests at a particular
$x$ succeed, it is enough to exclude full-dimensional
subdifferentials there for the detecting arrays. For example,
one may ignore an array which passes the Euler derivative test
of Proposition~\ref{p:euler7} in one variable over the field
of the other variables, provided the extension to that field
is already unique.

\section{A residue criterion and uniqueness at every nonunit radius}\label{s:residue8}
The previous two sections did not restrict the ordinary character.
A different argument disposes of \emph{every} nonunit radius
for an explicit class of characters. The point is that a small
entrywise perturbation of a tensor need not have small cost relative
to the cost of the tensor. On suitable invariant subspaces, tensor
powers give precisely this relative estimate.

\subsection{A constant value on an invariant space}
Let $K$ be algebraically closed of characteristic zero with trivial
norm and let $f\in\cD_k(K)$. Consider any finite group $G$ and
finite-dimensional absolutely irreducible rational $G$-modules
$V_1,\ldots,V_k$, in rational bases. Set
\[
    W_K=\left(\bigotimes_{i=1}^k(V_i\otimes_\Q K)\right)^G .
\]
Use only tuples for which $W_K\ne0$. We impose the following
condition on $f$.
\begin{equation}\label{eq:constant8}
        f(B)=c_W\quad\text{for every }B\in W_K\setminus\{0\}
        \quad\text{for each such tuple}.
\end{equation}
The positive constant $c_W$ may depend on the tuple. Invariants
over any larger field are obtained by scalar extension, since the
equations are linear. The tuple on the grouped $a$th power uses
$G^a$ and $V_i^{\otimes a}$ with the independent actions of its
$a$ factors. These modules are again absolutely irreducible.
Indeed after complexification the span of the group on each
original module is the full matrix algebra by the density theorem
\cite{DensityCut}, and on its external power these spans tensor to
the full matrix algebra. In particular \eqref{eq:constant8}
applies to the powered tuple with constant $c_W^a$ by evaluation
on the power of one nonzero $B\in W_K$.

Let $L/K$ be a valued extension, with residue field $\kappa$
containing $K$. Denote the maximum norm of the entries by
$\|\,\cdot\,\|$. A choice of coefficient field means an embedding
$\kappa\to \widehat L$ over $K$ splitting reduction. Here such
a choice always exists. Indeed completion leaves the residue
field unchanged by approximation to error strictly below one.
Lift a transcendence basis of $\kappa/K$ to units. Every nonzero
polynomial in those lifts over $K$ has nonzero residue, so the
generated rational field maps isomorphically to its residue.
Partially order the extensions of this section to intermediate
subfields of $\kappa$ by inclusion. Chains have unions. If a
maximal one missed an element, the element would be separable
algebraic over its domain. Lift its minimal polynomial by the
section. At any lift of the desired element the polynomial has
norm less than one and its derivative has norm one. Newton
iteration converges in $\widehat L$ to a root with that residue,
since successive corrections have norm at most the square of the
preceding one by polynomial expansion, and the derivative stays a
unit. The lifted polynomial is irreducible over the section field
by the field isomorphism. Adjoining the root extends the section,
as seen by reducing polynomial expressions of degree less than
the minimal degree. This contradicts maximality. The section
argument is a coefficient-field application of Hensel lifting
\cite{MarkerSeven}.

\begin{lem}[The cost of a block over a valuation ring]\label{l:rescost8}
Assume \eqref{eq:constant8}. Every integral extension $Q$ of $f$
to $L$ satisfies
\[
             Q(B)\le c_W\|B\|\qquad(B\in W_L).
\]
If the restriction of its continuous extension to a coefficient
field is the greatest ordinary lift of $f$ to $\kappa$, equality
holds throughout.
\end{lem}
\begin{proof}
Choose a $K$-basis $B_1,\ldots,B_h$ of $W_K$ in which some $h$
coordinate positions give the identity matrix. This is obtained
by choosing an invertible minor and changing basis. In the
expansion $B=\sum_j a_j B_j$ the coefficients are then entries
of $B$. Group the expansion of $B^{\bp n}$ by the multiplicities
of these coefficients. Each of at most $(n+1)^h$ terms is a scalar
of norm at most $\|B\|^n$ times a constant invariant of the powered
tuple. It has value at most $\|B\|^n c_W^n$. Subadditivity and
$n$th roots give the upper bound, also in the completion by the
same argument.

On the coefficient field the greatest ordinary lift has value
$c_W$ on every nonzero invariant array. In fact the invariant
equations and a specified nonzero coordinate persist under
specialization when the inverse of that coordinate is included
in the defining algebra. Apply Lemma~\ref{l:fieldgeneric}
and \eqref{eq:constant8}. For the lower bound, take nonzero
$B$ and divide by a largest entry. Now $\|B\|=1$, and the
coefficient-field lift $B_0$ of its reduction is a nonzero
invariant since the group acts by rational matrices. Write
$\rho=\|B-B_0\|<1$. Then
\[
            \|B^{\bp n}-B_0^{\bp n}\|\le\rho
                  \qquad(n\ge1)
\]
by telescoping each product of integral entries and using the
ultrametric inequality. The difference is invariant under $G^n$.
The already proved upper bound on the powered tuple gives
\[
             c_W^n=Q(B_0^{\bp n})
                   \le Q(B)^n+\rho c_W^n .
\]
Taking roots of the resulting lower bound with the fixed
positive factor $1-\rho$ proves equality. Undo the scalar
normalization. This argument does not require a discrete norm.
\end{proof}

\subsection{An equivalence with the ordinary residue problem}
The preceding estimate applies independently to each irreducible
projection of a power, even if most projections vanish. The number
of projections is polynomial in the exponent for a fixed array
format. This is where simultaneous permutation symmetry is useful.

\begin{thm}[Reduction of uniqueness to the residue field]\label{t:residue8}
Under \eqref{eq:constant8} the following are equivalent.
\begin{enumerate}
\item The given valued extension $L/K$ has a unique integral
character extending $f$ with the specified scalar norm.
\item The residue extension $\kappa/K$ has a unique ordinary
character extending $f$.
\end{enumerate}
More precisely an extension $Q$ is greatest if and only if its
continuous extension restricts to the greatest ordinary character
over one coefficient field. In that case the same is true for
every coefficient field. For the greatest extension and every
nonzero array $A$ the formula is
\[
              Q(A)=\lim_{n\to\infty}
       \left(\max_{B\in\mathcal B_n(A)} c_{W(B)}\|B\|\right)^{1/n},
\]
with the rational projections of Proposition~\ref{p:fieldabsolute}.
\end{thm}
\begin{proof}
Pass to $\widehat L$, which gives an order isomorphism on the
spaces of extensions by \eqref{eq:motlip} and
Theorem~\ref{t:motextension}. Restriction to any chosen coefficient
field is surjective by that same theorem, since the norm there
is trivial and reduction identifies it with $\kappa$. Thus the
greatest extension, which exists by Corollary~\ref{c:generalmax7},
restricts to the greatest one on each such field.

Conversely let $Q$ have greatest restriction on one of them.
For an array of format $(d_i)$, the simultaneous
$\mathfrak S_n$-action fixes $A^{\bp n}$. All nonzero independent
irreducible projections on the legs therefore satisfy
Lemma~\ref{l:rescost8}. Indeed the rational modules are absolutely
irreducible by the Young symmetrizer argument in
Proposition~\ref{p:fieldabsolute}. The number of such projections
is at most $(n+1)^{\sum_i d_i^2}$, since the projections in each
leg are independent elements in the commutant, whose dimension
counts orbits of pairs of words, determined by their joint letter
counts. Projection and reinsertion are integral as all their
matrices are rational. Each projected block has cost at most
$Q(A)^n$ and the sum of all the block costs is at least $Q(A)^n$
by reinsertion and subadditivity. The lemma now gives the formula
after taking roots. This formula is the same for the greatest
extension and $Q$, proving equality. Surjectivity of restriction
gives (1) implies (2). Under (2) all extensions have the same
greatest restriction, hence are greatest, proving (1).
\end{proof}

In the following family only the unit radius can remain exceptional.

\begin{cor}[A family with uniqueness at every nonunit radius]\label{c:family8}
For each probability vector $(\theta_i)_{1\le i\le k}$ the
ordinary character obtained by successive interpolation of the
single-site ranks with these weights satisfies
\eqref{eq:constant8} with $c_W=\prod_i(\dim V_i)^{\theta_i}$.
For every character satisfying \eqref{eq:constant8} the
one-variable exception set $B_1(f)$ is contained in $\{0\}$.
More generally, for logarithmic radii $x\in\R^D$ let
$d=\rk\{u\in\Z^D:\langle u,x\rangle=0\}$. Uniqueness at these
radii is equivalent to uniqueness of the ordinary extension
from $K$ to a rational function field in $d$ variables. In
particular every $x$ with rationally independent coordinates gives
uniqueness.
\end{cor}
\begin{proof}
On any nonzero invariant with the indicated irreducible legs the
flattening rank at $i$ equals $\dim V_i$. Its image on that leg
is a nonzero stable subspace. The block interpolation formula in
Theorem~\ref{t:powerfield8} for the trivial norm therefore preserves
\eqref{eq:constant8}, changing the constants by geometric averaging.
Start with a positive-weight site. When adding a site of positive
weight $\theta$ to sites of total weight $a$, use the old character
with exponent $a/(a+\theta)$ and the new rank with exponent
$\theta/(a+\theta)$. Induction gives the displayed values,
including probability vectors with zero entries by skipping them.
This uses the interpolation method of Vrana and Zuiddam
\cite[Theorems~2.10 and 3.1]{VZ}.

To compute the residue field, choose a basis $u_1,\ldots,u_d$
of the lattice displayed in the statement. The residues of
$T^{u_i}$ are algebraically independent by the Gauss norm and
independence of the exponent vectors. Each rational function of
norm one is a quotient of polynomials of equal Gauss norm.
Divide both by a monomial of largest norm in the denominator.
Terms of strictly smaller norm disappear in the residue, and
all surviving exponents belong to the lattice. The denominator
has nonzero reduction. This gives the full rational residue field
on the $d$ generators. Apply Theorem~\ref{t:residue8}. For
$D=1$ and $x\ne0$ the lattice is zero, proving the exceptional
set assertion.
\end{proof}

Thus the condition on invariant spaces removes even the exceptional
nonunit radii for this family. The conclusion also applies to
characters obtained from the family by grouping sites, by the
two inverse maps in Proposition~\ref{p:cutgroup} whenever the
grouped sites have mutual wire distance zero. No assertion that
all characters satisfy \eqref{eq:constant8} is needed. At a
unit radius the residue field retains the variable, so this last
reduction supplies no proof of ordinary uniqueness there.

\subsection{Regular hypergraphs and the prices of partial diagonals}
The hypothesis on invariant spaces can itself be tested by finite
configurations. We give a necessary condition involving every
partial diagonal. It also relates the residue argument to the
spectral SPN problem of Zhou \cite[Problem~8.1]{ZhouCut}. In the
notation of that problem, $P=(\beta_{ij})$ is the matrix of
two-site prices with zero diagonal, $J$ is the all-ones matrix
and the SPN cone consists of sums of a positive semidefinite matrix
and an entrywise nonnegative symmetric matrix.

\begin{thm}[A necessary star law]\label{t:star8}
Let $k\ge2$. For every $f$ satisfying \eqref{eq:constant8} there
is a probability vector $\theta$ on $[k]$ such that
\[
        f(D_S(q))=q^{\sum_{i\in S}\theta_i}
        \qquad (S\subseteq[k],\ |S|\ge2,\ q\ge1).
\]
Here $D_S(q)$ has one common label of size $q$ on $S$ and the
unit on the other sites. In particular $J-2P$ is positive
semidefinite. This last conclusion also holds after pulling back
the character by grouping sites.
\end{thm}
\begin{proof}
Write $b_S(q)=f(D_S(q))$. These values multiply when the
sizes multiply, since a pair of labels is a label on the product
set. They are nondecreasing by projection, at least one by
projection onto a single label and at most $q$ by folding the
legs outside $S$ of the full diagonal of size $q$. For $q\ge2$,
compare $q^n$ with $2^a$ and $2^{a+1}$ for
$a=\lfloor n\log_2 q\rfloor$. Taking logarithms and dividing by
$n$ gives $b_S(q)=q^{\alpha_S}$ with
$\alpha_S=\log_2 b_S(2)\in[0,1]$ as in Lemma~\ref{l:hwire}.
The full set has exponent one. For $k=2$ any probability vector
works. Suppose $k\ge3$.

Take a finite multiset of edges $S_e$ of size at least two in
which each vertex has the same degree $d>0$. We claim that
\begin{equation}\label{eq:regular8}
                   \sum_e\alpha_{S_e}=d .
\end{equation}
Choose a prime $p$ larger than the number of edges, counting
repetitions. Use $X=\mathbb F_p^d$ only as a finite label space.
The tensors and matrices below have rational entries. Choose
distinct $t_e\in\mathbb F_p$ and put
$\ell_e(x)=\sum_{j=1}^d t_e^{j-1}x_j$.
At each vertex $i$, the map
$L_i(x)=(\ell_e(x))_{e:\ i\in S_e}$ is a bijection onto the
space of local labels by the Vandermonde determinant. Denote the
basis with these local labels by $v^{(i)}_a$. Consider the tensors
\[
         B=\mathop{\boxtimes}_e D_{S_e}(p),
         \qquad
         C=\sum_{x\in X}\bigotimes_i v^{(i)}_{L_i(x)} .
\]
The first sums over all independent edge labels. The second is a
full diagonal of size $p^d$ in permuted bases.

To apply \eqref{eq:constant8}, take the subgroup of the product
of the signed permutation groups on the legs generated by the
following transformations.
\begin{enumerate}
\item For every $y\in X$, simultaneously translate each local
label at $i$ by $L_i(y)$.
\item For every edge $e$, every two distinct vertices of $S_e$
and every function $\epsilon:\mathbb F_p\to\{1,-1\}$, multiply
basis vectors on those two legs by $\epsilon(a_e)$ using their
respective coordinate on edge $e$. Act trivially elsewhere.
\end{enumerate}
This group is finite. Translations permute the summands of both
tensors and the paired signs cancel on each summand. On a fixed
leg the available signs separate the basis lines. Indeed for any
coordinate $e$ and any value $b$ one can choose a sign equal to
$-1$ exactly at $b$, using a second vertex of that edge.
Subtract the resulting local operator from the identity and divide
by two to project onto $a_e=b$. Products of these projections
give every individual coordinate line. Thus over any extension of
$\Q$ a nonzero stable subspace contains a basis line. Transitivity
of the translations puts every line in it. This verifies absolute
irreducibility on each leg. Applying \eqref{eq:constant8} to
$B$ and $C$ gives $p^{\sum_e\alpha_{S_e}}=p^d$, proving
\eqref{eq:regular8}.

Let $M$ be the incidence matrix with one column $\mathbf1_S$
for each available set $S$. The vector $u$ with every entry
one represents a regular multiset by permutation symmetry. If
$z\in\ker M$ is integral, then $Nu+z$ and $Nu$ represent regular
multisets of the same positive degree for all large integers $N$.
Subtracting \eqref{eq:regular8} gives $\alpha\cdot z=0$.
Rational elimination and clearing denominators show that such
$z$ span the real kernel. Hence $\alpha=M^{\mathsf T}\theta$.
The full column gives $\sum_i\theta_i=1$, and the column omitting
$i$ gives $\theta_i=1-\alpha_{[k]\setminus\{i\}}\ge0$.

Finally let $s_i$ be the sign vector with entry $-1$ at $i$
and $1$ elsewhere. Comparing the diagonal entries and then the
entries at distinct $a,b$, where $\beta_{ab}=\theta_a+\theta_b$,
gives
\[
                   J-2P=\sum_i\theta_i s_i s_i^{\mathsf T}.
\]
After grouping, repeat the entry of each sign vector at every site
of the corresponding group. Indeed two sites of the same group have
price zero since their wire becomes a nonzero one-leg vector.
Between different groups the price is the price of the grouped
wire. The resulting sum of outer products proves the assertion.
\end{proof}

For instance a flattening with at least two sites on each side
cannot satisfy \eqref{eq:constant8} before grouping. Inside either
side every pair has price zero, which would force every weight to
vanish. The theorem identifies an obstruction to the hypothesis
on invariant spaces. It verifies the SPN inclusion in this class
and leaves Zhou's question for unrestricted characters open.

\begin{proof}[Proof of Theorem~\ref{AK}]
Apply Theorem~\ref{t:locus8} with the fixed ordinary character.
In the additional case \eqref{eq:constant8}, Theorem~\ref{t:residue8}
gives the equivalence over the residue field, and
Theorem~\ref{t:star8} gives the same weights for all diagonals.
\end{proof}

\section{Interpolation of integral characters with a rank}\label{s:powerfield8}
An ordinary character close to a cut forces all its valued lifts
to be close to a single function by Theorem~\ref{t:cutrigidity}.
It is natural to ask whether uniqueness in some neighborhood of
a cut might be easier than uniqueness in the full spectrum.
We prove a local-to-global result for this question. The first
ingredient is a version of the interpolation of Vrana and Zuiddam
\cite[Theorems~2.10 and 3.1]{VZ}. There is an additional issue
for integral restriction. A small nonzero scalar need not dominate
the unit even after taking arbitrarily many direct summands.
We give the argument without an Archimedean hypothesis on this
preorder.

Let $L$ be a nonarchimedean valued field containing a trivially
valued $\Q$, and $k\ge2$. Fix a site $i$ and denote ordinary
flattening rank over $L$ at that site by $R_i$. For each $0<s\le1$
write $\mathcal X_s(L)$ for the integral characters with scalar norm
$|\,\cdot\,|^s$. At $s=0$ use the trivial scalar norm and ordinary
characters. All spaces carry the pointwise topology.

\subsection{The cover inequality over a valuation ring}
Call a nonzero based array a block here if it is fixed by simultaneous
actions of a finite group given in rational matrices on every leg,
with absolutely irreducible action on leg $i$. The other legs need
not be concise. Its rank $R_i$ is the full dimension $d$ of leg $i$,
since the image of the contraction by all other dual legs is a
nonzero stable subspace. Products of blocks are blocks, using
the product group. Indeed the rational spans of the acting
matrices on the specified legs become full matrix algebras over
$\C$ by irreducibility, hence already over $\Q$ by matrix rank.
Their tensor product has the same property. The full diagonal of
size $m$ is a block, using simultaneous permutations and independent
signs in the $m$ coordinates on leg $i$ paired with identical signs
on one other leg. The diagonal sign group separates the coordinate
lines and permutations act transitively on them.

\begin{lem}[Integral cover by a character and an ordinary rank]\label{l:coverfield8}
For $Q\in\mathcal X_1(L)$, a block $B$ and an integral restriction
$B\ord U\oplus V$, one has
\[
              1\le \frac{Q(U)}{Q(B)}+\frac{R_i(V)}{R_i(B)} .
\]
Consequently, for $0<s<1$ put $w_s(T)=Q(T)^s R_i(T)^{1-s}$
on nonzero arrays and $w_s(0)=0$. If $B\ord\bigoplus_j T_j$, then
$w_s(B)\le\sum_j w_s(T_j)$.
\end{lem}
\begin{proof}
We adapt the projection argument of \cite[Lemmas~3.6--3.9]{VZ}.
Let $\pi$ be any integral matrix with $d$ columns and reduction
of rank $r>0$, and let $B_\pi$ be obtained by applying $\pi$ on
leg $i$. We first prove
\[
                       Q(B_\pi)\ge (r/d) Q(B).
\]
Write $\rho$ for the representation on this leg. Over the residue
field, the kernels of at most $(d/r)(1+\log d)$ matrices
$\bar\pi\rho(g)^{-1}$ can be chosen to have zero intersection.
To see this, all entries needed in the residue field generate a
finitely generated field over $\Q$, which embeds in $\C$.
The assertion is a finite rank calculation, so it suffices to
prove it after this embedding. Make the finite group unitary by
averaging. If $W$ is the kernel of the embedded matrix and $D$
is the current intersection, the average of the orthogonal
projections to $gW$ is $(1-r/d)I$ by irreducibility and trace.
The trace of the product of the projections onto $D$ and $gW$
is at least $\dim(D\cap gW)$ by taking an orthonormal basis of
$D$ starting with a basis of the intersection. Some translate
therefore reduces the dimension by a factor at most $1-r/d$.
For $r<d$, $\lfloor(d/r)\log d\rfloor+1$ steps bring it below
one by $1-r/d\le\exp(-r/d)$. When $r=d$ one step suffices.

The stacked matrix of the corresponding $\pi\rho(g)^{-1}$ has
a unit maximal minor, hence an integral left inverse. The array
obtained with each of its row blocks has the value of $B_\pi$,
because invariance moves the group action to the other legs and
the rational matrices are integrally invertible. Stack the outputs
on leg $i$ and add them on all other legs by integral restrictions
from the external sum. The left inverse recovers $B$. Consequently
$Q(B)\le(d/r)(1+\log d)Q(B_\pi)$. Apply this bound to the
$n$th powers with $\pi^{\otimes n}$ whose reduction has rank
$r^n$. Taking roots removes the logarithmic factor.

Now use the original restriction $B\ord U\oplus V$. On the
specified leg the contribution from $V$ has image in a subspace
$W'$ of dimension at most $R_i(V)$, by the rank of the input
flattening. If $R_i(V)\ge d$ the desired inequality holds.
Otherwise choose an integral quotient matrix $\pi$ killing $W'$
with reduction of rank $d-\dim W'$. Indeed take a matrix of a
basis of $W'$ as columns, pivot successively on a largest entry
in the remaining rectangle, and use integral invertible row and
column operations. The column space becomes a coordinate space
over $L$. Projection to the complementary coordinates after the
row operations gives $\pi$. Then $B_\pi\ord U$ and the preceding
bound proves the first assertion.

For the second assertion group the indices with
$Q(T_j)/Q(B)\le R_i(T_j)/R_i(B)$ into $U$ and the rest into $V$.
Both $Q$ and $R_i$ are additive on external sums. The sum of the
minima of these ratios is therefore at least one. Each minimum
is bounded above by the weighted geometric mean of the two ratios,
which proves the claim.
\end{proof}

\subsection{Changing the scalar normalization}
For a fixed tensor format with leg dimensions $d_j$, project the
powers $T^{\bp n}$ on separate irreducible rational summands of
the permutation representations at every site, as in
Proposition~\ref{p:fieldabsolute}. Use rational bases and keep
only nonzero projections. Denote the list by $\mathcal B_n(T)$.
Each member is a block by the simultaneous permutation symmetry.
The number is at most $P_n=(n+1)^{\sum_j d_j^2}$.
Indeed, the dimension of the commutant of the position permutations
on each leg power is the number of orbits of pairs of length-$n$
words. Their joint letter counts determine these orbits.
The projections of the summands are linearly independent in the
commutant. This gives the bound on multiplying the numbers of
choices. Every block is an integral restriction of the power,
and the power is an integral restriction of their external sum
by reinserting and folding.

\begin{thm}[Interpolation with prescribed scalar exponent]\label{t:powerfield8}
For $0<s\le1$ there is a continuous order embedding
$I_s:\mathcal X_1(L)\to\mathcal X_s(L)$ characterized by
\[
             (I_sQ)(B)=Q(B)^s R_i(B)^{1-s}
                         \quad\text{on every block}.
\]
At $s=0$ put $I_0Q=R_i$. Evaluation at every array is jointly
continuous in $s,Q$ up to both endpoints. The construction
commutes with restriction along isometric embeddings. With
the scalar norm at each successive step understood,
$I_t I_s=I_{ts}$ for $0<s,t\le1$.
\end{thm}
\begin{proof}
The endpoints are given by $Q$ and $R_i$ respectively. For
$0<s<1$ define
\[
 F(T)=\sup_{\substack{n\ge1,\ B\ {\rm block}\\ B\ord T^{\bp n}}}
                         w_s(B)^{1/n}
\]
with empty supremum zero. This is finite by monotonicity of
$Q,R_i$, and positive for $T\ne0$ by projection to a nonzero entry.
It is monotone by construction, agrees with $w_s$ on blocks and
is supermultiplicative. For the latter assertion take two
witnesses, pass to a common multiple of their exponents by tensor
powers and multiply the two blocks.

If $T^{\bp n}\ord\bigoplus_j U_j$, then
\[
                            F(T)^n\le\sum_j w_s(U_j).
\]
Indeed raise any witness $B\ord T^{\bp m}$ to the $n$th power,
use the $m$th power of the indicated restriction, distribute the
external sums and apply Lemma~\ref{l:coverfield8} to $B^{\bp n}$.
The sum of weights of the resulting terms is
$(\sum_j w_s(U_j))^m$. Taking $m$th roots and the supremum gives
the bound. In particular, writing $M_n(T)=\max_{B\in\mathcal B_n(T)}
w_s(B)$ for $T\ne0$, one obtains
\[
                M_n(T)\le F(T)^n\le P_n M_n(T).
\]
To bound $F(T\bp U)^n$ from above, use the products of the two
decompositions at exponent $n$. The result is at most
$P_n(T)P_n(U)F(T)^n F(U)^n$, where $P_n(T)$ indicates the format
used in the bound. Roots give multiplicativity.

For $F(T\oplus U)^n$ expand by the number $h$ of copies of $T$.
For each of the $\binom nh$ choices use the decompositions at
$h,n-h$ respectively, with the unit at exponent zero. The upper
bound becomes $P_n(T)P_n(U)(F(T)+F(U))^n$. For the opposite
inequality suppose both arrays are nonzero. Pick blocks $B,C$
witnessing lower bounds $a,b$ for $F(T),F(U)$ at a common
exponent $m$, so $w_s(B)=a^m$ and $w_s(C)=b^m$. Among the
summands of $(T\oplus U)^{\bp mn}$ take all words with $mh$
occurrences of $T$, ordering the factors within each word.
They give a restriction to the block
\[
          \left\langle\binom{mn}{mh}\right\rangle
                  \bp B^{\bp h}\bp C^{\bp(n-h)},
\]
with the angle brackets denoting the full diagonal. Its weight
is $\binom{mn}{mh} a^{mh}b^{m(n-h)}$. Taking $(mn)$th roots with
$h/n\to a/(a+b)$ yields $a+b$ by the binomial type estimate.
Let the two lower bounds approach their suprema. A zero summand
is removed by projection and insertion, proving additivity in
every case. The unit and scalars are blocks, so $F$ is an integral
character for the claimed norm.

For any character with the prescribed block values the two
restrictions of the power decomposition give the same bounds by
$M_n(T)$ and $P_nM_n(T)$, proving uniqueness by taking roots.
These bounds also hold at the endpoints and approximate $\log F(T)$
with error at most $(\log P_n)/n$ by continuous functions of
$s,Q$ for $T\ne0$. This proves joint continuity and, since the
projections use rational coefficients, compatibility with isometric
embeddings. Block values give the composition law. If $s>0$,
an inequality between images gives the same inequality on
the original block values and hence on all arrays by the power
decomposition. Preservation of inequalities follows from the
same estimates. Finally compactness and the Hausdorff property
give a topological embedding.
\end{proof}

\section{A local test on a single complete valued field}\label{s:hahnfield8}
We now work at one fixed scalar norm. First we show that a single
integral character can be specified as the greatest lift of a
restriction to a countable subfield. This statement does not by
itself give a countable field working for every character. We then
show that even local separability at one explicit point on one
Hahn field would suffice to give universal uniqueness.

\subsection{Countably many upper tests}
For a character and a fixed format, the absolute homogeneity and
subadditivity of evaluation let us select powers by a determinant
argument. This extends the countability conclusion of
Proposition~\ref{p:fieldcount} to nontrivial norms without using
closedness of sublevel sets in the Zariski topology.

\begin{prop}[Countable determination from above]\label{p:fieldcontrol8}
For each $Q\in\mathcal X_1(L)$ there is a countable family
$\mathcal T$ of arrays such that, for $P\in\mathcal X_1(L)$,
\[
         P\le Q\quad\Longleftrightarrow\quad
                    P(T)\le Q(T)\quad(T\in\mathcal T).
\]
If $L$ is algebraically closed and contains a trivially valued
$\overline\Q$, then every separable subset of $\mathcal X_1(L)$
has metrizable closure, and every point in the closure of any
subset is a limit of a sequence in that subset.
\end{prop}
\begin{proof}
Fix a format with $m$ entries and an exponent $n\ge1$. The linear
span $W$ of the vectors $A^{\bp n}$ of this format has dimension
$d\le(n+1)^m$ by the monomial count. Project to $d$ coordinate
positions so that the resulting map is injective on $W$, by taking
a nonzero maximal minor in a basis matrix. For nonzero $A_j$ let
$D(A_1,\ldots,A_d)$ be the determinant of the resulting columns.
The supremum over all such tuples of
\[
           \frac{|D(A_1,\ldots,A_d)|}{\prod_j Q(A_j)^n}
\]
is positive by spanning and at most one since every entry of
$A_j$ has norm at most $Q(A_j)$. Select a tuple attaining more
than half this supremum. Express any $A^{\bp n}$ with $A\ne0$ in
the basis of the selected powers with coefficients $c_j$.
Cramer's rule and replacement of the $j$th column give
$|c_j|Q(A_j)^n\le2 Q(A)^n$. In particular the comparison of $P$
with $Q$ on this tuple implies
\[
 P(A)^n\le\sum_j |c_j|P(A_j)^n\le 2d Q(A)^n.
\]
Use all positive exponents and all formats for $\mathcal T$.
Taking roots proves the forward test for domination, and the
converse is immediate.

When $L$ is algebraically closed, take any countable algebraically
closed subfield $D$ containing the entries selected for $Q$ and
$\overline\Q$. By Corollary~\ref{c:generalmax7} the greatest
extension $S_{L/D}(Q|_D)$ exists. It is at most $Q$ by the test,
hence equal to $Q$. This works for every enlargement of $D$
inside $L$ that is algebraically closed. Countably many characters
can use one such countable $D$ by adjoining their selected entries
and taking the relative algebraic closure. The image of the
continuous section $S_{L/D}$ is compact metrizable, since its
inverse is restriction to the countable list of arrays over $D$.
A countable dense subset and therefore its closure lie in that
image.

For the last assertion take $Q\in\overline U$. Start with $D_1$
chosen for $Q$. At step $n$, enumerate the arrays over $D_n$ and
choose $Q_n\in U$ within $1/n$ of $Q$ on the first $n$ arrays of
each of the first $n$ enumerations. Include the entries of the
countable test family for $Q_n$ in the next countable algebraically
closed field $D_{n+1}\supseteq D_n$. The union $D_\infty$ is
algebraically closed, and every array over it belongs to an
enumeration used from some stage on. The restrictions converge
on $D_\infty$. Continuity of the common section $S_{L/D_\infty}$
gives convergence on $L$.
\end{proof}

\subsection{A prescribed point and a prescribed automorphism}
We place the coefficient fields in a common valued field. This will let us compare the effects of the same automorphism on different lifts.

Fix the Hahn field
\[
       H=\C((u^\R)),\qquad
       \left|\sum_a c_a u^a\right|=\exp(-\min\{a:c_a\ne0\})
\]
for nonzero series, using well-ordered supports and the trivial
norm on $\C$. We use the maximal completeness and embedding
theorems of Kaplansky, in the formulation of Poonen
\cite[Theorem~2 and Corollary~5]{PoonenHahn8}. In particular every
countable valued extension of $\overline\Q$ with trivial norm
there embeds isometrically into $D((u^\R))$ for any algebraically
closed $D\subset\C$ of countably infinite transcendence degree
over $\Q$. The residue field is countable of characteristic zero
and hence embeds in $D$. The additive value group for $-\log|\cdot|$
is already contained in $\R$. We can take the embedding over
$\overline\Q$ by extending the given map on this subfield.

Choose a transcendence basis for $\C$ over $\overline\Q$ and single
out one element $z_0$. Fix an extension to $\C$ of the automorphism
of the rational field sending $z_0$ to $2z_0$ and fixing
$\overline\Q$ and every other basis element. We choose the extension
to fix the entire relative algebraic closure of the field on the
other basis elements. This is possible by first adjoining that
closure and then extending $z_0\mapsto 2z_0$ to an algebraic
closure. Write $\sigma$ for the resulting coefficientwise isometry
on $H$. Let $C_i$ denote the integral rank character on $H$ at
the singleton cut $i$, the sum of the absolute elementary
divisors of its flattening as in Theorem~\ref{t:cutrigidity}.

\begin{thm}[Local uniqueness and a fixed coefficient symmetry]\label{t:hahnfield8}
Fix $k\ge2$ and put $X=\mathcal X_1(H)$. The following are equivalent.
\begin{enumerate}
\item For every algebraically closed trivially valued $K$ of
characteristic zero, every ordinary character $f$ over $K$ and
every valued extension $E/K$, there is exactly one lift of $f$.
\item The restriction $X\to\cD_k(\overline\Q)$ is injective.
\item This restriction is injective on some neighborhood of $C_i$.
\item Every character in some neighborhood of $C_i$ is fixed by
pullback along $\sigma$.
\item Some open neighborhood of $C_i$ satisfies the countable
chain condition.
\item $X$ is metrizable.
\end{enumerate}
If uniqueness fails, every neighborhood of $C_i$ contains a
family of $|\C|$ pairwise disjoint nonempty open subsets of $X$
meeting a single common fiber over $\overline\Q$. The fiber
may depend on the neighborhood.
\end{thm}
\begin{proof}
We first establish the reduction to a single automorphism.
By Corollary~\ref{c:count7}, failure of the first assertion gives
a countable algebraically closed valued field $F$ containing
the trivial constants $\overline\Q$, a unit Gauss variable $z$,
a character $Q$ over $F(z)$ and an array on which pullback by
$z\mapsto2z$ changes the value. Clearing denominators preserves
the strict difference since their absolute values are unchanged.
Embed $F$ into $D((u^\R))$ as above with $D$ algebraic over the
field generated by countably many of the other basis elements.
Then $z\mapsto z_0$ gives an isometry into $H$ over the chosen
embedding. Indeed the terms of any polynomial in $z_0$ of
largest norm give a nonzero polynomial in $z_0$ at the least
exponent of $u$, since $z_0$ is transcendental over $D$.
By Theorem~\ref{t:motextension}, $Q$ extends to a point of $X$,
moved by $\sigma$ because the polynomial witness lies in this
subfield. In particular the second condition fails.

We next localize this argument. For $0<s\le1$ let $\alpha_s$
act on $H$ by $u^a\mapsto u^{a/s}$ on every term. The exponent
map preserves the order and addition and is bijective, so this is
a field automorphism with $|\alpha_s(h)|^s=|h|$. Therefore
\[
             J_s(Q)(A)=(I_s Q)(\alpha_s A)
\]
defines a continuous embedding of $X$ into $X$ for each fixed
$s>0$. Injectivity follows by Theorem~\ref{t:powerfield8} and
surjectivity of $\alpha_s$ on arrays. It commutes with all
coefficient automorphisms of $\C$ over $\overline\Q$ by the
rational projection formula. On trivial constants it restricts
to interpolation with $R_i$. The images $J_s(X)$ are eventually
contained in any given neighborhood of $C_i$ as $s\downarrow0$.
Indeed on $\overline\Q$ the interpolations converge uniformly
on each fixed array to $R_i$ by joint continuity and compactness.
Any cluster point in $X$ as $s$ tends to zero thus extends this
cut rank. Theorem~\ref{t:cutrigidity} makes it $C_i$. If the
images did not eventually lie in the neighborhood, points in
its closed complement would have a cluster point there by
compactness, a contradiction. This argument makes no assumption
of continuity in $s$ of the changes of exponents.
Thus a point moved by $\sigma$ gives such points in every
neighborhood. Both a moved point and its pullback can be placed
in that neighborhood, and their restrictions to $\overline\Q$
are equal. This disproves the third and fourth assertions under
failure of the first.

For the disjoint open sets, fix a basic open neighborhood $N$ of
$C_i$ inside the proposed neighborhood. Choose $s$ so small that
$J_s(X)\subseteq N$. We can repeat the embedding argument with
a fresh family $(z_j)_{j\in I}$ of $|\C|$ basis elements unused
in the coefficients specifying $N$ or $D$. Indeed each well-ordered
subset of $\R$ is countable, since, except at its possible last
element, one can choose a different rational number between
each element and its successor. Every complex coefficient is
algebraic over a field generated by finitely many basis elements
over $\overline\Q$. Thus we need to fix only the relative algebraic
closure of the field on a countable subset of the basis.
Permutations of the fresh family extend to coefficient automorphisms
fixing this subfield and preserving $N$.

For one such $z_j$, the embedded witness and its transform
by $z_j\mapsto 2z_j$ differ on a polynomial array with coefficients
over $D((u^\R))$. They consequently differ on some nonzero
projected block of a power of that array, since the power
decompositions recover every character from its block values.
Take that projection and apply $\alpha_s^{-1}$ to the coefficients.
This gives a polynomial array $B(Z)$ over $D((u^\R))$ for which
$J_s(Q')$ has distinct values at $B(z_j)$ and $B(2z_j)$, where $Q'$
is the extended character. This follows from the exact block
formula and equality of ranks. Interchanging the two arguments if
necessary, by replacing $B(Z)$ by $B(2Z)$ and using $c=1/2$ in
place of $c=2$, choose $0<l<h$ strictly between the smaller and
larger values in order. For each index $j$ form
\[
 U_j=\{P\in N:P(B(z_j))<l,\ P(B(cz_j))>h\}.
\]
All these sets are nonempty by permutation. Write $b$ for the
degree of $B$ and take $n$ with $(nb+1)l^n<h^n$. No $P$ can
lie in $nb+1$ distinct indexed sets. Otherwise interpolate
$B(Z)^{\bp n}$ at the corresponding $z_j$. All Vandermonde
differences are units and all evaluation points $cz_j$ have
norm one. For any one of these indices, Lagrange interpolation
and subadditivity would give $h^n<P(B(cz_j))^n\le(nb+1)l^n$.

Take the largest number $p$ of distinct indexed sets with nonempty
intersection and choose a point there. Every $p$-fold intersection
meets the fiber of the restriction of this point to $\overline\Q$,
by coefficient permutations. Partition $I$ into disjoint sets of
$p$ elements. The corresponding intersections are open and disjoint
by maximality of $p$. This gives the cardinality claimed, as in
the ordinary countability argument of Theorem~\ref{t:fieldccc}.

Finally the first condition implies the second. The second gives
the third and fourth immediately and makes $X$ metrizable by
compactness and countability of the array coordinates over
$\overline\Q$. A compact metric space has a countable base and
therefore satisfies the countable chain condition. The failures
proved above complete all implications.
\end{proof}

Thus even the separability of one open neighborhood of $C_i$
would suffice. The countable determination from above in
Proposition~\ref{p:fieldcontrol8} concerns each point separately
and does not imply such separability. In the nonunique alternative,
the disjoint open sets can occur arbitrarily close to a point whose
own restriction fiber is a singleton.

\section{Finite certificates for strict uniform dilation bounds}\label{s:decfield8}
The preceding criterion uses a large field. There is also a test
that can be run without representing that field. We describe the
least uniform error at fixed format and polynomial degree by a
decreasing sequence of computable algebraic numbers. The coefficient
field, the character on it and all scalar valuations are allowed to
vary. Consequently the finite approximants have to control many
more possibilities than a calculation with fixed local data in
Section~\mbox{12~\cite{companion3}}.

\subsection{The polynomial test ring}
Fix a format with $m$ entries and a degree bound $b$. Take
independent symbols $X_{\alpha j}$ for all entry positions
$\alpha$ and $0\le j\le b$ and a symbol $Z$. Put
\[
 D=\Q[X_{\alpha j}],\qquad B=D[Z],\qquad
              A(Z)_\alpha=\sum_{j=0}^b X_{\alpha j}Z^j .
\]
We will use two classes of tests. In the first put $r=1$ and
allow arbitrary integral values of the $X_{\alpha j}$ in any
nonarchimedean field $F$ with trivial norm on $\Q$.
In the second allow $0<r\le1$ and take $F$ trivially valued.
In both cases let $Z$ be a Gauss variable of radius $r$ over $F$.
For either class let $\delta$ denote the supremum of
\[
                      |Q(A(2Z))-Q(A(Z))|
\]
over these data and all integral characters $Q$ on $F(Z)$ with
the specified norm. In the second class write $\delta_{\rm c}$
when a distinction is needed. The symbol $A$ in the supremum
denotes the specialized polynomial array. The normalization on
coefficients bounds the supremum by $m$.

Give each polynomial $a$ of $B$ a real variable $\nu(a)\in[0,1]$.
Require a multiplicative nonarchimedean seminorm, trivial on
$\Q^\times$ with $\nu(0)=0$, and the equations
\[
          \nu\left(\sum_j a_j Z^j\right)=\max_j \nu(a_j)r^j
                                      \qquad (a_j\in D).
\]
In the second class include $r=0$ for compactness, with $r^0=1$,
and impose $\nu(a)(1-\nu(a))=0$ on $D$. In both classes assign a
variable $q(T)$ in $[0,m_T]$ to every based polynomial array
$T$ with $m_T$ entries, of any format in arity $k$. Require the
value $\nu$ on scalar arrays, zero on zero arrays, addition on
external sums, multiplication on grouped products, and
\begin{align*}
 |q(T)-q(U)| &\le \sum_\alpha \nu(T_\alpha-U_\alpha),\\
 q\big((\otimes_i M_i)T\big)&\le
             q(T)\prod_i\max_{\alpha,\beta}\nu((M_i)_{\alpha\beta})
\end{align*}
for all same-format pairs in the first line and all compatible
polynomial matrices in the second. We can use positive dimensions
throughout since empty arrays have value zero.

\begin{lem}[Passing from polynomial tests to a field]\label{l:testfield8}
The two systems above describe precisely the evaluation data of
the respective classes, except that the added boundary $r=0$
represents evaluation at $Z=0$ with zero defect. A positive
defect in either system is realized over a coefficient field of
transcendence degree at most $m(b+1)$ over $\Q$, which can be
taken algebraically closed.
\end{lem}
\begin{proof}
A specialization with a character gives these inequalities by
\eqref{eq:motlip} and by dividing each nonzero local matrix by
an entry of largest norm before applying monotonicity.
Conversely the kernel of $\nu$ is prime, by the triangle inequality
and multiplicativity. The first array inequality makes $q$
well defined modulo this kernel. Write $B'$ for the quotient.
Scalar multiplication by $a\in B'$ acts by $\nu(a)$ by multiplying
with a scalar array. Thus on the fraction field one must set
\[
                         Q(T/a)=q(T)/\nu(a),\qquad a\ne0 .
\]
Clearing denominators gives independence of the expression since
$a'T=aT'$ implies $\nu(a')q(T)=\nu(a)q(T')$. It also gives
the two semiring identities. For an integral local operation
write each matrix as $M_i/a_i$ over $B'$. Each numerator entry
has norm at most $\nu(a_i)$, so division in the second array
inequality proves the required monotonicity. We have obtained an
integral character for the induced field norm.

Let $F$ be the fraction field of the image of $D$. If $r>0$,
the Gauss equations make the image of $Z$ transcendental over $F$
with the required norm, by clearing any denominator from $D$.
Thus $\operatorname{Frac}(B')=F(Z)$. The field $F$ is generated
by at most $m(b+1)$ elements, and in the second class it has the
trivial norm. Passing to an algebraic closure of $F$ carrying
an extension of the absolute value, give the rational field in
$Z$ over it the same Gauss radius. This is an isometric extension
of $F(Z)$, so Theorem~\ref{t:motextension} extends the character.
The field on the coefficients now contains trivially valued
$\overline\Q$ and is still countable. When $r=0$, $Z$ has zero
image and the two arguments of $q$ coincide in the quotient.
\end{proof}

\subsection{An exact upper approximation scheme}
The infinite system is an intersection of closed conditions over
bounded coordinates. The bounds on the polynomial coordinates
are essential. Using unrestricted values of rational functions
as variables would remove this compactness.

\begin{thm}[Uniform upper certificates]\label{t:decfield8}
In each test class the supremum is attained and is the limit of a
nonincreasing computable sequence of nonnegative real algebraic
numbers. For any given real algebraic $\epsilon>0$, a strict
uniform bound $\delta<\epsilon$ is equivalent to success of a
finite test in the sequence. The first condition of
Theorem~\ref{t:hahnfield8} is equivalent to success for each format,
each $b$ and every $\epsilon=1/n$, $n\ge1$, in the first class.
The corresponding family of tests in the second class is equivalent
to uniqueness over every Gauss curve with trivially valued
algebraically closed constants of characteristic zero and every
ordinary character on the constants.
\end{thm}
\begin{proof}
Enumerate all polynomial arrays, matrices and instances of the
indicated axioms over the countable polynomial ring. Rational
polynomial identity is decidable by coefficient comparison.
At stage $j$ impose the first $j$ conditions in their compact
coordinate intervals and maximize
$|q(A(2Z))-q(A(Z))|$, including the two objective coordinates
from the beginning. Each finite system is nonempty, for example
by taking zero coefficients, a unit Gauss variable and a cut
character. Absolute values of real differences and finite maxima
are continuous semialgebraic operations. Thus each maximum exists
and is computable as a real algebraic number by quantifier
elimination over real closed fields \cite{TarskiWSeven}. Explicitly
one may eliminate the coordinates from the objective equation and
the finite conditions, then isolate the largest point of the
resulting bounded closed subset of the real line. The maxima
decrease weakly. If their limit is $d$, impose also the closed
condition that the objective be at least $d$ on the product of
all the intervals. Each finite list of conditions has a solution
by a sufficiently late stage. Compactness gives a simultaneous
solution. Its objective is exactly $d$, so Lemma~\ref{l:testfield8}
identifies $d$ with the required supremum. The boundary $r=0$
cannot increase it, and a zero supremum is attained also at a
positive radius by the example above. Comparison of a finite
maximum with $\epsilon$ proves the strict test in both directions.

A positive value in the first class, after the algebraic extension
of Lemma~\ref{l:testfield8}, gives a character and its pullback
by $Z\mapsto 2Z$ that agree over $\overline\Q$ and differ on the
displayed array. Conversely any failure of universal uniqueness
gives a counterexample to the dilation condition of
Theorem~\ref{t:unit7}. Clear a common denominator and divide the
polynomial array by a nonzero coefficient of largest norm.
The denominator has unchanged norm under doubling. The normalized
array still separates the two characters, so a first-class
supremum is positive.

For the second class a positive value gives distinct extensions
of the same ordinary character over the algebraically closed
coefficient field. If a Gauss curve admits more than one lift,
some lift is moved by doubling, by the interpolation in the proof
of Theorem~\ref{t:slopes7}. For radius bigger than one first
invert the variable. The new radius is at most one and doubling
is changed to its inverse, which has exactly the same fixed
characters. Clearing denominators again gives a polynomial witness.
All its coefficients have norm at most one. This proves the
equivalences.
\end{proof}

A vanishing assertion requires successful tests at every accuracy.
There is no bound here on the stage needed for success or a
general method for recognizing a strictly positive limiting
defect from finitely many stages. In particular a positive finite
maximum by itself gives no pair of distinct characters.

\section{Generic uniqueness at prescribed nonunit radii}\label{s:pathfield8}
Theorem~\ref{t:locus8} fixes a character and varies the radii.
We can now reverse these roles for any logarithmic radius vector
with linearly independent coordinates over $\Q$. In particular
one may prescribe an arbitrary single radius different from one.
The character is allowed to vary along a specific path towards
the rank of a single flattening.

\begin{thm}[Exceptional parameters on each interpolation path]\label{t:pathfield8}
Let $K$ be algebraically closed of characteristic zero with trivial
absolute value, let $f\in\cD_k(K)$ and choose any site $i$.
Fix a countable collection of pairs $(D,x)$ with $D\ge1$ and
$x\in\R^D$ having linearly independent coordinates over $\Q$.
For all but countably many $s\in(0,1]$, the ordinary character
$I_s f$ of Theorem~\ref{t:powerfield8} has exactly one integral
extension to each specified Gauss field
$K(T_1,\ldots,T_D)$ with $|T_j|=e^{x_j}$.
The characters with this simultaneous uniqueness property are
therefore dense in $\cD_k(K)$. For countable $K$ they form a
dense $G_\delta$.
\end{thm}
\begin{proof}
First consider any nonzero polynomial array $B(T)$ in $d$
variables which is a block over the rational function field
in the sense of Section~\ref{s:powerfield8}. Put $a=R_i(B)$,
the dimension of the specified leg. For any ordinary character
$g$ write $\Phi_{B,g}$ for the log of the greatest Gauss
extension on $B$, as a function of the log radii.
We claim
\[
       \Phi_{B,I_s f}(y)=s\Phi_{B,f}(y/s)+(1-s)\log a
                  \qquad(0<s\le1).
\]
Indeed, every nonzero coefficient array in the $n$th power of
$B(T)$ is fixed by the product group of $n$ copies of the group
fixing $B$. This follows by comparing coefficients, since its
matrices are rational and constant in $T$. The action on the
specified leg is absolutely irreducible, giving rank $a^n$.
Thus the $I_s f$ value of each such coefficient is its $f$ value
to the power $s$ times $a^{n(1-s)}$. Multiplication by the
weight $\exp(\langle y,J\rangle)$ of a monomial of exponent $J$
puts the weight $\exp(\langle y/s,J\rangle)$ inside the $s$th
power. Maximizing over the coefficients, taking roots and using
\eqref{eq:gausserror} gives the claim. Consequently
\[
               \partial\Phi_{B,I_s f}(y)=\partial\Phi_{B,f}(y/s)
\]
by direct substitution in the subgradient inequalities.

Suppose uniqueness fails for $I_s f$ at a specified $x$. As in
Theorem~\ref{t:locus8}, restrict a witnessing character to a
monomial field of least rank $d$ on which it is not greatest.
There it gives a primitive exception at $y=Mx$ for an integral
matrix $M$ of rank $d>0$. In particular $y\ne0$ by the hypothesis
on $x$. In the new variables choose a polynomial array on which
the restriction differs from the greatest extension. Some
nonzero rational projection of a power in the decomposition of
Section~\ref{s:powerfield8} also distinguishes the two characters.
Otherwise their values on the array would coincide by the
polynomial bounds of that section at $s=1$ applied separately to
the two characters. This projection is a polynomial block $B$.
The character is still greatest on every smaller monomial field,
so Proposition~\ref{p:finitewidth8} applied to this block gives
nonempty interior of $\partial\Phi_{B,I_s f}(y)$, hence also of
$\partial\Phi_{B,f}(y/s)$.

Choose a countable algebraically closed field of definition for
$f$ as in Proposition~\ref{p:fieldcount}. As in the proof of
Corollary~\ref{c:curve8}, there are only countably many orbits
of finite coefficient tuples under the automorphisms fixing that
field. They preserve $f$ and the block condition, so only
countably many functions $\Phi_{B,f}$ occur in all formats and
degrees. For each function the subdifferentials with nonempty
interior occur at only countably many points. Indeed their
interiors are disjoint by the subgradient inequalities, and each
contains a rational vector. For fixed $y\ne0$ each possible point
$y/s$ determines $s$ uniquely. Taking the countable union over
the matrices and the prescribed pairs proves the first assertion.

We may choose good $s$ tending to one, and $I_s f\to f$ by
Theorem~\ref{t:powerfield8}. This proves density. If $K$ is
countable, for any one of the specified fields, any array there
and any positive integer $n$, the set of ordinary characters
with two lifts differing on that array by at least $1/n$ is
closed. It is the image of a closed subset of the compact product
of two copies of the integral character space at the given norm,
imposing also equal restriction. There are countably many
arrays and tests. Removing those closed sets leaves exactly the
asserted $G_\delta$, since lifts always exist.
\end{proof}

There is also a version over a nontrivially valued field $C$ with
trivial norm on $\Q$ and a countable dense subset. Fix an integral
character $P$ over $C$. For all but countably many $s$ the lift
of $I_s P$ to each of the same prescribed Gauss fields over $C$
is unique, where the norm on $C$ is now $|\cdot|^s$ and the norms
of the variables are held fixed. Indeed the argument with blocks
still gives
\[
   \Phi_{B,I_s P}(y)=s\Phi_{B,P}(y/s)+(1-s)\log R_i(B).
\]
Choose a countable dense subfield by adjoining the dense subset
to $\Q$. The topology on $C$ is unchanged by the positive power.
At a primitive exception approximate the coefficients of a
separating array in this subfield before taking projected powers,
as after Corollary~\ref{c:curve8}. A strict gap persists, and the
projections are rational, so now only countably many blocks need
be considered. The same disjoint-interior argument applies.
Since the scalar norm changes along this path, this assertion by
itself gives no density conclusion inside a fixed space of
integral characters over $C$.

The nonzero condition on $Mx$ in this proof has mathematical
content. If a monomial has radius one, a primitive exception
can be located at the origin in its logarithmic coordinate.
The point $0/s$ then stays fixed throughout interpolation.
In particular the density statement does not resolve the unit
dilation question of Theorem~\ref{t:unit7}.

\begin{proof}[Proof of Theorem~\ref{AL}]
Assertions (1), (5) and (6) of Theorem~\ref{t:hahnfield8}
give the local and topological equivalences. For density,
Theorem~\ref{t:pathfield8} provides a sequence of good interpolation
parameters tending to one on the path of every character.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Fibers, flags and uniqueness}}
{\centering\small\scshape Fibers, flags and uniqueness\par}\nopagebreak
\section{Modular characters from pairs and linear inequalities}\label{s:poly8}
Two different kinds of classification are useful in positive
characteristic. One can ask for parameters that work even in wild
representation type. Alternatively one can ask for a closed formula
on every arrow of a specific group. We first give the former
description by compact convex sets, and then obtain the latter for
a noncyclic Sylow subgroup. The convex construction does not require
an envelope or a semisimplicity hypothesis.

\subsection{What any pair of sites must see}
Fix an essentially small additive rigid symmetric tensor category
$\cC$, with bilinear tensor product, and $k\ge2$. The main examples
are representations of affine group schemes over fields of positive
characteristic, including finite groups, and the relative quotients
in Proposition~\ref{p:radrelative7}. The categorical constructions
below only need the displayed hypotheses on $\cC$.
By a tropical evaluation we mean a normalized monotone character
with maximum as addition and ordinary product as multiplication,
allowing zero. A state at sites $i,j$ padded by the unit at all
other sites is denoted by $[A]_{ij}$, with $A$ the corresponding
two-site state. We fix an orientation for each unordered pair.

\begin{lem}[The two-site marginal]\label{l:marginal8}
For $F\in\Delta_k(\cC)$, put $v(A)=F([A]_{ij})$ and
$\beta=\log_2 v(1\oplus1)$. Then $0\le\beta\le1$. If $\beta>0$,
$v^{1/\beta}$ belongs to $\Delta_2(\cC)$. If $\beta=0$, $v$ is
a tropical evaluation.
\end{lem}
\begin{proof}
Padding preserves products and restrictions. Each summand of a
two-site sum can be selected by projection. Conversely a sum
on just two sites is obtained from the external sum by folding
the unit copies on the other sites. Thus
\[
 \max(v(A),v(B))\le v(A\oplus B)\le v(A)+v(B).
\]
In particular $1\le v(1^{\oplus n})\le n$ for $n\ge1$. These
numbers are nondecreasing and multiplicative in the positive
integer $n$. Comparing $n^m$ with the two adjacent powers of two
and taking $m$th roots gives $v(1^{\oplus n})=n^\beta$, as in
the scalar multiplicity step of Lemma~\ref{l:hwire}. Now the $m$th
power of $A\oplus B$ splits into $m+1$ groups whose values are
\[
 \binom mj^\beta v(A)^j v(B)^{m-j},\qquad 0\le j\le m ,
\]
with the usual empty powers. Their maximum and their sum sandwich
$v(A\oplus B)^m$. For $\beta>0$ take $1/\beta$ powers of the
individual terms and sum. The resulting binomial expansion is
between the maximum of these new terms and $m+1$ times that maximum.
Taking roots gives the claimed additivity. At $\beta=0$ the
maximum before taking roots is $\max(v(A),v(B))^m$, which proves
the remaining case.
\end{proof}

\subsection{A compatible family of bounded polytopes}
We now describe the compatibility conditions on such pair data.
They are linear after passing to additive coordinates on products of
states. The method uses the pure-state argument of Handelman and
Burgdorf, Scheiderer and Schweighofer \cite[Proposition~4.1]{PureRank},
as in Lemma~\ref{l:orbitext}. We include the construction because
the order bounds here come from wires, and positivity of a functional
on single restrictions alone would not justify localization.

Choose for each oriented pair a proposed function $v_{ij}$ of the
form in Lemma~\ref{l:marginal8}. Fix any further desired values of
individual states, for instance the proper orbit zeros of
Section~\ref{s:marks7}. Write $v_U$ for each prescribed value
including those on padded states. It suffices to prescribe one
oriented copy of a pair, since the opposite one is obtained by
swapping. Put $S=\Sp_k(\cC)$ and let $V$ be the real vector space
with symbols $[T]$ for $T\in S$, subject to $[0]=0$ and
$[T\oplus U]=[T]+[U]$. It is a commutative algebra by bilinear
extension of $[T][U]=[T\bp U]$, by distributivity.
An inconsistent prescription for the same state simply imposes
both equations.

Use the following conditions on a linear functional $h$ on $V$.
\begin{align}
 h(1)&=1,\qquad h([U][T])=v_U h([T])
     &&\text{for all prescribed $U$ and all $T$},\label{eq:values8}\\
 h\left(\prod_{j=1}^m([B_j]-[A_j])\right)&\ge0
     &&\text{for all finite lists $A_j\ord B_j$}.\label{eq:mix8}
\end{align}
Here $1$ denotes the unit of $V$. The product of differences is
expanded before applying $h$. In particular each of these tests is
linear in state values. Denote the set of solutions by $\mathcal P(v)$.

\begin{thm}[A linear description of every fiber]\label{t:linear8}
The set $\mathcal P(v)$ is compact and convex in the pointwise
topology. It is the inverse limit of the bounded polytopes of finite
tests described below, with real coefficients, rational when all
$v_U$ are rational. The specified data extend to a character if
and only if all finite tests are feasible. The characters with
these data are exactly the extreme points of $\mathcal P(v)$.
This identifies the fiber homeomorphically with the extreme
boundary in its subspace topology. Equivalently one can specify
a point of this boundary by requiring the absence of a nonzero
linear perturbation preserving the constraints in both directions.
When nonempty this compact convex set is a Bauer simplex. Every
point has a unique representing regular Borel probability measure
on the compact space of characters in the fiber.
For arbitrary $\cC$ as above the complete space is obtained by
allowing the pair data to vary and using the evaluations $h([T])$
as coordinates.
\end{thm}
\begin{proof}
For a state $T$ on $X_1,\ldots,X_k$ form the product $W_T$ of
the coevaluations $W_{i1}(X_i)$, $i=2,\ldots,k$, with the notation
of Section~\mbox{3~\cite{companion1}} for bending wires. Then $T\ord W_T$.
Indeed the first site applies the morphism
$\bigotimes_{i>1}X_i^\vee\to X_1$ obtained from $T$ by evaluation,
and the triangle identities recover $T$. Choose one such product
for each coordinate. Its prescribed multiplicative value $b_T$
is the product of the corresponding pair values. Equations
\eqref{eq:values8}--\eqref{eq:mix8} imply
$0\le h([T])\le h([W_T])=b_T$. This bound is valid also when
one wire has price zero.

Take the product of these intervals over the states. Impose the
relations of $V$, normalization, the linear equalities and all
expanded inequalities. This gives a closed convex subset of the
compact product. A finite test consists of finitely many constraints
and any finite set of coordinates containing those occurring in the
constraints, with their interval bounds. Projection is compatible
under enlargement, since the bounds were fixed once for all.
Compatible points specify exactly a global solution. Compactness
and the finite intersection property give nonemptiness when each
finite test is feasible. Coordinates can be indexed by actual
states with relations for isomorphisms and restrictions in place
of passing to classes, since mutual restrictions force equality.
In this implementation choose a wire bound separately on each
representative.

Suppose $h$ is an extreme point. Fix a state $T$ and write
$w=[W_T]$, $t=[T]$. Multiplication by $t$ and by $w-t$ each
takes a product in \eqref{eq:mix8} to another such product,
using $0\ord T$ and $T\ord W_T$. Thus the two functionals
$h(t\,\cdot)$ and $h((w-t)\,\cdot)$ satisfy the homogeneous
conditions, and sum to $b_T h$. A functional satisfying the
homogeneous conditions and vanishing at the unit is zero, by
the same wire bounds. If $b_T=0$ both functionals vanish.
Otherwise normalize each nonzero functional by its value at one.
The resulting convex decomposition of $h$ forces
$h(t\,\cdot)=h(t)h$, including the case $h(t)=0$.
This proves multiplicativity on all states. A nonempty compact
convex solution set has an extreme point by Krein--Milman
\cite{KMRk}.

Conversely a character satisfies all the conditions by
multiplicativity. To check extremality we first show
$h((t-c)^2)\ge0$ for every solution $h$ and real $c$.
Every factor $b_T-t$ can be replaced inside $h$ by $w-t$,
even in repeated products, by \eqref{eq:values8}. If $b_T=0$
the vanishing argument just given applies to $h(t\,\cdot)$.
Otherwise put $x=t/b_T$. Then
$\binom ni h(x^i(1-x)^{n-i})$, $0\le i\le n$, are nonnegative
and sum to one. The first and second moments of $i/n$ for
these weights are $h(x)$ and
$(1-1/n)h(x^2)+h(x)/n$, by binomial expansion. Nonnegative
variance and passage to the limit prove $h(t^2)\ge h(t)^2$,
giving the desired inequality. If a character is a convex
combination with both coefficients positive, take $c$ to be
its value on $t$. The square then evaluates to zero under the
combination. Each summand must have value $c$ on $t$ since
$h((t-c)^2)\ge(h(t)-c)^2$. This holds for every coordinate.
Thus the two summands agree. Finally a point fails to be extreme
exactly when it is the midpoint of a nontrivial segment in the
set, by shortening any witnessing segment about the point.
The coordinate descriptions give the assertions on topology.

To see the last assertion, call the set of characters in the
fiber $X$. It is closed in the compact solution space by the
multiplicative equalities. The evaluations $e_T:X\to\R$,
$e_T(F)=F(T)$, span a unital separating real algebra on $X$
because $e_T e_U=e_{T\bp U}$. By Krein--Milman each solution
$h$ lies in the closed convex hull of $X$. Thus the rule sending
$e_T$ to $h([T])$ respects every linear relation among the
evaluations. It takes each linear combination to a number
between its minimum and maximum on $X$. In particular the rule
extends by uniform density to a positive unital functional on
$C(X,\R)$, by Stone--Weierstrass. The Riesz representation
theorem gives the unique regular Borel probability measure, with
uniqueness on the original coordinates by the same density
\cite[Chapters~4 and 7]{FollandMod8}. Conversely integration of
the coordinates against any such measure gives a solution since
all constraints are linear. Hence this is a simplex with closed
extreme boundary, as claimed.
\end{proof}

For $k=2$ the preceding result can be applied without prescribing
the entire two-site function. In fact the proof uses only the
coevaluations in the bound. This gives a test for a prescribed
nonnegative species on the split Green ring to admit values on
\emph{all} arrows. The same argument applies to the normalizer
quotients of Theorem~\ref{t:radmarks7} before taking the finite
orbit space.

\begin{cor}[Strict tests and extremal values]\label{c:cert8}
In Theorem~\ref{t:linear8} one may prescribe only the prices of
all wires in one star and any further selection of states. One
may also impose just integer upper bounds on these wires by
adjoining $b_W-[W]$ to the factors allowed in
\eqref{eq:mix8}, with one fixed nonnegative integer $b_W$ per
wire. In any of these bounded sets, an upper bound $H<c$ on
all compatible characters, for $H$ any finite real linear
combination of state coordinates, holds exactly when it holds
on a finite test. This includes polynomial tests by replacing
monomials with product states. With no compatible character the
criterion means that some finite test is infeasible.
For a finite group over an effective finite field and effectively
listed rational data and constraints, with computable rational
bounds and rational $H,c$, the affirmative cases admit a search
by rational linear programming.
\end{cor}
\begin{proof}
In the upper-bound version $b_T-w$ is a sum of products of
allowed factors with nonnegative coefficients. Indeed telescope
the difference between the products of the integer bounds and
the individual wires, replacing one factor at a time. Thus
$b_T-t$ is also such a sum. Use $b_T-t$ in place of $w-t$
in both arguments. In the prescribed version one needs only
the equations for the wires used to build $W_T$. Every character
belongs to an integer-bounded family by taking ceilings, although
a single bound need not cover all characters.

The maximum of a linear functional on a nonempty compact convex
set is attained on its compact maximizing face, whose extreme
points are extreme in the full set. Consequently a strict bound
on all compatible characters is equivalent to infeasibility of
the constraints with $H\ge c$. The finite intersection argument
proves the assertion, also for the empty fiber. Over a finite
field one lists modules by matrices satisfying the group equations,
states by invariance, and restrictions by tuples of intertwining
matrices. Sums, products and finite products of differences can
be expanded by finite arithmetic. Rational feasibility of each
finite test can be checked, for instance, by eliminating one
variable at a time between all lower and upper bounds. A finite
witness will be encountered by exhaustive enumeration.
\end{proof}

The tests classify by compatible bounded linear data. They need
not give a finite list of parameters, a uniform bound on the
required test size, or a decision of equality at a sharp threshold.
In particular a geometric description of the extreme boundary in
wild representation type remains a separate task.

\section{All two-site values for a Klein four Sylow subgroup}\label{s:klein8}
For this calculation put $P=C_2\times C_2$ and first let $K$ be
algebraically closed of characteristic two. There are already
infinitely many indecomposables in the relative quotient. A
dimension on objects does not determine how to evaluate maps
between them. We shall exhibit an entire family with identical
values on objects and different values even on maps out of the
unit.

\subsection{The representation-theoretic input}
We fix the conventions because the indexing of the discrete
parameters depends on them. We use Conlon's calculations
\cite{ConlonMod8}, the species of Benson and Parker
\cite{BensonParkerRadVII}, and the account in
\cite[\S5.9]{BensonMod8}. For the monoidal quotients we use
Coulembier and Flake \cite[\S6]{CFMod8}. In particular the
functors used below, their target categories and their kernels
are due to them. Their classification concerns linear symmetric
monoidal functors to tensor categories. A monotone character of
the arrow semiring need not be given by such a functor followed
by ordinary rank. We prove the statements about characters
separately.

Use the stable category, the quotient by maps factoring through
projectives. Its nonzero indecomposables are
\[
 S^a=\Omega^{-a}K\quad(a\in\Z),\qquad
 A_n(\lambda)\quad(n\ge1,\ \lambda\in\mathbb P^1(K)).
\]
Here $\Omega$ is the syzygy functor. Before passing to the quotient
one adds the free rank-one module. In $A_n(\lambda)$ the two
generators act as the identity plus the lower left blocks $I_n$
and $J_n(\lambda)$ respectively in two-by-two block notation,
where $J_n(\lambda)$ is a single Jordan block. For infinity swap
the generators at zero. We call these the band modules.
Write $L=\mathbb P^1(\mathbb F_2)$. The stable products are
\[
 \begin{gathered}
 S^a S^b=S^{a+b},\qquad S^a A_n(\lambda)=A_n(\lambda),\\
 A_n(\lambda) A_m(\mu)=
 \begin{cases}
 0&\lambda\ne\mu,\\
 A_2(\lambda)&\lambda=\mu\notin L,\ n=m=1,\\
 A_{\min(m,n)}(\lambda)^{\oplus 2}&\text{otherwise}.
 \end{cases}
 \end{gathered}
\]
Here and below juxtaposition of objects means tensor product up
to isomorphism. These rules are \cite[Lemma~6.2.1]{CFMod8}.
The permutation modules for the three subgroups of order two
are $A_1(\lambda)$ for $\lambda\in L$, since one generator,
the other, or their product acts trivially on the respective
coset spaces.

Two-site states are arrows. We write $D(X)$ for the value of
$1_X$ and $F(f)$ for the value of an arrow.
We handle both ordinary and tropical addition, always retaining
monotonicity under pre- and postcomposition. Either kind of
character satisfies $F(f)\le\min(D(X),D(Y))$ for $f:X\to Y$,
by factoring through the two identities. A map through an object
of zero value therefore has value zero. If two parallel maps
differ by such a map, their values agree, by folding sums and
subtracting in both directions. Consequently a character
vanishing on the free module descends to the stable category.
The descended function is monotone since representatives of all
local maps lift and errors through projectives have value zero.
We analyze first the stratum in which the free module and the
three proper permutation modules vanish.

\subsection{A surviving band determines the entire character}
Let $c=2$ for ordinary addition and $c=1$ for tropical addition.
The product rules show that positive bands can occur at only
one $\lambda$. At a fixed parameter positivity propagates to
all higher indices by the minimum formula. If the smallest
positive index is $r$, either
\[
 \lambda\in L,\quad r\ge2,\qquad\text{or}\qquad
 \lambda\notin L,\quad r=1\ \text{or}\ r\ge3 .
\]
Indeed for $\lambda\notin L$, $A_1^2=A_2$ ties the first two
values together. Each surviving band has value $c$ except
$A_1$ in the exceptional pair, whose value is $\sqrt c$.
All $S^a$ have value one by multiplication with a surviving band.
This is the positive part of the object calculation. To recover
the values on arrows we need a finite tensor quotient.

\begin{lem}[The character on a band stratum]\label{l:band8}
For each $(\lambda,r)$ in the preceding list there is exactly
one ordinary character and one tropical character in that
stratum. In the ordinary case the formula is
\[
 F(f)=\operatorname{FPdim}\big(\operatorname{im}\Theta(f)\big),
 \qquad
 \Theta=
 \begin{cases}
 \Theta_1^\lambda:\mathsf{Rep}_K P\to\mathsf{Ver}_4
                       &r=1,\\
 \Theta_{r-1}^\lambda:\mathsf{Rep}_K P\to\mathsf{Rep}_K\alpha_2
                       &r\ge2 ,
 \end{cases}
\]
with functors as in \cite[Theorem~6.1.2]{CFMod8}. In the tropical
case the formula is the indicator of $\Theta(f)\ne0$.
\end{lem}
\begin{proof}
In a finite tensor category the tensor functors given by a
fixed object are exact. Images of tensor products of arrows
are tensor products of images by the epi-mono factorizations.
Frobenius--Perron dimension on objects is positive on nonzero
objects, additive on exact sequences and multiplicative
\cite[Chapters~3 and 6]{EGNORadVII}. In particular tensor
products of nonzero objects are nonzero. Pre- and postcomposition
give a subquotient of the original image. These facts show that
the displayed formulas are characters with the required
additions. The functors have precisely the stated surviving
bands by their defining properties and the product rules.

For uniqueness work in the stable category and write
$B=A_r(\lambda)$. For $r\ge2$ take the full additive monoidal
subcategory on $1,B$ and their finite sums. For $r=1$ use
$1,A_1(\lambda),A_2(\lambda)$ instead. Call it $\mathcal B$.
We use here two precise finite quotient results of Coulembier
and Flake. In the first case the full quotient of $\mathcal B$
by the ideal of \cite[Lemma~6.2.4]{CFMod8} is
$\mathsf{Rep}_K\alpha_2$. The exceptional $m=2$ case of their
lemma is excluded by the restriction on $r$. In the second case
the full quotient is $\mathsf{Ver}_4$, by
\cite[\S6.3.1, equation (6.6)]{CFMod8}. The generators
$A_1,A_2$ then map to the simple of Frobenius--Perron dimension
$\sqrt2$ and the projective cover of the unit, respectively.
In either case the quotient kills none of the displayed
indecomposable objects.

We justify why passing to this quotient preserves every character
under consideration. Let $M$ be the direct sum of the displayed
indecomposables, one of each type. In the finite-dimensional
algebra $\operatorname{End}(M)$ the ideal of maps killed by
the quotient lies in the Jacobson radical. Indeed the diagonal
endomorphism rings of the indecomposables are local, so a killed
diagonal entry cannot be a unit. Composites through different
indecomposables have nonunit diagonal entry as an invertible
composite would give a split summand. More explicitly, the
diagonal projections modulo the respective local radicals give
a surjection to the product of the residue division rings.
A matrix in the kernel has $1$ minus any left multiple invertible
by successive block elimination. The diagonal pivots are units
because each correction through a different indecomposable is
again a nonunit in a local ring. This proves the radical claim.
The radical is nilpotent, since its powers stabilize in a
finite-dimensional algebra and Nakayama's lemma then forces the
stable power to vanish. A product of that many killed maps between
arbitrary sums in $\mathcal B$ vanishes by expanding all matrix
entries, with each entry viewed in $\operatorname{End}(M)$.
A tensor power of a killed map is such a composite, with the
map applied on one factor at a time, because the kernel is a
tensor ideal. Multiplicativity therefore gives zero value on
each killed map. Folding and lifting prove descent to the full
quotient.

In either finite target every indecomposable has positive
identity value and these values have already been forced by
the product rules. They are the Frobenius--Perron dimensions
in the ordinary case, since those dimensions give a solution,
and all are one in the tropical case. Choose a nonzero projective
object $Q$ of the target. For any $Y$, $Q\otimes Y$ is projective
by the exact right adjoint $-\otimes Y^\vee$ and is also injective
by the Frobenius property of finite tensor categories
\cite[Proposition~6.1.3]{EGNORadVII}. Thus $Q\otimes f$ splits through its
image in both directions. It is mutually restrictable with the
identity of $Q\otimes\operatorname{im} f$. Cancelling $D(Q)>0$
proves uniqueness on the quotient and hence on $\mathcal B$.

Finally for any stable arrow $f$, tensor with $B$. By the
product table all summands of its new source and target belong
to $\mathcal B$ or have zero value. Projecting out the latter
does not change the result since all terms involving them factor
through objects of zero value. The remaining map is in the full
subcategory. Division by $D(B)>0$ recovers $F(f)$, proving
uniqueness globally.
\end{proof}

\subsection{The polynomial category after removing the bands}
Suppose now that all bands have zero value. Their additive span
in the stable category is closed under tensoring with any object
by the product table. We quotient by the maps factoring through
that span. All characters in question descend by the same
zero-value argument. What remains has a particularly explicit
description.

\begin{lem}[Homogeneous maps]\label{l:polyhom8}
After removing the bands the category consists of finite sums
of $S^a$ with
\[
 \ch(S^a,S^b)=K[x,y]_{b-a},
\]
the homogeneous component being zero for negative degree.
Matrix composition is polynomial matrix multiplication. The
tensor product adds the labels and multiplies polynomial entries,
with the usual permutations of bases.
\end{lem}
\begin{proof}
Since $S$ is invertible it suffices to compute maps out of the
unit. For $d<0$ every stable map $1\to S^d$ factors through
$A_{-d}(0)$, as in \cite[\S6.3.4]{CFMod8}. For $d\ge0$ the stable
space is the degree-$d$ group cohomology of $P$, including $K$
in degree zero. Indeed one computes positive Ext by repeatedly
taking cokernels of embeddings into injectives. These are also
projective for the group algebra, so that passage to stable
maps gives the stated description. In degree zero the identity
does not factor through a projective since the trivial module
is not projective.

For clarity the group algebra is $K[u,v]/(u^2,v^2)$ with
$u,v$ the two generators minus one. Tensor the two resolutions
over $K$ with terms $K[u]/u^2$ and $K[v]/v^2$ and differentials
multiplication by $u$ and $v$, respectively. Their total
complex resolves $K$ by exactness of tensor products over the
field, and all differentials become zero on applying
$\ch(-,K)$. The two degree-lowering shifts on that complex
drop the corresponding resolution index by one, with zero at
the boundary. They commute with the differential in
characteristic two. Composing $i$ shifts in the first direction
and $j$ in the second, then taking augmentation, gives precisely
the dual basis vector indexed by $(i,j)$ in degree $i+j$.
These chain lifts compute Yoneda products and prove that
cohomology is the polynomial algebra on two generators $x,y$.
The product agrees with tensoring stable maps out of the unit,
since tensoring the defining injective sequence of the unit
with any module realizes the suspension on the stable category.
Thus multiplying a map by a shifted identity realizes its shift,
and composition of shifted maps is the tensor product out of
the unit. One may fix coherent identifications by taking ordinary
tensor powers of $S$ and its inverse and cancelling adjacent
dual pairs. The triangle identities give compatible cancellations.
The swap of two identical invertible generators is scalar with
square one and hence is the identity in characteristic two.
Naturality with duality gives the same convention for inverse
powers.

No nonzero homogeneous polynomial becomes zero modulo the
band ideal. Indeed \cite[Theorem~6.1.2(4)]{CFMod8} gives for
each projective line in the two-dimensional space of degree-one
classes a monoidal functor to vector spaces killing all bands
and having that line as its degree-one kernel. The projectives
also vanish by their construction on the stable category.
A nonzero binary homogeneous polynomial factors into finitely
many linear factors over $K$. Choose a kernel avoiding those
lines, using that $K$ is infinite. The image of the polynomial
is then nonzero between one-dimensional spaces. Constants
survive as well. This proves the lemma.
\end{proof}

\subsection{Valuations of the pencil and the formula on every arrow}
In the category of Lemma~\ref{l:polyhom8} let $z=D(S)>0$.
For each linear form $\ell$ set
$\nu(\ell)=F(\ell:1\to S)$. The following are the exact parameter
conditions on the degree-one space $H=Kx+Ky$.
\begin{equation}\label{eq:pencil8}
 \begin{gathered}
 \nu(0)=0,\qquad \nu(c\ell)=\nu(\ell)\quad(c\in K^\times),\\
 \nu(\ell+\ell')\le\max(\nu(\ell),\nu(\ell')),\qquad
 0\le\nu(\ell)\le\min(1,z).
 \end{gathered}
\end{equation}
Indeed the scalar and size conditions follow by restriction.
In the ordinary case expand $(\ell+\ell')^n$ and fold the
$n+1$ terms. Each nonzero scalar coefficient can be removed,
and each term costs at most $\max(\nu(\ell),\nu(\ell'))^n$.
Taking roots gives the inequality. The tropical case follows
already by folding two terms. By factorization and
multiplicativity $\nu$ extends uniquely to homogeneous
polynomials, with value one on nonzero constants. A single
entry $p:S^a\to S^b$ has value $z^a\nu(p)$.

Here is the formula for a matrix $M=(p_{ij})$ with source labels
$a_j$ and target labels $b_i$. Put $m_0=1$ and let
\begin{equation}\label{eq:pivot8}
 m_h=\max_{|I|=|J|=h}
       z^{\sum_{j\in J}a_j}\nu(\det M_{I,J}) .
\end{equation}
Every nonzero determinant is homogeneous of degree
$\sum_{i\in I} b_i-\sum_{j\in J} a_j$ by expansion. Define
$s_h=m_h/m_{h-1}$ when the denominator is positive and zero
otherwise. Stop at the smaller of the two matrix dimensions.
Write $\Phi(M)=\sum_h s_h$ for ordinary addition, and take
$\Phi(M)=m_1$ for tropical addition, with value zero on empty
matrices.

\begin{lem}[Completeness of the minor formula]\label{l:pivot8}
Every choice in \eqref{eq:pencil8} with $z>0$ gives the indicated
character $\Phi$, and these are all the characters on the
polynomial category, for each choice of addition. The topology
on these parameters is the usual topology in $z$ and pointwise
convergence on $H$.
\end{lem}
\begin{proof}
Let $\rho$ be the larger value of $\nu$ on two basis elements.
This is the maximum on $H$. If $\rho>0$, the vectors of smaller
value form a proper subspace. Choose a basis $X,Y$ with
$\nu(X)=\rho$ and $\nu(Y)=\rho u$, $0\le u\le1$, taking $Y$ on
the smaller line if it exists. For a homogeneous polynomial
$p=\sum_{i=0}^d p_i X^{d-i}Y^i$ one has
\[
                \nu(p)=\rho^d\max_{p_i\ne0} u^i ,
\]
using $0^0=1$ and empty maximum zero. This follows by taking
the multiplicity of the factor $Y$ when $u<1$, or directly
when $u=1$. Realize these values in a field with multiplicative
nonarchimedean norm trivial on $K$. For instance take independent
variables of sizes $z,\rho,u$ with Gauss norm, replacing the
last by zero if $u=0$. Evaluate $X$ at the second variable
and $Y$ at the product of the second and third. Denote this
evaluation by $\chi$ and the first variable by $Z$. The Gauss
norm on polynomials is multiplicative by selecting the first
largest term in a multiplicative monomial order in each factor
and then extends to fractions. If $\rho=0$, evaluate both
$X,Y$ at zero, keeping the variable $Z$.

Form the matrix $\chi(M)\operatorname{diag}(Z^{a_j})$.
Its maximal minor sizes are exactly \eqref{eq:pivot8}.
For a precomposition from labels $a'_l$ to $a_j$ the extra
right multiplier has entries $Z^{-a_j}\chi(q_{jl})Z^{a'_l}$.
They are integral since a nonzero entry has degree $a_j-a'_l$
and $\rho\le z$. Postcomposition gives an integral left
multiplier since $\rho\le1$. Direct sums give block sums and
tensor products give Kronecker products, up to reindexing.

For any matrix over this field, integral invertible row and
column operations preserve maximal minor sizes by Cauchy--Binet
in both directions. Repeatedly choosing an entry of largest
norm and clearing its row and column gives a diagonal matrix
with sizes weakly decreasing, namely $s_h$. These numbers add
as lists under block sum and multiply pairwise under tensor
product, by the diagonal forms. Each individual size can only
decrease under integral pre- and postcomposition. Indeed for
a threshold $\tau\ge0$ the count of sizes greater than $\tau$
is the least rank of a matrix differing from the given matrix
by entries of norm at most $\tau$. Truncation proves one
inequality. For the other, pass to the diagonal form and keep
the leading square on those sizes. Dividing each row by its
diagonal entry gives the identity plus a matrix with entries
of norm strictly below one, which is invertible by reduction
in the residue field. This proves the rank assertion, and
multiplication by integral matrices preserves the error bound
and cannot increase the approximating rank. All character
properties now follow. In the tropical case the formula is
also forced, because projection to one entry and folding all
entries give opposite bounds by the same maximum.

For ordinary addition we prove uniqueness by bounds polynomial
in the spread of the labels, independent of multiplicities. We
first record a triangular inequality valid for every ordinary
two-site character. For a block upper triangular arrow with
diagonal blocks $A,B$, its value is at least $F(A)+F(B)$.
In the $n$th tensor power retain on both sides exactly the
strings with $j$ choices of the second block. Between two such
strings a nonzero entry requires coordinatewise ordering, hence
the strings are identical. The projection therefore gives
$\binom nj$ copies of the product of the corresponding diagonal
blocks. Sum the resulting $n+1$ lower bounds, divide by $n+1$
and take $n$th roots to obtain the assertion. Iteration applies
to longer triangular lists.

Now take a rectangle, with common source label $a$ and target
label $b=a+d$, $d\ge0$. Write
$M=\sum_{i=0}^d M_i X^{d-i}Y^i$ with constant matrices $M_i$.
Put
\[
             R=z^a\rho^d\max_{0\le i\le d}u^i\rk_K M_i .
\]
When $\rho=0$ use $u=1$ and $\rho^0=1$. Each summand is
equivalent by constant basis changes to a diagonal of
$\rk_K M_i$ identical monomials and zeros. Folding gives the
upper bound in
\begin{equation}\label{eq:rect8}
                 R/(d+1)\le F(M)\le (d+1)R .
\end{equation}
For the lower bound fix $i$ with positive weighted rank.
Choose a row functional and an input vector pairing nontrivially
through $M_i$. Keep this row, and for subsequent choices restrict
the input space to the common kernel of this row applied to
all $M_0,\ldots,M_d$. The rank of $M_i$ on that space decreases
by at most $d+1$. Repeat until the rank is zero. Thus at least
$\rk M_i/(d+1)$ pairs of rows and vectors have been selected.
They define a restriction to a lower triangular matrix since
every earlier row vanishes on each later vector for every
coefficient. Each diagonal polynomial has nonzero coefficient
at $i$, hence value at least $z^a\rho^d u^i$. Reverse the
ordering and apply the triangular inequality. Maximizing over
$i$ proves \eqref{eq:rect8}.

For a general matrix raise to the $n$th tensor power and collect
equal source labels and equal target labels. The number of pairs
of labels is $O((n+1)^2)$ and all nonnegative differences are
$O(n)$, with constants depending on the original matrix. Blocks
with negative difference are zero. Each block is a restriction,
and the entire matrix is a folded sum of its blocks. Consequently
the $n$th powers of the values of any two characters with the
same parameters are bounded by one another times $O((n+1)^4)$
using \eqref{eq:rect8}. This holds also when a value vanishes.
Taking roots proves equality.

Finally each $m_h$ is continuous by factorization into fixed
linear forms. At a zero denominator $s_h\le m_{h-1}^{1/(h-1)}$
for $h>1$ by the decreasing pivot sizes. Thus the sizes extend
continuously there. Evaluation on $1_S$ and on degree-one arrows
is continuous in the reverse direction.
\end{proof}

The Klein four group illustrates the need to compare several subgroups at once.

\begin{thm}[The Klein four classification]\label{t:klein8}
Over an algebraically closed field of characteristic two the
ordinary two-site space $\mathcal E_2(P)$ consists exactly of
the band points of Lemma~\ref{l:band8} and the family
\eqref{eq:pencil8} with $z>0$ and formula \eqref{eq:pivot8}.
The same list with the tropical evaluation rules gives all
monotone tropical characters vanishing on the proper orbit
objects. Each band point is isolated. In the remaining family
the value on every object is independent of $\nu$ for fixed $z$.

The accumulation points of the set of band points over $K$ are
exactly the following parameters. One has $z=1$ and $\nu$ is
one on every nonzero linear form, except that it may vanish on
one prescribed line. Keeping $\lambda$ fixed and sending $r$
to infinity gives the exception on the line whose maps have
cokernel $A_1(\lambda)$ in the standard cosyzygy model. Letting
$\lambda$ leave each finite subset gives the point without an
exception, independently of $r$.

For a finite group $G$ with Klein four Sylow subgroup over a
perfect field of characteristic two, the ordinary two-site
spectrum is as follows. There is one point for the trivial
subgroup and one for each conjugacy class of subgroups of order
two. The remaining stratum is the list above over the algebraic
closure, modulo the normalizer and scalar Galois actions. The
formulas together with pointwise convergence of arrow values
give the topology, including at limits of different strata
of the list within $\mathcal E_2(P)$.
\end{thm}
\begin{proof}
The zero value of the regular permutation module implies passage
to the stable category. The positive band and zero band cases
exhaust the possibilities by the stable product table. Their
characters exist by Lemmas~\ref{l:band8} and~\ref{l:pivot8}
and pullback through the corresponding functors or quotients.
A band point is isolated by its value on the first surviving
band and, when $r>1$, the zero value on the preceding one, since
each of these coordinates takes only finitely many possible
values. The remaining family has identity values $z^a$ on
$S^a$ and zero on every band and projective. Direct sum determines
the other object values. The topology of this family was proved
in Lemma~\ref{l:pivot8}.

To prove the topological assertion, represent $S$ by $KP/(uv)$
with $u,v$ as in Lemma~\ref{l:polyhom8}. The maps
$f_\mu:1\to S$ sending one to $\mu u+v$ or, at infinity, to $u$,
represent all the lines of $H$. Indeed the invariant space is
spanned by $u,v$, and maps through the free module vanish there
because its invariant generator $uv$ annihilates $S$.
Their cokernels are $A_1(\mu)$, by the two generator matrices.
As in \cite[equation (6.2) and Lemma~6.3.7]{CFMod8}, tensor
these short exact sequences with the first surviving band
$B=A_r(\lambda)$. For $\mu\ne\lambda$ the cokernel becomes
projective by the product table, so $f_\mu\otimes 1_B$ is a
stable isomorphism. Its value equals $D(B)$, giving
$F(f_\mu)=1$. For $\mu=\lambda$ the cokernel is nonzero stably,
and the map cannot be a stable isomorphism. Otherwise its stable
left inverse could be corrected to a left inverse on modules,
since any endomorphism of $B$ factoring through a projective is
a nonunit in the local endomorphism ring. The cokernel would
then be projective, since $S B$ is stably $B$. Identifying
$S B$ with $B$ stably, the resulting nonunit endomorphism is
nilpotent by finite dimensionality and locality. If $\Theta(f_\mu)$
were nonzero, it would be an isomorphism between the unit and an
invertible object, both simple in the target tensor category.
Tensoring with the nonzero $\Theta(B)$ would make this nilpotent
endomorphism invertible. Hence $F(f_\lambda)=0$ for both rules.

The band points are uniformly bounded on each individual arrow
by its source value, since every indecomposable costs at most
two there. Their closure is therefore compact by the product
theorem and closedness of the character identities. A limit
outside the isolated points has all bands zero, has $z=1$, and
has the asserted zero-one values on the lines by the preceding
calculation. Conversely for the two indicated kinds of nets every
band value tends to zero by the stable product table, and each
degree-one coordinate has the stated limit. Every cluster point
is uniquely determined by these values by Lemma~\ref{l:pivot8},
so compactness gives convergence. Nets leaving every finite subset
exist since $K$ is infinite, and every fixed parameter admits
arbitrarily large thresholds.

Over the algebraic closure apply
Theorem~\ref{t:radmarks7}, using Lemma~\ref{l:radnil7} and the
two-site calculation of Theorem~\ref{t:radcyclic7} for each
proper subgroup. The normalizer acts by twisting arrows.
For a perfect field the algebraic closure is Galois. Apply
Theorem~\ref{t:motgalois}, noting that scalar conjugation
commutes with twisting by group automorphisms and fixes each
permutation mark. Both quotient topologies follow from those
theorems.
\end{proof}

For instance $z=1$ and a fixed basis $X,Y$ permit the one-parameter
choice $\nu(X)=1$, $\nu(Y)=u$ with all forms outside $KY$ of
value one, $0\le u\le1$. The arrow $Y$ separates this entire
interval although all its characters have the same species on
the Green ring. This explains why a classification of nonnegative
species alone would miss part of the modular spectrum. For larger
arities Lemma~\ref{l:marginal8} still tests every pair and
Theorem~\ref{t:linear8} imposes the remaining joint conditions.

\begin{proof}[Proof of Theorem~\ref{AM}]
First restrict the character to pairs by Lemma~\ref{l:marginal8}.
Theorem~\ref{t:linear8} identifies the fiber over these values by
evaluation on all states. For the stated Sylow subgroup the list
and the convergence of its parameters are those proved in
Theorem~\ref{t:klein8}.
\end{proof}

\section{How large can a failure of ordinary uniqueness be?}\label{new:uni}

Path connectedness of the complex spectrum \cite{VZ} concerns
the whole space. Restriction to a subfield poses a different
question. After prescribing the character on the relative algebraic
closure, can a path still move? We give a threshold in transcendence
degree for each prescribed character. Beyond that threshold the
size of the field can be read off near the greatest extension.
In particular the phenomenon of Theorem~\ref{t:extarcs} persists
on one component even if the upper field admits few automorphisms.

Throughout this section, except in the final corollary, the fields
have characteristic zero and carry the trivial absolute value.
Let $D$ be relatively algebraically closed in $E$, fix
$p\in\cD_k(D)$ and write
\[
 X_L=\{Q\in\cD_k(L):Q|_D=p\}.
\]
When $D$ is relatively algebraically closed in $L$ let $G_L$
be the greatest point of $X_L$ and $H_u$ the deformation of
Theorem~\ref{t:fieldcomponents}. Put
\[
 d(p)=\min\{m\ge1:|X_{D(T_1,\ldots,T_m)}|>1\},
 \qquad \min\varnothing=\infty ,
\]
where all the variables are independent. We regard $\infty$
as larger than every transcendence degree.

\begin{thm}[Size of each ordinary component]\label{new:uni:size}
The space $X_E$ is a singleton precisely when
$\operatorname{trdeg}_D E<d(p)$. Otherwise put $\kappa=|E|$
and let $0\le s<1$. The closed subspace
$X_E^s=\{Q\in X_E:H_sQ=Q\}$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It contains a closed copy of $W(C)$ of
Theorem~\ref{t:extarcs}, with $|C|=\kappa$ and endpoint $G_E$.
\item Each neighborhood of $G_E$ contains $\kappa$ pairwise
disjoint nonempty relatively open subsets of $X_E^s$.
\item Both the least cardinality of a neighborhood base at
$G_E$ and the least cardinality of a family of open neighborhoods
intersecting in $\{G_E\}$ are $\kappa$.
\end{enumerate}
\end{thm}

\subsection{Detection and transport}
We first separate the role of the algebraic extension from that
of the coordinates where a strict inequality occurs.

\begin{lem}[Detection and transport]\label{new:uni:detect}
For a transcendence basis $B$ of $E/D$, put $L=D(B)$.
Restriction $X_E\to X_L$ is surjective and the only point
above $G_L$ is $G_E$. Restriction commutes with $H_u$ between
these two fields and also for subsets of $B$.
\end{lem}
\begin{proof}
Surjectivity follows from Theorem~\ref{t:motextension}.
Restriction takes greatest points to greatest points by this same
surjectivity. In an algebraic closure $\Omega$ of $E$, write $\bar D$
for the algebraic closure of $D$. Extend $p$ to $\bar p$ on $\bar D$.
The greatest lift from $\bar p$ restricts on $E$ to $G_E$ by the
descent construction in Theorem~\ref{t:fieldcomponents}, and on
$L$ to $G_L$. All lifts of $G_L$ to $\Omega$ form one orbit under
$\operatorname{Gal}(\Omega/L)$ by Theorem~\ref{t:motgalois}.
Every conjugate of the displayed greatest lift is greatest over
a conjugate of $\bar p$, so again descends on $E$ to $G_E$.
Every putative lift on $E$ extends to $\Omega$, proving uniqueness.
For compatibility, apply Theorem~\ref{t:fieldhomotopy} after
adjoining $\bar D$ to all the fields and restrict the descended
operators. Each coordinate subset gives an embedding over $\bar D$,
and the construction is independent of the lift.
\end{proof}

It follows that if $X_E$ has more than one point then two points
on $L$ differ on a finite set of variables. Conversely a failure
on any finite subset of $B$ persists by the extension theorem.
This proves the threshold assertion, including the algebraic case.

\subsection{Arcs and disjoint open sets}
The finite bound used below is uniform in the character. It is
important that the coefficient field for the last variable have
a \emph{unique} lift of the prescribed point.

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{new:uni:size}]
Write $m=d(p)$, choose $m-1$ elements of $B$ and adjoin these
to $D$ to obtain $F$. The character $p$ has a unique extension
$p_F$ to $F$. Choose $x$ in the nonempty residual basis $I$.
Over $F(x)$ take a character $P$ extending $p_F$ and a polynomial
array $A(x)$ with
\[
 P(A(x))<G_{F(x)}(A(x)).
\]
We could clear denominators since nonzero scalars have value one.
On $F(x)$ the greatest extension of $p_F$ is the greatest extension
of $p$. For $0<u<1$ the logarithm of the evaluation of $H_uP$
on each nonzero array is a convex nondecreasing function of
$\log u$. Indeed after clearing denominators, the Taylor formula
of Theorem~\ref{t:fieldhomotopy} is a limit of maxima of affine
functions by \eqref{eq:gausserror}. For nonclosed $D$ apply this
argument to a lift over $\bar D$ and restrict. Continuity at both
endpoints and the secant inequality show that a strict gap at zero
persists at every $u<1$. Choose $s\le t<1$ such that
$u\mapsto H_uP$ is injective on $[t,1]$. This is possible since
the evaluation on $A$ strictly increases somewhere before one,
and then has strictly positive secant slopes thereafter.

If $b$ bounds the degree in $x$ of $A$, choose
$H_tP(A)<a<G_{F(x)}(A)$ and $n$ so large that
$(nb+1)^2 a^n<G_{F(x)}(A)^n$. For \emph{any} lift $Q$ of $p_F$
and distinct arguments $y$ (each separately
transcendental over $F$ suffices), one has
\begin{equation}\label{new:uni:escape}
 \#\{y: Q(A(y))<a\}\le nb .
\end{equation}
Indeed $nb+1$ such points recover each coefficient array of
$A^{\bp n}$ by Vandermonde inversion over the upper field. Its
$p_F$-value is at most $(nb+1)a^n$ by folding the summands.
The other factor $nb+1$ follows from \eqref{eq:gausserror}.
This argument works for every polynomial array over $F$ and
every strict threshold below its greatest value.

There are two ways to choose the arms over $L$.
If $|I|=\kappa$, put a copy of $P$ at each $y\in I$ and take
its greatest extension $P_y$ to $L$ in all the other variables.
On variables excluding $y$ this is the greatest extension from
$p_F$. Indeed the coefficient formula \eqref{eq:gausserror} for
the other variables uses only $p_F$ there. The formula applies
to any number of variables by finite restriction, since unused
variables leave values unchanged. On $F(y)$ the resulting path
restricts to the transported $H_uP$ by the lemma, and on any
other single variable it is greatest. Consequently the paths
for $t\le u\le1$ meet only at $G_L$. For each array all but
finitely many paths have exactly the greatest value on the
whole interval.

Otherwise $|D|=\kappa$. For $c\in D^\times$ denote substitution
$x\mapsto cx$ by $D_c$ on characters, so $(D_cP)(A)=P(A(cx))$.
Extend $D_cP$ to $P_c$ on $L$ by taking the greatest extension in
the other variables. On $F(x)$ the family $D_cP$ converges to
$G_{F(x)}$ as $c$ leaves finite sets by \eqref{new:uni:escape}
and clearing denominators. Continuity of the greatest section
in the remaining variables gives convergence to $G_L$, since
successive greatest extensions on rational variables over $p_F$
are greatest by monotonicity of the coefficient formula.
The bounds $P_c\le H_uP_c\le G_L$ give uniformity in $u$.
On $F(x)$ the operators $H_u$ commute with $D_c$ by equivariance.
For $u\in[t,1)$ the largest radius fixing $H_uP$ is precisely
$u$ by composition and injectivity on $[t,1]$. Hence an
intersection of dilated paths before the endpoint would have
equal parameters. By \eqref{new:uni:escape} the stabilizer of
$H_uP$ under dilations is finite, using any threshold strictly
between its value on $A$ and the greatest one. Choose one $c$
per coset of the roots of unity in $D^\times$. There are $\kappa$
such cosets, since the roots of unity are countable and distinct
positive integers represent distinct cosets. The selected paths
therefore meet only at their greatest endpoint.

In both constructions choose an arbitrary lift of every starting
character $P_y$ or $P_c$ to $E$ and apply $H_u$ there.
The lemma gives the original paths on restriction and the
semigroup law puts every lifted path in $X_E^s$. Uniform
convergence to $G_E$ outside finitely many arms follows since
the compact complement of any open neighborhood of $G_E$
projects to a compact set missing $G_L$. The paths thus define
a continuous injection of the compact quotient $W(C)$ into the
Hausdorff space $X_E^s$, after rescaling $[t,1]$. This proves (i).

To prove (ii), work first on $X_L^s$. In the first construction
use the opens $U_y=\{Q:Q(A(y))<a\}$ indexed by $y\in I$.
In the second use the same opens with $y=cx$ for \emph{all}
$c\in D^\times$. They are nonempty by transport of $H_tP$.
The group of basis permutations in the first case, and of
dilations in the second, acts transitively on their indices.
By \eqref{new:uni:escape} choose the largest $l$ for which
an intersection of $l$ distinct indexed opens is nonempty.
Choose a witnessing point in one such intersection.

In the second case the dilates of this point converge to $G_L$:
for an array involving extra variables this need not follow from
one-variable interpolation alone, so first restrict the witnessing
point to $F(x)$, take its greatest extension in the remaining
variables, and apply $H_s$. The resulting point is still in the
intersection by compatibility. Its dilates now converge by the
coefficient formula and the bounds used above. In the first case
make the same replacement, retaining the $l$ distinguished
variables and taking the greatest extension in the rest before
applying $H_s$. Transport this point to pairwise disjoint blocks
of $l$ variables. These points converge to $G_L$ off finite
sets, by the same argument with unused variables. In either case
there are $\kappa$ distinct translated index sets, since the
stabilizer of a finite nonempty set under multiplication is
finite in the dilation case. Distinct $l$-fold intersections are disjoint by
maximality. Thus every neighborhood of $G_L$ meets $\kappa$
of them. Restriction $X_E^s\to X_L^s$ is surjective by lifting
and applying $H_s$. The compact-complement argument shows that
the image of every neighborhood of $G_E$ contains a neighborhood
of $G_L$. Pulling back the intersections and cutting down to
the given neighborhood proves (ii).

Finally a family of fewer than $\kappa$ neighborhoods cannot
isolate the endpoint in (i), as each misses points on only
finitely many arms. The pointwise topology uses at most $\kappa$
array coordinates with countable bases. This gives both upper
bounds in (iii).
\end{proof}

A single component suffices for the topological test over a sufficiently large field.

\begin{cor}[A local test on one component]\label{new:uni:local}
If $E$ is uncountable, any one of first countability at $G_E$,
a countable family isolating $G_E$ by open neighborhoods, or the
countable chain condition in an open neighborhood of $G_E$,
on any $X_E^s$ with $s<1$, is equivalent to uniqueness in $X_E$.
\end{cor}
\begin{proof}
Each condition holds for a singleton. The other possibility is
excluded by Theorem~\ref{new:uni:size}.
\end{proof}

\subsection{A single automorphism with a uniform bound on exceptions}
The disjointness argument used many automorphisms.
A single one can test uniqueness if its different iterates
supply enough evaluations to recover all coefficients of a
multivariate power. In particular no countability assumption
on the ground field will be needed for the orbit estimate.

\begin{prop}[Interpolation along one orbit]\label{new:uni:orbit}
Let $L=D(T_i:i\in\mathbb Z)$ and let $\sigma$ fix $D$ and act by
$\sigma T_i=T_{i+1}$. Alternatively, on finitely or countably many
variables choose distinct rational primes $p_i$ and set
$\sigma T_i=p_iT_i$. Write $(\sigma^j Q)(A)=Q(\sigma^j A)$.
For a nonzero polynomial array $A$ in $m$ variables, of individual
degrees at most $b$, fix $0<a<G_L(A)$ and put $N=(nb+1)^m$.
Whenever $n\ge1$ satisfies $N^2a^n<G_L(A)^n$, one has
\begin{equation}\label{new:uni:count}
 \#\{j\in\mathbb Z:(\sigma^j Q)(A)\le a\}\le N-1
 \qquad(Q\in X_L).
\end{equation}
Consequently $\sigma^j Q\to G_L$ as $|j|\to\infty$ for every $Q$.
\end{prop}
\begin{proof}
Take $N$ distinct integers $j$ and form the square matrix with
entries $\sigma^j(T^\alpha)$ for all $0\le\alpha_i\le nb$ in
the variables used by the array. In the scaling case remove the
nonzero monomial from each column. The remaining entries are
$q_\alpha^j$ with distinct positive rationals
$q_\alpha=\prod p_i^{\alpha_i}$ by unique factorization.
This matrix is nonsingular. A dependence of the rows over the
reals would give a nonzero Laurent polynomial with at most $N$
terms vanishing at $N$ distinct positive arguments. Dividing by
its lowest power and applying Rolle's theorem to its derivative
proves impossibility by induction on the number of terms.
The nonzero rational determinant remains nonzero in $D$.

In the shift case write $i_1,\ldots,i_m$ for the original
variable indices. Choose integers $c,d$ so that $i_l+c$ and
$j+d$ are all nonnegative, and choose an integer $B>nb+1$.
Specialize the finitely many shifted variables by
$T_h\mapsto z^{B^{h+c+d}}$ with an indeterminate $z$. The entries
become
\[
 z^{\,B^{j+d}\sum_l\alpha_l B^{i_l+c}} .
\]
The sums in the exponent are distinct by base-$B$ expansion,
and the row factors $B^{j+d}$ are distinct. When both lists are
ordered increasingly only the order-preserving pairing attains
the highest degree of the determinant, since uncrossing an
inversion strictly increases its degree. Thus even overlapping
shifts give an invertible evaluation matrix.

If all $N$ iterates were exceptional, inversion would express
each coefficient of $A^{\bp n}$ as a sum of at most $N$ scalar
multiples of the corresponding shifted powers. Its $p$-value
would be at most $Na^n$. Apply \eqref{eq:gausserror} at unit
radii to contradict the hypothesis on $n$. Since $N$ grows
polynomially, such an $n$ exists for every strict threshold.
All orbit values are bounded above by $G_L(A)$, and rational
arrays reduce to polynomial ones by clearing denominators.
This proves the convergence.
\end{proof}

Over a countable field we can use repeated visits to a neighborhood to test uniqueness.

\begin{cor}[Recurrence criterion]\label{new:uni:rec}
On a countable rational function field
$L=\overline{\Q}(T_i:i\in\mathbb Z)$, the universal uniqueness
assertion of Theorem~\ref{t:fieldccc} is equivalent to density of
recurrent points of the bilateral shift in every fiber over
$\overline{\Q}$. It is also equivalent to recurrence of every
point of $\cD_k(L)$.
\end{cor}
\begin{proof}
Recurrence means that each neighborhood is revisited at arbitrarily
large positive times. By Proposition~\ref{new:uni:orbit} the only
recurrent point in each fiber is its greatest point, which is
fixed. Thus either criterion is exactly uniqueness for this
extension. If uniqueness fails on $\C/\overline{\Q}$, the
threshold theorem shows failure on finitely many variables and
hence on $L$. Conversely universal uniqueness includes $L$.
Now use Theorem~\ref{t:fieldccc}.
\end{proof}

Unequal radii require keeping the weight of each coordinate in the comparison.

\begin{cor}[Unequal Gauss radii]\label{new:uni:weighted}
Let $D$ be a real-valued nonarchimedean field containing $\Q$
with trivial restriction to $\Q$, and prescribe an integral
character $p$ on $D$. Give finitely or countably many independent
variables arbitrary positive Gauss radii $w_i$. For the prime
scalings in Proposition~\ref{new:uni:orbit}, its bound and
convergence hold for integral extensions of $p$, with $G_L$
replaced by $\mathcal G_w p$.
\end{cor}
\begin{proof}
Prime scalings are isometries. Factor the evaluation matrix
as in the proof above. The inverse of its rational factor has
entries of absolute value at most one. Hence for each coefficient
array $C_\alpha$ of $A^{\bp n}$ the bound on $N$ exceptional
iterates gives
\[
 w^\alpha p(C_\alpha)=Q(T^\alpha C_\alpha)\le Na^n .
\]
The same contradiction follows from \eqref{eq:gausserror}.
Finite-variable greatest extensions agree on overlaps by the
same formula. A common denominator has constant absolute value
along the orbit, so convergence holds on all rational arrays.
\end{proof}

\section{Higher determinants with fixed proper restrictions}\label{new:tan}

The relative positions of pairs of lattices constrain a tuple of
lattices. Determinants of vectors drawn from several lattices measure
more of its position. Related tropical determinants occur in affine
buildings and in intersection pairings for higher laminations
\cite{TanLeOD,TanLe}. We ask how many parameters can survive after
one fixes the character on \emph{every} proper subset of the sites.
For a single special linear group the answer grows with the dimension
of its defining representation.

Throughout this section $K$ is any field and $k\ge3$. For an affine
group scheme $G$ we use $D_k^{\rm inc}(G)$ for the characters on
finite-dimensional representations invariant under local inclusions.
The \emph{proper restrictions} are the values on states for which at
least one local representation is trivial. The trivial representation
can have any dimension. All $k$ sites are retained in these tests, so
the ordinary character is part of the data.

\subsection{Recovering a determinant norm}
The norm of an array in a chosen frame can be used to separate
characters if it can be recovered by evaluating invariant states.
Symmetric quotients give a convenient recovery procedure.

\begin{lem}\label{new:tanrate}
For a nonzero state $T$ on $X_1,\ldots,X_k$ let $T^{[n]}$ be
the image of $T^{\bp n}$ under the local maps to the symmetric
powers $\operatorname{Sym}^n X_i$. The function
\[
 L_T(F)=\lim_{n\to\infty}n^{-1}\log F(T^{[n]})
\]
is finite and continuous on $D_k^{\rm inc}(G)$. In any realization
$F=F_{g,Q}$ of \eqref{eq:univmodel} its value is the logarithm of
the largest absolute value of a transformed entry.
\end{lem}

\begin{proof}
Let $A$ be the transformed array in constant bases and put
$d_i=\dim X_i$. The transformed array for $T^{[n]}$ is the
polynomial power of $A$ in the separate symmetric algebras.
Every coefficient has absolute value at most $\|A\|_{\max}^n$.
Repeating a maximizing entry gives a monomial obtained in exactly
one way, hence equality for that coefficient. By \eqref{eq:treebounds},
\[
 0\le n^{-1}\log F(T^{[n]})-\log\|A\|_{\max}
 \le n^{-1}\sum_{i=1}^k\log\binom{n+d_i-1}{d_i-1}.
\]
Convergence is uniform, and each approximant is continuous in the
pointwise topology.
\end{proof}

\subsection{Independent parameters in one special linear group}
We use several relations, each involving all sites. Deleting a site
leaves independent leading rows. Weighting these rows makes exterior
powers read the relations in a prescribed order.

\begin{thm}\label{new:tancube}
Let $r\ge1$, $m\ge kr$. For every ordinary character
$f\in\Delta_k(\V)$ there is a fiber of the proper restrictions in
$D_k^{\rm inc}(\mathrm{SL}_m)$ over $f$ containing a retract
homeomorphic to $[0,m/r]^r$. For $V=K^m$ the parameters are
recovered by Lemma~\ref{new:tanrate} from the $r$ determinant states
\[
 T_h\in (\textstyle\bigwedge^h V)^{\otimes(k-1)}
          \otimes\textstyle\bigwedge^{m-(k-1)h} V,
 \qquad 1\le h\le r .
\]
Here $T_h$ pairs with exterior products of covectors by taking
their determinant in site order.
\end{thm}

\begin{proof}
Take independent variables $t,y_1,\ldots,y_r$. For
$s=(s_1,\ldots,s_r)\in[0,m/r]^r$ give them Gauss radii
$e^{-1},e^{-s_1},\ldots,e^{-s_r}$. Choose integral characters
$Q_s$ on the resulting valued fields extending $f$, continuous on
each fixed rational array as $s$ varies and agreeing on arrays
over $K(t)$. For infinite $K$ use the greatest Gauss extensions
of Lemma~\ref{l:gaussmax}. For finite $K$ first extend $f$ to a
character on the trivially valued infinite field $K(z)$ by
Proposition~\ref{p:treeextension}, then apply the lemma over this
field. Agreement on $K(t)$ follows from the coefficient formula
\eqref{eq:gausserror}, since all indices in the $y$ variables
are zero there. Write $\mathcal O_s$ for the valuation ring.

Write $e_{ia}$ for the first $kr$ coordinate rows of $K^m$
in lexicographic order, $1\le i\le k$, $1\le a\le r$.
Choose $U_i\in\mathrm{SL}_m(K)$ for $i<k$ with first $r$ rows
$e_{ia}$. For $U_k$ keep the last $m-r$ rows of the identity and
take as first $r$ rows
\[
 v_a=\sum_{i<k}e_{ia}+y_a e_{ka}.
\]
This matrix is upper triangular with unit diagonal. Put
\[
 b=\frac{r(r+1)}2,\qquad
 \lambda_a=m\max\{r+1-a,0\}-b\quad(1\le a\le m),\qquad
 D=\operatorname{diag}(t^{-\lambda_a})_{a=1}^m.
\]
The weights sum to zero. Use $g_i=DU_i$ in \eqref{eq:univmodel}
with $Q_s$. The resulting character $F_s$ lies over $f$ and
depends continuously on $s$ because each transformed state is
one fixed array of rational functions.

Fix a proper subset $J$ of the sites. For $i\in J$ let $U_i^0$
denote the matrix obtained by setting all $y_a=0$. In both lists
the leading $r$ rows of all matrices with $i\in J$ are jointly
independent modulo the maximal ideal of $\mathcal O_s$. Indeed
if $k\in J$, some $j<k$ is missing and the columns $e_{ja}$
supply pivots for the rows $v_a$. There are fewer than $m$
prescribed rows. Extend each list to a basis over $\mathcal O_s$
using a unit minor and rescale one spare row to obtain determinant
one. Thus a common $R\in\mathrm{SL}_m(\mathcal O_s)$ takes the
prescribed rows of $U_i$ to those of $U_i^0$ by right multiplication.
The matrix $U_i^0(U_iR)^{-1}$ has the first $r$ rows of the
identity. Conjugating by $D$ preserves integrality since the lower
left block acquires positive powers of $t$ and the lower right
block is unchanged. Consequently
\[
 DU_i^0=L_i g_iR,\qquad L_i\in\mathrm{SL}_m(\mathcal O_s),\qquad i\in J.
\]
Common right translation fixes every invariant state trivial
outside $J$. Each $L_i$ acts by an integral invertible matrix in
every rational representation, since the action and inverse are
regular over $K$. The value of such a state can therefore be
computed with the $DU_i^0$ alone, hence on arrays over $K(t)$.
This proves constancy of every proper restriction.

For $d_h=m-(k-1)h$ set
\[
 B_h=(k-1)\sum_{a=1}^h\lambda_a+\sum_{a=1}^{d_h}\lambda_a.
\]
The transformed entries of $T_h$ are determinants of $h$ selected
rows at each of the first $k-1$ sites and $d_h$ rows at the last.
Their weight, the sum of the selected $\lambda_a$, is at most
$B_h$. To attain it one must take the first $h$ rows at each
earlier site and all first $r$ rows at the last since $d_h\ge r$.
Any lower weight is at most $B_h-m$.

At maximal weight subtract the earlier selected rows from $v_a$
for each $a\le h$. The unweighted determinant is divisible by
$\prod_{a\le h}y_a$ over $\mathcal O_s$. Equality of absolute
values is attained by taking as extra last-site rows all $e_{ia}$
with $2\le i\le k$, $h<a\le r$, and all coordinate rows after
the first $kr$. For $a>h$ the row $v_a$ then supplies the
missing pivot in column $e_{1a}$. Every unweighted minor has
norm at most one and $\sum_{a\le h}s_a\le m$. Lemma~\ref{new:tanrate}
now gives
\begin{equation}\label{new:tandefect}
 B_h-L_{T_h}(F_s)=\sum_{a=1}^h s_a .
\end{equation}
Successive differences, starting with zero, recover $s$. On the
whole fiber, clip each such difference to $[0,m/r]$ and send
the resulting vector $s$ to $F_s$. This continuous map fixes the
displayed family pointwise.
\end{proof}

For $r=1$ the determinant rate is $(k-1)m-s_1$. Three sites for
$\mathrm{SL}_3$ already admit an interval on which every two-site
test is constant. The theorem gives a lower bound for the number
of parameters. Whether a prescribed list of higher determinants
suffices under extra hypotheses is a different question.

\begin{cor}\label{new:tancubeinf}
For any set $I$ and $G=\prod_{i\in I}\mathrm{SL}_k$, every
ordinary $f$ admits a fiber of the proper restrictions containing
$[0,1]^I$ as a retract.
\end{cor}

\begin{proof}
Use $r=1$, $m=k$ independently for each factor, with the same
$t$ and a separate $y_i$ of radius $e^{-s_i}$ for each $i$.
On a finite list of factors the preceding proof is unchanged,
using common right translation separately in each factor.
The Gauss extensions are compatible for finite sublists by
\eqref{eq:gausserror}. Every finite-dimensional representation
involves finitely many factors because its finitely many matrix
coefficients belong to a finite tensor subproduct of the coordinate
Hopf algebra. Hence all evaluations are well defined and continuous
in the product topology. Determinants pulled back from individual
factors recover each coordinate. Clipping those coordinates to
$[0,1]$ gives the required retraction.
\end{proof}

\section{A decomposition by algebra objects and modular flags}\label{new:tanmod}
The preceding families preserve inclusions. In modular settings
one has to ask which objects a character can kill. Tensor ideals
and relative stable categories play a central role in the
theories of \cite{TanBalmer,TanBS,TanBIKP}. Here we consider
additive quotients and evaluations on states. Our argument uses
the multiplication of a commutative algebra object and does
not require a triangulated structure.

\subsection{The ideal detected by a wire}
Let $\cC$ be a rigid additive symmetric monoidal category as in
the conventions, and $k\ge2$. Write $W_{ij}(X)$ for the
coevaluation wire of $X$ at sites $i,j$ with other legs trivial.
Write $\mathcal I_X$ for maps factoring through objects
$X\otimes M$ as $M$ varies. This is an additive tensor ideal,
since sums factor through $X\otimes(M\oplus M')$ and the
symmetry moves an extra factor past $X$. The quotient below
has the same objects and morphism groups modulo this ideal.
If the unit vanishes in a quotient, its normalized spectrum is
understood to be empty.

\begin{lem}\label{new:tanprime}
For $F\in\Delta_k(\cC)$ the following conditions are equivalent.
\begin{enumerate}
\item $F(W_{ij}(X))=0$ for some pair of distinct sites.
\item $F$ vanishes on every state in $\mathcal I_X$.
\item $F$ descends to a character of $\cC/\mathcal I_X$.
\end{enumerate}
In this case the wire vanishes for every pair. The objects
satisfying these conditions form a proper prime tensor ideal of
objects, closed under finite sums and retracts.
\end{lem}

\begin{proof}
A state in the ideal has the form
$\one\to X\otimes M\to Y$ with $Y=\bigotimes_lY_l$.
By duality it is $a\circ\operatorname{coev}_X$ for some
$a:X\otimes X^\vee\to Y$. Turn $a$ into a state with two extra
dual legs $X^\vee,X$ at $i,j$, respectively. Taking the grouped
product with $W_{ij}(X)$ and evaluating those pairs locally
gives the original state by the duality identities. This proves
the second condition.

If two states differ by such a map, folding the external sum
bounds each value by the other plus zero. Negation is an
invertible local map. The value therefore depends only on the
quotient state. Every quotient state and every local map lift,
so the induced character is monotone and unique. Conversely all
the stated wires become zero in the quotient. Finally
$W_{ij}(X\otimes Z)$ is locally isomorphic to
$W_{ij}(X)\bp W_{ij}(Z)$, proving primality and closure under
tensoring. Retracts preserve vanishing by local restriction.
The wire of a sum is the sum in its ambient object of the
inserted wires, so folding proves closure under sums. The unit
wire has value one.
\end{proof}

\subsection{A decomposition for any commutative algebra}
Let $B$ be a commutative unital algebra object. Write $R_B$
for the functor sending $X$ to the free module $B\otimes X$.
Morphisms between free modules are $B$-linear maps and
correspond to maps $X\to B\otimes Y$ in $\cC$ by insertion
of the unit and extension by multiplication. The tensor product
of free modules is free on the tensor product of their generators.
On maps in this description one tensors and multiplies the $B$
coefficients. Associativity, commutativity and the unit identities
give a symmetric monoidal category without requiring cokernels in
$\cC$.

Let $S_B$ be the image of $\Sp_k(\cC)$ in the state semiring of
the free category, with the order induced by all its local maps.
Write $\Delta(S_B)$ for its monotone normalized characters in
the pointwise topology. Let $C_B$ be the state of the
$(k-1)$-fold multiplication $B^{\otimes(k-1)}\to B$, with output
at the first site and one copy of $B^\vee$ at each remaining
site. For $k=2$ the map is the identity.

\begin{thm}\label{new:tansplit}
Pullback gives a homeomorphism
\[
 \Delta(S_B)\amalg\Delta_k(\cC/\mathcal I_B)
                   \longrightarrow\Delta_k(\cC).
\]
The first component is given by $F(C_B)\ge1$, the second
by $F(C_B)=0$. Both are open and closed.
\end{thm}

\begin{proof}
Give the first leg of $C_B$ the regular action and every other
leg the transpose of multiplication. Acting on any one of the
legs gives the same morphism $B\to B\otimes(B^\vee)^{\otimes(k-1)}$.
Indeed after pairing with the $k-1$ inputs, both sides multiply
those inputs with the extra factor. By iteration, acting on the
legs separately equals acting at the first leg by the product
of the coefficients.

Suppose $R_B(T)\ord R_B(U)$, witnessed by maps
$a_i:X_i\to B\otimes Y_i$ on the generators. The restriction
identity says that applying all $a_i$ to $U$ and multiplying
the coefficients gives $\eta\otimes T$, where $\eta:\one\to B$
is the unit. Apply $a_i$ locally to the $U$ legs of $C_B\bp U$
and let the resulting coefficients act on the corresponding
legs of $C_B$. The preceding identity gives
\[
                    C_B\bp T\ord C_B\bp U .
\]
Thus $F(C_B)>0$ permits cancellation and gives a unique character
on $S_B$. Conversely $R_B(C_B)$ restricts to the unit. Pair the
dual legs with $\eta$, leaving $\eta$ on the first leg, and use
multiplication $B\otimes B\to B$ there. This proves the lower
bound on the image of $\Delta(S_B)$.

Before extension, pairing every dual leg except the second with
$\eta$ gives $W_{12}(B)\ord C_B$. Hence $F(C_B)=0$ implies descent
by Lemma~\ref{new:tanprime}. Conversely $C_B$ vanishes in the
quotient because its first leg becomes zero. The gap between zero
and one makes both pieces clopen. The inverse maps are continuous
by choosing one representative for each evaluation.
\end{proof}

For several algebra objects the positive locus of $B\otimes D$
is the intersection of their positive loci, since $C_{B\otimes D}$
is locally isomorphic to $C_B\bp C_D$. A unital algebra map
$B\to D$ makes $D$ a retract of $B\otimes D$, so positivity for
$D$ implies positivity for $B$ by Lemma~\ref{new:tanprime}.

\subsection{Finite homogeneous spaces}
The preceding result also applies to nonreduced schemes. For an
affine group scheme $G$ over $K$ and a closed subgroup scheme $H$,
suppose that the quotient sheaf $G/H$ for the faithfully flat
topology is represented by a finite $K$-scheme. Put $B=K[G/H]$
with its left translation action. A map $X\to B\otimes Y$ of
$G$-modules is an equivariant family of linear maps $X\to Y$
on $G/H$. Evaluation at the identity coset identifies these with
the $H$-linear maps. Indeed an $H$-linear $a$ gives the family
$gH\mapsto gag^{-1}$, which descends by the quotient property.
All formulas hold on points over arbitrary base algebras.
Multiplication of coefficients becomes pointwise multiplication,
so $S_B$ is precisely the restriction image with the induced
$H$-order. This description makes no extension assertion about
characters on a proper subsemiring.

\begin{cor}\label{new:tanfinite}
For every finite group scheme $G$ over any field and every $k\ge2$,
\[
 D_k(G)\simeq\Delta_k(\V)\amalg
              \Delta_k(\underline{\mathsf{Rep}}_K G),
\]
where the underlined category is the additive quotient by maps
factoring through finite-dimensional projectives. The first piece
is precisely the inclusion-invariant spectrum.
\end{cor}

\begin{proof}
Take $H=1$. The image with induced order is the ordinary semiring
since every array admits trivial actions. The dual of $B=K[G]$
with its translation action is the regular left module over the
dual Hopf algebra. Indeed translation on functions is pullback by
left multiplication by the inverse, so the dual action on
distributions is left convolution. It is projective, and every
finite projective is a retract of a finite sum of its copies.
Tensoring with any finite module preserves projectives because
the right adjoint tensors with the dual and is exact. The duality
identities exhibit $B$ as a retract of $B\otimes B^\vee\otimes B$
and $B^\vee$ as a retract of $B^\vee\otimes B\otimes B^\vee$.
Thus $\mathcal I_B$ is precisely the ideal of maps through
projectives. Apply Theorem~\ref{new:tansplit}. Ordinary characters
preserve inclusions. Conversely the unit of $B$ is an inclusion,
so any inclusion-invariant character gives its one-leg state
value one. This state is in $\mathcal I_B$, excluding the second
component by Lemma~\ref{new:tanprime}.
\end{proof}

\subsection{Flags detected by homology}
We now exhibit modular points for which even a list of quotient
marks leaves an ambiguity. Assume $\operatorname{char}K=2$,
let $E=K^d$ and set $G=\alpha_2^d$, the kernel of Frobenius on
the vector group. Its coordinate Hopf algebra is the truncated
polynomial ring on $d$ primitive variables with zero squares.
The dual Hopf algebra has the same presentation on the dual
generators. Indeed the monomials indexed by subsets have coproduct
given by all ordered partitions into two subsets, and their duals
multiply by disjoint union, with zero for an overlap. A module
thus has commuting square-zero operators $N_v$ linear in $v\in E$.
The operator on a tensor product is the sum of the two operators.
For a subspace $U\subseteq E$ let $B_U$ be the function algebra of
the quotient by the Frobenius kernel of the vector subgroup $U$.
In a basis adapted to $U$ this is the truncated polynomial ring on
the complementary coordinates, with the corresponding actions by
partial differentiation.

\begin{thm}\label{new:tanflags}
Fix any $f\in\Delta_k(\V)$. Each flag
$\mathcal L=(0=E_0<E_1<\cdots<E_h\subseteq E)$ with
$\dim E_i=i$ gives a distinct character $F_{\mathcal L}$ on $G$
over $f$. For each $U$,
\[
 F_{\mathcal L}(C_{B_U})=
 \begin{cases}
 f(C_{B_U}^{\rm vec})&E_h\subseteq U,\\
 0& E_h\not\subseteq U ,
 \end{cases}
\]
where the superscript denotes forgetting the action. Thus the
values of these multiplication states recover the terminal subspace
but need not recover the flag.
\end{thm}

\begin{proof}
At step $i$ take homology $\ker N_v/\operatorname{im}N_v$
for any $v\in E_i\setminus E_{i-1}$. Previous directions act by
zero and the remaining operators commute with the differential.
The new actions therefore factor through $E/E_i$ and the choice
of a nonzero generator of the intervening line has no effect.

Each homology operation is strong symmetric monoidal. Indeed the
canonical tensor comparison sends classes of cycles to classes
of their products. To verify it is an isomorphism, split each
square-zero operator into zero blocks and two-dimensional Jordan
blocks as vector spaces. A two-dimensional block admits a map
$s$ with $sN+Ns=1$. The map $s\otimes 1$ contracts its tensor
product with any other differential space because the cross terms
cancel in characteristic two. What remains is the product of the
zero blocks. The comparison is natural, commutes with residual
primitive actions and respects symmetry, associativity and the
unit on representatives. Forgetting the final actions gives an
additive strong symmetric monoidal functor to $\V$. Composing
with $f$ gives the desired character over $f$.

On $B_U$ directions in $U$ act by zero. The first chosen direction
outside $U$ acts in adapted coordinates on the quotient as
differentiation in one square-zero variable. Multiplication by
that variable is a contraction. This kills $B_U$, proving the
formula. In the other case the ordinary multiplication tensor is
nonzero and its value is at least one by coordinate projection.

For distinct terminal spaces the formula separates the flags by
taking one of the spaces as $U$. For equal terminal spaces let
$i$ be the first different step of $\mathcal L,\mathcal L'$.
Choose linear forms $\lambda,\mu$ with $\lambda$ zero on $E'_i$
and nonzero on $E_i$, and $\mu$ zero on $E_i$ and nonzero on
$E'_i$. On a space with basis $x,y,u,w$ set
\[
 Jx=y,\qquad Ju=w,\qquad J'x=w,
 \qquad N_v=\lambda(v)J+\mu(v)J',
\]
all unlisted images being zero. Every product of two of these
operators vanishes. The first $i-1$ steps leave the space unchanged.
At step $i$ the first flag gives zero homology while the second
leaves the classes of $y,u$, on which all induced operators are
zero. A coevaluation wire goes to coevaluation of the final space,
so its value is zero in one case and at least one in the other.
\end{proof}

To distinguish characters after restriction we check that the flag tests remain available.

\begin{cor}\label{new:tanconnected}
The flag characters remain distinct after pullback by restriction
from $\mathbb G_a^d$. Every nonempty flag gives a character there
that fails to preserve inclusions. For $m\ge2$, each ordinary $f$
also has at least $\lfloor m/2\rfloor$ distinct lifts to
$D_k(\mathrm{SL}_m)$ failing to preserve inclusions.
\end{cor}

\begin{proof}
The four-dimensional separating modules in the proof extend to
the vector group by $v\mapsto 1+N_v$, since every pairwise
product vanishes. To separate different terminal spaces use a
linear form vanishing on one and nonzero on the other, multiplied
by a two-dimensional nilpotent Jordan block. The same extension
works and the wire values distinguish dimensions two and zero.
For a nonempty flag choose a two-dimensional module killed by
the flag. Its fixed line supplies an inclusion of the unit whose
image has value zero.

For $1\le a\le\lfloor m/2\rfloor$ take a square-zero matrix $N$
of rank $a$ on $V=K^m$ and restrict along
$\alpha_2\to\mathrm{SL}_m$, $z\mapsto1+zN$. Apply homology and
then $f$. The defining representation goes to dimension $m-2a$.
The determinant inclusion $\one\to V^{\otimes m}$, given by the
alternating sum of all ordered basis tensors, is nonzero even in
characteristic two. Its image in homology is zero. Indeed choose
a linear chain projection $V\to H(V)$ inducing the identity on
homology by the block splitting above. Its tensor power computes
the image under the inverse tensor comparison. It kills the
alternating tensor since $\dim H(V)<m$.

To distinguish these lifts, some ordinary binary wire
$W_{1j}(K^2)$ must have $f$-value greater than one. The product
of all such wires for $j=2,\ldots,k$ restricts to the sum of
two units by retaining only matching labels at site one. For
that $j$, the values on positive wire dimensions $n$ are
$n^\beta$ for $\beta>0$, since they are multiplicative and
nondecreasing. Explicitly compare $n^q$ with the adjacent
powers of two and take $q$-th roots as $q$ tends to infinity.
The wire on $V$ at that pair of sites thus has value
$(m-2a)^\beta$, including zero for dimension zero, and separates
all the lifts.
\end{proof}

The clopen decomposition leaves the spectrum of the additive
quotient to be determined. The flag calculation shows that
knowing all the indicated quotient tests need not determine a
point of that spectrum.

\section{Ordered shifts, determinant tests and infinite flags}\label{r18:det}
Three finite tests from the preceding sections admit extensions.
The first allows overlapping translates in many directions. The
second reconstructs dependencies without prescribing a circuit.
The last distinguishes orders even on infinite products.

\subsection{Exceptional sets for an ordered group}
Let $B$ be an infinite group with a total order invariant under
both left and right multiplication. Put $L=D(T_h:h\in B)$
with independent variables. Translation by $g$ takes $T_h$ to
$T_{gh}$. Give $D$ a nonarchimedean absolute value, allowing the
trivial one, and all variables a common positive Gauss radius
$\rho$. Assume $D$ contains an infinite trivially valued subfield
as in Lemma~\ref{l:gaussmax}. Fix an integral character $p$ on
$D$. Write $G$ for its greatest Gauss extension and $X$ for its
fiber of integral extensions. The finite-variable constructions
agree by \eqref{eq:gausserror}.

\begin{thm}[Sparse exception bound]\label{r18:order}
For a polynomial array $A$ with nonempty set $S$ of exponent
vectors put $M_n=|nS|$, with $nS$ the $n$-fold sumset.
For $0<a<G(A)$ and $M_n^2a^n<G(A)^n$ one has
\[
              |\{g\in B:Q(gA)\le a\}|\le M_n-1\qquad(Q\in X).
\]
Such $n$ exist. For each neighborhood of $G$ there is a uniform
finite bound on the number of visits outside it along the entire
group, counting group elements. The point mass at $G$ is the
only invariant regular Borel probability measure on $X$.
\end{thm}
\begin{proof}
Order monomials lexicographically starting at the greatest index
of disagreement. For $g>g'$ and $\alpha>\beta$, the leading
nonzero entry of $g(\alpha-\beta)-g'(\alpha-\beta)$ is positive.
Indeed if $h$ is the greatest index of disagreement it is at
$gh>g'h$. Left invariance orders each translated support and right
invariance compares the maxima. Thus exchanging an inversion
strictly increases the monomial product in the determinant with
entries $T^{g\alpha}$. On any $M_n$ distinct rows and columns
indexed by $nS$ the greatest product occurs exactly once. Its
coefficient is a unit in every characteristic.

The determinant has Gauss norm $\prod_{\alpha\in nS}\rho^{|\alpha|}$
because this is the weight of every term and the greatest survives.
Deleting column $\alpha$ bounds any corresponding cofactor by this
product divided by $\rho^{|\alpha|}$. Inverting at $M_n$ exceptional
translates gives $\rho^{|\alpha|}p([T^\alpha]A^{\bp n})\le M_n a^n$
by scalar homogeneity and subadditivity. The upper estimate in
\eqref{eq:gausserror} works with $M_n$ by summing only over $nS$.
This contradicts the stated inequality. Polynomial growth follows
from $M_n\le(n+1)^{|S|}$.

For rational arrays clear denominators, whose norms are invariant.
A basic neighborhood involves finitely many evaluations, and the
greatest point bounds them from above. Add the individual bounds
to get a uniform exception count $C$. Invariance of $G$ follows
from maximality. For an invariant probability integrate the sum
of the indicators of the complement translated by any $N$ distinct
group elements. Its integral is $N$ times the mass of the complement
and at most $C$. Regularity gives mass one to $\{G\}$.
\end{proof}

For $B=\mathbb Z^s$ this controls translates over the whole lattice.
Uniqueness of the invariant measure alone does not establish ordinary
uniqueness. The bound still allows exceptional evaluations.

\subsection{Represented matroids in a single character}
Return to the assumptions of Lemma~\ref{new:tanrate}. A loopless
represented matroid here means the rank function
$d(J)=\dim_K\langle u_i:i\in J\rangle$ of a list of nonzero rows.

\begin{thm}[Reconstruction of all subset ranks]\label{r18:matroid}
For $m\ge2$ and any $k$ nonzero rows in $K^m$, every ordinary
character $f$ has a lift $F$ to $D_k^{\rm inc}(\mathrm{SL}_m)$
with the following property. For $J$ of size $1\le j\le m$
use the determinant state $T_J$ with $V=K^m$ at $j-1$ of its
sites, $\bigwedge^{m-j+1}V$ at the remaining one and trivial
lines elsewhere. Then
\[
                    L_{T_J}(F)=m(d(J)-1).
\]
Thus these states recover the entire rank function.
\end{thm}
\begin{proof}
Complete $u_i$ to a constant determinant-one row basis $U_i$.
Use the realization of Theorem~\ref{new:tancube} over $K(t)$
with $|t|=e^{-1}$ and
$g_i=\operatorname{diag}(t^{1-m},t,\ldots,t)U_i$. Only an
extension of $f$ is required, supplied by the same construction
also for finite $K$. Every nonzero determinant entry uses
$a\le d(J)$ first rows and has log norm $m(a-1)$.
To attain equality select first rows at sites of a basis of the
span. Modulo that span the remaining rows at \emph{each} site
span the quotient, since its first row maps to zero. Fill the
remaining slots in any order with rows independent modulo the
span enlarged so far. There are exactly $m-d(J)$ such slots,
including all extra exterior slots. No row can be repeated.
The determinant of the unscaled rows is nonzero and has norm
one. Lemma~\ref{new:tanrate} gives the identity. For larger $J$
maximize the ranks over its subsets of size at most $m$.
\end{proof}

This uses the determinant valuation of lattice configurations
as in \cite{TanLeOD,TanLe}. The reconstruction concerns the
values of one spectral character. It neither classifies lattice
configurations nor represents nonrepresentable matroids.

\subsection{Compact families in characteristic two}
For a set $I$ let $\operatorname{LO}(I)$ be the space of strict
total orders with the topology of agreement on finite subsets.
The defining conditions are closed in $\{0,1\}^{I\times I}$.

\begin{thm}[Order spaces in a single fiber]\label{r18:orderspace}
In characteristic two the fiber over every ordinary $f$ for
$\prod_{i\in I}\alpha_2$ contains a closed copy of
$\operatorname{LO}(I)$. The characters agree on all multiplication
tests $C_{B_U}$ of Theorem~\ref{new:tanflags} inflated from
finite coordinate sets. For infinite $I$ this fiber contains a
closed copy of $\{0,1\}^{I}$.
\end{thm}
\begin{proof}
Each finite-dimensional representation factors through a finite
coordinate set. Indeed the finitely many coefficients of its
coaction involve only finitely many variables in the coordinate
algebra. On that set apply Theorem~\ref{new:tanflags} to the
complete ordered coordinate flag. Adding a coordinate acting by
zero inserts homology for the zero differential, which changes
nothing. Thus values agree on overlaps. The character axioms and
monotonicity are checked on common finite sets and every evaluation
depends only on a finite induced order. All complete flags have
the same terminal space, giving the assertion about the specified
tests. Two different orders reverse some pair and are separated
by the four-dimensional module in Theorem~\ref{new:tanflags}
inflated from that pair. Compactness and the Hausdorff property
give a closed embedding. Finally partition the infinite index set
into pairs indexed by $I$, order the pairs once and choose the
order inside each pair independently. This embeds the indicated
compact cube.
\end{proof}

\section{Small defining fields and Hilbert space coordinates}\label{r19:field}

How many independent coefficients can affect a character by a
prescribed amount? We give a bound uniform in the character. It
leads to a Hilbert space description of the ordinary spectrum and
to a test for uniqueness using a single measure. The contractibility
theorem of Winters \cite{r19:winters}, extending work of Vrana and
Zuiddam \cite{VZ} and Zhou \cite{ZhouCut}, concerns the topology of
the whole space. Here the issue is the extent to which a point
can vary while its restriction stays fixed.

Fix $k\ge2$ and an algebraically closed field $E$ of arbitrary
characteristic, with trivial norm. Let $D\subseteq E$ be the
algebraic closure of the prime field in $E$. Write $\operatorname{acl}$
for relative algebraic closure in $E$. We use
Lemma~\ref{l:fieldgeneric} also in positive characteristic. Its proof
uses the evaluation pairing on a space of monomials over a reduced
finitely generated domain, the Nullstellensatz, and simultaneous
approximation on finitely many open sets. None requires separability
of a chosen system of parameters or division by a factorial. We do
not use Taylor translation in positive characteristic.
For $g\in\cD_k(E)$ and an algebraically closed subfield $K$ write
$g_K^+=S_{E/K}(g|_K)$. Call $K$ a defining field of $g$ when
$g_K^+=g$. If $K\subseteq L$ then
$g\le g_L^+\le g_K^+$ by maximality.

\subsection{An intrinsic field and a finite approximation}
Fix a format with $m$ entries and write
$D_n=\binom{n+m-1}{m-1}$. The bound counts monomials, with
repetitions of the same monomial discarded. This distinction
is useful in small characteristic.

\begin{thm}[Defining coefficients]\label{r19:fieldleast}
Each $g$ has a least algebraically closed defining field $K_g$.
It is countable. For any one format and $n\ge1$ there is an
algebraically closed $K\subseteq E$ of transcendence degree at
most $(m-1)D_n$ over $D$ such that, simultaneously for every
array of the format,
\[
              g(A)\le g_K^+(A)\le D_n^{1/n}g(A).
\]
One may choose $K$ using at most $D_n$ normalized arrays. The
estimate for the upper bound also holds for every character
taking values at most those of $g$ on these arrays.
\end{thm}
\begin{proof}
For a real $t\ge0$ let $W_{n,t}$ be the span over $E$ of all
$A^{\bp n}$ with $g(A)\le t$. It has dimension at most $D_n$.
Sublevels are closed by the interpolation argument of
Proposition~\ref{p:fieldcount}, which works over $E$ in any
characteristic \cite[Corollary~2.4]{CHNVZField}. In particular
any nonempty collection of arrays in this format has a member
of least value. Otherwise an infinite strictly decreasing sequence
of attained values gives a strictly descending chain of Zariski
closed sublevels in a fixed affine space.

Start with zero span. At each step choose a power outside the
span whose underlying array has least value among the remaining
choices. Normalize one nonzero entry to one, without changing
the value or the line spanned by the power. Stop when the span
contains all powers. For any $A$, at the first step when its power
belongs to the span, every chosen array has value at most $g(A)$.
The zero array needs no step. Subadditivity on arrays of equal
format bounds the value of the power for any character as in the
statement by $D_n g(A)^n$. Taking $K$ to be the algebraic closure
of the field generated over $D$ by the chosen entries proves the
estimate.

To remove choices, take all formats, $n\ge1$ and rational $t\ge0$.
Fix coordinate orders. Let $K_g$ be generated over $D$, followed
by algebraic closure, by the entries of the reduced row echelon
bases of these spaces $W_{n,t}$. There are countably many entries.
For any defining field $L$, formula \eqref{eq:fieldsup} shows
that $g$ is invariant under every automorphism fixing $L$.
Uniqueness of reduced row echelon form fixes the entries. The
fixed field is $L$, since a transcendental element can be included
in a transcendence basis and translated by one, extending the
automorphism to the algebraic closure. Thus $K_g\subseteq L$.

Conversely, if $g(A)\le t$, the condition $A^{\bp n}\in W_{n,t}$
is given by polynomial equations over $K_g$. Every specialization
in \eqref{eq:fieldsup} over $K_g$ preserves these equations.
The specialized power is a combination of at most $D_n$ powers
of value at most $t^n$ under $g$. Hence
$g_{K_g}^+(A)\le D_n^{1/n}t$ for all $n$. Let $n$ increase and
then let rational $t$ decrease to $g(A)$. This proves the claim.
\end{proof}

\subsection{Controlling simultaneous losses}
Choose a transcendence basis $B$ over $D$. For $J\subseteq B$
put $E_J=\operatorname{acl}(D(J))$. For a finite nonempty $J$,
an array $A\ne0$ over $E_J$ and a character $g$, consider
\[
 \eta_{J,A}(g)=
 \min_{j\in J}\bigl(\log g^+_{E_{J\setminus\{j\}}}(A)
                          -\log g(A)\bigr).
\]
This continuous quantity lies in $[0,\log m]$. It is positive
only if every single deletion loses information.

\begin{lem}[Bounded overlap]\label{r19:fieldcount}
Fix the format, $h\ge1$ and $\varepsilon>0$. Choose $n$ with
$n^{-1}\log D_n<\varepsilon$ and put $r=(m-1)D_n$. For each
$g$, the union of all $h$-element sets $J$ for which some $A$
of this format has $\eta_{J,A}(g)\ge\varepsilon$ has at most
$hr$ elements.
\end{lem}
\begin{proof}
Use $K$ from Theorem~\ref{r19:fieldleast}. For an indicated
$J$ and $j\in J$ set $F=E_{J\setminus\{j\}}$ and
$L=\operatorname{acl}(KF)$. If $j$ is transcendental over $L$,
then $E_J$ and $L$ are linearly disjoint over $F$. In detail,
$L\otimes_F E_J$ is a domain. To see this for two nonzero
factors, express both using $F$-linearly independent elements on
the $E_J$ side. Specialize their finitely many coefficients
on the $L$ side to $F$, keeping a nonzero coefficient from
each factor by localization and the Nullstellensatz. The product
cannot vanish. The multiplication map is injective on $L[j]$.
Localizing the domain there gives an algebraic domain over $L(j)$,
hence a field, so multiplication has zero kernel on the tensor
product.

It follows that the monomial bases used in \eqref{eq:fieldint}
over $F$ remain bases over $L$ for $A$. The coefficient arrays
are the same, with entries in $F$, and taking roots gives
$g_F^+(A)=g_L^+(A)\le g_K^+(A)$. This contradicts the choice of
$n$. Consequently every $j$ of every indicated $J$ is algebraic
over $K(J\setminus\{j\})$.

Starting with $U=\varnothing$, adjoin a set $J$ whenever it adds
at least one new element. If it adds $b$ elements, transcendence
degree over $K(U)$ increases by at most $b-1$, by applying the
preceding conclusion to one new element. The deficiency
$|U|-\operatorname{trdeg}_K K(U)$ increases by at least one per
step. Independence over $D$ bounds this deficiency by $r$.
Thus at most $r$ steps exhaust the union.
\end{proof}

The coordinates impose a topological constraint on the entire ordinary spectrum.

\begin{thm}[Uniform Eberlein spectrum]\label{r19:hilbert}
The ordinary spectrum $\cD_k(E)$ is homeomorphic to a weakly
compact subset of a Hilbert space. Every subspace satisfying
the countable chain condition lies in the image of a single
$S_{E/L}$ with $L$ countable and algebraically closed, and has
metrizable closure. This applies in particular to the support
of every finite Radon measure.
\end{thm}
\begin{proof}
Enumerate the nonzero arrays of each format over each $E_J$
for finite $J$ separately. They form countable sets. Make one
level for each tuple consisting of $h$, the format, an enumeration
index and an integer $l\ge1$. Within it take the coordinates
\[
       \frac{\max(0,\eta_{J,A}-1/l)}{1+\log m},\qquad |J|=h,
\]
using the specified array of each $J$. At most
$N=\binom{hr}{h}$ coordinates on this level are nonzero at any
point, by Lemma~\ref{r19:fieldcount} with $\varepsilon=1/l$.
Include as separate singleton levels the evaluations on nonzero
arrays over $D$, divided by $m$, with $N=1$. These countably
many levels separate points. Indeed the truncated coordinates
recover all the $\eta_{J,A}$ by passage to the limit. Having
recovered evaluations for all smaller subsets, the first term
of each minimum is known by \eqref{eq:fieldsup}, so the difference
determines $\log g(A)$. Every array is defined over some $E_J$
with $J$ finite.

Multiply the coordinates on level $s\ge1$ by
$2^{-s}/\sqrt{1+N}$. The resulting vector has norm at most one
in the real $\ell^2$ of the entire index set. Its coordinates are
continuous. On a bounded ball this implies weak continuity, by
approximating each testing vector by finitely supported vectors.
Compactness of the spectrum and the Hausdorff property give the
claimed embedding.

Let $Y$ satisfy the countable chain condition. On each level the
relative open sets of positivity have multiplicity bounded by
$N$. Only countably many can be nonempty. Indeed the nonempty
intersections of $N$ distinct indexed sets are disjoint as the
index collection varies. Discard their countably many participants
and induct on $N$. Take $C\subset B$ the countable union of all
indices $J$ occurring in coordinates nonzero somewhere on $Y$ and put
$L=E_C$. For $g\in Y$ compare $g$ with $g_L^+$ on each $E_J$
by induction on $|J|$. They agree when $J\subset C$. Otherwise
$\eta_{J,A}(g)=0$. The larger character agrees on every deletion
by induction and is bounded by the greatest extension from each
deletion. Taking the minimum gives equality on $A$.

The image of $S_{E/L}$ is compact metrizable by restriction to
the countable field $L$. Finally, a finite Radon measure is
concentrated on its support by inner regularity, and every
nonempty relatively open part of its support has positive measure.
This proves the last assertion.
\end{proof}

\subsection{A test on a single fiber}
The preceding argument yields a relative test without assuming
that the lower field is countable.

\begin{cor}[Measure test]\label{r19:measure}
Let $K\subset E$ be algebraically closed with
$\operatorname{trdeg}_K E$ uncountable, and fix $f\in\cD_k(K)$.
The following are equivalent for the fiber over $f$: it is a
singleton, it admits a Radon probability of full support, and
it satisfies the countable chain condition. Moreover, for a
fixed arity and characteristic, injectivity for all extensions
of algebraically closed base fields is equivalent to existence
of a full support Radon probability on the whole ordinary spectrum
of one algebraically closed field of uncountable transcendence
degree in that characteristic.
\end{cor}
\begin{proof}
The first two implications for a fiber follow from the
point mass and finiteness of the measure. In the third case every
$K_g$ in the fiber lies in the same countable field by
Theorem~\ref{r19:hilbert}. If some $K_g$ contains an element
transcendental over $K$, automorphisms fixing $K$ can move it to
each member of a transcendence basis over $K$. They preserve the
fiber and carry $K_g$ to the least field of the transported
character, by the construction with row echelon forms. This is
impossible. Thus $K_g\subseteq K$ for every lift, proving uniqueness.

For the global assertion, injectivity embeds the spectrum by
restriction into the metrizable spectrum over $D$. A probability
with positive masses on a countable dense set suffices. Conversely
the same automorphism argument for the whole space forces all
least fields into $D$. Suppose there is a failure over some
algebraically closed base $K'$ in this characteristic. Extend
the two distinct characters to an algebraic closure of their
upper field using ordinary spectral extension
\cite[Lemma~2.38(1)]{ZhouCut}. At least one extended character $q$ has
$K_q\not\subseteq K'$, by greatestness. Some row echelon
coefficient is then transcendental over the prime field. Restrict
$q$ to a countable algebraically closed subfield containing the
entries of arrays whose powers form a basis of that particular
$W_{n,t}$. Its corresponding echelon form is unchanged, since
extension of the smaller span recovers the entire span. Embed
that field in $E$ and extend the restricted character to $E$.
The extension is greatest from $D$. Its restriction to the embedded
field is itself greatest from $D$ by Lemma~\ref{l:fieldgeneric}.
Thus the restricted character would have all echelon coefficients
in $D$, a contradiction.
\end{proof}

In characteristic zero this adds a measure criterion to
Theorem~\ref{t:fieldccc}. There is also a valued consequence.
Under \eqref{eq:constant8}, if the residue field is algebraically
closed of uncountable transcendence degree over the base, uniqueness
of the integral lift is equivalent to the existence of a full
support Radon probability on the space of integral lifts.
Indeed restriction on a coefficient field after completion maps
this space continuously onto the ordinary residue fiber by
Theorem~\ref{t:residue8}. Continuity follows by approximating
each coefficient array over the original field, uniformly in the
lift by \eqref{eq:motlip}. Push a full support measure forward and
apply Corollary~\ref{r19:measure} and Theorem~\ref{t:residue8}.
The reverse implication uses a point mass. Existence of an
invariant probability concentrated at the greatest point alone
does not meet the full support requirement.

\begin{cor}[Arbitrary ground fields]\label{r19:anyfield}
For every field $F$ the ordinary spectrum $\cD_k(F)$ is uniform
Eberlein. In the global assertion of Corollary~\ref{r19:measure}
the test field can equally be any perfect field of uncountable
transcendence degree in the prescribed characteristic.
\end{cor}
\begin{proof}
Take an algebraic closure $\overline F$. Restriction is a
continuous surjection by \cite[Lemma~2.38(1)]{ZhouCut}.
The continuous image theorem of Benyamini, Rudin and Wage
\cite[Theorem~3.1]{r19:BRW} gives the first assertion. The
bounded multiplicity approach to Hilbert compactness in
Theorem~\ref{r19:hilbert} is classical \cite[\S1]{r19:BRW}.
The estimate used here comes from the transcendence deficiency
of the coordinate sets.

For perfect $F$ the restriction map is a compact group quotient
by Galois descent, Theorem~\ref{t:motgalois} for the trivial
group. The proof there uses finite separable descent, followed
by passage to the limit, and works in arbitrary characteristic:
division by a group order in the invariant semiring argument
is in the real values of a character. A full support probability
pushes down under a continuous surjection. To lift such a probability,
first average a continuous real function upstairs by normalized
Haar measure on the Galois group. The result is continuous by
compactness and constant on orbits. Integrating the descended
function defines a positive normalized functional and hence a
Radon probability upstairs. For a nonnegative function positive
at a point the average is positive on its orbit, since a nonempty
open subset of a compact group has positive Haar measure.
The descended function thus has positive integral. This proves
full support and the result follows by Corollary~\ref{r19:measure}.
\end{proof}

\subsection{How many ordinary observations can distinguish a fiber?}
The distinction between ordinary tensors and representations now
has a consequence even if one allows arbitrary continuous observations.
Here an observation of a family of characters means a continuous map
from the family into an ordinary tensor spectrum, of any finite
arity at least two and over any field. Real-valued continuous
observations are allowed as well.

\begin{thm}[Separation cost of two families]\label{r19:blind}
Let $I$ be uncountable. On the copy of $[0,1]^I$ in
Corollary~\ref{new:tancubeinf}, and on the copy of $\{0,1\}^I$
in Theorem~\ref{r18:orderspace}, every observation depends on
only countably many coordinates. In either case the least
cardinality of a separating family of observations is $|I|$.
Even if real-valued observations are disallowed, the same
minimum holds. The fields and arities of the observations may
vary. Neither cube can be a continuous image of a compact
subspace of a countable product of ordinary spectra.
\end{thm}
\begin{proof}
Give either cube its product probability, with uniform
marginals. This is a full support Radon probability: integrate
finite-coordinate continuous functions by the finite products,
extend by uniform density, and use positivity on basic open
cylinders. Thus the compact image of an observation satisfies
the countable chain condition. In the ordinary case it embeds
into a bounded Hilbert ball with its weak topology by
Corollary~\ref{r19:anyfield}. In an orthonormal basis, the
relative open sets where a coordinate has absolute value greater
than $1/n$ have uniformly bounded multiplicity for each $n$,
by the common norm bound. The argument of
Theorem~\ref{r19:hilbert} leaves only countably many nonzero
coordinates. They separate the compact image, so it is metrizable.
The real-valued case is immediate.

For each $n$ cover the cube by finitely many basic open sets
whose images have diameter below $1/n$ in a compatible metric.
Two points agreeing on the countable union of the finite
coordinate lists belong to the same members of every such cover,
so have identical outputs. Fewer than $|I|$ observations leave
some coordinate unused, since $\mu\aleph_0<|I|$ for every
infinite cardinal $\mu<|I|$. Conversely the coordinate functions
separate. To use only ordinary spectra, choose two distinct
singleton flattening ranks on three sites, distinguished by a
pair on two of the sites, and use the path between them
\cite{r19:winters}. For
each
real coordinate $x\in[0,1]$ and rational $0<a<b<1$, evaluate
the path at $\min(1,\max(0,(x-a)/(b-a)))$. Any two distinct
values are separated by one of these countably many maps.
The number of observations is still $|I|$.

Finally a countable product of the weakly compact models lies
in a weakly compact Hilbert ball after rescaling the successive
models into balls of radii $2^{-n}$ and taking their Hilbert
direct sum. The map is weakly continuous by uniform tail control.
A compact subspace therefore has only uniform Eberlein compact
images by \cite[Theorem~3.1]{r19:BRW}. Either cube would then
be metrizable by the argument above. A countable neighborhood
base at the zero point is impossible, since refining its members
to basic neighborhoods would leave an unused coordinate.
\end{proof}

The obstruction concerns the displayed infinite families. It
does not exclude a finite description for a particular algebraic
group of finite type. Nor does it produce different ordinary
lifts of one character over a fixed field extension.

\section{Translation radii and the spectrum of three flags}
\label{r20:sec}

In a space of complexity one the generic highest weight multiplicities
are controlled by one rational function. We measure how far its
constant translates can move at a prescribed invariant valuation.
This one real number will replace the product tests
\eqref{eq:admissible}. The scalar geometry of complexity one has a
classical theory \cite[\S2.1]{Timashev}. Here the extra issue is to
recognize the integral characters on \emph{arrays} compatible with
that geometry. The calculation also works in higher complexity
when the coordinates move independently.

Let $K$ be algebraically closed of characteristic zero, $G$ connected
reductive, $k\ge2$, $P=G^k$, $X=P/\operatorname{diag}G$, $L=K(X)$,
and $B$ a Borel subgroup of $P$. Write $p a$ for the translate of a
function by $p\in P(K)$. Fix $f\in\Delta_k(\V)$ and an invariant
valuation $v\in\mathcal V_P(L)$, and put $|a|=e^{-v(a)}$ for $a\ne0$.
Let $E=L^B$ with this induced absolute value and let $\mathcal F(f,v)$
be the fiber of Proposition~\ref{p:invval}. For $F$ in this fiber put
$q_F=R_F|_E$, with $R_F$ as in Theorem~\ref{th:canonical}.

\subsection{Distances between translates}

Each nonconstant rational function $z\in L$ has a positive
\emph{translation radius}
\[
 R(z)=\max_{p\in P(K)}|p z-z|.
\]
We justify the maximum, including at valuations with dense value group.

\begin{lem}[Separated translates]\label{r20:sep}
The maximum exists, and $0<R(z)\le |z-c|$ for each $c\in K$.
For any integer $m\ge1$ there are $p_1,\ldots,p_m\in P(K)$ with
$|p_i z-p_j z|=R(z)$ whenever $i\ne j$.
The same statements hold for a connected algebraic subgroup in place
of $P$ if it moves $z$.
\end{lem}

\begin{proof}
Write $z=a/b$ with regular functions on $X$, $b\ne0$. The denominator
of $p z-z$ has norm $|b|^2$. The numerators $(p a)b-a(p b)$ belong
to a finite-dimensional space over $K$ by local finiteness.
A basis from the numerators captures their maximum norm because
scalars from $K$ have norm at most one. At least one numerator is
nonzero by transitivity, or by the subgroup hypothesis. Subtracting
$c$ from both translates proves the upper bound. The elements moving
$z$ by strictly less than $R(z)$ form a subgroup by the ultrametric
inequality and invariance. It is closed in the Zariski topology since
the numerators of norm strictly below $R(z)|b|^2$ in their span form
a linear subspace and the numerator depends regularly on $p$.
This proper closed subgroup has infinite index by irreducibility.
Representatives of distinct left cosets give the assertion.
\end{proof}

We use coordinates $E=K(z_1,\ldots,z_d)$ algebraically independent
over $K$, $d\ge1$. Assume that commuting connected subgroups
$P_i\subseteq P$ fix all $z_j$ with $j\ne i$ and move $z_i$ through
the full radius $R_i=R(z_i)$. This holds for $d=1$ with $P_1=P$.
For a product of groups where each factor has complexity zero or
one, use the product of the rational quotients by the respective
Borels. Indeed, the product of the quotient maps has a single
orbit as general fiber by Rosenlicht's theorem
\cite{RosenlichtCat}. In characteristic zero this identifies
its function field with the invariant field. Each factor of
complexity one gives a rational coordinate by the argument in the
proof of Theorem~\ref{Q}. The separate direct factors give the
required $P_i$.

For a polynomial array $A(Z)$ over $K$, $Z=(Z_1,\ldots,Z_d)$, write
$D_I A$ for the coefficient of $Y^I$ in $A(Z+Y)$. Let $b_i$ bound
its degree in $Z_i$, $N(b)=\prod_i(b_i+1)$ and $R^I=\prod_i R_i^{I_i}$.
All orders on multi-indices below are coordinatewise.

\begin{thm}[Independent translation radii]\label{r20:jets}
Under the preceding hypotheses, $F\mapsto q_F$ identifies
$\mathcal F(f,v)$ homeomorphically with the integral extensions $q$
of $f$ to $E$ at the given absolute value satisfying
\begin{equation}\label{r20:ineq}
 R^I q((D_I A)(z))\le N(b) q(A(z))
 \qquad (0\le I\le b)
\end{equation}
for every polynomial array and every degree bound $b$.
There is a continuous order-preserving retraction onto this space
from the space of all such extensions before imposing
\eqref{r20:ineq}. On polynomial arrays it is
\begin{equation}\label{r20:ret}
 (J_R q)(A(z))=
 \lim_{n\to\infty}
 \left(\max_{I\le nb} R^I q((D_I A_n)(z))\right)^{1/n},
 \qquad A_n(Z)=A(Z)^{\bp n}.
\end{equation}
For a nonzero array the absolute error in the logarithm at level
$n$ is at most $n^{-1}\log N(nb)$.
\end{thm}

\begin{proof}
Extend $q$ to $Q$ on $L$ by Theorem~\ref{t:motextension}.
The generic-frame map $j$ of \eqref{eq:gaussretract} gives
$F=j(Q)\in\mathcal F(f,v)$ and
\[
 q_F(A(z))=\sup_{p\in P(K)}Q(A(p z)).
\]
Here $p z$ denotes simultaneous translation of the coordinates.
Since $|p z_i-z_i|\le R_i$, expansion at $z$ gives
\[
 q_F(A(z))\le N(b)M,\qquad
 M=\max_{I\le b}R^I q((D_I A)(z)).
\]

For the other direction use Lemma~\ref{r20:sep} in $P_i$ to choose
$b_i+1$ translates of $z_i$ separated by distance $R_i$.
Their Cartesian product consists of simultaneous translates, since
the subgroups commute and fix the other coordinates. Choose
$u_i\in L$ with $|u_i|=R_i$ from a maximizing difference.
After subtraction of $z_i$ and division by $u_i$, all interpolation
nodes are integral and all pairwise differences within each list
are units. Thus each Vandermonde matrix has integral inverse, by
its determinant, and so does their tensor product. Interpolation
of $A(z_1+u_1Y_1,\ldots,z_d+u_dY_d)$ expresses its coefficient
$u^I (D_I A)(z)$ as a sum of at most $N(b)$ integral scalar
multiples of these translated arrays. Subadditivity for $Q$ gives
$M\le N(b)q_F(A(z))$.

Apply the two bounds to $A_n$ and use multiplicativity of $q_F$.
This proves \eqref{r20:ret} and the claimed error, independently
of the lift $Q$. Fractions are recovered by dividing by the fixed
absolute value of a common denominator. The uniform logarithmic
error proves continuity, and the maximum formula preserves order.
Starting at $q=q_F$ we can choose $Q=R_F$, for which $j(R_F)=F$.
The lower estimate just proved then gives \eqref{r20:ineq}.
Conversely, when \eqref{r20:ineq} holds, the maximum in
\eqref{r20:ret} lies between $q(A(z))^n$ and $N(nb)q(A(z))^n$,
proving that the retraction fixes $q$. Finally, for fixed $v$ all
the eigenfunction prices are fixed. Hence Theorem~\ref{th:boreltest}
gives injectivity and continuity of the inverse. It also shows that
the inverse preserves order by \eqref{eq:highestlimit}.
\end{proof}

\subsection{Contraction and the saturation test}

We next record the topology supplied by the radius. A Gauss hypothesis
in several variables must concern the \emph{joint} absolute value.

\begin{cor}[Deformation at fixed scalar data]\label{r20:contract}
Suppose in Theorem~\ref{r20:jets} that $w_i=z_i-c_i$ for some
$c_i\in K$ are Gauss coordinates of radii $\rho_i=|w_i|$ on $E$.
Then $\mathcal F(f,v)$ strongly deformation retracts onto its
pointwise greatest element. Every state takes a compact interval
of values. The fiber is a singleton if $R_i=\rho_i$ for every $i$.
For $d=1$ this applies to every invariant valuation, with
$\rho_1=\min_{c\in K}|z_1-c|$.
\end{cor}

\begin{proof}
For one variable, if $|z_1|>1$ all distances to constants equal
$|z_1|$. Otherwise at most one distance is strictly below one, and
if none is, all equal one. Thus the minimum exists. The norm of
$w_1-a$ is $\max(\rho_1,|a|)$ by minimality and the ultrametric
inequality. Factorization into linear factors and multiplicativity
give the Gauss formula.

In all dimensions $R_i\le\rho_i$ by Lemma~\ref{r20:sep}.
Use the deformation $H_t$ on extensions of $f$ in the proof of
Theorem~\ref{t:gausspath}, in the coordinates $w_i$. On the image
of \eqref{r20:ret} take the maps $q\mapsto J_R H_t(q)$.
The initial map is the identity. The terminal map is constant
at the greatest extension $q_*$ to $E$, since $J_R q\ge q$ by
its zero-index term and hence $J_R q_*=q_*$. Both operations fix
$q_*$ for every time. Transfer the homotopy through
Theorem~\ref{r20:jets}. Compactness follows by
Proposition~\ref{p:invval}, and continuous evaluation has connected
image. If $R=\rho$, Lemma~\ref{l:gaussmax} applied to $A(z+Y)$
over $E$ identifies $J_R$ with $H_1$ by the coefficient formula,
so the whole image consists of $q_*$.
\end{proof}

For instance Theorem~\ref{r20:jets} applies at three sites to
$\mathrm{SL}_3^d\times\mathrm{SL}_2^s\times\mathbb G_m^t$
for arbitrary $d\ge1$ and $s,t\ge0$, by
Proposition~\ref{p:flagfield} and the transitive torus action.
It applies at four sites to products of $\mathrm{SL}_2$ and tori.
The characterization by inequalities permits dependencies among the
residues of different coordinates. It is the extra contraction
argument that uses the joint Gauss hypothesis. The corresponding
spectra for finite central quotients follow by Theorem~\ref{L}.

\subsection{An explicit formula in type \texorpdfstring{$A_2$}{A2}}

We specialize to $G=\mathrm{SL}_3$ and $k=3$, taking the lower
triangular Borels. Write the rows of the $i$th generic frame as
$x_i,x'_i,x''_i$ and let $y_i$ be the linear form
$u\mapsto\det(x_i,x'_i,u)$ on row vectors. Set
\[
 a_{ij}=y_i(x_j)\quad(i\ne j),\qquad
 d_x=\det(x_1,x_2,x_3),\qquad d_y=\det(y_1,y_2,y_3),
\]
where the forms are written in the dual basis. Put
\[
 U=a_{12}a_{23}a_{31},\qquad V=a_{13}a_{32}a_{21},
 \qquad z=U/V .
\]
The determinant of $(y_i(x_j))$ gives $d_xd_y=U+V$.
This is the triple ratio of flags up to the ordering convention
\cite[\S9]{GradFG}. In particular $E=K(z)$ by
Proposition~\ref{p:flagfield}. Denote the norms of $a_{ij},d_x,d_y$
by $A_{ij},D_x,D_y$, respectively.

\begin{prop}[Six simple moves]\label{r20:radius}
With $\{i,j,l\}=\{1,2,3\}$, the translation radius is
\begin{equation}\label{r20:r3}
 R(z)=|z|\max_{1\le i\le3}
 \left\{\frac{D_y}{A_{ji}A_{li}},\,
       \frac{D_x}{A_{ij}A_{il}}\right\}.
\end{equation}
Thus the six incidences, the first determinant and the norm on
$K(z)$ suffice to compute the Taylor test.
\end{prop}

\begin{proof}
The lower triangular matrices fix $z$. Together with signed swaps
of adjacent rows at each site they generate $P(K)$, since conjugation
gives all elementary row additions. For two group elements $p,h$,
\[
 |ph z-z|\le\max\{|h z-z|,|p z-z|\}
\]
by invariance. Hence it suffices to examine these six swaps.
Interchanging the first two rows with a sign keeps $y_i$ fixed
and replaces $x_i$ by $x'_i$ up to sign. The part of the ratio
involving $x_i$ is $y_j(x_i)/y_l(x_i)$ for a suitable ordering.
Subtract the two ratios and divide by the original one. The
numerator up to sign is
\[
 y_j(x'_i)y_l(x_i)-y_j(x_i)y_l(x'_i)=\pm d_y,
\]
by evaluating the three forms on the determinant-one frame whose
last dual row is $y_i$. The denominator has norm $A_{ji}A_{li}$
by invariance under the swap. For the second swap $x_i$ is fixed
and $y_i$ changes to $u\mapsto\pm\det(x_i,x''_i,u)$. In the
basis $x_i,x'_i,x''_i$ the two forms read the last two coordinates
up to sign. Their two-by-two determinant on $x_j,x_l$ is $\pm d_x$,
and the denominator has norm $A_{ij}A_{il}$. This proves the formula.
Finally $D_xD_y=|V|\,|1+z|$ recovers $D_y$.
\end{proof}

\subsection{A finite scalar test before imposing the array inequalities}

For this group one can specify the invariant valuation by scalar
data on the flags and check its existence without searching through
valuations on $L$. We give the details, since imposing conditions only
on pairwise relative positions would discard the triple ratio.

Prescribe positive $A_{ij},D_x$ and a nonarchimedean absolute value
on $K(z)$ trivial on $K^\times$. Require
\[
 |z|=\frac{A_{12}A_{23}A_{31}}{A_{13}A_{32}A_{21}} .
\]
Take $c\in K$ minimizing $|z-c|=\rho$. Work over the Gauss extension
of $K(z)$ in six variables $d$ and $b_{ij}$ for $i\ne j$ other than
$(3,1)$, of radii $D_x$ and $A_{ij}$. Define
\[
 b_{31}=z\,b_{13}b_{32}b_{21}/(b_{12}b_{23}),\qquad b_{ii}=0.
\]
Choose rows $X_1=d e_1,X_2=e_2,X_3=e_3$ in the standard basis,
and forms $Y_i$ with $Y_i(X_j)=b_{ij}$. Use the cyclic successor
$j$ of $i$ and define a frame $h_i$ by its three rows
\begin{equation}\label{r20:gauge}
 X_i,\qquad X'_i,\qquad X_j/b_{ij},\qquad
 \det(X_i,X'_i,\cdot)=Y_i,\quad Y_j(X'_i)=0 .
\end{equation}
The linear map in the middle row onto forms vanishing at $X_i$
has kernel the line $K' X_i$, where $K'$ denotes the Gauss extension.
Since $b_{ji}\ne0$ the second condition fixes a unique solution.
The determinant is $Y_i(X_j)/b_{ij}=1$.

For a regular function $a$ on $X$ let $M_h(a)$ be the maximum
of $|(p a)(h)|$ over constant translates, with $h=(h_1,h_2,h_3)$.
This is a finite calculation. One may use a basis from the translates
of $a$, or expand $(p a)(h)$ in a linearly independent list of
regular functions of $p$ over $K$ and take the maximum norm of
its coefficients. Indeed evaluation at finitely many constant
points gives an invertible constant matrix on that list by density.

\begin{thm}[Scalar parameters for three flags]\label{r20:finite}
The prescribed data arise from exactly one invariant valuation if
\begin{align}
 M_h(a_{ij})&\le A_{ij}\quad(i\ne j),&
 M_h(d_x)&\le D_x,\nonumber\\
 M_h(U-cV)&\le \rho A_{13}A_{32}A_{21}.
 \label{r20:fincheck}
\end{align}
If any test fails there is no such valuation.
Combined with \eqref{r20:r3} and Theorem~\ref{r20:jets} these tests
parametrize the three-site spectrum over each ordinary character.
\end{thm}

\begin{proof}
We first relate the constructed frames to the generic ones.
On the generic triple change the middle row at site $i$ by a
multiple of $x_i$ so that $y_j$ vanishes on it. This is possible
since $a_{ji}\ne0$. Replace the last row by $x_j/a_{ij}$.
Its coefficient on the previous last row is one, by applying $y_i$.
Both operations are lower unitriangular. Then a common right matrix of
determinant one takes the first rows to $d_x e_1,e_2,e_3$, since the
two ordered triples have the same determinant. The resulting frames
are precisely \eqref{r20:gauge} with $d=d_x,b_{ij}=a_{ij}$, by
uniqueness of the middle rows and by the prescribed pairings.

The six elements $d_x,a_{ij}$ with $(i,j)\ne(3,1)$ and $i\ne j$ are
algebraically independent over $K(z)$ and, at any invariant valuation,
carry the Gauss norm over that field. To see this, under diagonal left
multiplication the first rows scale by arbitrary $s_i$ and the
forms by independent $t_i$, using diagonal entries
$(s_i,t_i/s_i,1/t_i)$. The monomials in question have characters
$s_1s_2s_3$ and $t_i s_j$. The five edges $(i,j)$ join the six
symbols $t_i,s_j$ in a tree, so their exponent vectors are independent
by successively removing leaves. The determinant vector has unequal
total exponents on the two sides and adds one independent vector.
Thus distinct monomials have distinct weights. Since $z$ is fixed,
each term of any finite Laurent sum with coefficients in $K(z)$
is a constant linear combination of diagonal translates of the sum,
by linear independence of torus characters and interpolation.
This excludes a polynomial relation and gives the Gauss equality
by invariance and the ultrametric inequality.

Suppose now that an invariant valuation realizes our data. The
middle-row correction just used has coefficient of norm one,
since the swap of the first two rows at $i$ preserves the norm
of $y_j(x_i)$. In the original frame the coefficients of
$x_j/a_{ij}$ are integral, since each determinant replacing a
row of the frame by $x_j$ has norm $A_{ij}$ by signed permutations
at $i$. The normalized triple therefore differs from the generic
one by integral lower unitriangular matrices with integral inverses,
followed by the common right change of coordinates.

For clarity, if $W$ is any finite-dimensional translation module
of regular functions, the matrix of a lower unitriangular translation
on $W$ is polynomial in its lower entries, with coefficients in $K$.
It and its inverse are integral for the transformations just used.
Consequently the maximum of the norms of a basis of $W$ evaluated
on the generic triple is unchanged upon normalization. The common
right change has no effect on any function on $X$. Take $W$ to be
the span of the translates of $a$, with a basis of such translates.
The maximum before normalization is $|a|$ by invariance. After
normalization it is $M_h(a)$ by the Gauss equality above. This proves
necessity and uniqueness on all regular functions and hence on $L$.

Conversely $M_h$ is a multiplicative norm on $K[X]$. Indeed, for
nonzero $a$ its translate function on $P_{K'}$ is nonzero by
transitivity after field extension. Divide its expansion in the
chosen constant basis by a coefficient of maximal norm. Reduction
gives a nonzero regular function on $P$ over the residue field.
For any two such functions there is a common constant point where
both reductions are nonzero, by geometric irreducibility and density
of $P(K)$ after extension of scalars. The latter follows by expanding
each finite list of coefficients in a $K$-basis of their span.
The two maxima thus occur together, proving multiplicativity.
The ultrametric inequality and invariance follow directly from the
definition. Pass to the fraction field. The identity translate
attains all bounds in \eqref{r20:fincheck}, so the resulting norm
has the specified edge and determinant values. For every $a\in K$,
the identity translate gives
\[
 M_h(U-aV)\ge |z-a|\, A_{13}A_{32}A_{21}.
\]
Writing $U-aV=(U-cV)+(c-a)V$ gives the reverse bound since
$|z-a|=\max(\rho,|c-a|)$. Factorization into linear factors now
recovers the entire norm on $K(z)$. Finally
Proposition~\ref{p:invval} supplies a character over each $f$.
\end{proof}

\subsection{A family on which saturation is attained}

The radius can detect uniqueness even at a nontrivial scalar
valuation. It can also show exactly where this particular argument
loses force.

\begin{ex}[Equal pair norms and a moving triple ratio]\label{r20:example}
Let $s>1$, $c\in K\setminus\{0,-1\}$ and $0<\rho\le1$.
Give $K(z)$ the Gauss norm centered at $c$ of radius $\rho$.
Invariant valuations restricting to this norm with
\[
 A_{ij}=s^2,\qquad D_x=D_y=s^3
\]
exist exactly when $\rho\ge s^{-1}$. At $\rho=s^{-1}$ every ordinary
character has a unique lift with these data.
\end{ex}
\begin{proof}
Formula~\eqref{r20:r3} gives $R(z)=s^{-1}$, because $|z|=1$.
Necessity follows by Lemma~\ref{r20:sep}. For sufficiency adjoin a
Gauss variable $u$ of norm $s$. First use $X_i=e_i$ in
\eqref{r20:gauge}, with all six off-diagonal entries equal to one
except $b_{31}=z$. The frames have integral entries since $z$ is
a unit and the equations involve division only by units. The
determinants of the first rows and of the forms are $1$ and $1+z$,
both units. Now multiply each frame on the left by
$\operatorname{diag}(u,1,u^{-1})$. In the orbit norm construction
of the preceding proof the largest possible norm of each row or
each exterior square of two rows is $s$. This bounds every
translated pairing by $s^2$ and every translated determinant by
$s^3$, and the identity attains the bounds. In each translated
pairing the leading contribution uses the original first two rows
for the form and the first row for the vector. Every other term
has norm at most $s$. The two cyclic products have the same leading
scalar multiplier at each translation, since each uses each
form and each vector once. Therefore the translated difference
$U-cV$ has norm at most $\max(s^6\rho,s^5)=s^6\rho$ for
$\rho\ge s^{-1}$. As in the preceding proof this recovers the
prescribed norm on the ratio. Theorem~\ref{r20:finite} gives
uniqueness of the valuation and Corollary~\ref{r20:contract} gives
uniqueness of the lift at equality.
\end{proof}

In this family the data on every pair of sites stay fixed. Indeed
the maximum entry and maximum two-row minor norms of a relative
matrix are given by the two opposite incidences, by signed permutations
of rows and the cofactor formula. Proposition~\ref{p:hc} therefore
fixes the two-site restrictions. In contrast, at $\rho=s^{-1}$
different centers $c$ give different invariant valuations and hence
different characters for each fixed $f$. This separates loss of
information in the pair tests from uniqueness after retaining the
scalar valuation. For $R(z)<\rho$ the contraction alone does not
settle uniqueness.

\begin{proof}[Proof of Theorem~\ref{r20:CS}]
Theorem~\ref{r20:jets} with $d=1$ and Corollary~\ref{r20:contract}
give the assertions on the fiber. Proposition~\ref{r20:radius} and
Theorem~\ref{r20:finite} give the scalar tests at three sites.
\end{proof}

\section{Simultaneous translations and configurations of flags}\label{fl21:sec}

Separate commuting motions are convenient for interpolation. For a
simple group they can be scarce. We first give a criterion involving
one orbit of tuples, then apply it where the motions of the coordinates
share a projective frame. We use the notation of Section~\ref{r20:sec}.

\begin{prop}[Interpolation on the residue orbit]\label{fl21:dense}
Write $E=K(z_1,\ldots,z_d)$ with algebraically independent coordinates.
For each $i$ take $u_i\in L^\times$ with
$|p z_i-z_i|\le |u_i|$ for all $p\in P(K)$. If
\[
  \left\{\left(\overline{(p z_i-z_i)/u_i}\right)_{i=1}^d:
          p\in P(K)\right\}
\]
is Zariski dense in affine space over the residue field, then
$R_i=|u_i|$ are the full radii. The conclusions of
Theorem~\ref{r20:jets} and, under its Gauss hypothesis,
Corollary~\ref{r20:contract} hold with these radii.
\end{prop}
\begin{proof}
No coordinate vanishes throughout a dense set. For a degree box
$0\le I\le b$, evaluations on the set span the dual of the
corresponding polynomial space. Otherwise a nonzero polynomial
vanishes on the set. Choose $N(b)$ evaluations forming a basis.
Their matrix on monomials lifts to a matrix over the valuation
ring with unit determinant. Its inverse is integral by the adjugate
formula. Apply that inverse to the translated arrays as in the
proof of Theorem~\ref{r20:jets}. It expresses each
$u^I(D_I A)(z)$ with at most $N(b)$ integral scalar coefficients.
The upper estimate needs only the assumed inequalities. These are
exactly the two estimates used in that proof, also for every
tensor power. The homotopy in Corollary~\ref{r20:contract} uses
only the resulting retraction formula and the joint Gauss property.
\end{proof}

\subsection{Many sites and unequal gaps}
Use Laurent series in $t^{1/m}$ with rational functions of the
generic matrix entries and roots of their determinants as coefficients.
Divide each frame by an $m$th root of its determinant, using
$\mathrm{SL}_m\times\mathbb G_m\to\mathrm{GL}_m$, $(s,c)\mapsto cs$
for the constant matrices. Left translation acts on the coefficient
field, preserving the valuation. Evaluation on $L$ is injective since
the left special linear factors vary freely at fixed $h_i,t$.
Scalar normalization leaves row flags unchanged.

If $k\ge m+1$ take the unique projectivity sending the first
$m+1$ lines to the coordinate points and the all-ones point.
This is rational by rescaling the first $m$ basis vectors using
the last point. Take affine coordinates for each extra line
and big cell coordinates for every refining flag on the quotient
by its line, in rational local bases. These freely generate $E$
by unique rational reconstruction of the normalized configuration.
For $k<m+1$ use Proposition~\ref{p:flagfield}. When $E=K$, existence
and the Borel test already give a singleton.

\begin{lem}[Motion of the normalized configuration]\label{fl21:motion}
The absolute value on $E$ is trivial. The translates satisfy
Proposition~\ref{fl21:dense} with the stated radii.
\end{lem}
\begin{proof}
In the row basis of $h_i$, at positive gap the line is
$[1:t^{a_i}v_i]$ with $v_i$ the tail of the first row of $p_i g_i$
divided by its leading entry. Eliminate the first entry in the
other rows and divide them by $t^{a_i}$. The lower block is the
Schur complement in $p_i g_i$. Its row flag gives the residual
refinement. This flag and $v_i$ vary independently over the
coefficient field. Take lower left column zero, prescribe the
block and $v_i$, and scale the first row to give determinant
$\det g_i$. At zero gap the full flag moves freely. Generic
independent $h_i$ give algebraically independent residues of the
quotient coordinates, also after any constant translation.

If $k<m+1$, fix all residual lines and vary all refinements.
This dominates the quotient since general tuples of at most
$m+1$ lines form one projective orbit. Otherwise each extra
line in the normalized frame changes by order at least $a_i$,
since the first $m+1$ gaps are at least $a_i$ and the formula
for the frame is regular at the generic reduction. Hold those
first lines fixed even at higher orders. For a positive extra
gap the change of order $a_i$ is the invertible differential of
the residual projectivity applied to the change of $v_i$.
For a zero gap the extra line moves freely. All residual
refinements remain independent given these choices. Hence the
leading changes dominate affine space.

These changes divided by the indicated powers of $t$ reduce to
rational functions of the translating matrices over the coefficient
field. Constant $K$-points are dense even over that field, by
expanding coefficients in a $K$-basis. For each coordinate take
one difference with nonzero leading change as $u_i\in L$.
This merely rescales residue coordinates and yields density also
over the smaller residue field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fl21:main}]
Triviality gives a joint Gauss norm with radii one. Apply
Proposition~\ref{fl21:dense} and Lemma~\ref{fl21:motion}.
When the gaps beyond the frame all vanish, saturation gives
uniqueness. The smaller radii in other cases do not by themselves
imply nonuniqueness.
\end{proof}

\section{A quadratic test and maximal fibers on finite covers}\label{univ26:sec}

An extension theorem gives surjectivity of restriction, as in
\cite[Lemma~2.38]{ZhouCut} for ordinary characters. Galois descent
bounds the size of a fiber by the degree. We ask when the bound
can be attained. We use the Gauss coefficient method of
\cite[Proposition~2.5]{Sim} and the block interpolation of
Theorem~\ref{t:powerfield8}, building on \cite{VZ}. The key is to put one exceptional argument and
all of its conjugates in the same valued field. Their differences
will be Gauss variables over the field of the exceptional argument,
even though the differences need not be independent of one another.

\subsection{Separating conjugates by a single array}

Write $\widetilde L$ for the residue field of a valued field $L$,
including $L$ itself for the trivial norm. Write $\mathcal X_1(L)$
for the space of integral characters with the prescribed scalar
norm in our fixed arity. All fields in this section have trivially
valued $\overline\Q$. For a singleton cut $i$ we use $C_i$ also
over $L$ for the unique lift of its ordinary rank, given by
Theorem~\ref{t:cutrigidity}.

\begin{lem}[One exceptional argument]\label{univ26:separate}
Suppose $F(z)\subset L$ with $z$ a unit Gauss variable over $F$.
Let $Q$ on $F(z)$ restrict to $P$ on $F$ and suppose that a
polynomial array $A$ over $F$ satisfies
\[
       Q(A(z)) < (\mathcal G_1P)(A(z)).
\]
There is a single extension $q$ of $Q$ to $L$ such that
\[
 q(A(z+d))=(\mathcal G_1P)(A(z))
\]
for every unit $d\in L$ whose residue is transcendental over
$\widetilde{F(z)}$.
\end{lem}

\begin{proof}
Take a valued algebraic closure of $L$ and let $D$ be the relative
algebraic closure of $F(z)$ there. Extend $Q$ to $Q_D$ by
Theorem~\ref{t:motextension}. Take the greatest extension from
$D$ to the ambient algebraic closure by
Corollary~\ref{c:generalmax7}, then restrict to $L$. This defines
$q$ before any $d$ has been chosen.

The residue extension $\widetilde D/\widetilde{F(z)}$ is algebraic.
Indeed an integral element algebraic over $F(z)$ satisfies a
polynomial over its valuation ring with at least one unit
coefficient, by scaling. Reduction gives the assertion. Thus $d$
is a unit Gauss variable over $D$, by reducing a polynomial after
division by a coefficient of greatest norm. On $D(d)$ our
extension is $\mathcal G_1Q_D$ by compatibility with restriction.
Translation of $d$ by $z$ is isometric in both directions and
fixes $D$, so preserves this greatest extension. Its value on
$A(d)$ is the greatest Gauss value from $P$ by the coefficient
formula \eqref{eq:gausserror}. This proves the claim.
\end{proof}

We use two choices for the base $B$. For the valued question take
$B=H$ as in Theorem~\ref{univ26:main}. For the ordinary question
take $B=K_*$ and give all fields the trivial norm. In either case
$B$ contains a trivially valued algebraically closed field of
constants $B_0$ mapping isomorphically onto $\widetilde B$, namely
$\C$ or $K_*$. Its transcendence degree over $\Q$ is infinite.

\begin{thm}[Finite groups acting on residues]\label{univ26:finite}
Let $L/B$ be any valued extension in the chosen setting. Let a
finite group $G$ of order greater than one act by isometric
$B$-automorphisms of $L$, faithfully on $\widetilde L$. If the
corresponding universal uniqueness assertion fails, every
neighborhood of $C_i$ in $\mathcal X_1(L)$ contains an entire
fiber over $L^G$ of size $|G|$. Over the same point on $L^G$,
the fibers on all $L^U$, $U\le G$, then have size $[G:U]$.
The restriction maps between them are the natural maps of
coset spaces $U\backslash G$.
\end{thm}

\begin{proof}
We first obtain a witness $Q$ as in Lemma~\ref{univ26:separate}
on an abstract unit Gauss field $F(z)$, where $F$ has finite
transcendence degree over $\Q$. In the valued setting
Corollary~\ref{c:count7} supplies a point moved by $z\mapsto 2z$.
In the ordinary setting use Theorem~\ref{t:fieldccc} to get a
nongreatest point over a countable algebraically closed field.
It is moved by doubling, since otherwise interpolation on the
distinct powers of two would force greatestness by
Lemma~\ref{l:extdilate}. Restrict to the algebraic closure in the
coefficient field of the finitely many coefficients needed to
witness this movement over $\overline\Q$. In both cases a moved
point differs from the greatest one, which is fixed by doubling.
Clear denominators to obtain the strict polynomial inequality of
the lemma.

For each $0<s\le1$ replace $Q$ by $I_s Q$ from
Theorem~\ref{t:powerfield8}, using the specified cut $i$. This
changes the norm on $F$ to its $s$th power and leaves the radius
of $z$ equal to one. The new point is still moved by doubling.
Indeed the block projections are rational, so interpolation
commutes with doubling and is injective. A separating polynomial
array may now depend on $s$. Embed the rescaled $F$ isometrically
into $B$, using the Hahn embedding of
Section~\ref{s:hahnfield8} in the valued case and a transcendence
basis in the ordinary case. The image residue field
$\widetilde F$ has finite transcendence degree over $\Q$, since
algebraically independent residues lift to algebraically
independent elements.

Choose $\bar y\in\widetilde L$ with trivial stabilizer in $G$.
The fixed subspaces of the nonidentity elements are finitely many
proper linear subspaces over the infinite field $B_0$ and cannot
cover $\widetilde L$. For $g\ne1$ put
$\bar d_g=g\bar y-\bar y$. Each $\bar d_g$ is transcendental over
$B_0$. Otherwise it belongs to $B_0$ by algebraic closedness, and
summing its translates under the powers of $g$ would give
$\operatorname{ord}(g)\bar d_g=0$, contrary to characteristic zero
and the choice of $\bar y$.

Choose $c\in B_0$ transcendental over
$\widetilde F(\bar y,(\bar d_g)_{g\ne1})$, possible by finite
transcendence degree of that field. Lift $\bar y$ to a unit
$y\in L$ and realize $z=c+y$. Its residue is transcendental
over $\widetilde F$, so this embeds the required Gauss field.
Moreover $\widetilde{F(z)}=\widetilde F(c+\bar y)$ by reducing
fractions in the Gauss coordinate. For each $g\ne1$ the pair
$\bar d_g,c+\bar y$ is algebraically independent over
$\widetilde F$, first by transcendence of $\bar d_g$ and then
by the choice of $c$. Apply Lemma~\ref{univ26:separate} with
$d_g=gy-y$. The resulting character $q_s$ has strictly smaller
value on $A(z)$ than on each $A(gz)$ with $g\ne1$. Its stabilizer
is therefore trivial.

By Theorem~\ref{t:extgalois} this orbit is the entire fiber over
$L^G$, using the common restriction to $\overline\Q$. Applying the
same theorem to $L/L^U$ identifies the intermediate fiber with
$U\backslash G$, since every intermediate character extends to
$L$ by Theorem~\ref{t:motextension}. The identifications use
$g\mapsto gq_s$ throughout. Finally each orbit point restricts
on $\overline\Q$ to $I_s(Q|_{\overline\Q})$, which tends to the
ordinary singleton rank as $s\downarrow0$. By compactness and
Theorem~\ref{t:cutrigidity} every cluster point is $C_i$.
Hence the entire orbit lies in the prescribed neighborhood for
small enough $s$.
\end{proof}

For example, any finite group acts faithfully on residues by
permuting independent unit Gauss coordinates indexed by its
regular action. The previous result also applies directly to a
given extension with the stated action. In particular, for every
proper inclusion $U<V$ of subgroups, injectivity from $L^U$ to
$L^V$ on a neighborhood of $C_i$ would suffice for universal
uniqueness. Indeed the constructed points restrict continuously
to those fields and the two intermediate cardinalities differ.

\begin{proof}[Proof of Theorem~\ref{univ26:main}]
Universal uniqueness gives injectivity by restriction to
$\overline\Q$. Conversely put $L=B(Z)$ and $y=Z$. The argument
of Theorem~\ref{univ26:finite} works simultaneously for all
$Z\mapsto\zeta Z$ with $\zeta$ any root of unity. In fact every
residue difference is $(\zeta-1)\bar Z$, and all these differences
belong to $\widetilde F(\bar Z)$ since $F$ contains
$\overline\Q$. Thus a single $c$ works at each $s$ and the lemma
gives a single character. Its orbit under each group of $m$th
roots of unity has size $m$ and is the full fiber over $B(Z^m)$.
The same compactness argument applies to the union of these
orbits as $s\downarrow0$, since their restrictions to
$\overline\Q$ agree. Taking $m=2$ proves the local test.
\end{proof}

\subsection{Effective stabilizers at a prescribed vector of radii}

For the next test the constant field $K$ is any trivially valued
algebraically closed field of characteristic zero. Use Gauss
variables $T=(T_1,\ldots,T_D)$ with logarithmic radii
$x\in\R^D$. Fix $f\in\cD_k(K)$ and write
$P=\mathcal G_{\exp x}f$. Recall from Theorem~\ref{t:locus8}
that a primitive witness is an extension $Q\ne P$ agreeing
with $P$ on every monomial field of rank less than $D$. The
torus $(K^\times)^D$ acts by substitutions $T\mapsto cT$
coordinatewise.

\begin{prop}[An explicit bound on the stabilizer]\label{univ26:bound}
Suppose a primitive witness $Q$ has
$Q(A)\le e^{-\epsilon}P(A)$ on a nonzero polynomial array of
degree at most $b$ in each variable, where $\epsilon>0$.
Choose any integer $n\ge1$ with
$(nb+1)^{2D}<e^{n\epsilon}$. The stabilizer $S$ of $Q$ in the
torus is finite, with
\[
                  |S|\le D^{D/2}(nb)^D .
\]
More precisely, its annihilator in $\Z^D$ contains $D$ linearly
independent differences of exponents occurring in $A^{\bp n}$.
\end{prop}

\begin{proof}
Partition the exponents of the power according to equality of
the functions $c\mapsto c^a$ on $S$. Denote the corresponding
partial sums of the power by $B_1,\ldots,B_h$, with
$h\le(nb+1)^D$. Distinct group characters are linearly
independent over $K$. Indeed a shortest dependence, translated
by an element distinguishing two terms and then subtracted from
a suitable multiple of itself, would give a shorter one. Thus
$h$ evaluations on $S$ give an invertible matrix. Inverting it
expresses each $B_j$ as a linear combination over $K$ of $h$
translates of the power, so $Q(B_j)\le hQ(A)^n$.

Let $M$ be the lattice generated by the differences within these
classes. If its rank were below $D$, factoring a monomial from
each $B_j$ would give an array over $K(T^M)$. The scalar norm is
fixed, hence $P(B_j)=Q(B_j)$ by primitivity. Subadditivity gives
\[
   P(A)^n\le\sum_j P(B_j)\le h^2 Q(A)^n<P(A)^n,
\]
a contradiction. Choose $D$ independent differences as the rows
of a matrix $V$. Each entry has absolute value at most $nb$.
The group $S$ is contained in the kernel of the monomial map
given by $V$. By Smith normal form this kernel has order
$|\det V|$, bounded as claimed by Hadamard's inequality.
\end{proof}

The bound allows a single power substitution to remove every
stabilizer of a given witness. Interpolation then restores the
original radii. This second step may change the character on
constants, a point essential to the quantifiers below.

\begin{thm}[Power maps at fixed radii]\label{univ26:powers}
Fix a primitive witness at $x$ for $f$ in dimension $D$.
For every positive multiple $N$ of the exponent of its stabilizer
$S$ in Proposition~\ref{univ26:bound}, there is a primitive
witness at the same $x$ for $I_{1/N}f$ with trivial torus
stabilizer. Its fiber over $K(T^M)$ has size $[\Z^D:M]$
simultaneously for every full-rank sublattice $M\le\Z^D$.
These characters can be chosen arbitrarily close to any one
singleton cut rank by taking $N$ large and using that cut.
\end{thm}

\begin{proof}
Restrict $Q$ to $U_j=T_j^N$. The logarithmic radii become $Nx$.
The restriction is still greatest on every monomial field of
rank below $D$. Suppose that $c$ fixes the restriction, and choose
$a$ with $a_j^N=c_j$. Then $Q$ and its pullback by $T\mapsto aT$
agree on $K(U)$. By Theorem~\ref{t:extgalois} they differ by
an element of $\mu_N(K)^D$. Hence
$a\in S\mu_N(K)^D=\mu_N(K)^D$, proving $c=1$. In particular
the restriction cannot be greatest.

Apply $I_{1/N}$ and rename $U$ as $T$. Injectivity and equivariance
in Theorem~\ref{t:powerfield8} preserve the trivial stabilizer.
On each smaller monomial field the original restriction was
invariant under all dilations in its own coordinates. Interpolation
commutes with field restriction by its rational block formula and
preserves this invariance. Such invariance implies greatestness:
interpolate each power on a product of grids of distinct nonzero
constants, with $nb+1$ values per variable for degree bound $b$
before taking the power. Every weighted coefficient value is at
most $(nb+1)^D$ times the value of the power, as one recovers the
coefficient times its monomial by interpolation. Now use
\eqref{eq:gausserror} and take roots. Thus the witness remains
primitive. For full-rank $M$, Smith normal form gives a Galois
extension with group the torus elements annihilating $M$ and
order $[\Z^D:M]$. Galois descent gives the asserted fiber.
Finally the restriction to constants tends to the singleton
rank, so compactness and cut rigidity give convergence as before.
\end{proof}

For fixed radii a squaring map already detects ambiguity of the lift.

\begin{cor}[One squaring test for any fixed radii]\label{univ26:square}
For fixed $K,D,x$ the following are equivalent.
\begin{enumerate}
\item Every ordinary character over $K$ has a unique lift at $x$.
\item Restriction to $K(T_1^2,\ldots,T_D^2)$ is injective on
some neighborhood of one singleton cut rank in
$\mathcal X_1(K(T))$ at $x$.
\end{enumerate}
If the first condition fails and a witness first differs from
the greatest lift on a monomial field of rank $d$, there are
characters arbitrarily close to each singleton cut rank whose
fibers over $K(T_1^m,\ldots,T_D^m)$ have exactly $m^d$ points
simultaneously for all $m\ge2$.
\end{cor}

\begin{proof}
The forward implication follows by restriction to $K$. In the
other direction take a lattice of minimum rank $d$ for the
given witness and replace it by its saturation, namely the
intersection of its rational span with $\Z^D$. The strict
difference persists, and all smaller ranks still give agreement.
Extend a basis of this saturated lattice to an integral basis
of $\Z^D$ and use the resulting monomial coordinates. Apply
Theorem~\ref{univ26:powers} to the first $d$ coordinates, then
take the greatest Gauss extension in the remaining coordinates.
It is invariant under all dilations of the remaining coordinates,
and a stabilizing dilation must be trivial on the first $d$ by
restriction. The change of basis preserves $m\Z^D$, so the
orbit under $\mu_m(K)^D$ has size $m^d$ in the original
coordinates as well. Apply Theorem~\ref{t:extgalois} and use
convergence on constants as above.
\end{proof}

\subsection{Curves and prices with degrees}

For a curve with nontrivial norm the radius itself can be
prescribed independently of the initial witness. This conclusion
uses the freedom to vary the ordinary character.

\begin{cor}[Sharp alternative on a rank interpolation path]\label{univ26:curve}
Suppose $f$ has two lifts at some single radius $0<r_0<1$.
Fix any singleton cut for the interpolation. For each prescribed
$0<r<1$ the set of parameters $s\in(0,1]$ for which $I_s f$
has more than one lift at $r$ is countable and dense. For any prescribed prime $p$, on a dense subset of
these parameters a single lift has fibers of size $m$ over
$K(T^m)$ simultaneously for every $m$ prime to $p$. On a
sequence tending to zero one can include every $m\ge2$.
\end{cor}

\begin{proof}
Countability is Theorem~\ref{t:pathfield8}. Choose a nongreatest
lift at $r_0$, with stabilizer of order $h$ by
Lemma~\ref{l:extdilate}. Restriction along the $h$th power gives
trivial stabilizer at $r_0^h$ by the first paragraph of the
proof of Theorem~\ref{univ26:powers}. For $b=p^j$ with $j\ge0$,
extend this point along the $b$th power to $r_0^{h/b}$ by
Theorem~\ref{t:motextension}. Every stabilizing dilation upstairs
has $b$th power one by restriction. Restrict now along the $a$th
power for any integer $a\ge1$. The resulting stabilizer is the
image of the preceding one under $c\mapsto c^a$. Indeed every
dilation downstairs lifts to a dilation upstairs, and if the
downstairs character is fixed, one may correct the lifted dilation
by an $a$th root of unity by Theorem~\ref{t:extgalois}.
The stabilizer is thus still a subgroup of $\mu_b(K)$.

Whenever $s=b\log r/(ha\log r_0)\le1$, apply $I_s$. This returns
the radius to $r$ and preserves the stabilizer. Its intersection
with $\mu_m(K)$ is trivial for $p\nmid m$, so Galois descent
gives exactly $m$ points. The ratios $p^j/a$ are dense in the
positive reals, by taking $a$ to be the ceiling of $p^j$ divided
by the desired ratio. Taking $j=0$ and letting $a$ increase
gives the last assertion.
\end{proof}

There is a direct consequence for the degree constructions.
In the graded setting of Theorem~\mbox{A~\cite{companion1}}
fix the degree potential and use ordinary fields. For the
filtered free lattices of the integral filtered character
theorem in \cite[\S21]{companion3}, fix the nonnegative vector
of tilts and use valued fields. In each case the preceding
restriction fibers are unchanged when the corresponding
degree data are retained. Indeed the block formula commutes
with scalar extension: direct sums and projections to the
degree summands extend, and a chosen integral splitting extends
to an integral splitting with the same degrees. Restriction
to degree-zero objects recovers the original character, while
line states recover the fixed potential or tilts. Thus the two
classifications identify the restriction maps as well as their
domains. This assertion concerns the full characters. A single
degree block or a single prescribed mean need not determine them.

These tests leave open whether a witness exists. In particular
the change from $f$ to $I_{1/N}f$ in Theorem~\ref{univ26:powers}
cannot be discarded on the basis of the argument. The local
quadratic test and the effective bound give necessary consequences
of a failure, without providing one.

\section{Fixed base characters and two finite-dimensional fibers}
\label{r30fx:sec}
We now hold the base character fixed when passing to cyclic covers. Two finite-dimensional examples then distinguish ambiguities in scalar data from those due to the allowed maps.

\subsection{All cyclic covers without changing the base character}
Theorem~\ref{univ26:powers} changes the prescribed character
on constants. A change of centre avoids this when the Gauss
radius belongs to the value group of the base.

Let $B$ be a nonarchimedean field containing a trivially valued
algebraically closed subfield $K$ of characteristic zero. Fix
an integral character $P$ on $B$, give $z$ unit Gauss radius
and let $\mathcal X(P)$ consist of the extensions to $B(z)$
at this norm, with greatest point $G=\mathcal G_1P$.

\begin{thm}[Projective stabilizers and a fixed-base test]
\label{r30fx:fixed}
For $Q\ne G$ in $\mathcal X(P)$ choose a polynomial array
$A$ of degree $b$ and $n\ge1$ with
\[
             (nb+1)^2 Q(A)^n<G(A)^n .
\]
The stabilizer of $Q$ in $\mathrm{PGL}_2(K)$ has at most $nb$
elements. Except at most $nb-1$ centres $c\in K$, the fiber
of $Q$ over $B((z-c)^m)$ has exactly $m$ points simultaneously
for all $m\ge2$. Given such a nonmaximal point, every neighborhood of $G$ contains a point
and all its fibers over $B(z^m)$, of size $m$ for every $m\ge2$.
Consequently uniqueness for this particular $P$ is equivalent
to injectivity of restriction to $B(z^2)$ on some neighborhood
of $G$ in its fiber.
\end{thm}
\begin{proof}
A witness exists by greatestness and clearing denominators.
Projectivities $h$ over $K$ preserve the Gauss norm, and
distinct nodes $hz$ have distinct residues by transcendence.
For a polynomial array $D$ of degree $b'$ and $a<G(D)$ choose
$N$ with $(Nb'+1)^2 a^N<G(D)^N$. At most $Nb'$ projectivities
can have $Q(D(hz))\le a$. Otherwise the Vandermonde matrix on
$Nb'+1$ such nodes has integral inverse. Recovering the
coefficients of $D^{\bp N}$ gives each of them $P$-value at
most $(Nb'+1)a^N$, contradicting \eqref{eq:gausserror}.
This proves the stabilizer bound and convergence of
$Q\circ h$ to $G$ as $h$ leaves finite sets, using the fixed
norms of denominators.

Each nonidentity homothety $z\mapsto c+\zeta(z-c)$ fixes
just one finite centre. At most $nb-1$ centres can have a
nontrivial stabilizing homothety. Apply Galois descent,
Theorem~\ref{t:extgalois}, to the cyclic groups at every
other centre. All conjugations fix $B$ and $P$. Finally
take $Q_c(D)=Q(D(z-c))$. Its translates under all roots of
unity evaluate at $\zeta(z-c)$, distinct projectivities for
distinct pairs $(\zeta,c)$. Hence convergence is uniform
over the union of these orbits as $c$ leaves finite sets.
Conjugating a dilation back to $Q$ gives the homothety
about $c$. Taking $m=2$ proves the test.
\end{proof}

Rescaling covers every radius in $|B^\times|$. In the ordinary
case of Section~\ref{new:uni}, if $d(f)=d<\infty$ over
algebraically closed $K$, take $B=K(T_1,\ldots,T_{d-1})$.
The extension $P$ of $f$ to $B$ is unique. Thus already in
the first dimension of failure the cyclic fibers can be
made simultaneously maximal near the greatest extension of
the same $f$. We do not establish that $d(f)$ is ever finite.

\subsection{A complete scalar fiber for three equal pair positions}

Use $A_{ij},D_x,D_y,z,U,V$ of Proposition~\ref{r20:radius}
for $\mathrm{SL}_3$ on three sites over algebraically closed
$K$ of characteristic zero. Fix an ordinary $f$, $s>1$,
$a=\log s$ and impose $A_{ij}=s^2$ for all $i\ne j$.
This fixes all proper restrictions. Indeed the two opposite
incidences give the largest entry and largest two-row minor
norms of a relative matrix, so its elementary factors have
norms $s^2,1,s^{-2}$. Normalize the two active frames to
a diagonal and the identity as in Proposition~\ref{p:hc}.
In a simple decomposition, invariance pairs only dual simples
by Schur's lemma. In dual weight bases there are matching
labels on both active sites, each carrying a constant array
on the multiplicities and the trivial leg, times a scalar
determined in norm by the position. In a power project one
active leg by label counts. On each piece the scalar is common
and the rest is a constant array valued by $f$. The largest
piece value bounds the power value below and bounds it above
after multiplication by the polynomial number of count lists.
Taking roots proves the assertion even for arbitrary multiplicity
of the trivial representation. The exterior wires recover the
positions by Proposition~\ref{p:hc}.

Put $\delta=\log(D_x/s^3)$ and $h_c=-\log|z-c|$ for
$c\in K^\times$. Since $|z|=1$, at most one height is positive.

\begin{thm}[Scalar parameters and simultaneous deformation]
\label{r30fx:triangle}
The scalar image of this proper-restriction fiber is
homeomorphic to the following compact set in the product topology:
\begin{equation}\label{r30fx:domain}
 \begin{gathered}
 -a\le\delta\le a,\qquad h_c\ge0,\qquad h_c h_{c'}=0
                                       \quad(c\ne c'),\\
 h_c\le a-|\delta|\quad(c\ne-1),\qquad h_{-1}\le a-\delta .
 \end{gathered}
\end{equation}
Here $D_y=s^3e^{-\delta-h_{-1}}$. The character fiber strongly
deformation retracts, preserving its scalar valuation, onto
a section of this set. In particular it is contractible.
With $D_x=D_y=s^3$ the retract has one interval of length $a$
per $c\in K^\times\setminus\{-1\}$, joined at their origins,
with all but finitely many entire intervals in each neighborhood
of the origin.
\end{thm}
\begin{proof}
The determinant identity gives $D_y$. Put $h=\max_c h_c$,
$\rho=e^{-h}$. By \eqref{r20:r3} and Lemma~\ref{r20:sep},
\[
 R=s^{-1}\max(e^\delta,e^{-\delta-h_{-1}})\le\rho.
\]
For $h_{-1}=0$ this is $h\le a-|\delta|$.
For $h_{-1}>0$ it is $\delta\ge-a$, $h\le a-\delta$.

To realize the data give $z$ the Gauss norm centered at the
positive-height centre with radius $\rho$, using the trivial
norm if all heights vanish. Start with \eqref{r20:gauge} with
first rows $e_i$, off-diagonal pairings one except $b_{31}=z$,
and first determinant one. Entries and inverses are integral,
since the equations only divide by units. Adjoin independent
Gauss variables $u,v$ with $|u|=s e^{\delta/3}$,
$|v|=s e^{-\delta/3}$ and multiply all frames on the left by
$\operatorname{diag}(u,v/u,1/v)$. The successive smaller to
larger scaling ratios are
$r_x=s^{-1}e^{-\delta}$ and $r_y=s^{-1}e^\delta$.
Use the orbit norm of Theorem~\ref{r20:finite}. Every translated
row has norm at most $|u|$ and every two-row exterior product
has norm at most $|v|$. The identity attains the required
bounds for the incidences and $d_x$.

For $h_{-1}=0$ the identity also attains $|v|^3$ on $d_y$.
In each translated cyclic product the top contribution takes
the original first row and first exterior pair at every site.
Its multiplier is the same in both products. Every other term
is bounded by $s^6\max(r_x,r_y)\le s^6\rho$. Hence the orbit
norm of $U-cV$ is $s^6\rho$ at the chosen centre, attained at
the identity. With no positive height this works at every
centre with $\rho=1$. For $h_{-1}>0$ use cancellation in $d_y$
itself. Its leading contribution is bounded by $|v|^3\rho$
and the others by $|v|^3r_y\le|v|^3\rho$. The identity gives
equality. Thus $U+V=d_xd_y$ has orbit norm $s^6\rho$ even
when $r_x>\rho$. This explains the longer interval at $-1$.
Factorization into linear factors recovers the norm on $K(z)$.
Theorem~\ref{r20:finite} gives uniqueness of the valuation and
Proposition~\ref{p:invval} supplies characters.

The closed coordinate conditions give compactness. Each fixed
rational function of $z$ has continuous norm by factorization.
Orbit norms are continuous too. Each regular function requires
only finitely many translates, whose evaluations are Laurent
polynomials in $u,v$ over $K(z)$ with joint Gauss norm. This
proves the homeomorphism, taking fractions for valuations.

Let $q_*$ be the greatest Gauss lift of $f$ on $K(z)$.
On each branch it varies continuously by Lemma~\ref{l:gaussmax}.
For a polynomial array $A$ and the greatest lift $G$ at trivial
norm, $f(A(c))\le q_*(A)\le G(A)$ on the branch at $c$.
For the lower bound take the constant Taylor coefficient of
each power. For the upper bound increase the radius to one.
As $c$ leaves finite sets, $f(A(c))\to G(A)$ by Vandermonde
interpolation as in Theorem~\ref{r30fx:fixed} with constant
nodes. This gives continuity at the origin uniformly over
the remaining branches. Scalar denominators are continuous.
Theorem~\ref{th:boreltest} and Corollary~\ref{r20:contract}
therefore give a continuous greatest section.

For $0\le t\le1$ apply the Taylor operation of absolute radius
$\min(t,\rho)$ to $q=q_F$. It preserves admissibility since
$q$ is fixed by the operation of radius $R$ and composition
takes the larger radius (Proposition~\ref{p:extconvex} in the
centered coordinate). Although $\rho$ can be discontinuous,
on polynomial arrays the resulting evaluation is
\[
 \min\left\{q_*(A),\
 \lim_{n\to\infty}
  \left(\max_{0\le j\le n\deg A}
   t^j q\big((D_j A^{\bp n})(z)\big)\right)^{1/n}\right\}
\]
with $0^0=1$. Indeed the second term increases weakly in $t$
and reaches $q_*(A)$ at $t=\rho$. For larger $t$ it is still
defined by Gauss extension on $A(z+Y)$, without requiring the
substitution to preserve the original norm. The uniform logarithmic
error in \eqref{eq:gausserror} proves continuity on nonzero
arrays, including at zero radius by the constant term.
Divide by the original scalar norms for fractions and use
Theorem~\ref{th:boreltest}. This homotopy fixes the section
and ends there. The parameter set contracts by shrinking
all heights and then $\delta$ to zero.
\end{proof}

With $D_x=D_y=s^3$ each regular scalar test depends on only
finitely many centres by the Laurent expansion and factorization
above. Precisely $|K|$ such tests are needed for the scalar
data on this subspace, using all $U-cV$ for sufficiency.
This does not assert uniqueness after fixing the scalar data.

\subsection{Higher homology for one finite group scheme}

Let $K$ be algebraically closed of characteristic two, $E=K^2$,
$G=\alpha_2^2$ and $f$ any ordinary character of arity $k\ge2$.
Use the primitive operators $N_v$ of Theorem~\ref{new:tanflags}.
A complete flag is specified by a line $\ell=Ku$. Choose a
complementary vector $v$ and on $M[[t]]$ use the differential
$\partial=N_u+tN_v$. These are the cycle and boundary spaces
of the usual successive pages for the $t$-adic filtration:
\[
 \begin{aligned}
 Z_j(M)&=\{\bar x:\partial x\in t^j M[[t]]\},\\
 B_j(M)&=\{\overline{t^{1-j}\partial y}:
                      \partial y\in t^{j-1}M[[t]]\},\\
 H_{\ell,j}(M)&=Z_j(M)/B_j(M),\qquad j\ge1 .
 \end{aligned}
\]
Bars denote reduction modulo $t$, with $x,y$ ranging over
$M[[t]]$. Boundaries have closed lifts since $\partial^2=0$.
Changing the adapted basis multiplies the differential by a unit
and replaces $t$ by $bt/(a+ct)$ with $ab\ne0$. Neither changes
these spaces. Write $H_{\ell,\infty}$ for the eventual quotient,
which exists since cycles decrease and boundaries increase in
the finite-dimensional space $M$.

\begin{thm}[Infinitely many characters over the same marks]
\label{r30fx:pages}
Each $H_{\ell,j}$ is an additive strong symmetric monoidal
functor to vector spaces. Page one is homology along $\ell$,
and page two gives the complete flag character after applying
$f$. All the characters $F_{\ell,j}=f\circ H_{\ell,j}$
for $2\le j\le\infty$ are distinct and have exactly the same
values on all $C_{B_U}$ of Theorem~\ref{new:tanflags}.
Their closure is the one-point compactification of the disjoint
union over the lines of convergent sequences
$\{2,3,\ldots,\infty\}$. The added point has the same marks.
\end{thm}
\begin{proof}
Morphisms preserve the indicated subspaces. Tensoring lifts of
cycles gives a natural comparison. Tensoring a boundary
$t^{1-j}\partial y$ with a cycle lift $x$ gives a boundary
modulo $t$ by applying $t^{1-j}\partial$ to $y\otimes x$,
since the cross term belongs to $t(M\otimes M')[[t]]$.
To check bijectivity split each differential over $K[[t]]$
as zero lines and pairs $e\mapsto t^a e'\mapsto0$.
Indeed the kernel is a direct summand since the image is free.
Use Smith form for the image inside the kernel and lift the
resulting image basis. A pair survives in full for $a\ge j$
and gives zero for $a<j$. In the latter case a homotopy $s$
satisfies $\partial s+s\partial=t^a I$ also after tensoring
with any differential space, using $s\otimes1$ and characteristic
two. For a cycle lift $x$, the boundary obtained from
$y=t^{j-1-a}sx$ has reduction $\bar x$, as the error
$t^{-a}s\partial x$ vanishes modulo $t$. Thus the whole
product summand disappears. On surviving summands the product
differential is divisible by $t^j$ and the comparison is an
isomorphism. Coherence holds on representatives. For the
eventual quotient take a common large index on each finite
diagram.

At $j=2$ the lifting equations are
$N_u x_0=0$, $N_v x_0=N_u x_1$. Boundaries are
$\operatorname{im} N_u+N_v(\ker N_u)$, giving the asserted
iterated homology, compatibly with products.
Each proper quotient algebra $B_U$ already dies at this page
by Theorem~\ref{new:tanflags}, hence at every later one.
The algebra for $U=E$ is the unit.

For the fixed line use two copies of $K^n$ with $N_u,N_v$
mapping the first to the second by a nilpotent Jordan block
and the identity, respectively, and killing the second.
The pencil has $n-1$ unit Smith factors and last factor $t^n$
by its determinant and a unit minor. Its page has dimension
two for $j\le n$ and zero for $j>n$. A coevaluation wire
separates these cases. To distinguish lines, on $K\oplus E$
use $N_w(1)=w$, $N_w(E)=0$. On every page the remaining
space is $E/\ell$. The state sending the unit to a nonzero
$w\in E$, with other legs trivial, has value zero exactly
for $\ell=Kw$ and one otherwise.

It remains to verify the topology. For any finite collection
of modules the rank of $N_{(1,x)}$ is generically constant
in $x$, with finitely many exceptions. At each point of this
open set its generic nonzero maximal minor is a unit locally
(choose any minor nonzero there), so every nonzero Smith
factor of the local pencil is a unit. Thus all pages there
agree with the first, including on arrows. By choosing pivots
over $K(x)$ the ordinary array obtained by first homology
of any fixed state is rational in $x$ and specializes to the
correct array outside finitely many points. This follows
by solving for bases of kernels, images and their quotients,
and using the tensor comparison already proved.

For a polynomial array $A(x)$ the values $f(A(c))$ tend,
as $c$ leaves finite sets, to the greatest ordinary value
over $K(x)$. Indeed expand its $n$th power into coefficients.
The upper bound is the coefficient maximum times $n\deg A+1$,
and interpolation on that many distinct constants gives the
reverse estimate for their maximum. Take roots and use the
ordinary coefficient formula of Section~\ref{r19:field},
which works in positive characteristic. Clearing denominators
handles rational arrays. Hence all pages converge uniformly
in the index as the line leaves finite sets, to the character
of generic homology followed by the greatest ordinary lift.
The preceding one-leg states all have value one there, so it
is new. For a fixed line convergence to page infinity is
eventual on each state. This gives a continuous injection
of the stated compactification into the Hausdorff spectrum
and proves the closure assertion.
\end{proof}

Thus a single finite scheme has an infinite sequence over
each complete flag even with all the indicated multiplication
tests fixed. We have classified the closure of this family,
not the full stable spectrum.

\section{Local detection by arbitrary separable reductions}
\label{rat31sec}

A cyclic group of deck transformations was useful in
Theorem~\ref{r30fx:fixed}. We can test the same fixed character
on a rational cover with no deck transformations at all. The
argument uses two roots in a single valued overfield. It also
works in positive characteristic.

Let $B$ be nonarchimedean with infinite residue field $k_B$,
write $\mathcal O_B$ for its valuation ring, and give $z$ the
unit Gauss norm. Fix an integral character $P$ of $B$ and
let $\mathcal X(P)$ be its extensions to $B(z)$ with the
prescribed norm and pointwise topology. Write $G$ for the greatest
point constructed below. We say $f\in B(T)$ has separable
reduction of degree at least two if a presentation by integral
polynomials has nonzero reduced denominator and the reduced
quotient $\bar f\in k_B(T)$, after cancellation, has degree
at least two and nonzero derivative.

\begin{lem}[Interpolation at different residues]\label{nodes31}
For any valued extension $L/B$ and integral character $R$ above
$P$, let $w$ range over elements of norm one whose residues
are transcendental over $k_B$. The pullbacks $R_w$ along
$z\mapsto w$ belong to $\mathcal X(P)$. For every neighborhood
of $G$, at most finitely many distinct residues of these $w$
can give a pullback outside the neighborhood.
\end{lem}
\begin{proof}
Transcendence makes each substitution isometric, by dividing a
polynomial by a coefficient of largest norm and then reducing.
We prove the one-variable estimate \eqref{eq:gausserror} when
only the residue field is assumed infinite. Take an extension
$Q$ to $B(z)$ by Theorem~\ref{t:motextension}. For a polynomial
array $D$ of degree at most $b$ let $M_n$ be the largest
$P$-value of a coefficient array of $D^{\bp n}$ and $N=nb+1$.
For any Gauss substitution subadditivity gives $R_w(D)^n\le NM_n$.
If $N$ nodes with different residues have $R_w(D)\le a$,
the Vandermonde inverse has integral entries since all differences
are units. Interpolation of the power gives $M_n\le Na^n$.
Apply this to the substitutions $z+c$ in $Q$, using one
integral lift $c$ of each residue class. With
$H(D)=\sup_c Q_{z+c}(D)$ this gives $M_n\le NH(D)^n$.
Consequently every pullback is at most $H(D)$ by taking roots,
and any $0\le a<H(D)$ bounds the values at only finitely many
residues, by choosing $n$ with $N^2a^n<H(D)^n$. Thus the
translates of $Q$ converge along the cofinite filter to $H$,
first on polynomial arrays and then on fractions since
denominators have fixed norm. Character identities and order
inequalities pass to pointwise limits. This gives the greatest
extension $G=H$ and the assertion for any finite list of arrays.
\end{proof}

Interpolation lets us compare lifts from different branches of a single rational function.

\begin{thm}[The test on a rational subfield]\label{rational31}
Let $f$ have separable reduction of degree at least two. The
following conditions are equivalent:
\begin{enumerate}
\item $P$ has a unique extension at the given Gauss norm.
\item Restriction to $B(f(z))$ is injective on some neighborhood
of $G$ in $\mathcal X(P)$.
\end{enumerate}
If uniqueness fails, arbitrarily close to $G$ there is a single
character with another distinct nearby lift of its restriction
for each member of any prescribed finite list of such functions.
\end{thm}
\begin{proof}
Assume $Q\ne G$. Extend $Q$ to $R$ on an algebraic closure
of $B(z)$ with an extended absolute value by
Theorem~\ref{t:motextension}. After clearing denominators there
is a polynomial array $D$ with $Q(D)<G(D)$. For a finite list
$f_i$ choose $a\in\mathcal O_B$ such that every $\bar f_i$ is
regular and has nonzero derivative at $\bar a$. Only finitely
many residues are excluded. Put
\[
 u(T)=a+1/T,\qquad F_i=f_i\circ u .
\]
No reduced function $\bar F_i$ has a nonzero additive period,
even over an extension field. Indeed at infinity its expansion
starts with $\bar f_i(\bar a)+\bar f_i'(\bar a)/T$.
Translation by $\delta$ changes the coefficient of $T^{-2}$
by $-\delta\bar f_i'(\bar a)$.

For each lift $c$ used in the lemma take $x_c=z-c$.
Choose a solution $w_{i,c}$ of
$F_i(w_{i,c})=F_i(x_c)$ whose residue differs from $\bar x_c$.
Indeed the reduced equation after cancellation has at least two
distinct simple roots since $\bar x_c$ is transcendental and the
rational function is separable. Every root is transcendental
over $k_B$, hence finite and away from the cancelled factors.
A lift exists by the simple-root form of Hensel's lemma in
the algebraically closed valued overfield, where the original
denominator is a unit at this lift.

As $c$ varies, the $\bar w_{i,c}$ are distinct for each $i$,
since equality would give a period of $\bar F_i$ by
transcendence of $\bar z$. Also any fixed residue $v$ occurs
only finitely often as $\bar w_{i,c}+\bar c$. Otherwise
\[
           \bar F_i(v-T)=\bar F_i(\bar z-T)
\]
as rational functions of $T$, since the equality would hold at
infinitely many constants. Thus $v-\bar z$ would be a period,
forcing $v=\bar z$, contrary to the choice of root.

Use the pullbacks of $R$ by $u(x_c)$ and $u(w_{i,c})$. All tend
to $G$ by Lemma~\ref{nodes31}, and the first agrees with the
$i$th over $B(f_i(z))$. To distinguish them evaluate on the
array $D(u^{-1}(z)+c)$. Its first value is $Q(D)$, whereas
the $i$th value is $R(D(w_{i,c}+c))$, tending to $G(D)$ by the
same lemma. Avoiding the finite exceptional sets for the entire
list proves the simultaneous assertion. The converse follows
from injectivity on a singleton.
\end{proof}

In positive residue characteristic $p$ one can test $z^p-z$,
whereas the proof does not apply to $z^p$. In residue
characteristic zero the result applies to every rational function
of degree at least two over a trivially valued subfield.
Whether the local test always succeeds remains open.

\section{A single sequence for arbitrary residue fields}\label{escape32sec}

The translation argument in Section~\ref{rat31sec} uses infinitely many residue classes in the
ground field. Instead we take preimages of the Gauss variable under
polynomials of increasing degree. This gives one sequence for every
rational test at once. The exceptional index from which a test works
may depend on the test.

Let $B$ be a nonarchimedean field with residue field $k_B$, possibly
finite. Fix an integral character $P$ over $B$. The unit Gauss
norm on $B(z)$ is the maximum coefficient norm on polynomials,
extended to fractions by division. As in Section~\ref{rat31sec},
write $\mathcal X(P)$ for the space of integral characters at this
norm restricting to $P$, ordered pointwise and with the topology
of pointwise convergence. Fix a valued algebraic closure
$L$ of $B(z)$. Its residue field is algebraically closed: a monic
lift of a monic polynomial splits into linear factors with integral
roots, by the ultrametric inequality. Write $\kappa$ for the
algebraic closure of $k_B$ in this residue field and $s=\bar z$.
For $m\ge1$ put
\[
                H_m(T)=T^m(T-1).
\]
Choose all positive $m$ in residue characteristic zero and all
positive multiples of the residue characteristic otherwise. Limits
below run over this sequence. We use the same symbol for the
reduction of $H_m$.

\begin{lem}[Separation on a correspondence of curves]\label{escapecurve32}
Let $a_m,b_m$ be transcendental over $\kappa$ in the residue field,
with $H_m(a_m)=s$ and $a_m\ne b_m$. Suppose
$F(a_m)=F(b_m)$ for one nonconstant $F\in\kappa(T)$. Then
$H_m(b_m)$ eventually avoids each finite set of residues.
\end{lem}
\begin{proof}
Suppose $H_m(b_m)=w$ on an infinite subsequence. The element $w$
is transcendental over $\kappa$ and algebraic over $\kappa(s)$.
There are finitely many irreducible components of $F(X)=F(Y)$ in
$\mathbb P^1\times\mathbb P^1$. On a further subsequence all the
pairs represent the generic point of the same nondiagonal component.
Indeed each pair defines a point of the product over $\kappa$
whose residue field has transcendence degree one. Its closure is a
curve because the first coordinate is transcendental and the second
is algebraic over the first. Since $a_m\ne b_m$, this closure cannot
be the diagonal.
Let $x,y$ be its coordinate functions on its smooth projective model
$C$. Thus $x,y$ are distinct and nonconstant. On the smooth projective
model $C'$ of $\kappa(s,w)$ the two functions $s,w$ are fixed.
For each index there is a finite morphism $C\to C'$ with pullbacks
$H_m(x),H_m(y)$. To see this, identify $\kappa(C)$ with
$\kappa(a_m,b_m)$ through the given generic point. Under this
identification the pair $H_m(x),H_m(y)$ maps to $s,w$.
Hence $\kappa(s,w)$ embeds into $\kappa(C)$, and the extension
is finite since $x$ satisfies $H_m(X)-s=0$ after pullback and
$y$ is algebraic over $\kappa(x)$. Apply the function field
correspondence \cite[\S53.2]{FieldStacks}. Their orders at a point upstairs are
the corresponding orders downstairs multiplied by the same
ramification index, including for inseparable morphisms. Indeed a
nonzero rational function downstairs is a uniformizer to its order
times a local unit. The pullback of the unit is a unit, and the order
of the pulled-back uniformizer is the ramification index.

At any zero or pole $v$ of $y$, the order of $H_m(y)$ is respectively
$m\operatorname{ord}_v y$ or $(m+1)\operatorname{ord}_v y$.
The image of $v$ must be one of the finitely many zeros and poles of
$w$. If $x(v)=c$ is finite and nonzero, then
\[
 \operatorname{ord}_v(H_m(x)-H_m(c))=\operatorname{ord}_v(x-c)
\]
for all sufficiently large indices. Indeed the derivative at $c$
is $c^{m-1}((m+1)c-m)$, nonzero by the choice of indices in positive
characteristic and with at most one exception in characteristic zero.
The order on the right bounds the ramification index, since the
pullback on the left vanishes there. This contradicts the unbounded
order in absolute value of $H_m(y)$.

Consequently $x(v)$ is zero or infinity. It cannot be infinity
at a zero of $y$, or zero at a pole of $y$. Otherwise the ratio of
the orders of $H_m(y)$ and $H_m(x)$ would be a fixed nonzero rational
number times $m/(m+1)$ or $(m+1)/m$. Only finitely many ratios are
possible on $C'$ at zeros or poles of $w$. Thus the zeros and poles
of $y$ occur at the corresponding zeros and poles of $x$. Their
orders agree: at the common value zero or infinity, compose with
$F$ and use a uniformizer at its image. The local degree of $F$ at
the common value multiplies both orders by the same integer.
Also $\deg x=\deg y$ by $F(x)=F(y)$. The two divisors coincide.

We have $y=c_0x$ for a constant $c_0\ne0,1$. The ratio
\[
 \frac{H_m(y)}{H_m(x)}=c_0^m\,\frac{c_0x-1}{x-1}
\]
is a nonconstant fractional linear function of $x$. It generates
$\kappa(x)$ and belongs to the image of $\kappa(s,w)$ in $\kappa(C)$.
It follows that $[\kappa(s,w):\kappa(s)]\ge m+1$, the degree of
$H_m$. This is impossible on an infinite subsequence.
\end{proof}

The next result concerns rational functions represented by integral
polynomials with nonzero reduced denominator. The separable degree of
a nonconstant reduced quotient $F$ means the separable degree of
$k_B(T)/k_B(F)$. Equivalently it is the number of distinct geometric
points of a generic fiber. We allow a further inseparable factor.

\begin{thm}[Simultaneous detection without a residue field bound]\label{detect32}
There is a greatest point $G$ of $\mathcal X(P)$. If this space has
any other point, there is a sequence $Q_m\to G$ in it with the
following property. For each rational function $f$ whose reduction
has separable degree at least two, there are, for all sufficiently
large $m$, points $Q'_{f,m}$ such that
\[
 Q'_{f,m}\longrightarrow G,\qquad Q'_{f,m}\ne Q_m,\qquad
 Q'_{f,m}|_{B(f(z))}=Q_m|_{B(f(z))}.
\]
In particular local injectivity of any one such restriction at $G$
is equivalent to uniqueness. The sequence $Q_m$ is independent of
$f$.
\end{thm}
\begin{proof}
First repeat the interpolation in Lemma~\ref{nodes31}, replacing
$z+c$ by $z^j$ for $j=1,2,\ldots$. These have pairwise distinct
transcendental residues, so the Vandermonde inverses are integral.
For clarity, on a polynomial array $D$ of degree at most $b$ put
$M_n$ equal to the largest $P$-value of a coefficient of its
$n$th tensor power and $N=nb+1$. By Theorem~\ref{t:motextension}
choose a lift $Q$ to $B(z)$ and put $H(D)=\sup_j Q(D(z^j))$.
This supremum is finite by \eqref{eq:motlip}, since each entry at
a node is bounded by the largest absolute value of its coefficients.
Write $D(T)^{\bp n}=\sum_{r=0}^{N-1}D_rT^r$, including zero
coefficients. For $N$ chosen nodes the determinant of the evaluation
matrix is the product of their pairwise differences and is a unit.
Thus each $D_r$ is an integral linear combination of the $N$
evaluated arrays. Subadditivity and scalar homogeneity give
$M_n\le N H(D)^n$. Every substitution $u$ of transcendental residue
in a valued extension with character $R$ over $P$ satisfies
$R(D(u))^n\le N M_n$ by evaluating the same expansion termwise.
Taking roots in $R(D(u))^n\le N^2H(D)^n$ gives $R(D(u))\le H(D)$
because $N^{2/n}\to 1$. In particular, using $u=z$ for any
extension to $B(z)$ shows that the bound is independent of the
chosen lift in the sense that it dominates all lifts, including
their pullbacks along $z\mapsto z^j$. Interchanging the chosen
lifts gives equality of their suprema.
For $0\le t<H(D)$ choose $n$ with $N^2 t^n<H(D)^n$.
There cannot be $N$ different residues in a single such field with
$R(D(u))\le t$, since interpolation would give $M_n\le Nt^n$.
This proves convergence along any sequence escaping finite sets of
residues. Taking $u=z^j$ constructs $G$ as a pointwise limit, with
the same conclusion for fractions by the fixed scalar norm.
All character axioms pass to this limit.

Now extend a point $Q\ne G$ to $R$ on $L$ using
Theorem~\ref{t:motextension}. Fix a polynomial array $D$ with
$Q(D)<G(D)$, clearing denominators. Choose a root $u_m$ of
$H_m(u_m)=z$. It has norm one, and $a_m=\bar u_m$ is
transcendental. These residues are distinct, since a common root
would satisfy $a_m^{m-m'}=1$ for two different indices.
Let $Q_m$ be the pullback of $R$ by $z\mapsto u_m$. Then $Q_m\to G$.

Write $f=A/B_0$ in the specified presentation and let $F$ denote
its reduction after cancellation. The equation $F(T)=F(a_m)$ has
a root $b_m\ne a_m$ by the separable degree assumption. This root
is transcendental and avoids all cancelled factors. We can lift it
to a solution $v_m$ of $f(v_m)=f(u_m)$ even if it is a multiple
root in reduction. Indeed $A(T)-f(u_m)B_0(T)$ has nonzero reduction.
Factor it into linear factors in $L$, normalizing each to have
Gauss norm one. Their product still has norm one because the
product of the reductions is nonzero. The remaining scalar is a
unit. Some reduced linear factor must vanish at $b_m$, and its
leading coefficient is a unit. Its root gives $v_m$ and the
denominator there is a unit.

Each value $F(b_m)$ occurs only finitely often, since the $a_m$
are distinct. Hence $Q'_{f,m}$ obtained by substitution of $v_m$
converges to $G$ and agrees with $Q_m$ on the stipulated field.
The substitutions agree on every entry of every array over
$B(f(z))$, because they fix $B$ and take $f(z)$ to the same
element of $L$. The array $D(H_m(z))$ has $Q_m$-value $Q(D)$. Its $Q'_{f,m}$-value
tends to $G(D)$ by Lemma~\ref{escapecurve32} and the interpolation
just proved. The two points therefore differ for all sufficiently
large indices. The distinguishing array may depend on $m$, while
the two convergences to $G$ are pointwise on fixed arrays. Thus
any neighborhood of $G$ contains both points for large $m$,
excluding local injectivity. If the fiber is a singleton, every
restriction is injective on it.
\end{proof}

For example in residue characteristic $p>0$ the reduction
$(T^d+T)^p$ with $d>1$ prime to $p$ has zero derivative but
separable degree $d$. The result applies over a finite residue field
as well. A purely inseparable reduction of separable degree one
does not supply the second residue used in this proof. The criterion
leaves open the existence of two extensions of a fixed character.

\section{Limitations and open problems}\label{s:open}

The determinant constructions concern invariant states. The distinction
from ordinary extensions leads to three questions.
\begin{enumerate}
\item Over a trivially valued algebraically closed field of
characteristic zero, must two integral characters at a prescribed
extension norm coincide if they restrict to the same ordinary
character? Equivalently, does the universal test of
Theorem~\ref{AH} always succeed?
\item For a fixed $B,P$ as in Theorem~\ref{detect32}, what additional
conditions permit local detection by a rational function of degree
at least two whose reduction has separable degree one?
\item For a finite group scheme in positive characteristic, which
characters of the stable spectrum occur beyond the families
constructed here?
\end{enumerate}

\subsection{Remaining spectral and cycle questions}
For a fixed character the exceptional logarithmic radii in
Theorem~\ref{AK} have measure zero. The origin is still a possible
exception. Even in one variable the argument does not remove every
nonzero exceptional radius for every character. Theorem~\ref{AL}
changes the quantifiers and gives a local topological test.
Metrizability of that space has not been proved. The star law
uses constancy on entire invariant spaces. A general proof of
the SPN inclusion in Zhou's Problem~8.1 would have to go beyond
that condition, as the nonsingleton cuts show.

\subsection{Does the scalar valuation suffice?}
For connected $G$, Theorem~\ref{th:canonical} makes the remaining
classification problem precise. Fix an ordinary character $f$ and
an invariant valuation $v$ on $K(G^k/\operatorname{diag}G)$. Classify
the invariant integral characters over this pair. Theorems~\ref{th:boreltest} and~\ref{th:fourfield} give
coefficient tests in the reductive and four-site settings. A universal
affirmative answer to uniqueness would require the comparisons of
Corollary~\ref{c:dualframe}. Even for the one-variable test in
Theorem~\ref{th:liftreduction} we have neither such a result for
arbitrary ordinary characters nor two distinct extensions of one
ordinary character at the same absolute value. A contraction can
exist on a space with more than one point. The different
characters in Proposition~\ref{p:cross} do not prove nonuniqueness
for fixed $v$. Indeed the top coefficient of the transformed $C_j$
is a regular function on the homogeneous space. Its value at the
chosen frame is already the maximum over constant translates, since
the other coefficients are smaller and a constant change of basis
cannot increase that maximum. Consequently the scalar valuation
itself distinguishes these examples. A genuine example of
nonuniqueness would have to agree on every such regular function.

For nonreductive groups Theorem~\ref{AI} gives parameters for
the full spectrum. It is useful to ask how to read them directly
from a chosen set of generators. The two inclusion
parameters of Theorem~\ref{t:twoGa} are both one for a character
given by frames. Conversely if both equal one, choose
$g_1=\left(\begin{smallmatrix}1&t^{-d}\\0&1\end{smallmatrix}\right)$
in the standard unipotent realization, $g_2=1$ over the field of
Section~\ref{s:alltree}. The invariant line is fixed and the largest
entry of the transformed bracket has absolute value $e^d$. The
polynomial power argument of that section gives wire rate $d$,
so uniqueness in Theorem~\ref{t:twoGa} supplies a realization. An
analogous finite formula in higher arity would require control
of both the envelope seminorm and the character over its field.

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
Run \path{flags.py} at the root of the archive. The frame and minor calculations are in \path{origin/checks}.

The following experiment tests the order sensitivity of
Theorem~\ref{new:tanflags}. It is independent of the proof.
For commuting square-zero $4$ by $4$ matrices $A,B$ over $\mathbf F_2$,
let $h(A,B)$ be the dimension after taking homology first for
$A$, then for the induced $B$. We compute
\[
 h(A,B)=4-2\left(\operatorname{rank}
 \begin{pmatrix} A&0\\B&A\end{pmatrix}-\operatorname{rank}A\right).
\]
Indeed the projection of the block image onto the first coordinate
has dimension $\operatorname{rank}A$. Its kernel in the image has
second coordinate $B(\ker A)+\operatorname{im}A$. The induced
rank is the dimension of this sum less $\operatorname{rank}A$,
giving the formula. The three orders begin with $A,B,A+B$,
respectively, and end with $B,A,A$. The program \texttt{flags.py}
uses binary elimination on a GPU over all $2^{32}$ ordered pairs.
With \texttt{--cpu} it first lists all square-zero matrices,
then constructs images and kernels explicitly. Both implementations
give the following counts for the three dimensions.
\[
\begin{array}{c|rrrrrr}
(h_1,h_2,h_3)&(0,0,0)&(0,0,2)&(0,2,0)&(2,0,0)&(2,2,2)&(4,4,4)\\
\hline
\text{count}&7350&630&630&630&1575&1
\end{array}
\]
Thus $1890$ of $10816$ admissible ordered pairs distinguish flags
in this test. The count is over matrices, with no division by
change of basis.

\subsection{Exact tests on three sites}
Two further tests used a GeForce RTX 3050 Laptop GPU, CuPy 14.2.0,
Python 3.14.4 and CUDA runtime 12.9. A separate Python 3.12.16
implementation on a CPU used integers of arbitrary precision. Both
produced identical counts and sums. They test consequences of the
estimates on explicit inputs. They do not evaluate a random functional
from the simultaneous comparison law.

For the first test take one three-site edge of size two with maps
$g_i$ of size $3$ by $2$, entries $-1,0,1$, and independent columns.
There are $26$ choices for the first column and $24$ for the second,
since among the $27$ possible vectors exactly zero and the two signs
of the first column are on its line. Write
$g_i^tg_i=\left(\begin{smallmatrix}a_i&b_i\\b_i&c_i\end{smallmatrix}\right)$.
Expanding the squared norm of the sum of two pure tensors gives
$F=\prod_i a_i+2\prod_i b_i+\prod_i c_i$. Formula
\mbox{(6.5)~\cite{companion3}} in the neutral case gives
\[
 F^2\ge4\prod_i(a_i c_i-b_i^2).
\]
Among $624^3=242\,970\,624$ ordered triples there were $940\,032$
equalities and no violations. In $373\,248$ triples the two columns
agreed modulo two at every site. The tensor is then even and $4\mid F$,
as checked separately. Indeed each column is nonzero modulo two and
the two are proportional over $\mathbb F_2$ exactly when their minors
are all even.

The second test uses a full sum of two triangle tensors, each with
three two-site edges. The first has weight matrix $\operatorname{diag}(1,t^2)$
on every edge and overall scalar $c$. The second uses $u,d'$ instead
of $t,c$. The squared norms are $c^2(1+t^4)^3$ and
$(d')^2(1+u^4)^3$. In the first summand the archimedean pivot term
is $\log(ct^3)$, since each edge contributes $\tfrac12\log(t^2)$.
Both geometric prices are the same. The equal-weight archimedean
step of Proposition~\mbox{7.1~\cite{companion3}} and \mbox{(6.5)~\cite{companion3}} give
\[
 c^2(1+t^4)^3+(d')^2(1+u^4)^3\ge16cd'(tu)^3 .
\]
This also follows directly by two arithmetic--geometric mean inequalities.
For $1\le t,u\le12$ and $1\le c,d'\le256$ the $9\,437\,184$ ordered
pairs gave $256$ equalities and no violations. Equality requires
$t=u=1$ and $c=d'$. The largest sum is at most
$2\cdot256^2(1+12^4)^3<2^{61}$. The device tests use exact integer
products and 64-bit counters. The archive contains the two programs,
environment data, the precise checksum conventions and both outputs.

\subsection{Invariant factors of products in dimension three}
The matrix description in Section~\ref{s:higher} admits a check that
tests the sign of the valuation, reversal under inversion and the
ordering of repeated exponents. Take $D_a=\operatorname{diag}(t^{a_i})$
over $\Q((t))$ and write
\[
 X=D_a A D_b,\qquad Y=D_c B D_d,\qquad
 \begin{array}{ll}
 a=(0,1,4),&b=(0,2,3),\\
 c=(0,1,5),&d=(0,2,6).
 \end{array}
\]
Independently let $A,B$ run over the $11\,808$ invertible matrices
among the $3^9$ matrices with entries $-1,0,1$. Denote the increasing
elementary-divisor orders of $X,Y,XY$ by $x,y,z$. These are the
negatives of the decreasing logarithmic absolute values when
$|t|=e^{-1}$. Their sums are $10,14,24$. For $1\le i,j\le3$ test
\[
 z_{i+j-1}\ge x_i+y_j\quad(i+j\le4),\qquad
 z_{i+j-3}\le x_i+y_j\quad(i+j\ge4).
\]
The second set follows from applying the first to the inverse
product, reversing both index lists and changing signs. These are
twelve specific inequalities for each pair.

For minors of orders one and two the middle exponents $b+c=(0,3,8)$
have distinct subset sums at fixed size. In the Cauchy--Binet
expansion of a fixed minor the terms indexed by different middle
subsets thus have distinct orders. Taking a minimum over nonzero
terms is exact. The first order and the minimum order of a minor
of size two give the first coordinate and the sum of the first
two coordinates. The determinant gives the last coordinate by
subtraction. The script \texttt{cartan\_gpu.py} used the same GPU
and software versions as above to enumerate the $139\,428\,864$
ordered pairs, with integer arithmetic and no tolerance.

For a second method, classify $A$ by the first supported row in
each column and the first supported row pair in each column pair
of its second compound matrix. Use the same six indices for
$B^{\mathsf T}$. The two outer weight lists have strictly increasing
subset sums in lexicographic order for each of these sizes. Fixing
a middle subset therefore makes the smallest possible outer order
on each side depend only on these six indices. Minimizing over the
middle subsets shows that the two signatures determine the orders
for $XY$. Using just one signature gives the same conclusion for
$X$ or $Y$. There are $22$ classes on each side.

The script \texttt{cartan\_cpu.py} multiplies representative matrices
over the integers at $t=8$ and weights by both class sizes. For a
nonzero minor of order one or two the leading coefficient is an
integer of absolute value at most four, since a ternary two-row
minor has absolute value at most two and the middle subset is unique
at the least order. Thus the largest power of eight dividing the gcd
of all minors of each size recovers their minimum order. Size three
uses the determinant orders above, since a product of constant
determinants can be divisible by eight. The computations agree on
all sixteen recorded statistics, including zero violations and
$5\,907\,136$ pairs with repeated coordinates in $z$. The check
concerns this finite set of positions. It cannot test surjectivity
of a character extension or determine an entire spectral fiber.

\subsection{Four sites and the effect of the constant field}\label{s:fourcheck}
The determinant in Section~\ref{s:slfour} suggests a finite test in
which the choice of scalar field matters. Work over $\Q((t))$ with
$|t|=e^{-1}$ and the maximum norm on coordinates. For four frames
$g_i\in\mathrm{SL}_2(\Q((t)))$ let
\[
 [ij]=g_i\begin{pmatrix}0&1\\-1&0\end{pmatrix}g_j^{\mathsf T},
 \qquad d_{ij}=\log\|[ij]\|,\qquad U=[12][34],\qquad V=[13][24].
\]
Place both columns in site order. Keep the original labels throughout,
even when the sums $p=d_{12}+d_{34}$ and $q=d_{13}+d_{24}$ are out
of the order in \eqref{eq:fourpq}. They equal $\log\|U\|$ and
$\log\|V\|$. Write $D_i$ for the perimeter omitting $i$ and
$D=\max_i D_i$ as in \eqref{eq:fourrad}.

In fact $\log\|U\wedge V\|=D$ for these frames, where the exterior
coordinates are the two-row minors. To see the upper bound let $\tau_i$
swap the two copies at site $i$ in $U\otimes V$. Expand
\[
 U\otimes V-V\otimes U
   =\sum_{i=1}^4 \tau_1\cdots\tau_{i-1}(1-\tau_i)(U\otimes V).
\]
If $j,k$ are the partners of $i$ in $U,V$, antisymmetrizing at $i$
gives the alternating tensor at that site times $[jk]$, up to sign,
since $\det g_i=1$. The two untouched brackets join $j,k$ to the
remaining site. Thus each summand has norm $e^{D_i}$. Conversely, at
the three sites other than $i$ contract both columns against the same
respective rows $(1,c_j)$ with $c_j\in\Q$. The two-coordinate
determinant is, up to sign, the product of the three evaluated
brackets on those sites. Each bracket's leading coefficient after
evaluation is a nonzero polynomial in the row parameters, since
$1,c_j,c_k,c_jc_k$ are distinct monomials. Their product is nonzero
at some rational tuple. This contraction has integral coefficients
and yields a determinant of absolute value $e^{D_i}$, proving the
reverse inequality.

Choose a row $j$ with $|V_j|=\|V\|$. For
$M_{rs}=U_rV_s-U_sV_r$ the identity
$M_{rs}=(V_sM_{rj}-V_rM_{sj})/V_j$ shows that the pivot minors
already attain the maximum. Consequently $\lambda=U_j/V_j$ minimizes
$\log\|U-\lambda V\|$ over $\Q((t))$ with value $D-q$, since
$(U-\lambda V)\wedge V=U\wedge V$ for every $\lambda$. Over the
constant field we therefore test
\[
       m=\min_{\lambda\in\Q}\log\|U-\lambda V\|\ \ge\ D-q .
\]
All nonzero constants have norm one, so $m=p$ if $p\ne q$. When
$p=q$, any improvement on $\lambda=0$ must cancel the coefficient
of $t^{-q}$ in the pivot row. This determines the only candidate
by division of the two coefficients at that order.

We used all $32^4=1\,048\,576$ ordered quadruples with repetitions from
\[
 g=\begin{pmatrix}t^{-w}&t^{-w}(a+bt)\\0&t^w\end{pmatrix},
 \qquad a,w\in\{0,1,2,3\},\qquad b\in\{0,1\}.
\]
The script \texttt{four\_gpu.py} computes the pivot minors by integer
convolution, using one thread per quadruple on the same GPU as above.
For row bits $r_i\in\{0,1\}$ both entries have a common factor
$t^{\sum_i(2r_i-1)w_i}$. The remaining polynomials have coefficient
bounds $(9,6,1)$ in increasing degree, by multiplying two linear
factors with bounds $(3,1)$. The corresponding bounds on a minor
are $(162,216,108,24,2)$ by twice the convolution. Clearing the
candidate denominator in the difference gives a bound of $162$.

Independently, \texttt{four\_cpu.py} evaluates $t^3g$ at $t=257$
and computes all $120$ minors over the integers. Each nonzero
leading coefficient has absolute value below $257$ by the preceding
bounds. Thus the order at $257$ of the gcd of the entries gives
their least order after the shift, which is $6$ for brackets, $12$
for columns and $24$ for minors. Centered residues after removing
the common power recover the leading column coefficients exactly.
The three double transpositions preserve each matching and reverse
an even number of bracket signs. The CPU counts one representative
per orbit with its actual multiplicity. Each nonidentity element
fixes $32^2$ tuples, giving $(32^4+3\cdot32^2)/4=262\,912$ orbits.

Both methods agree on all eleven statistics. The exterior norm
identity holds throughout. The constant-field bound is an equality
in $919\,504$ cases and strict in $129\,072$. There are $634\,576$
ties $p=q$, including $427\,576$ ties of all three matching sums.
The maximum perimeter occurs at least twice in $545\,152$ cases.
In $238\,104$ cases a constant lowers the norm of $U$.

The largest observed gap $m+q-D$ is five. Take all $w_i=3$ and the
four values of $a+bt$ equal to $0,1,2,3+t$ in that order. Every
$d_{ij}=6$, hence $p=q=12$ and $D=18$. The row with all bits zero
is $t^{-12}(1+t,4+2t)$ and every other entry has norm at most $e^6$.
The unique improving constant $1/4$ leaves $t^{-11}/2$ in that row.
Thus $m=11$ although the minimum over the Laurent series field is
$6$. The finite counts measure this distinction for the displayed
family of frames.

\section*{Provenance and review}
ChatGPT and Codex assisted
in the mathematical development, literature review, computations,
writing and preparation of the diagrams. Letters and numbers refer to results within this article unless an external citation is given. The numerical tests do not certify the
general proofs. This draft awaits independent mathematical review.

\end{document}